\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}

\newcommand{\OO}{\mathcal O}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Qbar}{{\overline{\QQ}}}

\usepackage{graphicx}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Alb}{\operatorname{Alb}}
\providecommand{\Bir}{\mathrm{Bir}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\Bpinf}{B_{p,\infty}}
\providecommand{\Burn}{\mathrm{Burn}}
\providecommand{\CHM}{\mathrm{CHM}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Fix}{\operatorname{Fix}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Grass}{\mathbf{G}}
\providecommand{\Gr}{\operatorname{Gr}}
\providecommand{\Hdg}{\mathrm{Hdg}_\ZZ}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\KVd}[2]{K_0(\mathrm{Var}^{\leq #2}_{#1})}
\providecommand{\Kadd}{K_0^{\oplus}}
\providecommand{\Kahl}{\mathrm{K\ddot ah}}
\providecommand{\Kbl}[1]{K_{\mathrm{bl}}(\mathrm{Sm}^{\mathrm c}_{#1})}
\providecommand{\Khat}{\widehat{K}_0(\mathrm{Var}_\CC)}
\providecommand{\LF}{\operatorname{LF}}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\NUM}{\mathrm{NUM}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\Nrd}{\operatorname{Nrd}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\Pj}{\mathbb{P}}
\providecommand{\Qbar}{{\overline{\QQ}}}
\providecommand{\Ralg}{{\RR_{\mathrm{alg}}}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Rrat}{R_{\mathrm{rat}}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\SF}{\operatorname{SF}_1}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\ZSB}[1]{\ZZ^{(\SB_{#1})}}
\providecommand{\Zar}{\operatorname{Zar}}
\providecommand{\addcat}{\operatorname{add}}
\providecommand{\add}{\operatorname{add}}
\providecommand{\age}{\operatorname{age}}
\providecommand{\gr}{\operatorname{gr}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\perf}{\operatorname{perf}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\wdim}{d}
\hypersetup{pdftitle={The Grothendieck ring of varieties is not reduced in characteristic zero},pdfauthor={David Ganz}}
\title{The Grothendieck ring of varieties is not reduced in characteristic zero}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the Grothendieck ring of varieties $K_0(\mathrm{Var}_k)$ contains nonzero nilpotent elements for
every field $k$ of characteristic $0$, answering a question of Bot, Cangini and van~Santen. The nilpotents are
differences $x=[A']-[A]$ of classes of abelian varieties with $A'\times A\cong A\times A\cong A'\times A'$ and
$A'\not\cong A$; they satisfy $x^2=0$ and $x\notin\mathbb L\cdot K_0(\mathrm{Var}_k)$. Such pairs arise from stably
free, non-free modules over the endomorphism ring, the first case being a maximal order of class number $2$ in
the definite quaternion algebra of discriminant $11$. The observation that the classical failure of cancellation
for such orders yields an element of square zero, and not only a zero divisor, is the starting point; the work is
in realising the orders as endomorphism rings over a given field and in analysing the consequences.

Over $\mathbb C$ we give a direct construction in dimension $4$; over $\mathbb Q$ an explicit fourfold; over an
arbitrary field of characteristic $0$ a witness of bounded dimension whose nilpotent persists under every field
extension. We determine the least dimension of such a pair over several fields: $4$ over algebraically closed
fields and over $\mathbb Q$, $2$ over $\mathbb Q(i)$ and most $\mathbb Q_p$, and $8$ over $\mathbb R$. We classify the
nilpotent differences of abelian varieties, prove that over an algebraically closed field a nilpotent difference
of an abelian variety and a connected smooth projective variety forces the latter to be abelian, and show that
the nilradical contains elements of every order, is not finitely generated and is not stable under the Kapranov
operations, and that the unit group of the ring is not finitely generated.

We show that these nilpotents are invisible to the standard integral realizations, relate their survival after
inverting $\mathbb L$ to $\mathbb L$-equivalence of abelian varieties, produce nonzero square-zero elements annihilated
by $\mathbb L$, and prove that the two abelian varieties need not be derived equivalent. We transfer the result to
quotients, graded and relative variants of the ring and to complex tori, show that numerical motives give a
reduced ring, and realise the nilpotents by schemes of lines on smooth hypersurfaces and by varieties of
prescribed Kodaira dimension. In positive characteristic we prove non-vanishing only in dimension at most $2$;
whether the ring is reduced there, and whether the localisation at $\mathbb L$ is reduced in any characteristic,
remain open.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{s:intro}

\subsection{The question}

Let $k$ be a field. The Grothendieck ring of varieties $\KVar{k}$ is the abelian group generated by the
isomorphism classes $[X]$ of $k$-varieties, subject to the scissor relations $[X]=[Z]+[X\setminus Z]$ for closed
$Z\subset X$, with product $[X][Y]=[X\times_k Y]$. It is the universal recipient of additive and multiplicative
invariants: point counts, Euler characteristics, Hodge polynomials, classes of motives. Its ring structure has
turned out to be much less tame than those invariants suggest. Poonen~\cite{Poonen02} showed that $\KVar{k}$ is not
a domain when $\operatorname{char}k=0$; Koll\'ar~\cite{Kollar05} and Naumann~\cite{Naumann07} gave further zero
divisors; Borisov~\cite{Borisov18} showed that the class $\LL=[\mathbb A^1]$ itself is a zero divisor, and
several families of $\LL$-torsion classes are now known~\cite{IMOU16,IMOU20,KuznetsovShinder18}.

One elementary property was left undecided by all of this. A ring is \emph{reduced} if it has no nonzero nilpotent
element. Bot, Cangini and van~Santen~\cite{BCvS25} recently asked, in the title of their note, whether the
Grothendieck ring of varieties contains nilpotent elements. They proved that a closely related ring does: over an
algebraically closed field of characteristic $11$ or $\ge 17$ the blow-up ring $\Kbl{k}$, generated by smooth
complete varieties modulo the blow-up relations, contains a nonzero element of square zero, the difference of
two supersingular elliptic curves. In characteristic $0$ the blow-up ring coincides with $\KVar{k}$ by Bittner's
theorem~\cite{Bittner04}, but there the construction has no input, because products of elliptic curves over a
field of characteristic $0$ can be cancelled. The characteristic-$0$ question was left open.

This paper answers it.

\begin{theorem}\label{I:t:main}
Let $k$ be a field of characteristic $0$. Then $\KVar{k}$ is not reduced. More precisely, there are abelian
varieties $A$ and $A'$ over $k$, of the same dimension, such that
\[
 x=[A']-[A]\ne 0,\qquad x^2=0,\qquad x\notin\LL\cdot\KVar{k}.
\]
Over $\CC$, over $\Qbar$ and over $\QQ$ one can take $\dim A=4$, and over $\QQ$ the varieties are given by
explicit equations.
\end{theorem}

The statement over $\CC$ is Theorem~\ref{A:t:mainC}; over an arbitrary field of characteristic $0$ it is
Theorem~\ref{C:t:main}; the explicit example over $\QQ$ is Theorem~\ref{B:t:fourfoldQ}. The rest of the paper
studies what the mechanism behind Theorem~\ref{I:t:main} does and does not give: which fields and which
dimensions it reaches, what the nilradical looks like, why the classical invariants cannot see these
nilpotents, how they interact with $\LL$ and with derived categories, what survives in positive characteristic
and in neighbouring Grothendieck rings, and which geometric constructions realise them.

\subsection{The mechanism}

The idea fits in a few lines. Let $A$ be an abelian variety over $k$ and $\Lambda=\End_k(A)$. Every finitely
generated projective right $\Lambda$-module $P$ gives an abelian variety $A_P=P\otimes_\Lambda A$ (Serre's
tensor construction), and $P\mapsto A_P$ is additive and fully faithful. Suppose that $P$ is \emph{stably free
but not free}: $P\oplus\Lambda\cong\Lambda^2$ and $P\not\cong\Lambda$. Then
\[
 A_P\times A\;\cong\;A\times A\;\cong\;A_P\times A_P,\qquad A_P\not\cong A ,
\]
the second isomorphism because $P\oplus P\cong\Lambda^2$ as well (Lemma~\ref{A:l:rankone}). Hence, for
$x=[A_P]-[A]$,
\[
 x^2=[A_P\times A_P]-2[A_P\times A]+[A\times A]=0
\]
in $\KVar{k}$, over any field. In characteristic $0$ the class $x$ is not zero: by the theorem of Larsen and
Lunts~\cite{LarsenLunts03}, in the form valid over every field of characteristic $0$
(Proposition~\ref{A:p:sb}), the quotient $\KVar{k}/(\LL)$ is the free abelian group on stable birational classes
of smooth projective varieties, and two stably birational abelian varieties are isomorphic. So $x\notin(\LL)$.
This is Theorem~\ref{A:t:mechanism}.

Orders with stably free non-free modules are classical. By the theorems of Eichler, Jacobinski~\cite{Jacobinski68},
Fr\"ohlich and Swan, an order in a semisimple $\QQ$-algebra can fail cancellation only if the algebra has a
totally definite quaternion factor; and for a maximal order $\OO$ in a definite quaternion algebra over $\QQ$,
\emph{every} right ideal $I$ satisfies $I\oplus\OO\cong\OO^2$, so cancellation fails exactly when the class number
of $\OO$ exceeds $1$. The smallest case is the algebra $(-1,-11)_\QQ$ of discriminant $11$, whose maximal orders
have class number $2$. Thus the whole problem is to produce, over a given field of characteristic $0$, an abelian
variety whose endomorphism ring is \emph{exactly} such an order. Over $\CC$ this is a statement about the very
general member of a family of abelian fourfolds with quaternionic multiplication; we prove it directly, from an
explicit family of period matrices, without the theory of Shimura varieties (Theorem~\ref{A:t:existence}). A
definite quaternion algebra cannot be the endomorphism algebra of an abelian surface over an algebraically
closed field of characteristic $0$ (Lemma~\ref{B:l:nosurface}), and
dimension $4$ is the least possible over every such field (Proposition~\ref{B:p:lowdim}).

\subsection{What was known}

We want to be precise about what is new here, because the ingredients are old.

The failure of cancellation for abelian varieties goes back to Shioda, and its connection with the Grothendieck
ring is due to Poonen~\cite{Poonen02}, whose zero divisors are $([A]+[B])([A]-[B])$ with $A\times A\cong B\times B$
and $A\not\cong B$. The closest earlier work is Ekedahl's~\cite{Ekedahl09}. He proved that if $A\times C\cong
B\times C$ for abelian varieties, then $B\cong I\otimes_{\End A}A$ for a locally free rank-one module $I$, that
cancellation therefore holds whenever $\End A$ is hereditary and no simple factor of $\End A\otimes\QQ$ is a
totally definite quaternion algebra, and he remarked that for maximal orders in definite quaternion algebras
cancellation does fail. He used this to produce zero divisors in localisations and completions of $\KVar{k}$. Ito,
Miura, Okawa and Ueda~\cite{IMOU20} took up the same circle of ideas for derived equivalent abelian varieties.
The existence of abelian varieties whose endomorphism ring is a prescribed order in a definite quaternion
algebra is likewise classical in spirit (Shimura~\cite{Shimura63}).

What does not seem to have been observed is the one-line computation above: the same module-theoretic identity
that gives a failure of cancellation, $P\oplus\Lambda\cong\Lambda^2$, also gives $P\oplus P\cong\Lambda^2$, and
therefore the difference $[A_P]-[A]$ does not merely divide zero; it squares to zero. We have found no
nilpotent element of $\KVar{k}$ in characteristic $0$ in the literature. In positive characteristic the element
of~\cite{BCvS25} is an instance of the same mechanism, with the endomorphism ring of a supersingular elliptic
curve as the order; we make the comparison exact in Theorem~\ref{F:t:bcvs}: at $p=11$ their element and ours come
from the \emph{same} order and the same ideal class.

\subsection{Fields and dimensions}

For which fields can one write the nilpotent down, and how small can it be? Call an abelian variety $A$ over $k$ a
\emph{witness} if $\End_k(A)$ has a stably free non-free module.

\begin{theorem}\label{I:t:fields}
\begin{enumerate}
\item[\textup{(a)}] \textup{(Theorem~\ref{C:t:main}.)} There is one number field $F$ such that every field $k$ of
characteristic $0$ carries a witness of dimension $4[kF:k]\le 4[F:\QQ]$, with endomorphism ring the maximal order
of $(-1,-11)_\QQ$. The resulting nilpotent stays nonzero, and outside $(\LL)$, after every extension of the base
field \textup{(Corollary~\ref{C:c:persist})}.
\item[\textup{(b)}] \textup{(Theorem~\ref{B:t:fourfoldQ}.)} Over $\QQ$ there is an explicit witness of dimension
$4$: the Weil restriction from $\QQ(i,\sqrt{-11})$ of an explicit quadratic twist of the elliptic curve
$y^2+y=x^3-x^2-7x+10$ with complex multiplication by $\ZZ[\tfrac{1+\sqrt{-11}}2]$.
\item[\textup{(c)}] \textup{(Theorems~\ref{B:t:surface} and~\ref{B:t:mindim}.)} The least dimension of a witness is
$4$ over every algebraically closed field of characteristic $0$ and over $\QQ$; it is $2$ over $\QQ(i)$, over
$\QQ_2,\QQ_3,\QQ_5,\QQ_7$ and over $\QQ_p$ for all $p$ outside a set of primes of density $2^{-7}$; and it is $8$
over $\RR$ \textup{(Theorem~\ref{B:t:real})}.
\end{enumerate}
\end{theorem}

Part~(a) requires a witness defined over a number field whose endomorphism ring does not grow over $\Qbar$ and
whose Galois conjugates are pairwise $\Hom$-orthogonal. We obtain it from a moduli space of abelian fourfolds
with quaternionic multiplication by a combination of Deligne's theorem of the fixed part, a dimension count on
the moduli space and Hilbert irreducibility in the form of Serre and Noot (Section~\ref{s:allfields}); a second
proof uses Andr\'e's normality theorem. The explicit example in~(b) has a feature worth recording: its nilpotent
is \emph{arithmetic}. It is nonzero in $\KVar{\QQ}$ and in $\KVar{\QQ_2}$ but becomes zero in $\KVar{\Qbar}$ and in
$\KVar{\RR}$, because over $\Qbar$ the fourfold is isomorphic to the fourth power of an elliptic curve, and over $\RR$
its endomorphism ring becomes Hermite (Theorem~\ref{B:t:real}). The witness
in~(a) is of the opposite, geometric kind. The value $8$ over $\RR$ reflects a rigidity of real structures: a real
abelian variety of dimension at most $7$ with an action of a definite quaternion algebra always acquires extra
real endomorphisms, and its endomorphism ring has cancellation.

The minimal dimensions in~(c) concern differences of two abelian varieties. Over an algebraically closed field
they are minimal among all differences $[A]-[Y]$ with $Y$ smooth, projective and connected, by the rigidity
theorem below.

\subsection{The nilradical}

Write $\ZZ[\AV_k]$ for the monoid ring of isomorphism classes of abelian varieties over $k$; in characteristic
$0$ it is a subring of $\KVar{k}$ meeting $(\LL)$ trivially (Proposition~\ref{A:p:avsub}).

\begin{theorem}\label{I:t:nil}
Let $k$ be a field of characteristic $0$.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Classification, Theorem~\ref{D:t:class}.)} For abelian varieties $A,B$ over $k$ the
class $[A]-[B]$ is nilpotent in $\KVar{k}$ if and only if $A\times A\cong A\times B$, if and only if
$B\cong P\otimes_{\End A}A$ with $P$ stably free of rank one. In that case $([A]-[B])^2=0$. In particular
$\ZZ[\AV_k]$ is reduced if and only if every $\End_k(A)$ has stably free cancellation.
\item[\textup{(b)}] \textup{(Rigidity, Theorem~\ref{D:t:rigid}.)} Let $k$ be algebraically closed, $A$ an abelian
variety and $Y$ a connected smooth projective variety. If $[A]-[Y]$ is nilpotent, then $Y$ is an abelian variety
and $A\times A\cong A\times Y$. No nonzero nilpotent is a combination of classes of varieties of dimension at
most $1$.
\item[\textup{(c)}] \textup{(Size, Corollary~\ref{C:c:poly}, Theorems~\ref{D:t:filt} and~\ref{D:t:units}.)} The ring
$\ZZ[X_1,X_2,\dots]/(X_i^2)$ embeds in $\KVar{k}$. Hence $\KVar{k}$ contains nilpotents of every order, its
nilradical is neither nilpotent nor finitely generated, and for $k\supseteq\Qbar$ the powers of the nilradical
strictly decrease. For a simple witness, $x\cdot\KVar{k}$ is a square-zero ideal of rank $|k|$, and
$1+x\cdot\KVar{k}$ is a subgroup of the unit group isomorphic to it; so $\KVar{k}^\times$ is not finitely generated,
and is far from $\{\pm1\}$.
\item[\textup{(d)}] \textup{(Albanese, Theorem~\ref{D:t:alb}.)} For $k$ algebraically closed, the Albanese
homomorphism $\KVar{k}\to\ZZ[\AV_k]$ maps the nilradical onto the nilradical of $\ZZ[\AV_k]$, and its kernel
contains further nonzero nilpotents, for example $x\cdot[C]$ for a curve $C$ of genus at least $2$ whose Jacobian has
$A$ as an isogeny factor.
\end{enumerate}
\end{theorem}

The Albanese homomorphism and its use as a retraction are due to Poonen~\cite{Poonen02}, Joshi~\cite{Joshi18} and
Bot--Cangini--van~Santen~\cite{BCvS25}; part~(d) adds the description of the nilradical. For surfaces we have only
partial results (Proposition~\ref{D:p:surfaces}), and the general description of the nilradical is open.

\subsection{Blindness, \texorpdfstring{$\LL$}{L} and derived categories}

Nilpotents are invisible to every homomorphism into a reduced ring, hence to point counts, Hodge and Poincar\'e
polynomials and Euler characteristics. More is true: they are invisible to the finer, non-commutative or
integral, realizations that were introduced to separate classes which such invariants confuse.

\begin{theorem}\label{I:t:blind}
\begin{enumerate}
\item[\textup{(a)}] \textup{(Theorem~\ref{E:t:blind}.)} If $X\times Z\cong Y\times Z$ for abelian varieties in the
additive category generated by $A$, then every motivic measure computed from a system of functors with a
K\"unneth decomposition takes the same value on $[X]$ and $[Y]$. This covers integral Hodge structures
\textup{(}Efimov's measure\textup{)}, integral $\ell$-adic cohomology with its Galois action and ring structure,
and, by a direct argument, Ekedahl's Picard invariant. Over $\CC$, the integral homological and numerical
motives of $A_I$ and $A$ become isomorphic after adding one copy of the motive of $A$
\textup{(Theorem~\ref{E:t:integral})}. Over every field, the Grothendieck
ring of numerical motives with rational coefficients is reduced \textup{(Theorem~\ref{G:t:num})}.
\item[\textup{(b)}] \textup{(Theorem~\ref{E:t:Lclass}.)} Let $k$ be algebraically closed of characteristic $0$. If
$A,B$ are abelian varieties with $[A]=[B]$ in $\KVar{k}[\LL^{-1}]$, then $B\cong M\otimes_{\End A}A$ with $M$
locally free of rank one, and $B$ is a Serre twist of $A$ by a stably free module when $\End A$ is hereditary,
for instance a maximal order. For the order of discriminant $11$ the only candidates are $A$ and $A_I$, and
$x\cdot\LL^n\ne0$ for all $n$ if and only if every abelian variety $\LL$-equivalent to $A$ is isomorphic to $A$
\textup{(Corollary~\ref{E:c:localisation})}.
\item[\textup{(c)}] \textup{(Theorem~\ref{E:t:annL}.)} Let $k$ be algebraically closed of characteristic $0$.
There are nonzero square-zero elements $y$ with $\LL y=0$
and $y\notin(\LL)$: the products of $x$ with the difference of the two Calabi--Yau threefolds of the $G_2$-pair
of~\cite{IMOU16}. Over $\CC$ they span a subgroup of rank $2^{\aleph_0}$, so $\LL$ is a zero divisor on the
nilradical, and it is a zero divisor modulo the nilradical.
\item[\textup{(d)}] \textup{(Theorems~\ref{E:t:type} and~\ref{E:t:FM}.)} Over $\CC$, derived equivalent abelian
varieties with definite quaternionic multiplication have conjugate endomorphism orders. For the order of
discriminant $11$ this gives $D^b(A_I)\not\simeq D^b(A)$: the two varieties whose classes differ by a nilpotent
are not derived equivalent. When $\End(A)$ is a maximal order, the Fourier--Mukai partners of $A$ among its Serre twists are determined
by an explicit parity condition at the ramified primes.
\end{enumerate}
\end{theorem}

Part~(b) isolates what we could \emph{not} prove: we do not know whether $x$ remains nonzero in the localisation
$\KVar{k}[\LL^{-1}]$, the ring in which motivic integration takes its values. Equivalently, we do not know
whether $\KVar{k}[\LL^{-1}]$ is reduced because of these elements. The stable birational invariant, which is the
only tool we have that detects $x$, is defined modulo $\LL$ and says nothing after $\LL$ is inverted. This is the
main open problem of the paper (Section~\ref{s:open}).

\subsection{Positive characteristic and neighbouring rings}

In characteristic $p$ the mechanism produces square-zero elements already from supersingular elliptic curves, but
there is no Bittner presentation and no stable birational homomorphism, and non-vanishing in $\KVar{k}$ itself is
exactly the question of~\cite{BCvS25}. \emph{We do not resolve it.} Section~\ref{s:charp} determines precisely
when the phenomenon occurs for elliptic curves (Theorem~\ref{F:t:fields}: characteristic $p$ with $p=11$ or
$p\ge17$, and $\FF_{p^2}\subseteq k$), proves non-vanishing in the truncation of the Grothendieck group to
dimension at most $2$, where resolution and factorisation of birational maps are available
(Theorem~\ref{F:t:trunc}), and shows that non-reducedness of $\KVar{k}$ would follow from a Bittner-type
presentation (Theorem~\ref{F:t:cond}).

Section~\ref{s:rings} transfers Theorem~\ref{I:t:main} to rings related to $\KVar{k}$. Non-reducedness passes to
every quotient by an ideal contained in $(\LL)$ and to $\KVar{k}\otimes\Lambda$ for every nonzero coefficient ring
(Theorem~\ref{G:t:quot}), to the associated graded ring, to the Burnside ring of Kontsevich and Tschinkel and to
the graded ring of Nicaise and Ottem (Theorem~\ref{G:t:graded}), to $K_0(\mathrm{Var}_S)$ for every noetherian
scheme $S$ with a point of characteristic $0$, such as $\operatorname{Spec}\ZZ$ (Theorem~\ref{G:t:relative}), and
to the analogous rings of complex tori and compact K\"ahler manifolds, where the minimal dimension drops to $2$
(Theorem~\ref{G:t:kahler}). On the other side, the subrings generated by varieties of dimension $0$, and of
dimension at most $1$ modulo $\LL$ over an algebraically closed field, are reduced (Theorem~\ref{G:t:deg1}).

\subsection{Geometry}

The nilpotents are classes of abelian varieties, but they propagate to other geometric settings
(Section~\ref{s:geometry}).

\begin{theorem}\label{I:t:geom}
Let $k$ be a field of characteristic $0$ and $x=[A_I]-[A]$ as in Theorem~\textup{\ref{I:t:main}}.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Theorem~\ref{H:t:lines}.)} There are smooth hypersurfaces $X_I,X\subset\mathbb P^N$ of
the same degree, members of one smooth family, whose schemes of lines are $A_I$ and $A$. Thus the classes of the
Fano schemes of lines of two smooth hypersurfaces in one family can differ by a nonzero nilpotent, while
$[X_I]-[X]$ itself is not nilpotent.
\item[\textup{(b)}] \textup{(Theorem~\ref{H:t:sym}, Corollary~\ref{H:c:notlambda}.)} For $k$ algebraically closed,
the classes $[\Sym^nA_I]-[\Sym^nA]$, $n\ge2$, and the values $\sigma^n(x)$ of the Kapranov operations are not
nilpotent. Hence the nilradical of $\KVar{k}$ is not stable under the operations $\sigma^n$ and $\lambda^n$: it is
not a $\lambda$-ideal.
\item[\textup{(c)}] \textup{(Theorem~\ref{H:t:kodaira}.)} With $g=\dim A$: for every $d\ge g$ and every
$\kappa\in\{0,\dots,d-g\}$, and for $\kappa=-\infty$ when $d>g$, there are smooth projective geometrically
integral varieties $Y,Y'$ of dimension $d$ and Kodaira dimension $\kappa$ with $[Y]-[Y']$ nonzero of square zero.
\end{enumerate}
\end{theorem}

Part~(a) rests on the realisation of arbitrary projective schemes as schemes of lines in the
preprint~\cite{Ganz4}. Part~(b) rests on a rigidity statement for quotients of abelian varieties with terminal
singularities (Proposition~\ref{H:p:rigid}). Whether a difference of two varieties of general type can be a
nonzero nilpotent is open.

\subsection{What is not proved}

For orientation we list the main limits of the results; Section~\ref{s:open} discusses them.
\begin{itemize}
\item We do not know whether $\KVar{k}[\LL^{-1}]$, its completion, or the Grothendieck ring of stacks is reduced,
for any field. Equivalently for our elements: whether $A_I$ and $A$ are $\LL$-equivalent.
\item We do not know whether $\KVar{k}$ is reduced when $k$ has positive characteristic.
\item We have no invariant that detects $x$ other than the stable birational class. In particular we do not know
whether the measure of Bondal, Larsen and Lunts with values in the Grothendieck ring of pretriangulated
categories~\cite{BondalLarsenLunts04} detects $x$, nor whether the integral Chow motives of $A_I$ and $A$ are
isomorphic.
\item The nilradical of $\KVar{k}$ is not determined, even over $\CC$; already for surfaces the classification is
open.
\item Minimal dimensions are established for differences of abelian varieties, and absolutely only over
algebraically closed fields.
\end{itemize}

\subsection{Organisation and conventions}

Section~\ref{s:prelim} fixes conventions and recalls the Bittner presentation, the stable birational
homomorphism, orders and the Serre tensor construction. Section~\ref{s:mechanism} proves the mechanism and the
theorem over $\CC$. Section~\ref{s:fields} treats explicit witnesses, base fields and minimal dimensions, and
Section~\ref{s:allfields} proves the theorem over every field of characteristic $0$. Section~\ref{s:nilradical}
studies the nilradical. Sections~\ref{s:blind} and~\ref{s:derived} treat blindness, $\LL$-equivalence and derived
categories. Section~\ref{s:charp} is about characteristic $p$, Section~\ref{s:rings} about neighbouring rings, and
Section~\ref{s:geometry} about geometric realisations. Section~\ref{s:open} collects open problems.

A \emph{variety} over $k$ is a reduced separated scheme of finite type over $k$. Endomorphism rings of abelian varieties
act on the left, modules over orders are right modules, and $\End_k$ always means endomorphisms defined over
$k$. Each theorem states the fields over which it is proved; statements about $\CC$, about algebraically closed
fields and about arbitrary fields of characteristic $0$ are kept apart throughout, and the scope is part of the
statement. Results quoted from the literature are attributed where they are used; results quoted from preprints
are identified as such in the bibliography.
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Bl}{\operatorname{Bl}}

\section{Preliminaries}\label{s:prelim}

This section fixes notation and conventions for the whole paper and collects the classical input: Bittner's
presentation of $\KVar{k}$, the stable-birational homomorphism over an arbitrary field of characteristic~$0$, the
fact that stably birational abelian varieties are isomorphic, the arithmetic of maximal orders in definite
quaternion algebras (class numbers and cancellation), and the Serre tensor construction. Nothing in this section
is new except perhaps the packaging; every statement is either proved in full or cited.

\subsection{Conventions}\label{A:ss:conventions}

The following conventions are used throughout the paper.

\begin{enumerate}
\item[(C1)] $k$ denotes a field and $\bar k$ an algebraic closure. A \emph{variety} over $k$ is a separated reduced
  $k$-scheme of finite type. Products are fibre products over $k$.
\item[(C2)] $\KVar{k}$ is the Grothendieck ring of varieties over $k$: the free abelian group on isomorphism classes
  $[X]$ of $k$-varieties modulo $[X]=[Z]+[X\smallsetminus Z]$ for $Z\subseteq X$ closed, with product
  $[X][Y]=[X\times_k Y]$. $\LL=[\mathbb{A}^1_k]$. For a commutative ring $R$, $\Nil(R)$ is its nilradical.
\item[(C3)] An abelian variety $A$ over $k$ comes with its origin $0\in A(k)$; homomorphisms are morphisms of group
  schemes over $k$. $\End_k(A)$ acts on $A$ \emph{on the left}: $(\alpha\beta)(a)=\alpha(\beta(a))$. We write
  $\End(A)$ for $\End_k(A)$ when $k$ is clear, $\End^0(A)=\End(A)\otimes\QQ$, and $\Hom_k(A,A')$ similarly.
\item[(C4)] $\AV_k$ is the commutative monoid of isomorphism classes of abelian varieties over $k$ under $\times$
  (the class of $\operatorname{Spec}k$ is the identity), and $\ZZ[\AV_k]$ its monoid ring. For abelian varieties
  $A,A'$ we write $A\,\rho\,A'$ if $A\times A\cong A\times A'\cong A'\times A'$.
\item[(C5)] $B$ denotes a \emph{definite} quaternion algebra over $\QQ$ (so $B\otimes\RR\cong\mathbb{H}$), with
  canonical involution $b\mapsto\bar b$, reduced trace $\trd(b)=b+\bar b$ and reduced norm $\nrd(b)=b\bar b$; $D$
  is its discriminant (the product of the finite ramified primes). $\OO$ denotes a \emph{maximal} order of $B$, and
  $\Lambda$ an arbitrary order of $B$ (a subring that is a lattice of rank $4$); in \S\ref{A:ss:orders} and in (C8),
  $\Lambda$ may more generally be an order in a semisimple $\QQ$-algebra, for instance $\End_k(A)$.
\item[(C6)] Modules over orders are \emph{right} modules unless said otherwise; $\Lambda^n$ means column vectors, so
  that $\End_\Lambda(\Lambda^n)=M_n(\Lambda)$ acts on the left. An \emph{ideal} of $\OO$ means a right
  $\OO$-ideal: a lattice $I\subset B$ with $I\OO\subseteq I$. Its left order is
  $\OO_l(I)=\{b\in B: bI\subseteq I\}$.
\item[(C7)] For right ideals $I,J$ we identify $\Hom_\OO(I,J)=\{b\in B: bI\subseteq J\}$, $b$ acting by left
  multiplication (Lemma~\ref{A:l:homideals}). $\Cls\OO$ is the set of isomorphism classes of right $\OO$-ideals,
  i.e.\ right ideals modulo $I\sim bI$ for $b\in B^\times$, and $h(\OO)=\#\Cls\OO$ is the class number.
\item[(C8)] For an abelian variety $A$ with $\Lambda=\End_k(A)$ and a finitely generated projective right
  $\Lambda$-module $P$, $A_P=P\otimes_\Lambda A$ is the Serre tensor construction (\S\ref{A:ss:serre}). For a
  right $\OO$-ideal $I$ and $\End_k(A)=\OO$ we write $A_I=I\otimes_\OO A$ and
  \[x=x_I=[A_I]-[A]\in\KVar{k}.\]
  With these conventions $\Hom_k(A_I,A_J)\cong\Hom_\OO(I,J)=\{b\in B:bI\subseteq J\}$ compatibly with
  composition, and $\End_k(A_I)\cong\OO_l(I)$ (Corollary~\ref{A:c:serreideals}).
\item[(C9)] Over $\CC$, $H_1(A,\ZZ)$ is a left $\End(A)$-module and $H_1(A_P,\ZZ)=P\otimes_\Lambda H_1(A,\ZZ)$. A
  \emph{Riemann form} for a complex torus $V/L$ with complex structure $J$ on $V=L\otimes\RR$ is an alternating
  form $E\colon L\times L\to\ZZ$ with $E(Jv,Jw)=E(v,w)$ and $E(v,Jv)>0$ for $v\neq 0$. (With the opposite sign
  convention replace $E$ by $-E$; nothing in the paper depends on the sign.)
\item[(C10)] $\SB_k$ is the set of stable birational equivalence classes of non-empty connected smooth projective
  $k$-varieties, $\ZZ^{(\SB_k)}$ the free abelian group on it, and $\sbm\colon\KVar{k}\to\ZZ^{(\SB_k)}$ the
  homomorphism of Proposition~\ref{A:p:sb} ($\operatorname{char}k=0$). We write $\ZZ[\SB_k]$ only when $k$ is
  algebraically closed, where it is a monoid ring (Remark~\ref{A:r:sbring}).
\end{enumerate}

\subsection{Bittner's presentation and the stable-birational homomorphism}\label{A:ss:bittner}

\begin{proposition}[Bittner {\cite[Theorem~3.1]{Bittner04}}]\label{A:p:bittner}
Let $k$ be a field of characteristic~$0$. The group $\KVar{k}$ is isomorphic to the abelian group generated by
isomorphism classes of smooth projective $k$-varieties subject to the relations $[\varnothing]=0$ and
\[[\Bl_YX]-[E]=[X]-[Y],\]
where $X$ is smooth projective, $Y\subseteq X$ is a smooth closed subvariety, $\Bl_YX$ is the blow-up and $E$ the
exceptional divisor; the isomorphism sends a generator $[X]$ to the class of $X$.
\end{proposition}

Bittner states the presentation with smooth complete generators and notes that one may restrict to projective
ones, or to connected ones \cite[Theorem~3.1 and the remark after it]{Bittner04}; we use only the restriction to
projective generators. Her conventions allow an arbitrary field of characteristic~$0$, the needed weak
factorization being available over such fields \cite[Theorem~2.1]{Bittner04}.

Two smooth projective $k$-varieties $X,Y$ (not necessarily connected) are \emph{birational} if they contain
isomorphic dense open subschemes, and \emph{stably birational} if $X\times\mathbb{P}^a$ and $Y\times\mathbb{P}^b$
are birational for some $a,b\geq 0$. For connected $X$ we write $\SB(X)\in\SB_k$ for its class.

\begin{proposition}[Larsen--Lunts; Nicaise--Shinder {\cite[Theorem~2.4.2]{NicaiseShinder19}}]\label{A:p:sb}
Let $k$ be a field of characteristic~$0$. There is a unique group homomorphism
\[\sbm\colon\KVar{k}\longrightarrow\ZZ^{(\SB_k)}\]
with $\sbm[X]=\SB(X)$ for every non-empty connected smooth projective $X$. It is surjective and its kernel is the
ideal $\LL\cdot\KVar{k}$.
\end{proposition}

Larsen and Lunts proved this for $k=\CC$ \cite[Theorem~2.3, Proposition~2.7]{LarsenLunts03}; their paper works
over $\CC$ throughout. Kollár observed that the proof works over any field of characteristic~$0$
\cite[Introduction]{Kollar05}, and Nicaise and Shinder give the statement above with a proof via Bittner's
presentation. Only the \emph{existence} of the homomorphism is used for the non-vanishing results of this
paper, and it is elementary given Proposition~\ref{A:p:bittner}:

\begin{proof}[Proof of existence]
Define $\sbm$ on the free group on smooth projective varieties by $\sbm[X]=\sum_i\SB(X_i)$, the sum over the
connected components $X_i$ of $X$. We check the blow-up relation. Let $Y=\bigsqcup_jY_j$ with $Y_j$ connected of
codimension $c_j$ in the component of $X$ containing it. If $c_j=0$ then $Y_j$ is a component of $X$, the blow-up
of $X$ along $Y_j$ removes that component and contributes nothing to $E$, and $Y_j$ contributes $\SB(Y_j)$ to both
$\sbm[X]$ and $\sbm[Y]$. If $c_j\geq1$, the blow-up is an isomorphism away from $Y_j$, so the components of
$\Bl_YX$ are birational to those of $X$; and $E_j=\mathbb{P}(N_{Y_j/X})\to Y_j$ is a Zariski-locally trivial
$\mathbb{P}^{c_j-1}$-bundle, so $E_j$ is connected and birational to $Y_j\times\mathbb{P}^{c_j-1}$, whence
$\SB(E_j)=\SB(Y_j)$. Summing, $\sbm[\Bl_YX]-\sbm[E]=\sbm[X]-\sbm[Y]$. By Proposition~\ref{A:p:bittner} $\sbm$
descends to $\KVar{k}$. Since $[\mathbb{P}^1]=\LL+1$ and $\sbm[\mathbb{P}^1]=\SB(\operatorname{Spec}k)=\sbm[1]$,
we have $\sbm(\LL)=0$.
\end{proof}

\begin{remark}\label{A:r:sbring}
Over a non-closed field a product of connected varieties need not be connected (e.g.\
$\operatorname{Spec}\CC\times_\RR\operatorname{Spec}\CC$), so $\ZZ^{(\SB_k)}$ carries no evident monoid-ring
structure compatible with $\sbm$; it is only a group, and we expand products in $\KVar{k}$ before applying
$\sbm$. Nevertheless $\KVar{k}/(\LL)$ is a ring, and Proposition~\ref{A:p:sb} identifies its underlying group with
$\ZZ^{(\SB_k)}$. If $k$ is algebraically closed, products of connected varieties are connected, $\SB_k$ is a
monoid under $\times$, and $\sbm$ induces a ring isomorphism $\KVar{k}/(\LL)\cong\ZZ[\SB_k]$; for $k=\CC$ this is
\cite[Proposition~2.7]{LarsenLunts03}.
\end{remark}

\subsection{Abelian varieties inside $\KVar{k}$}\label{A:ss:albanese}

We use two classical facts, valid over any field $k$: (W) a rational map from a smooth $k$-variety to an
abelian variety extends to a morphism (Weil; see \cite{Milne86}); (R) a morphism of abelian varieties
$f\colon A\to A'$ with $f(0)=0$ is a homomorphism, and every morphism from $\mathbb{P}^1_{\bar k}$ to an abelian
variety is constant \cite{Mumford70,Milne86}.

\begin{lemma}\label{A:l:sbabelian}
Let $A,A'$ be abelian varieties over a field $k$. If $A'\times\mathbb{P}^a$ and $A\times\mathbb{P}^b$ are
birational over $k$ for some $a,b\geq0$, then $A'\cong A$ as abelian varieties over $k$.
\end{lemma}

\begin{proof}
Let $f\colon A'\times\mathbb{P}^a\dashrightarrow A\times\mathbb{P}^b$ be birational. By (W),
$G=\mathrm{pr}_A\circ f$ extends to a morphism $A'\times\mathbb{P}^a\to A$. For every
$y\in A'(\bar k)$ the restriction of $G$ to $\{y\}\times\mathbb{P}^a_{\bar k}$ is constant, since any two points of
$\mathbb{P}^a$ lie on a line and lines map to points by (R). Fix $t_0\in\mathbb{P}^a(k)$ and put
$g=G(-,t_0)\colon A'\to A$, a $k$-morphism. Then $G$ and $g\circ\mathrm{pr}_{A'}$ agree on $\bar k$-points, hence
are equal, the source being geometrically reduced. In the same way $H=\mathrm{pr}_{A'}\circ f^{-1}$ extends to
$h\circ\mathrm{pr}_A$ with $h\colon A\to A'$ a $k$-morphism. On a dense open $U\subseteq A'\times\mathbb{P}^a$ on
which $f$ is defined, $f(U)$ lies in the domain of $f^{-1}$ and $f^{-1}\circ f=\mathrm{id}$, we get
\[\mathrm{pr}_{A'}=\mathrm{pr}_{A'}\circ f^{-1}\circ f=h\circ\mathrm{pr}_A\circ f=h\circ g\circ\mathrm{pr}_{A'}.\]
Both sides are morphisms from a reduced scheme to a separated one, so they agree everywhere, and restricting to
$A'\times\{t_0\}$ gives $h\circ g=\mathrm{id}_{A'}$. Symmetrically $g\circ h=\mathrm{id}_A$. Thus $g$ is an
isomorphism of $k$-varieties, $g(0)\in A(k)$, and $t_{-g(0)}\circ g$ is an isomorphism of abelian varieties by
(R).
\end{proof}

The lemma is the abelian-variety instance of the principle ``stable birationality implies birationality for
varieties without rational curves''; compare the use of the maximal rationally connected fibration for
Calabi--Yau varieties in \cite{Borisov18}. Note that it is the isomorphism class of $A$ as a variety that is
recovered, not merely its isogeny class or its Hodge structure.

\begin{proposition}\label{A:p:avsub}
Let $k$ be a field of characteristic~$0$. The ring homomorphism $\ZZ[\AV_k]\to\KVar{k}$, $[A]\mapsto[A]$, is
injective, and so is its composite with $\sbm$ (a group homomorphism). In particular $\ZZ[\AV_k]$ is a subring of
$\KVar{k}$ meeting $\LL\cdot\KVar{k}$ only in $0$.
\end{proposition}

\begin{proof}
The map is a ring homomorphism because $[A\times A']=[A][A']$. A product of abelian varieties is an abelian
variety, hence connected, smooth and projective, so the composite sends the basis element $[A]$ of
$\ZZ[\AV_k]$ to the basis element $\SB(A)$ of $\ZZ^{(\SB_k)}$. By Lemma~\ref{A:l:sbabelian} distinct basis
elements go to distinct basis elements, so the composite is injective. The last assertion follows from
$\ker\sbm=\LL\cdot\KVar{k}$ (Proposition~\ref{A:p:sb}).
\end{proof}

\begin{remark}
Over an algebraically closed field of characteristic~$0$, Joshi constructs directly a ring homomorphism
$\mathrm{Alb}\colon\KVar{k}\to\ZZ[\AV_k]$ with $[X]\mapsto[\mathrm{Alb}X]$ for smooth projective connected $X$
\cite[Theorem~2.2.1]{Joshi18}; it is a retraction of the inclusion of Proposition~\ref{A:p:avsub}. Over a
non-closed field the Albanese of a variety without rational points is only a torsor, which is why we work with
$\sbm$ and Lemma~\ref{A:l:sbabelian} instead. Over $\CC$ the subring of Proposition~\ref{A:p:avsub} is Poonen's
monoid ring \cite[\S4]{Poonen02}.
\end{remark}
\subsection{Orders and cancellation}\label{A:ss:orders}

Let $\mathfrak{A}$ be a finite-dimensional semisimple $\QQ$-algebra. An \emph{order} $\Lambda\subset\mathfrak{A}$ is
a subring that is a finitely generated $\ZZ$-module spanning $\mathfrak{A}$. For a prime $\ell$ put
$\Lambda_\ell=\Lambda\otimes\ZZ_\ell$. A finitely generated right $\Lambda$-module $M$ is \emph{stably free} if
$M\oplus\Lambda^r\cong\Lambda^{s}$ for some $r,s$, and \emph{locally free of rank $n$} if
$M_\ell\cong\Lambda_\ell^n$ for all $\ell$. The order $\Lambda$ is \emph{Hermite} (has \emph{stably free
cancellation}) if every stably free module is free, and has \emph{locally free cancellation} if
$X\oplus Z\cong Y\oplus Z$ implies $X\cong Y$ for locally free $X,Y,Z$. The algebra $\mathfrak{A}$ satisfies the
\emph{Eichler condition} if no simple factor of $\mathfrak{A}$ is a totally definite quaternion algebra over its
(totally real) centre.

\begin{proposition}[Jacobinski {\cite[Theorem~3.4]{Bley24}}]\label{A:p:jacobinski}
If $\mathfrak{A}$ satisfies the Eichler condition, every order in $\mathfrak{A}$ has locally free cancellation,
hence is Hermite.
\end{proposition}

Bley, Hofmann and Johnston refer to Curtis--Reiner, \emph{Methods} II, (51.24), and to Jacobinski's original paper
for the proof. Thus a non-Hermite order lives in an algebra with a totally definite quaternion factor. The
following consequences are classical (Swan, Jacobinski); we include the short derivations because the precise
form is what makes $x^2=0$ work.

\begin{lemma}\label{A:l:rankone}
Let $\Lambda$ be an order in a semisimple $\QQ$-algebra $\mathfrak{A}$.
\begin{enumerate}
\item[(a)] If $M\oplus\Lambda^r\cong\Lambda^{r+n}$, then $M$ is locally free of rank $n$.
\item[(b)] If $M\oplus\Lambda^r\cong\Lambda^{r+n}$ with $n\geq2$, then $M\cong\Lambda^n$.
\item[(c)] $\Lambda$ is non-Hermite if and only if there is a right module $P$ with $P\oplus\Lambda\cong\Lambda^2$
  and $P\not\cong\Lambda$.
\item[(d)] If $P\oplus\Lambda\cong\Lambda^2\cong P'\oplus\Lambda$, then $P\oplus P'\cong\Lambda^2$; in particular
  $P\oplus P\cong\Lambda^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Lambda_\ell$ is an order over the complete local ring $\ZZ_\ell$, so finitely generated $\Lambda_\ell$-lattices
satisfy the Krull--Schmidt theorem \cite{CurtisReiner81}. From $M_\ell\oplus\Lambda_\ell^r\cong\Lambda_\ell^{r+n}$
we get $M_\ell\cong\Lambda_\ell^n$.

(b) Enlarging $r$ we may assume $r=kn$ with $k\geq1$. Put $\Gamma=M_n(\Lambda)$, an order in $M_n(\mathfrak{A})$.
Every simple factor of $M_n(\mathfrak{A})$ is a matrix algebra of size $\geq2$, hence not a division algebra, while a
totally definite quaternion algebra is a division algebra (it is ramified at a real place); so
$M_n(\mathfrak{A})$ satisfies the Eichler condition. The Morita functor $F(N)=N\otimes_\Lambda\Lambda^{1\times n}$
(row vectors, with $\Gamma$ acting on the right) is an equivalence from right $\Lambda$-modules to right
$\Gamma$-modules with $F(\Lambda^n)\cong\Gamma$, and it commutes with $\otimes\ZZ_\ell$. Hence $X=F(M)$ is locally
free of rank one by (a), and $X\oplus\Gamma^k\cong\Gamma^{k+1}$. Proposition~\ref{A:p:jacobinski} gives
$X\cong\Gamma$, i.e.\ $M\cong\Lambda^n$.

(c) Let $M$ be stably free and not free, $M\oplus\Lambda^r\cong\Lambda^{r+n}$ with $r$ minimal. Then $n\geq1$
($M\neq0$), $r\geq1$, and $n=1$ by (b). Now $(M\oplus\Lambda)\oplus\Lambda^{r-1}\cong\Lambda^2\oplus\Lambda^{r-1}$,
so (b) with $n=2$ gives $M\oplus\Lambda\cong\Lambda^2$. The converse is clear.

(d) $P\oplus P'\oplus\Lambda^2\cong(P\oplus\Lambda)\oplus(P'\oplus\Lambda)\cong\Lambda^4$, so (b) applies.
\end{proof}

\begin{remark}\label{A:r:commutative}
Part (d) is where non-commutativity enters. For a commutative Dedekind order $R$ (Poonen's case
\cite{Poonen02}) and invertible ideals $I,J$, Steinitz's theorem gives $I\oplus J\cong R\oplus IJ$, so $I\oplus
R\cong R^2$ forces $I\cong R$: commutative orders satisfy the Eichler condition and are Hermite. Poonen's
non-principal ideal $I$ of $\ZZ[\sqrt{10}]$ has $I\oplus I\cong R^2\not\cong I\oplus R$, which produces the zero
divisor $([A]+[A_I])([A]-[A_I])=0$ but no nilpotent: here $([A]-[A_I])^2=2[A]([A]-[A_I])$, which is non-zero.
\end{remark}

\subsection{Maximal orders in definite quaternion algebras}\label{A:ss:maximal}

Let $B$ and $\OO$ be as in (C5). Recall that every lattice $I\subset B$ with $I\OO\subseteq I$ has right order
exactly $\OO$ (the right order is an order containing the maximal order $\OO$), is invertible, and has maximal left
order $\OO_l(I)$ \cite[Proposition~16.6.15(b)]{Voight21}; invertible lattices are the same as locally principal
ones \cite[Main Theorem~16.1.3]{Voight21}.

\begin{lemma}\label{A:l:homideals}
Let $I,J$ be right $\OO$-ideals. Every right $\OO$-linear map $\varphi\colon I\to J$ is left multiplication by a
unique $b\in B$ with $bI\subseteq J$. Hence $\Hom_\OO(I,J)=\{b\in B: bI\subseteq J\}$, composition corresponds to
multiplication in $B$, $\End_\OO(I)=\OO_l(I)$, and $I\cong J$ if and only if $J=bI$ for some $b\in B^\times$.
\end{lemma}

\begin{proof}
Since $I\otimes\QQ=B$, $\varphi\otimes\QQ$ is a right $B$-linear endomorphism of $B$, hence left multiplication by
$b=(\varphi\otimes\QQ)(1)$. An isomorphism corresponds to $b$ with $bI=J$, and then $b\neq0$ is a unit of the
division algebra $B$.
\end{proof}

\begin{proposition}\label{A:p:maximalorders}
Let $\OO$ be a maximal order in a definite quaternion algebra $B$ over $\QQ$ of discriminant $D$.
\begin{enumerate}
\item[(a)] Every finitely generated torsion-free right $\OO$-module is projective and a direct sum of right ideals,
  and every finitely generated projective right $\OO$-module of rank $\geq2$ is free
  \cite[Theorem~3.3]{JKPRST18} (Eichler). Consequently, for all right ideals $I,J$,
  \[I\oplus\OO\;\cong\;\OO^2\;\cong\;I\oplus J.\]
\item[(b)] $\OO$ is Hermite if and only if $h(\OO)=1$, if and only if $D\in\{2,3,5,7,13\}$
  \cite[Example~20.7.22, Theorem~25.4.1]{Voight21}.
\item[(c)] (Eichler) If $D=p$ is prime, then
  $h(\OO)=\frac{p-1}{12}+\frac14\bigl(1-\bigl(\frac{-4}{p}\bigr)\bigr)+\frac13\bigl(1-\bigl(\frac{-3}{p}\bigr)\bigr)$
  \cite[Theorem~30.1.5]{Voight21}. In general $h(\OO)\geq\varphi(D)/12$, by the mass formula
  $\sum_{[I]\in\Cls\OO}1/w_I=\varphi(D)/12$ with $w_I=\#\OO_l(I)^\times/\{\pm1\}\geq1$
  \cite[Theorem~25.1.1]{Voight21}.
\end{enumerate}
\end{proposition}

\begin{proof}
JKPRST state (a) for left modules over a maximal order in a quaternion division algebra over $\QQ$. Right
$\OO$-modules are left modules over $\OO^{\mathrm{op}}$, which is isomorphic, via $b\mapsto\bar b$, to the
maximal order $\bar\OO=\OO$ of $B$; so (a) holds for right modules. Then $I\oplus\OO$ and $I\oplus J$ are projective
of rank two, hence free. Part (b): by (a) every right ideal $I$ satisfies $I\oplus\OO\cong\OO^2$. Conversely, by
Lemma~\ref{A:l:rankone}(c) a stably free non-free module may be taken with $P\oplus\OO\cong\OO^2$; such a $P$ is
torsion-free of rank one, hence a right ideal by (a). So $\OO$ is Hermite exactly when every right ideal is
principal. (Equivalently: by the theorem of Fröhlich and Swan the reduced norm identifies the stable class group of
$\OO$ with the narrow class group of $\ZZ$, which is trivial \cite[Theorem~20.7.16]{Voight21}.) The list of
discriminants is \cite[Theorem~25.4.1]{Voight21}. Part (c) is quoted.
\end{proof}

Note that (a) gives directly the two isomorphisms needed below and that (b) shows that every non-principal right
ideal $I$ is a module $P$ as in Lemma~\ref{A:l:rankone}(c).

\begin{example}[the algebra of discriminant $11$]\label{A:ex:B11}
Let $B=(-1,-11)_\QQ$, with $i^2=-1$, $j^2=-11$, $ij=-ji$. At $11$ the Hilbert symbol is
$\bigl(\frac{-1}{11}\bigr)=-1$; at $2$ it is $(-1)^{\varepsilon(-1)\varepsilon(-11)}=+1$ because $-11\equiv1\pmod 4$;
at odd $\ell\neq11$ both entries are units. So $B$ is ramified exactly at $\{11,\infty\}$ and $D=11$. Since
$\bigl(\frac{-4}{11}\bigr)=\bigl(\frac{-3}{11}\bigr)=-1$ (the squares modulo $11$ are $1,3,4,5,9$),
Proposition~\ref{A:p:maximalorders}(c) gives $h(\OO)=\frac{10}{12}+\frac12+\frac23=2$. Explicitly
\cite[Example~42.3.11]{Voight21}: $\OO=\ZZ\langle i,(1+j)/2\rangle$ is maximal, $\#\Cls\OO=2$, the two classes have
left orders with unit groups of orders $4$ and $6$ (so $w_I=2,3$ and $\frac12+\frac13=\frac{10}{12}$, as the mass
formula requires), and a
non-principal ideal is generated by $2$ and $1+i(1+j)/2$. This is the smallest discriminant with $h(\OO)>1$.
The same computation shows that $(-1,-q)_\QQ$ is ramified exactly at $\{q,\infty\}$ for each
$q\in\{11,19,43,67,163\}$ (all $\equiv3\bmod4$), and $h\geq2$ for these by (b).
\end{example}

The algebra $B_{11}=(-1,-11)_\QQ$ is also the endomorphism algebra of the two supersingular elliptic curves in
characteristic~$11$: by \cite[Example~42.3.11]{Voight21}, the curve $E$ with $j=1728$ has $\End(E)\cong\OO$ and the
curve $E'$ with $j=0$ has $\Hom(E,E')\cong I$, $E'\cong E/E[I]$. The pair $(E,E')$ is the characteristic-$11$
instance of the nilpotent of Bot, Cangini and van Santen (Section~\ref{s:charp}); the varieties $A$ and $A_I$
of Section~\ref{s:mechanism} are a characteristic-$0$ counterpart, with the same order and the same ideal.

\subsection{The Serre tensor construction}\label{A:ss:serre}

Let $A$ be an abelian variety over a field $k$ (any characteristic) and $\Lambda\subseteq\End_k(A)$ a subring
that is finitely generated as a $\ZZ$-module; $\Lambda$ acts on $A$ on the left. Let $P$ be a finitely generated
projective right $\Lambda$-module. Choose an idempotent $e\in M_n(\Lambda)$ and an isomorphism $P\cong e\Lambda^n$.
Since $M_n(\Lambda)\subseteq M_n(\End_kA)=\End_k(A^n)$ (acting on column vectors), $e$ is an idempotent
endomorphism of $A^n$, and $a\mapsto(ea,(1-e)a)$ is an isomorphism $A^n\cong\ker(1-e)\times\ker(e)$. Each factor is
a direct factor of an abelian variety, hence an abelian variety. Put
\[A_P=P\otimes_\Lambda A:=\ker(1-e)=e(A^n)\subseteq A^n.\]

\begin{proposition}[Serre; see {\cite{Lauter02}}, {\cite[\S3]{Poonen02}}, {\cite[Proposition~2]{AmirKhosravi15}}]
\label{A:p:serre}
In the situation above:
\begin{enumerate}
\item[(a)] For every $k$-scheme $T$ there is a natural isomorphism $A_P(T)\cong P\otimes_\Lambda A(T)$. Hence $A_P$
  does not depend on the choices up to unique isomorphism, and $P\mapsto A_P$ is an additive functor with
  $A_\Lambda=A$ and $A_{P\oplus Q}\cong A_P\times A_Q$.
\item[(b)] For every field extension $k'/k$, $(A_P)_{k'}\cong P\otimes_\Lambda A_{k'}$.
\item[(c)] The natural map $\Hom_\Lambda(P,Q)\to\Hom_k(A_P,A_Q)$ is injective and compatible with composition. It
  is bijective if $\Lambda=\End_k(A)$.
\item[(d)] If $\Lambda=\End_k(A)$, then $A_P\cong A_Q$ as abelian varieties if and only if $P\cong Q$.
\item[(e)] If $P\otimes\QQ\cong(\Lambda\otimes\QQ)^r$, then $A_P$ is isogenous to $A^r$; in particular
  $\dim A_P=r\dim A$.
\item[(f)] If $k=\CC$, then $H_1(A_P,\ZZ)\cong P\otimes_\Lambda H_1(A,\ZZ)$, compatibly with the Hodge structures,
  and $\Lie(A_P)\cong P\otimes_\Lambda\Lie(A)$.
\item[(g)] Let $\Lambda=\End_k(A)$ and let $Y$ be an abelian variety isomorphic to a direct factor of some $A^n$.
  Then $\Hom_k(A,Y)$, a right $\Lambda$-module by composition, is finitely generated projective, and evaluation
  $\Hom_k(A,Y)\otimes_\Lambda A\to Y$ is an isomorphism. Hence $P\mapsto A_P$ is an equivalence from finitely
  generated projective right $\Lambda$-modules to the abelian varieties isomorphic to direct factors of powers of
  $A$, with quasi-inverse $Y\mapsto\Hom_k(A,Y)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\ker(1-e)(T)=\{a\in A(T)^n:a=ea\}=e\,A(T)^n$, and
$e\,A(T)^n=e(\Lambda^n\otimes_\Lambda A(T))=(e\Lambda^n)\otimes_\Lambda A(T)$ because $\Lambda^n\otimes_\Lambda
A(T)=e\Lambda^n\otimes_\Lambda A(T)\oplus(1-e)\Lambda^n\otimes_\Lambda A(T)$. The rest follows from Yoneda's lemma.
(b) Formation of $\ker(1-e)$ commutes with base change. (c) Write $P=e\Lambda^n$, $Q=f\Lambda^m$. Then
$\Hom_\Lambda(P,Q)=f\,M_{m\times n}(\Lambda)\,e$, and since $e(A^n)$, $f(A^m)$ are direct factors,
$\Hom_k(A_P,A_Q)=f\,M_{m\times n}(\End_kA)\,e$; the natural map is the inclusion, and composition is matrix
multiplication on both sides. (d) follows from (c). (e) Choose $\varphi\in\Hom_\Lambda(\Lambda^r,P)$ and
$\psi\in\Hom_\Lambda(P,\Lambda^r)$ with $\psi\varphi=N$ and $\varphi\psi=N$ for some integer $N\geq1$ (clear
denominators in an isomorphism over $\QQ$); by (a) and (c) the induced maps between $A^r$ and $A_P$ compose to
multiplication by $N$. (f) $H_1(-,\ZZ)$ and $\Lie$ are additive, so $H_1(e(A^n),\ZZ)=e\,H_1(A,\ZZ)^n=P\otimes_\Lambda
H_1(A,\ZZ)$, and similarly for $\Lie$. (g) The projection of $A^n\cong Y\times Y'$ onto $Y$ is an idempotent
$e\in\End_k(A^n)=M_n(\Lambda)$, so $Y\cong e(A^n)=A_P$ with $P=e\Lambda^n$. By (c),
$\Hom_k(A,A_P)\cong\Hom_\Lambda(\Lambda,P)=P$ as right $\Lambda$-modules, and under this identification evaluation
is the identity of $P\otimes_\Lambda A$. Together with (c) this gives the equivalence.
\end{proof}

\begin{corollary}\label{A:c:serreideals}
Let $A$ be an abelian variety over $k$ with $\End_k(A)=\OO$, a maximal order in a definite quaternion algebra
over $\QQ$. For right $\OO$-ideals $I,J$:
\begin{enumerate}
\item[(a)] $A_I$ is an abelian variety over $k$ isogenous to $A$, with $\dim A_I=\dim A$;
\item[(b)] $\Hom_k(A_I,A_J)\cong\{b\in B:bI\subseteq J\}$ compatibly with composition, and
  $\End_k(A_I)\cong\OO_l(I)$, again a maximal order of $B$;
\item[(c)] $A_I\cong A_J$ if and only if $[I]=[J]$ in $\Cls\OO$; so $[I]\mapsto[A_I]$ is an injection
  $\Cls\OO\hookrightarrow\AV_k$, and $A_I\cong A$ if and only if $I$ is principal;
\item[(d)] $A_I\times A_J\cong A\times A$ for all $I,J$; in particular $A_I\times A\cong A\times A\cong A_I\times A_I$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is Proposition~\ref{A:p:serre}(e) with $r=1$. (b) and (c) combine Proposition~\ref{A:p:serre}(c),(d) with
Lemma~\ref{A:l:homideals}. (d) is Proposition~\ref{A:p:serre}(a) with Proposition~\ref{A:p:maximalorders}(a).
\end{proof}

\begin{remark}
The varieties $A_I$ for $[I]\in\Cls\OO$ form the \emph{genus} of $A$: they are exactly the abelian varieties $A'$
with $A'\times A\cong A\times A$ (this, over every field and for arbitrary pairs of abelian varieties, is part of
Theorem~\ref{D:t:class}; Ekedahl proved that $A\times C\cong A'\times C$ forces
$A'\cong\Hom(A,A')\otimes_{\End A}A$ with $\Hom(A,A')$ locally free of rank one \cite[Proposition~3.6]{Ekedahl09},
restated over $\CC$ in \cite[Proposition~6.3]{IMOU20}).
Their endomorphism rings $\OO_l(I)$ run through the maximal orders of $B$ up to conjugacy, so $A$ and $A_I$ need
not have isomorphic endomorphism rings when the type number of $B$ exceeds one; Section~\ref{s:derived} exploits
this.
\end{remark}
\section{The mechanism and the theorem over $\CC$}\label{s:mechanism}

This section proves that $\KVar{\CC}$ is not reduced. The argument has two independent halves. The first is a
general mechanism, valid over every field: an abelian variety whose endomorphism ring has a stably free module
that is not free yields an element $x$ with $x^2=0$, and in characteristic~$0$ this $x$ is non-zero
(Theorem~\ref{A:t:mechanism}). The second half produces such abelian varieties: complex abelian varieties of every
even dimension $2m\geq4$ whose endomorphism ring is a prescribed order in a definite quaternion algebra over $\QQ$
(Theorem~\ref{A:t:existence}). The construction is an explicit family of Riemann forms together with a Baire
category argument; it does not use Shimura's classification of endomorphism algebras. Putting the halves together
gives Theorem~\ref{A:t:mainC}.

\subsection{Statements}\label{A:ss:statements}

\begin{theorem}[the mechanism]\label{A:t:mechanism}
Let $k$ be a field, $A$ an abelian variety over $k$, $\Lambda=\End_k(A)$, and $P$ a finitely generated right
$\Lambda$-module with
\[P\oplus\Lambda\cong\Lambda^2,\qquad P\not\cong\Lambda.\]
Put $A_P=P\otimes_\Lambda A$ and $x_P=[A_P]-[A]\in\KVar{k}$.
\begin{enumerate}
\item[(i)] $A_P\times A\cong A\times A\cong A_P\times A_P$ as abelian varieties over $k$. Consequently $x_P^2=0$ in
  $\KVar{k}$, and $[A]\,x_P=[A_P]\,x_P=0$.
\item[(ii)] $A_P$ and $A$ are not stably birational over $k$; in particular $A_P\not\cong A$ as $k$-varieties.
\item[(iii)] If $\operatorname{char}k=0$, then $\sbm(x_P)=\SB(A_P)-\SB(A)\neq0$. Hence $x_P\neq0$, $x_P\notin\LL\cdot
  \KVar{k}$, the image of $x_P$ in the ring $\KVar{k}/(\LL)$ is a non-zero element of square zero, and
  $[A_P]-[A]$ is a non-zero element of square zero in the subring $\ZZ[\AV_k]$ of Proposition~\ref{A:p:avsub}.
\item[(iv)] If $k'/k$ is a field extension of characteristic~$0$ with $\End_{k'}(A_{k'})=\End_k(A)$, then the image of
  $x_P$ in $\KVar{k'}$ is non-zero of square zero.
\end{enumerate}
A module $P$ as above exists if and only if $\End_k(A)$ is not Hermite.
\end{theorem}

Part (i) holds in every characteristic and uses only isomorphisms of varieties; the characteristic enters only
through the detection of $x_P$ in (iii). The relations $[A]x_P=[A_P]x_P=0$ show that $x_P$ is also a zero divisor
killed by the classes of the varieties from which it is built.

\begin{theorem}[endomorphism rings over $\CC$]\label{A:t:existence}
Let $B$ be a definite quaternion algebra over $\QQ$ and $\Lambda\subset B$ any order. For every $m\geq2$ there is a
complex abelian variety $A$ of dimension $2m$ with $\End(A)=\Lambda$. More precisely, in the family $A_g$ of
\S\ref{A:ss:family} attached to a skew-hermitian form $T=\operatorname{diag}(t_1,\dots,t_m)$, a very general member
has $\End(A_g)=\Lambda$, provided $m\geq3$, or $m=2$ and $\nrd(t_1)\nrd(t_2)\notin\QQ^{\times2}$; and for every $B$
such a $T$ with $m=2$ exists.
\end{theorem}

\begin{theorem}[$\KVar{\CC}$ is not reduced]\label{A:t:mainC}
Let $B$ be a definite quaternion algebra over $\QQ$, $\Lambda\subset B$ a non-Hermite order, $m\geq2$, and $A$ a
complex abelian variety of dimension $2m$ with $\End(A)=\Lambda$ (Theorem~\ref{A:t:existence}). For every
right $\Lambda$-module $P$ with $P\oplus\Lambda\cong\Lambda^2$ and $P\not\cong\Lambda$, the element
$x_P=[A_P]-[A]\in\KVar{\CC}$ is non-zero and $x_P^2=0$. The same holds in $\KVar{k}$ for every algebraically
closed field $k$ of characteristic~$0$ and infinite transcendence degree over $\QQ$.

In particular, let $B=(-1,-11)_\QQ$, $\OO$ a maximal order, $I$ a non-principal right $\OO$-ideal, and $A$ a
complex abelian fourfold with $\End(A)=\OO$ (it exists, with $T=\operatorname{diag}(i,j)$). Then
\[x=[I\otimes_\OO A]-[A]\neq0,\qquad x^2=0\qquad\text{in }\KVar{\CC}.\]
\end{theorem}

Non-Hermite orders are plentiful: a maximal order is non-Hermite exactly when $D\notin\{2,3,5,7,13\}$
(Proposition~\ref{A:p:maximalorders}(b)), and up to ring isomorphism only $303$ definite quaternion orders over all
totally real fields are Hermite \cite[Theorem~1.3]{Smertnig19}, \cite[Theorem~20.7.21]{Voight21}. Since the orders
$\ZZ+n\OO$ ($n\geq1$) of a fixed $B$ have unbounded discriminants and so are pairwise non-isomorphic, every definite
quaternion algebra over $\QQ$ contains non-Hermite orders, and Theorems~\ref{A:t:existence} and~\ref{A:t:mainC}
give nilpotents in $\KVar{\CC}$ from abelian fourfolds and sixfolds attached to every such algebra.

\begin{corollary}\label{A:c:consequences}
Let $k$ be a field of characteristic~$0$ and $A$ an abelian variety over $k$ with $\End_k(A)=\OO$, a maximal order
of discriminant $D$ in a definite quaternion algebra over $\QQ$ (for instance $k=\CC$ and $A$ as in
Theorem~\ref{A:t:mainC}).
\begin{enumerate}
\item[(a)] $x_Ix_J=0$ for all right ideals $I,J$; hence the ideal $\mathfrak{n}_A\subseteq\KVar{k}$ generated by
  all $x_I$ satisfies $\mathfrak{n}_A^2=0$.
\item[(b)] The elements $x_I$, for $[I]$ running over the $h(\OO)-1$ non-trivial classes of $\Cls\OO$, are
  $\ZZ$-linearly independent, even modulo $\LL\cdot\KVar{k}$. Thus $\mathfrak{n}_A$ has rank at least
  $h(\OO)-1\geq\varphi(D)/12-1$.
\item[(c)] If $h(\OO)\geq2$, the rings $\KVar{k}/(\LL)$ and $\ZZ[\AV_k]$ are not reduced, and the monoid $\AV_k$ is not separative. If
  $k$ is algebraically closed, $\ZZ[\SB_k]\cong\KVar{k}/(\LL)$ is not reduced and the monoid $\SB_k$ is not
  separative.
\end{enumerate}
\end{corollary}

Over $\CC$, $D$ is arbitrary in (b) (Theorem~\ref{A:t:existence} with $m=2$), so the square-zero ideal
$\mathfrak{n}_A$ attached to one abelian fourfold has rank at least $h(\OO)-1$, which is unbounded as $D$ varies. Nilpotents of higher order over every field of
characteristic~$0$ are constructed in Section~\ref{s:allfields} (Corollary~\ref{C:c:poly}); the full abelian part of
the nilradical and the rank $2^{\aleph_0}$ over $\CC$ are treated in Section~\ref{s:nilradical}; explicit witnesses
over $\QQ$, number fields, $p$-adic and real fields in Section~\ref{s:fields}; every field of
characteristic~$0$ in Section~\ref{s:allfields}.

\paragraph{Why this matters, and what was known.}
Bot, Cangini and van Santen asked whether $\KVar{k}$ contains nilpotents \cite{BCvS25}; they found nilpotents in
the blow-up ring $K_{\mathrm{bl}}(\mathrm{Sm}^c_k)$ over algebraically closed fields of characteristic $11$ or
$\geq17$, from two supersingular elliptic curves $E_1,E_2$ with $E_1^2\cong E_1E_2\cong E_2^2$. In
characteristic~$0$ that ring is $\KVar{k}$ by Bittner's theorem, but no such pair of elliptic curves exists, and
their question was open. Poonen showed that $\KVar{k}$ is not a domain, using the Serre tensor construction with a
commutative order of class number two \cite{Poonen02}; Remark~\ref{A:r:commutative} explains why a
commutative order can never give a nilpotent. Ekedahl isolated the obstruction exactly: if $A\times C\cong
A'\times C$ for abelian varieties then $A'\cong I\otimes_{\End A}A$ with $I$ locally free of rank one, and
cancellation holds when $\End A$ is hereditary and no simple factor of $\End^0A$ is a totally definite quaternion
algebra \cite[Proposition~3.6]{Ekedahl09}; in the remark following it he notes that cancellation fails, and that a
positive-characteristic example of Shioda yields one with $\End A$ a maximal order in a definite quaternion algebra
over $\QQ$. Ekedahl used these facts for zero divisors and for the stack and completed versions of $\KVar{k}$;
Ito--Miura--Okawa--Ueda \cite[Remark~6.5]{IMOU20} and Efimov \cite[Theorem~2.3]{Efimov18} work under
cancellation-type hypotheses on $\End A$. The new point here is that the failure of cancellation \emph{squares to
zero}, because over an order with a totally definite quaternion factor cancellation fails in rank one but holds in
rank two (Lemma~\ref{A:l:rankone}(d)); combined with the existence, in characteristic~$0$ and already in
dimension~$4$, of abelian varieties with such endomorphism rings (classically a consequence of Shimura's work,
reproved below for arbitrary orders), this answers the question of Bot, Cangini and van Santen in
characteristic~$0$.

\subsection{Proof of Theorem~\ref{A:t:mechanism}}\label{A:ss:proofmech}

The ring $\Lambda=\End_k(A)$ is a finitely generated free $\ZZ$-module and $\End^0_k(A)$ is semisimple by Poincaré
reducibility, so $\Lambda$ is an order in a semisimple $\QQ$-algebra and \S\ref{A:ss:orders} applies.

(i) By Lemma~\ref{A:l:rankone}(d), $P\oplus P\cong\Lambda^2$. By Proposition~\ref{A:p:serre}(a),
\[A_P\times A\cong A_{P\oplus\Lambda}\cong A_{\Lambda^2}=A\times A,\qquad A_P\times A_P\cong A_{P\oplus P}\cong
A\times A.\]
These are isomorphisms of $k$-varieties, so in $\KVar{k}$
\[x_P^2=[A_P\times A_P]-2[A_P\times A]+[A\times A]=[A\times A](1-2+1)=0,\]
and $[A]x_P=[A\times A_P]-[A\times A]=0$, $[A_P]x_P=[A_P\times A_P]-[A_P\times A]=0$.

(ii) If $A_P$ and $A$ were stably birational, Lemma~\ref{A:l:sbabelian} would give an isomorphism of abelian
varieties $A_P\cong A=A_\Lambda$, hence $P\cong\Lambda$ by Proposition~\ref{A:p:serre}(d), a contradiction. An
isomorphism of varieties is in particular a birational map.

(iii) $A_P$ and $A$ are connected smooth projective, so $\sbm(x_P)=\SB(A_P)-\SB(A)$, a difference of two basis
elements of $\ZZ^{(\SB_k)}$ that are distinct by (ii). Thus $\sbm(x_P)\neq0$, and $x_P\notin\ker\sbm=\LL\cdot\KVar{k}$
(Proposition~\ref{A:p:sb}). The image $\bar x_P$ in the ring $\KVar{k}/(\LL)$ is therefore non-zero, and
$\bar x_P^2=0$ by (i). In $\ZZ[\AV_k]$, $[A_P]\neq[A]$ by Proposition~\ref{A:p:serre}(d), and the square vanishes by
(i).

(iv) By Proposition~\ref{A:p:serre}(b), the image of $x_P$ is $[P\otimes_\Lambda A_{k'}]-[A_{k'}]$, and
$\End_{k'}(A_{k'})=\Lambda$. Apply (i)--(iii) over $k'$.

Finally, the existence statement is Lemma~\ref{A:l:rankone}(c). \qed

\begin{remark}\label{A:r:ranktwo}
The proof uses two facts about the module $P$: it is \emph{not} free (so that $A_P\not\cong A$), and both $P\oplus
\Lambda$ and $P\oplus P$ are free (so that the three products agree). For a maximal order $\OO$ of a definite
quaternion algebra over $\QQ$ and a non-principal right ideal $I$ both are immediate from
Proposition~\ref{A:p:maximalorders}(a), and in characteristic~$0$, $x_I\neq0$ needs only that $I$ is non-principal. Detection uses only the
group homomorphism $\sbm$; no product structure on $\ZZ^{(\SB_k)}$ is needed. Over an algebraically closed field one
may instead use Joshi's Albanese measure \cite[Theorem~2.2.1]{Joshi18}.
\end{remark}

\begin{remark}\label{A:r:charp}
Part (i) is characteristic-free: whenever $\End_k(A)$ is non-Hermite, $x_P^2=0$ in $\KVar{k}$. In
characteristic $p$ the non-vanishing of $x_P$ in $\KVar{k}$ itself is a different problem, since Bittner's
presentation and Proposition~\ref{A:p:sb} are not available; see Section~\ref{s:charp}.
\end{remark}
\subsection{A family of abelian varieties with quaternionic multiplication}\label{A:ss:family}

Let $B$ be a definite quaternion algebra over $\QQ$ and $m\geq2$. Let $V=B^m$ (row vectors), with $B$ acting on the
left and $M_m(B)$ on the right; for $X\in M_m(B)$ let $X^*=\bar X^{t}$. Fix non-zero pure quaternions
$t_1,\dots,t_m\in B$ ($\bar t_i=-t_i$) and put $T=\operatorname{diag}(t_1,\dots,t_m)$, so $T^*=-T$. Define
\[E(v,w)=\trd(v\,T\,w^*)\qquad(v,w\in V),\]
where $vTw^*=\sum_iv_it_i\bar w_i\in B$.

\begin{lemma}\label{A:l:riemann}
(a) $E$ is alternating and $E(bv,w)=E(v,\bar bw)$ for $b\in B$.
(b) Let $\lambda_i=\nrd(t_i)^{1/2}$, $u_i=t_i/\lambda_i\in B\otimes\RR=\mathbb{H}$ and $S=\operatorname{diag}(u_1,\dots,
u_m)$. Then $S^2=-1$, $STS^*=T$, and $E(v,vS)=2\sum_i\lambda_i\nrd(v_i)>0$ for $v\in V_\RR\smallsetminus0$.
(c) Let $G_1=\{g\in GL_m(B):gTg^*=T\}$, an algebraic group over $\QQ$, with Lie algebra
$\mathfrak{g}=\{X\in M_m(B):XT+TX^*=0\}$. For $g\in G_1(\RR)$ put $S_g=g^{-1}Sg$ and $J_g(v)=vS_g$. Then $J_g$ is a
complex structure on $V_\RR$ with $E(J_gv,J_gw)=E(v,w)$ and $E(v,J_gv)>0$ for $v\neq0$, and $S_g\in\mathfrak{g}_\RR$.
\end{lemma}

\begin{proof}
(a) $(wTv^*)^*=vT^*w^*=-vTw^*$ and $\trd(\bar y)=\trd(y)$ give $E(w,v)=-E(v,w)$. Also $E(bv,w)=\trd(b\,vTw^*)=
\trd(vTw^*\,b)=E(v,\bar bw)$, using $\trd(yz)=\trd(zy)$ and $(\bar bw)^*=w^*b$.

(b) $u_i$ is a pure unit quaternion, so $u_i^2=-u_i\bar u_i=-1$, and $u_it_i\bar u_i=\lambda_iu_iu_i\bar u_i=t_i$.
Further $T S^*=\operatorname{diag}(t_i\bar u_i)=\operatorname{diag}(\lambda_i)$, so $E(v,vS)=\trd(vTS^*v^*)=
\sum_i\lambda_i\trd(v_i\bar v_i)=2\sum_i\lambda_i\nrd(v_i)$, positive because $\nrd$ is positive definite on
$\mathbb{H}$.

(c) Right multiplication by $h\in G_1(\RR)$ preserves $E$, since $E(vh,wh)=\trd(vhTh^*w^*)$. The element $S$ lies in
$G_1(\RR)$ by (b), hence so does $S_g$, and $S_g^2=-1$. Positivity: with $v'=vg^{-1}$,
$E(v,vS_g)=E(vg^{-1},vg^{-1}S)=E(v',v'S)>0$. Finally, any $X\in G_1(\RR)$ with $X^2=-1$ satisfies $X^{-1}=-X$ and
$(X^*)^{-1}=-X^*$, so $XTX^*=T$ gives $XT=T(X^*)^{-1}=-TX^*$, i.e.\ $X\in\mathfrak{g}_\RR$.
\end{proof}

Let $\Lambda\subset B$ be an order and $L=\Lambda^m\subset V$. Since $E(L,L)\subseteq N^{-1}\ZZ$ for some integer
$N\geq1$, $NE$ is a Riemann form for $(V_\RR,J_g)$ in the sense of (C9). By Riemann's theorem
\[A_g=(V_\RR,J_g)/L\qquad(g\in G_1(\RR)^0)\]
is a complex abelian variety of dimension $2m$. Left multiplication by $\lambda\in\Lambda$ preserves $L$ and commutes
with the right multiplication $J_g$, so $\Lambda\subseteq\End(A_g)$; and $\End^0(A_g)$ is the algebra of
$f\in\End_\QQ(V)$ with $fJ_g=J_gf$. The Rosati involution of the polarization $NE$ restricts to the canonical
involution of $B$ by Lemma~\ref{A:l:riemann}(a).

\subsection{The commutant lemma}\label{A:ss:commutant}

\begin{lemma}\label{A:l:commutant}
Assume that $\mathfrak{g}=\mathfrak{g}_\QQ$ is a simple $\QQ$-Lie algebra. If $f\in\End_\QQ(V)$ commutes with $J_g$
for every $g\in G_1(\RR)^0$, then $f$ is left multiplication by an element of $B$.
\end{lemma}

\begin{proof}
Let $\mathfrak{h}\subseteq\mathfrak{g}_\RR$ be the $\RR$-span of $\{S_g:g\in G_1(\RR)^0\}$. Since $h^{-1}S_gh=S_{gh}$,
$\mathfrak{h}$ is stable under $\operatorname{Ad}(G_1(\RR)^0)$, hence under $\operatorname{ad}(\mathfrak{g}_\RR)$; so
it is a non-zero ideal ($S=S_1\in\mathfrak{h}$). Write $R_X$ for right multiplication by $X$. The space
$K=\{X\in\mathfrak{g}:fR_X=R_Xf\}$ is defined over $\QQ$ and $K_\RR\supseteq\mathfrak{h}$. Let $U\subseteq\mathfrak{g}$ be
the smallest $\QQ$-subspace with $U_\RR\supseteq\mathfrak{h}$ (intersections of rational subspaces commute with
$\otimes\RR$). For $Y\in\mathfrak{g}$, $U'=U\cap\operatorname{ad}(Y)^{-1}U$ satisfies
$U'_\RR\supseteq\mathfrak{h}\cap\operatorname{ad}(Y)^{-1}\mathfrak{h}=\mathfrak{h}$, so $U'=U$; thus $U$ is a
non-zero ideal, $U=\mathfrak{g}$ by simplicity, and $K\supseteq U=\mathfrak{g}$.

So $f$ commutes with $R_X$ for every $X\in\mathfrak{g}_\CC$. Identify $B\otimes\CC=M_2(\CC)$, so that
$V_\CC=M_{2\times2m}(\CC)$ with $B_\CC$ acting on the left and $M_m(B)\otimes\CC=M_{2m}(\CC)$ on the right. The map
$\sigma(X)=TX^*T^{-1}$ is an involution of $M_m(B)$ that is trivial on the centre $\QQ$ (use $(T^{-1})^*=-T^{-1}$),
hence extends to an involution of the first kind of $M_{2m}(\CC)$, and $\mathfrak{g}$ is the space of
$\sigma$-skew elements. Its dimension is $m(2m-1)$: a diagonal entry $a$ of $X\in\mathfrak{g}$ satisfies
$at_i+t_i\bar a=0$, which forces $a\in\QQ t_i$ (write $a=a_0+a'$ with $a_0\in\QQ$, $a'$ pure; the equation reads
$2a_0t_i+[a',t_i]=0$ with $[a',t_i]$ orthogonal to $t_i$, so $a_0=0$ and $a'\in\QQ t_i$); and for $i<j$ the entry
$X_{ij}=b\in B$ is free while $X_{ji}=-t_j\bar bt_i^{-1}$ is determined. Skew elements of an involution of the first
kind on $M_{2m}(\CC)$ form $\mathfrak{so}_{2m}$ (dimension $m(2m-1)$) or $\mathfrak{sp}_{2m}$ (dimension $m(2m+1)$);
so $\mathfrak{g}_\CC\cong\mathfrak{so}_{2m}(\CC)$ acting on $\CC^{2m}$ by its standard representation, which is
irreducible for $2m\geq3$. By Burnside's theorem the associative algebra generated by $1$ and $\mathfrak{g}_\CC$ is
$M_{2m}(\CC)$, whose commutant on $M_{2\times2m}(\CC)$ is $M_2(\CC)=B_\CC$ acting on the left. Hence $f_\CC$ is left
multiplication by some $\beta\in B_\CC$; since $f$ is rational, $\beta$ (the first coordinate of $f(1,0,\dots,0)$)
lies in $B$.
\end{proof}

\begin{lemma}\label{A:l:simple}
$\mathfrak{g}$ is simple if $m\geq3$, or if $m=2$ and $\nrd(t_1)\nrd(t_2)\notin\QQ^{\times2}$.
\end{lemma}

\begin{proof}
If $m\geq3$, $\mathfrak{g}_\CC\cong\mathfrak{so}_{2m}(\CC)$ is simple ($\mathfrak{so}_6\cong\mathfrak{sl}_4$), so
$\mathfrak{g}$ is simple. Let $m=2$. Then $\mathfrak{g}_\CC\cong\mathfrak{so}_4\cong\mathfrak{sl}_2\times\mathfrak{sl}_2$,
so if $\mathfrak{g}$ is not simple it is a sum $\mathfrak{a}\oplus\mathfrak{b}$ of two $3$-dimensional ideals. By the
proof of Lemma~\ref{A:l:commutant},
\[\mathfrak{g}=\Bigl\{\begin{pmatrix}\alpha t_1&b\\-t_2\bar bt_1^{-1}&\delta t_2\end{pmatrix}:\alpha,\delta\in\QQ,\ b\in
B\Bigr\},\]
and $\mathfrak{t}=\{\operatorname{diag}(\alpha t_1,\delta t_2)\}$ is an abelian subalgebra. For
$t=\operatorname{diag}(\alpha t_1,\delta t_2)\neq0$, $\operatorname{ad}(t)$ kills $\mathfrak{t}$ and acts on the
off-diagonal part by $b\mapsto\alpha t_1b-\delta bt_2$. If $b\neq0$ lies in the kernel then $\alpha\delta\neq0$
and $t_1=(\delta/\alpha)\,bt_2b^{-1}$, so $\nrd(t_1)\nrd(t_2)=(\delta/\alpha)^2\nrd(t_2)^2$ is a square, which is
excluded. Hence $\ker\operatorname{ad}(t)=\mathfrak{t}$ for every non-zero $t\in\mathfrak{t}$; in particular the
centralizer of $\mathfrak{t}$ is $\mathfrak{t}$. Write $t=a+b$ with $a\in\mathfrak{a}$, $b\in\mathfrak{b}$. For
$t'\in\mathfrak{t}$, $0=[t,t']=[a,t']+[b,t']$ with summands in $\mathfrak{a}$ and $\mathfrak{b}$, so $a$ centralizes
$\mathfrak{t}$ and $a\in\mathfrak{t}\cap\mathfrak{a}$. If the projection of $\mathfrak{t}$ to $\mathfrak{a}$ is
zero, then $\mathfrak{t}\subseteq\mathfrak{b}$, so $\mathfrak{a}$ centralizes $\mathfrak{t}$ and
$\mathfrak{a}\subseteq\mathfrak{t}$, impossible as $\dim\mathfrak{a}=3>2$. Otherwise there is
$0\neq a\in\mathfrak{t}\cap\mathfrak{a}$, and $\ker\operatorname{ad}(a)\supseteq\mathfrak{b}$ has dimension
$\geq3>2=\dim\mathfrak{t}$, a contradiction.
\end{proof}

\begin{lemma}\label{A:l:disc}
For every definite quaternion algebra $B$ over $\QQ$ there are pure quaternions $t_1,t_2$ with
$\nrd(t_1)\nrd(t_2)\notin\QQ^{\times2}$. For $B=(-1,-11)_\QQ$ one can take $t_1=i$, $t_2=j$.
\end{lemma}

\begin{proof}
Choose non-zero pure $v_1,v_2$ orthogonal for the bilinear form of $\nrd$. Then
$\nrd(xv_1+yv_2)=\alpha x^2+\beta y^2$ with $\alpha=\nrd(v_1)$, $\beta=\nrd(v_2)$. If $\alpha\beta\notin\QQ^{\times2}$
take $(t_1,t_2)=(v_1,v_2)$; otherwise $\beta=\alpha s^2$ with $s\in\QQ^\times$ and $(t_1,t_2)=(v_1,v_1+s^{-1}v_2)$
gives $\nrd(t_1)\nrd(t_2)=2\alpha^2$. For $(-1,-11)_\QQ$, $\nrd(i)\nrd(j)=11$.
\end{proof}

\subsection{Proof of Theorem~\ref{A:t:existence}}\label{A:ss:proofexist}

Choose $T$ as in the statement; for $m=2$ it exists by Lemma~\ref{A:l:disc}. By Lemma~\ref{A:l:simple}
$\mathfrak{g}$ is simple. For $f\in\End_\QQ(V)\smallsetminus B$ let
$Z_f=\{g\in G_1(\RR)^0:fJ_g=J_gf\}$. The map $g\mapsto J_g$ is real-analytic on the connected real-analytic manifold
$G_1(\RR)^0$, so $Z_f$ is a closed real-analytic subset. If $Z_f$ had an interior point, the identity principle
would give $Z_f=G_1(\RR)^0$, and Lemma~\ref{A:l:commutant} would give $f\in B$. So each $Z_f$ is closed and nowhere
dense. As $\End_\QQ(V)$ is countable, the Baire category theorem shows that the complement of
$\bigcup_fZ_f$ is dense. For $g$ in it,
\[\End^0(A_g)=\{f\in\End_\QQ(V):fJ_g=J_gf\}=B,\]
\[\End(A_g)=\{b\in B:b\Lambda^m\subseteq\Lambda^m\}=\Lambda,\]
the last equality because $b\Lambda\subseteq\Lambda$ forces $b=b\cdot1\in\Lambda$. \qed

\begin{remark}\label{A:r:totaro}
The exceptions are genuine. For $m=1$ no complex abelian surface has $\End^0$ a definite quaternion algebra over
$\QQ$, and for $m=2$ with $\nrd(t_1)\nrd(t_2)$ a square (e.g.\ $T=\operatorname{diag}(i,i)$) the generic member has a
larger endomorphism algebra. This agrees with Shimura's classification in the form given by Totaro
\cite[Theorem~3.1, case (b) and case (a)]{Totaro15}: for type~III with centre $\QQ$, the very general member of the
relevant families has endomorphism algebra $B$ exactly when $m\geq3$, or $m=2$ and the discriminant is not a square.
Theorem~\ref{A:t:existence} reproves the existence half for orders over $\QQ$ without appeal to that classification,
and gives $\End=\Lambda$ for an arbitrary order rather than only $\End^0=B$.
\end{remark}

\begin{remark}\label{A:r:explicitAI}
In the family, the Serre twists are again members of a family of the same kind: by
Proposition~\ref{A:p:serre}(f), for $\End(A_g)=\OO$ maximal and a right ideal $I$,
\[I\otimes_\OO A_g\cong(V_\RR,J_g)/I^m,\]
since $I\otimes_\OO\OO^m=I^m\subset B^m$ and $J_g$ is right multiplication. Its endomorphism ring is
$\OO_l(I)=\{b:bI\subseteq I\}$, in accordance with Corollary~\ref{A:c:serreideals}(b).
\end{remark}

\subsection{Proof of Theorem~\ref{A:t:mainC} and Corollary~\ref{A:c:consequences}}\label{A:ss:proofmain}

\begin{proof}[Proof of Theorem~\ref{A:t:mainC}]
By Theorem~\ref{A:t:existence} there is a complex abelian variety $A$ of dimension $2m$ with $\End(A)=\Lambda$, and
by Lemma~\ref{A:l:rankone}(c) a module $P$ as in the statement exists because $\Lambda$ is not Hermite.
Theorem~\ref{A:t:mechanism}(i),(iii) over $k=\CC$ gives $x_P\neq0$ and $x_P^2=0$.

Let $k$ be algebraically closed of characteristic~$0$ with $\operatorname{trdeg}_\QQ k$ infinite. The abelian variety
$A$ and all its endomorphisms are defined over a finitely generated subfield
$k_0\subset\CC$; let $\bar k_0$ be its algebraic closure in $\CC$. Endomorphisms of abelian varieties do not change
under extension of algebraically closed fields (rigidity), so $\End_{\bar k_0}(A)=\End_\CC(A)=\Lambda$. Since
$\operatorname{trdeg}_\QQ k_0<\infty$, there is an embedding $\bar k_0\hookrightarrow k$, and then
$\End_k(A_k)=\Lambda$. Theorem~\ref{A:t:mechanism} over $k$ gives the claim.

For the last assertion, $B=(-1,-11)_\QQ$ has $h(\OO)=2$ (Example~\ref{A:ex:B11}), so $\OO$ is not Hermite and every
non-principal right ideal $I$ satisfies $I\oplus\OO\cong\OO^2$ (Proposition~\ref{A:p:maximalorders}). Lemma~\ref{A:l:disc}
and Theorem~\ref{A:t:existence} with $m=2$, $T=\operatorname{diag}(i,j)$ give a complex abelian fourfold with
$\End(A)=\OO$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{A:c:consequences}]
(a) By Corollary~\ref{A:c:serreideals}(d), $A_I\times A_J\cong A_I\times A\cong A\times A_J\cong A\times A$, so
$x_Ix_J=[A_IA_J]-[A_IA]-[AA_J]+[AA]=0$. Products of elements of $\mathfrak{n}_A$ are sums of multiples of products
$x_Ix_J$, so $\mathfrak{n}_A^2=0$.

(b) $\sbm(x_I)=\SB(A_I)-\SB(A)$. By Corollary~\ref{A:c:serreideals}(c) and Lemma~\ref{A:l:sbabelian}, the classes
$\SB(A_I)$ for $[I]\in\Cls\OO$ are pairwise distinct basis elements of $\ZZ^{(\SB_k)}$, and $\SB(A)=\SB(A_\OO)$ is one
of them. So the $\sbm(x_I)$ for $[I]\neq[\OO]$ are linearly independent, and the bound is
Proposition~\ref{A:p:maximalorders}(c).

(c) Since $h(\OO)\geq2$ there is a non-principal right ideal $I$, and $I\oplus\OO\cong\OO^2$
(Proposition~\ref{A:p:maximalorders}(a)). The first two assertions are Theorem~\ref{A:t:mechanism}(iii) for
$P=I$. Non-separativity of $\AV_k$ is the relation $A\,\rho\,A_I$ with $A\not\cong A_I$.
For $k$ algebraically closed, $\KVar{k}/(\LL)\cong\ZZ[\SB_k]$ as rings (Remark~\ref{A:r:sbring}), and
$\SB(A)^2=\SB(A)\SB(A_I)=\SB(A_I)^2$ with $\SB(A)\neq\SB(A_I)$.
\end{proof}

\begin{remark}\label{A:r:lowdim}
Dimension~$4$ is the least dimension of a complex abelian variety whose endomorphism ring is not Hermite: if
$\dim A\leq3$, every stably free $\End(A)$-module is free. Indeed, write $A\sim\prod_iA_i^{n_i}$ with $A_i$ simple and
pairwise non-isogenous, so $\End^0(A)\cong\prod_iM_{n_i}(\End^0A_i)$. A totally definite quaternion factor needs
$n_i=1$ and $\End^0(A_i)$ totally definite quaternion over a totally real field $F_i$; then $4[F_i:\QQ]$ divides
$2\dim A_i$ \cite[Theorem~3.1]{Totaro15}, so $\dim A\leq3$ forces $F_i=\QQ$ and $\dim A_i=2$, the excluded
case~(a) of that theorem. So $\End^0(A)$ satisfies the Eichler condition and Proposition~\ref{A:p:jacobinski}
applies. Proposition~\ref{B:p:lowdim} extends this bound to every algebraically closed or orderable field of
characteristic~$0$, and the minimal dimensions over $\QQ$, $\QQ(i)$ and $\RR$ are treated in Section~\ref{s:fields}. Dimension~$6$ ($m=3$) needs no discriminant
condition, which is why it is the more robust choice in families.
\end{remark}

\begin{remark}\label{A:r:realizations}
The varieties $A$ and $A_I$ are isogenous, have the same Hodge numbers and isomorphic rational Hodge structures and
$\ell$-adic Tate modules, and $H_1(A_I,\ZZ)\oplus H_1(A,\ZZ)\cong H_1(A,\ZZ)^2$ as integral Hodge structures. So the
standard realizations (Hodge numbers, Hodge--Deligne polynomials, Chow motives with rational coefficients) take the same value on $A$ and $A_I$, and the detection above goes through the stable-birational type,
which for abelian varieties is the isomorphism class (Lemma~\ref{A:l:sbabelian}). Accordingly $x$ is detected
modulo $\LL$, and whether $x\LL^n\neq0$ for all $n$ is open; Section~\ref{s:blind} proves a general blindness
theorem.
\end{remark}

\begin{question}\label{A:q:localization}
Is $x\,\LL^n\neq0$ for every $n\geq0$, i.e.\ does $x$ survive in $\KVar{\CC}[\LL^{-1}]$? Is $\KVar{\CC}[\LL^{-1}]$
reduced?
\end{question}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\Ralg}{\RR_{\mathrm{alg}}}
\providecommand{\wdim}{d}

\section{Explicit witnesses and base fields}\label{s:fields}

Section~\ref{s:mechanism} reduces the construction of a non-zero square-zero element of $\KVar{k}$, for a field $k$
of characteristic~$0$, to the construction of an abelian variety $A$ over $k$ whose endomorphism ring
$\End_k(A)$ is not Hermite. We call such an $A$ a \emph{witness} over $k$: if $P\oplus\Lambda\cong\Lambda^2$,
$P\not\cong\Lambda$ for $\Lambda=\End_k(A)$, then $x_P=[P\otimes_\Lambda A]-[A]\neq0$ and $x_P^2=0$. Conversely, by
Theorem~\ref{D:t:class}, if $A,A'$ are abelian varieties over $k$ and $[A]-[A']$ is a non-zero nilpotent of
$\KVar{k}$, then $A$ is a witness. So
\[\wdim(k)=\min\{\dim A: A \text{ a witness over }k\}\]
is the least dimension of an abelian variety $A$ over $k$ such that $[A]-[A']$ is a non-zero nilpotent for some
abelian variety $A'$ over $k$; it is finite by Section~\ref{s:allfields}. Over an algebraically closed field it is
also the least $\dim A$ for which $[A]-[Y]$ is a non-zero nilpotent with $Y$ smooth projective connected
(Section~\ref{s:nilradical}); over other fields we only make statements about differences of two abelian
varieties (Remark~\ref{B:r:scope}).

This section does three things. First, it writes down explicit witnesses: Weil restrictions of quadratic twists
of seven explicit CM elliptic curves over $\QQ$ (Theorems~\ref{B:t:fourfoldQ}, \ref{B:t:surface}
and~\ref{B:t:fields}). They exist over every number field except possibly those containing, for each of seven
explicit primes $q$, one of $\sqrt q,\sqrt{-q}$; over every field in which $\QQ$ is algebraically closed; and over
$\QQ_p$ for all $p$ outside a set of primes of density $2^{-7}$. Second, it determines $\wdim(k)$ for many $k$
(Theorem~\ref{B:t:mindim}): $\wdim=4$ over algebraically closed fields, over $\QQ$ and over many ordered fields;
$\wdim=2$ over $\QQ(i)$, $\QQ_2$, $\QQ_3$, $\QQ_5$, $\QQ_7$; and $\wdim=8$ over $\RR$ (Theorem~\ref{B:t:real}).
Third, it records how witnesses behave under change of field: the explicit nilpotent over $\QQ$ vanishes in
$\KVar{\RR}$ and in $\KVar{\Qbar}$.

\subsection{Statements}\label{B:ss:statements}

Throughout, $k$ is a field of characteristic~$0$ and $\bar k$ an algebraic closure. For an abelian variety $X$
over a quadratic extension $F/k$ with non-trivial automorphism $\tau$ we write $X^\tau=X\times_{F,\tau}F$.

\paragraph{The data.}\label{B:par:data}
Let $\mathcal{Q}$ be the following list of seven pairs $(q,R')$, where $q$ is a prime with $q\equiv3\pmod4$,
$K'=\QQ(\sqrt{-q})$, and $R'\subseteq\OO_{K'}$ is an order of class number one:
\[(11,\OO_{K'}),\ (19,\OO_{K'}),\ (43,\OO_{K'}),\ (67,\OO_{K'}),\ (163,\OO_{K'}),\ (3,\ZZ[3\omega]),\
(7,\ZZ[\sqrt{-7}]),\]
with $\omega=(1+\sqrt{-3})/2$; the last two orders have discriminants $-27$ and $-28$. For each pair fix the
elliptic curve $E_0=E_0^{(q,R')}$ over $\QQ$ in the following table, written as $Y^2=f(x)$ with $f\in\QQ[x]$ a
separable cubic; $\Delta$ is the discriminant of the integral model in the second column and $j$ the
$j$-invariant.
\begin{center}
\resizebox{\textwidth}{!}{\begin{tabular}{llll}
$(q,R')$ & integral model & $f(x)$ & $\Delta$,\ $j$\\ \hline
$(11,\OO_{K'})$ & $y^2+y=x^3-x^2-7x+10$ & $4x^3-4x^2-28x+41$ & $-11^3$,\ $-2^{15}$\\
$(19,\OO_{K'})$ & $y^2+y=x^3-38x+90$ & $4x^3-152x+361$ & $-19^3$,\ $-2^{15}3^3$\\
$(43,\OO_{K'})$ & $y^2+y=x^3-860x+9707$ & $4x^3-3440x+38829$ & $-43^3$,\ $-2^{18}3^35^3$\\
$(67,\OO_{K'})$ & $y^2+y=x^3-7370x+243528$ & $4x^3-29480x+974113$ & $-67^3$,\ $-2^{15}3^35^311^3$\\
$(163,\OO_{K'})$ & $y^2+y=x^3-2174420x+1234136692$ & $4x^3-8697680x+4936546769$ & $-163^3$,\ $-640320^3$\\
$(3,\ZZ[3\omega])$ & $y^2=x^3-120x+506$ & $x^3-120x+506$ & $-2^63^5$,\ $-2^{15}\cdot3\cdot5^3$\\
$(7,\ZZ[\sqrt{-7}])$ & $y^2=x^3-595x+5586$ & $x^3-595x+5586$ & $2^{12}7^3$,\ $255^3$
\end{tabular}}
\end{center}
In the first five rows $Y=2y+1$. The values of $\Delta$ and $j=c_4^3/\Delta$ follow from Tate's formulas (for
instance $c_4=352$, $\Delta=-1331$ in the first row and $c_4=28560$, $\Delta=1404928$ in the last), and the seven
$j$-invariants are the classical rational $j$-invariants of the orders $R'$ \cite{Silverman94}. Since
$R'$ has class number one, $j$ determines the geometric endomorphism ring: $\End_{\Qbar}(E_0)=R'$. Only this, and
the fact that $E_0$ is defined over $\QQ$, is used below. Let
\[B_q=(-q,-1)_\QQ=K'\oplus K'u,\qquad u^2=-1,\quad u\alpha=\bar\alpha u\ (\alpha\in K').\]
It is ramified exactly at $\{q,\infty\}$: at $\infty$ both entries are negative; at $q$ the symbol is
$\bigl(\frac{-1}{q}\bigr)=-1$; at $2$ it is $(-1)^{\frac{-q-1}2\cdot\frac{-1-1}2}=+1$ because $-q\equiv1\pmod4$; at
other primes both entries are units. Put
\[\Lambda(q,R')=R'\oplus R'u\subset B_q .\]
This is a ring, since $\bar\alpha\in R'$ for $\alpha\in R'$ and $(\alpha u)(\beta u)=-\alpha\bar\beta$. We write
$\OO_q=\Lambda(q,\OO_{K'})$, $\Lambda_{27}=\Lambda(3,\ZZ[3\omega])$ and $\Lambda_{28}=\Lambda(7,\ZZ[\sqrt{-7}])$.
For $q=11$, $B_{11}=(-11,-1)_\QQ\cong(-1,-11)_\QQ$ is the algebra of Section~\ref{s:prelim}, and $\OO_{11}$ is conjugate to
the maximal order $\ZZ\langle i,(1+j)/2\rangle$ used there: $B_{11}$ has exactly two conjugacy classes of maximal orders,
with unit groups of orders $4$ and $6$, the order $\ZZ\langle i,(1+j)/2\rangle$ having unit group $\langle i\rangle$ of
order $4$ \cite[Example~42.3.11]{Voight21}; and $\OO_{11}^\times=\{\pm1,\pm u\}$ because $\nrd(\alpha+\beta u)=\Nm(\alpha)+\Nm(\beta)$ and $\Nm$ takes the
value $1$ on $\OO_{K'}$ only at $\pm1$ (the next value is $\Nm((1+\sqrt{-11})/2)=3$).

\begin{theorem}[the explicit fourfold over $\QQ$]\label{B:t:fourfoldQ}
Let $L_1=\QQ(i,\sqrt{-11})$, $\delta=1+i$, $E_0$ the curve $y^2+y=x^3-x^2-7x+10$ of conductor $121$, and $E_\delta$
the quadratic twist
\[E_\delta:\ (1+i)\sqrt{-11}\,Y^2=4x^3-4x^2-28x+41\qquad\text{over }L_1.\]
Let $R=\Res_{L_1/\QQ}E_\delta$, an abelian fourfold over $\QQ$. Then $\End_\QQ(R)\cong\OO_{11}$, a maximal order of
the quaternion algebra $B_{11}=(-1,-11)_\QQ$ of discriminant $11$, whose class number is $2$. For a non-principal
right ideal $I$ of $\OO_{11}$,
\[x=[I\otimes_{\OO_{11}}R]-[R]\in\KVar{\QQ}\quad\text{satisfies}\quad x\neq0,\quad x^2=0 .\]
Over $\Qbar$ there is an isomorphism of abelian varieties $R_{\Qbar}\cong E_{0,\Qbar}^4$ (not merely an isogeny), and
$\End(R_{\Qbar})=M_4(\OO_{K'})$. The image of $x$ in $\KVar{\RR}$ and in $\KVar{\Qbar}$ is zero; its image in
$\KVar{\QQ_2}$ is a non-zero element of square zero.
\end{theorem}

\begin{theorem}[surfaces]\label{B:t:surface}
Let $(q,R')\in\mathcal{Q}$, and suppose that $\sqrt{-q}\notin k$ and $-1$ is a norm from $F=k(\sqrt{-q})$;
equivalently, $\sqrt{-q}\notin k$ and $B_q\otimes_\QQ k\cong M_2(k)$. Let $\tau$ generate $\mathrm{Gal}(F/k)$, choose
$c\in F$ with $\Nm_{F/k}(c)=-1$, put $d=1+c^2$ if $c^2\neq-1$ and $d=\sqrt{-q}$ if $c^2=-1$, and let $E_d:\
dY^2=f(x)$ be the twist of $E_0$ over $F$. Then $A=\Res_{F/k}E_d$ is an abelian surface over $k$ with
\[\End_k(A)\cong\Lambda(q,R'),\]
which is not Hermite. Consequently $K_0(\mathrm{Var}_k)$ contains $x\neq0$ with $x^2=0$ coming from abelian
surfaces. Conversely, if an abelian surface over $k$ has endomorphism algebra containing a definite quaternion
algebra $B$ over $\QQ$, then $B\otimes_\QQ k\cong M_2(k)$.
\end{theorem}

\begin{theorem}[fields with explicit witnesses]\label{B:t:fields}
Let $k$ be a field of characteristic~$0$. Suppose that for some $(q,R')\in\mathcal{Q}$ one of the following
holds:
\begin{enumerate}
\item[(a)] $\sqrt{-q}\notin k$ and $(-1,-q)_k=1$, i.e.\ $x^2+qy^2=-1$ is solvable in $k$;
\item[(b)] $i\notin k$, $\sqrt{-q}\notin k(i)$, and some non-zero sum of two squares in $k$ does not lie in the
  subgroup $k^{\times2}\langle-1,-q\rangle$ of $k^\times$.
\end{enumerate}
Then $k$ has a witness with endomorphism ring $\Lambda(q,R')$, of dimension $2$ in case (a) and $4$ in case (b).
In case (b), if $s=\Nm(\delta)$ with $\delta\in k(i)^\times$ is such a sum of two squares, the witness is
$\Res_{k(i,\sqrt{-q})/k}E_\delta$ with $E_\delta:\ \delta\sqrt{-q}\,Y^2=f(x)$. Condition (b) holds for every number
field with $i\notin k$ and $\sqrt{-q}\notin k(i)$, and for every field in which $\QQ$ is algebraically closed.
\end{theorem}

Case (a) contains the case $i\in k$, $\sqrt{-q}\notin k$ ($c=i$). The sum-of-two-squares condition in (b)
cannot be omitted from the proof: for a Pythagorean field the construction gives a strictly larger endomorphism
ring (Remark~\ref{B:r:pythagorean}).

\begin{proposition}[dimension at most three]\label{B:p:lowdim}
Let $k$ be a field of characteristic~$0$ and $A$ an abelian variety over $k$ with $\dim A\leq3$ and $\End_k(A)$
not Hermite. Then $A$ has a $k$-simple isogeny factor $A_1$ of dimension $2$, occurring with multiplicity one,
such that $\End^0_k(A_1)$ is a definite quaternion algebra $B$ over $\QQ$, and $B\otimes_\QQ k\cong M_2(k)$. In
particular, if $k$ is algebraically closed or admits an ordering, then every abelian variety of dimension
$\leq3$ over $k$ has Hermite endomorphism ring, lies in a trivial $\rho$-class, and $\wdim(k)\geq4$.
\end{proposition}

\begin{theorem}[minimal dimensions]\label{B:t:mindim}
For every field $k$ of characteristic~$0$, $\wdim(k)\geq2$, and $\wdim(k)\leq3$ only if $B\otimes_\QQ k$ is split
for some definite quaternion algebra $B$ over $\QQ$. Moreover:
\begin{enumerate}
\item[(a)] $\wdim(k)=4$ if $k$ is algebraically closed;
\item[(b)] $\wdim(k)=4$ if $k$ admits an ordering and satisfies Theorem~\ref{B:t:fields}(b) for some
  $(q,R')\in\mathcal Q$; this includes $\QQ$, every field in which $\QQ$ is algebraically closed and that admits an
  ordering (e.g.\ $\QQ(t_1,\dots,t_n)$, $\QQ((t))$), and every number field with a real place not containing all of
  $\sqrt3,\sqrt7,\sqrt{11},\sqrt{19},\sqrt{43},\sqrt{67},\sqrt{163}$;
\item[(c)] $\wdim(k)=2$ if $k$ satisfies Theorem~\ref{B:t:fields}(a) for some $(q,R')\in\mathcal Q$; this includes
  $\QQ(i)$, $\QQ_2$, $\QQ_3$, $\QQ_5$, $\QQ_7$, and $\QQ_p$ for every prime $p$ except the odd primes
  $p\notin\{3,7,11,19,43,67,163\}$ that split completely in
  $\QQ(\sqrt{-3},\sqrt{-7},\sqrt{-11},\sqrt{-19},\sqrt{-43},\sqrt{-67},\sqrt{-163})$;
\item[(d)] $\wdim(\RR)=\wdim(\Ralg)=8$, where $\Ralg=\Qbar\cap\RR$; more generally $\wdim(R)=8$ for every real
  closed subfield $R\subseteq\RR$, and $4\leq\wdim(R)\leq8$ for every real closed field $R$.
\end{enumerate}
\end{theorem}

\begin{theorem}[the real case]\label{B:t:real}
\begin{enumerate}
\item[(a)] There is an abelian eightfold $R$ over $\RR$, the Weil restriction $\Res_{\CC/\RR}A$ of a complex
  abelian fourfold, with $\End_\RR(R)=\OO_{11}$; so $\KVar{\RR}$ contains $x=[I\otimes R]-[R]\neq0$ with $x^2=0$.
\item[(b)] If $R_0\subseteq\RR$ is a real closed field and $A$ is an abelian variety over $R_0$ with $\dim A\leq7$,
  then $\End_{R_0}(A)$ is Hermite.
\item[(c)] More precisely, every abelian fourfold $A$ over $\RR$ with $\End^0_\RR(A)\supseteq B$ for a definite
  quaternion algebra $B$ over $\QQ$ satisfies $\End^0_\RR(A)\supsetneq B$.
\end{enumerate}
\end{theorem}

\S\ref{B:ss:orders} treats the orders, \S\ref{B:ss:twists} the twists (Theorems~\ref{B:t:surface},
\ref{B:t:fields}, \ref{B:t:fourfoldQ}), \S\ref{B:ss:local} number fields, $p$-adic fields and change of field,
\S\ref{B:ss:lower} the lower bounds, and \S\ref{B:ss:real} the real case.

\subsection{The orders}\label{B:ss:orders}

\begin{lemma}\label{B:l:orders}
Let $(q,R')\in\mathcal{Q}$ and $\Lambda=\Lambda(q,R')$.
\begin{enumerate}
\item[(a)] $\OO_q$ is a maximal order of $B_q$, of reduced discriminant $q$; its class number is at least $2$.
\item[(b)] $\Lambda_{27}$ has reduced discriminant $27$, unit group $\{\pm1,\pm u\}$, and
  $\mathrm{mass}(\Cls\Lambda_{27})=3/2$.
\item[(c)] $\Lambda_{28}$ has reduced discriminant $28$, unit group $\{\pm1,\pm u\}$, and
  $\mathrm{mass}(\Cls\Lambda_{28})=3/2$.
\item[(d)] In all seven cases $\nrd(\Lambda_\ell^\times)=\ZZ_\ell^\times$ for every prime $\ell$, every locally
  principal right ideal $I$ of $\Lambda$ satisfies $I\oplus\Lambda\cong\Lambda^2\cong I\oplus I$, and $\#\Cls\Lambda
  \geq2$. Hence $\Lambda$ is not Hermite, and every non-principal locally principal right ideal $I$ is a module $P$
  as in the mechanism of Section~\ref{s:mechanism}.
\end{enumerate}
\end{lemma}

Here the mass is $\sum_{[I]\in\Cls\Lambda}1/w_I$ with $w_I=\#\OO_l(I)^\times/\{\pm1\}$, as in
\cite[Theorem~25.3.15]{Voight21}.

\begin{proof}
For $\alpha,\beta\in K'$ we have $\nrd(\alpha+\beta u)=\Nm(\alpha)+\Nm(\beta)$, $\trd(\beta u)=0$ (since
$\overline{\beta u}=\bar u\bar\beta=-u\bar\beta=-\beta u$), $(\beta u)^2=-\Nm(\beta)$ and $u\omega' u=-\bar\omega'$.

(a) Let $\omega_q=(1+\sqrt{-q})/2$. In the basis $1,\omega_q,u,\omega_qu$ the Gram matrix of $(x,y)\mapsto\trd(xy)$ is
block diagonal with blocks $\left(\begin{smallmatrix}2&1\\1&(1-q)/2\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}-2&-1\\-1&-(1+q)/2\end{smallmatrix}\right)$, of determinants $-q$ and $q$; so the
discriminant is $q^2$ in absolute value, the reduced discriminant is $q=\operatorname{disc}B_q$, and $\OO_q$ is
maximal \cite[Theorem~15.5.5]{Voight21}. Its class number is $\geq2$ because $q\notin\{2,3,5,7,13\}$
\cite[Theorem~25.4.1]{Voight21}.

(b) In the basis $1,3\omega,u,3\omega u$ the Gram blocks are $\left(\begin{smallmatrix}2&3\\3&-9\end{smallmatrix}
\right)$ and $\left(\begin{smallmatrix}-2&-3\\-3&-18\end{smallmatrix}\right)$, of determinants $-27$ and $27$; so
$\operatorname{discrd}\Lambda_{27}=27$. The order $\OO=\ZZ[\omega]\oplus\ZZ[\omega]u$ is maximal (part (a)
with $q=3$: the blocks have determinants $-3$, $3$), contains $\Lambda_{27}$, and agrees with it away from $3$. At
$3$, $B_3$ is ramified, $\OO_3$ is its valuation ring, with maximal ideal $\mathfrak{P}=\sqrt{-3}\,\OO_3$,
$\OO_3/\mathfrak{P}\cong\FF_9$ and $\mathfrak{P}^2=3\OO_3\subseteq\Lambda_{27,3}$. Then $\#(\OO_3/\mathfrak{P}^2)^\times=
81-9=72$, and $\Lambda_{27,3}/\mathfrak{P}^2=\FF_3\oplus\FF_3\bar u$ with $\bar u^2=-1$ is a field $\FF_9$, with $8$
units. Since $1+\mathfrak{P}^2\subseteq\Lambda_{27,3}^\times$ and an element of $\Lambda_{27,3}$ is a unit if and only if it is
a unit of $\OO_3$ (its reduced norm is a unit), $[\OO_3^\times:\Lambda_{27,3}^\times]=72/8=9$. By
\cite[Proposition~26.6.4]{Voight21} and \cite[Theorem~25.3.15]{Voight21},
$\mathrm{mass}(\Cls\Lambda_{27})=9\cdot\varphi(3)/12=3/2$. On $\ZZ[3\omega]$,
$\Nm(a+3b\omega)=(a+\tfrac32b)^2+\tfrac{27}4b^2$ takes the value $1$ only at $\pm1$, so
$\Lambda_{27}^\times=\{\pm1,\pm u\}$.

(c) In the basis $1,\sqrt{-7},u,\sqrt{-7}u$ the Gram matrix is $\operatorname{diag}(2,-14,-2,-14)$, of determinant
$28^2$. The maximal order $\OO=\ZZ[\omega_7]\oplus\ZZ[\omega_7]u$ contains $\Lambda_{28}$ with index $4$ and agrees with
it away from $2$. At $2$, $B_7$ is split, $\OO_2\cong M_2(\ZZ_2)$, and $2\OO_2\subseteq\Lambda_{28,2}$ because
$2\omega_7=1+\sqrt{-7}$. Since $\sqrt{-7}\equiv1$ modulo $2\OO$, $\Lambda_{28,2}/2\OO_2=\FF_2\oplus\FF_2\bar u$ with
$\bar u^2=1$; its units are $1,\bar u$ (as $(1+\bar u)^2=0$). Hence $[\OO_2^\times:\Lambda_{28,2}^\times]=
\#GL_2(\FF_2)/2=3$ and $\mathrm{mass}(\Cls\Lambda_{28})=3\cdot\varphi(7)/12=3/2$. As in (b), $\Nm(a+b\sqrt{-7})=
a^2+7b^2$ gives $\Lambda_{28}^\times=\{\pm1,\pm u\}$.

(d) At primes where $\Lambda_\ell$ is maximal, $\nrd(\Lambda_\ell^\times)=\ZZ_\ell^\times$: for $\ell$ split,
$\Lambda_\ell\cong M_2(\ZZ_\ell)$ and $\nrd=\det$ is onto $\ZZ_\ell^\times$; for $\ell$ ramified, $\Lambda_\ell$ is the
valuation ring of the division algebra and contains the integers of the unramified quadratic extension of
$\QQ_\ell$, whose norm is onto $\ZZ_\ell^\times$. For the two remaining cases it suffices, since $\nrd(a)=a^2$ for
$a\in\ZZ_\ell^\times$, to exhibit units whose reduced norms represent $\ZZ_\ell^\times/\ZZ_\ell^{\times2}$; an element of
$\Lambda_\ell$ whose reduced norm is a unit is a unit. At $\ell=3$ for $\Lambda_{27}$: $\nrd(1)=1$ and $\nrd(1+u)=2$. At
$\ell=2$ for $\Lambda_{28}$: $\nrd(1)=1$, $\nrd(1+2u)=5$, $\nrd(\sqrt{-7})=7$, $\nrd(2+\sqrt{-7}\,u)=4+7=11$, which are
$1,5,7,3$ modulo $8$. So $\nrd(\Lambda_\ell^\times)=\ZZ_\ell^\times$ for all $\ell$. By the theorem of Fr\"ohlich and Swan in the form
\cite[Corollary~3.14]{Smertnig19}, the stable class group of $\Lambda$ is
$\QQ_{>0}\backslash\widehat{\QQ}^\times/\nrd(\widehat\Lambda^\times)=\widehat\ZZ^\times/\nrd(\widehat\Lambda^\times)=1$. So every locally
principal right ideal $I$ is stably free, and $I\oplus\Lambda\cong\Lambda^2$ and $I\oplus I\cong\Lambda^2$ by the
rank-two cancellation of Section~\ref{s:prelim}. The class number is $\geq2$: in (a) by \cite[Theorem~25.4.1]{Voight21};
in (b), (c) because the class of $\Lambda$ contributes $1/[\Lambda^\times:\{\pm1\}]=1/2<3/2$ to the mass. A
non-principal locally principal $I$ is stably free and not free, so $\Lambda$ is not Hermite.
\end{proof}

\begin{remark}\label{B:r:ordertables}
Smertnig and Voight list the $303$ definite Hermite quaternion orders \cite[Theorem~1.3]{Smertnig19}. As they must be,
$\Lambda_{27}$ and $\Lambda_{28}$ are absent from their list of $\ZZ$-orders \cite[Appendix~B, Table~1]{Smertnig19}: the
listed orders of reduced discriminant $27$ (two Bass orders) have Eichler symbol $0$ at $3$, and the only one of reduced
discriminant $28$ is residually inert at $2$ (symbol $-1$), whereas $\Lambda_{27,3}$ has symbol $-1$ (residue ring
$\FF_9$) and $\Lambda_{28,2}$ has symbol $0$ (residue ring $\FF_2$). (The class-number-one table
\cite[Table~25.4.4]{Voight21} has no order of reduced discriminant $27$ and only that residually inert one of reduced
discriminant $28$.) The two non-maximal orders are included because $q=3,7$ cover primes $p$ at which all five maximal
orders fail (Corollary~\ref{B:c:padic}).
\end{remark}
\subsection{Twists and Weil restrictions}\label{B:ss:twists}

Fix $(q,R')\in\mathcal{Q}$, $E_0:\ Y^2=f(x)$ as in \S\ref{B:ss:statements}, and for a field $F\supseteq K'$ and
$a\in F^\times$ let $E_a:\ aY^2=f(x)$, the quadratic twist of $E_0$ over $F$. It is isomorphic to $E_0$ over
$F(\sqrt a)$, so $\End_{\bar F}(E_a)=R'$; all these endomorphisms are defined over $F$ because $F\supseteq K'$
(the endomorphisms of a CM elliptic curve are defined over the compositum of a field of definition with the CM
field). Let $\iota_a\colon R'\to F$ be the normalized embedding, through which $R'$ acts on the one-dimensional
$F$-space $\Lie(E_a)$. In characteristic~$0$ an endomorphism is determined by its action on $\Lie$.

\begin{lemma}[twists]\label{B:l:twist}
If $a,b\in F^\times$ and $a/b\notin F^{\times2}$, then $\Hom_F(E_a,E_b)=0$.
\end{lemma}

\begin{proof}
Put $F'=F(\sqrt{a/b})$ and let $g$ generate $\mathrm{Gal}(F'/F)$. The map $\theta(x,Y)=(x,\sqrt{a/b}\,Y)$ is an
isomorphism $E_a\to E_b$ over $F'$ (indeed $b(\sqrt{a/b}\,Y)^2=aY^2$), and $\theta^g=-\theta$. For $\varphi\in
\Hom_F(E_a,E_b)$, $\theta^{-1}\varphi\in\End_{F'}(E_a)=\End_F(E_a)$ is $g$-invariant, while
$(\theta^{-1}\varphi)^g=(\theta^g)^{-1}\varphi=-\theta^{-1}\varphi$. Hence $\theta^{-1}\varphi=0$.
\end{proof}

\begin{lemma}[quadratic Weil restriction]\label{B:l:weil}
Let $F/k$ be a quadratic extension with non-trivial automorphism $\tau$, and $X,Y$ abelian varieties over $F$.
Then $(\Res_{F/k}X)_F\cong X\times X^\tau$, and
\[\Hom_k(\Res_{F/k}X,\Res_{F/k}Y)\cong\Hom_F(X,Y)\oplus\Hom_F(X^\tau,Y).\]
For $X=Y$ the ring structure on $\End_F(X)\oplus\Hom_F(X^\tau,X)$ is
\[(a,b)\cdot(c,d)=(ac+b\,d^\tau,\ ad+b\,c^\tau),\]
and $a\mapsto(a,0)$ corresponds to the injective ring map $\Res\colon\End_F(X)\to\End_k(\Res_{F/k}X)$.
\end{lemma}

\begin{proof}
The first two assertions are the Weil restriction adjunction $\Hom_k(Z,\Res_{F/k}Y)=\Hom_F(Z_F,Y)$
\cite{BLR90} applied to $Z=\Res_{F/k}X$, together with $F\otimes_kF\cong F\times F$. By Galois descent,
$k$-homomorphisms $\Res X\to\Res Y$ are the $F$-homomorphisms $X\times X^\tau\to Y\times Y^\tau$ commuting with the
descent data, which interchange the two factors after applying $\tau$; these are exactly the matrices
$\left(\begin{smallmatrix}a&b\\b^\tau&a^\tau\end{smallmatrix}\right)$ with $a\in\Hom_F(X,Y)$, $b\in\Hom_F(X^\tau,Y)$,
and the first row is the image under the adjunction. Matrix multiplication gives the product formula, and
$\Res(a)=\operatorname{diag}(a,a^\tau)$.
\end{proof}

\begin{proposition}[the crossed product]\label{B:p:crossed}
Let $F/k$ be quadratic with $F\supseteq K'$ and $\sqrt{-q}\notin k$, so that $\tau|_{K'}$ is complex conjugation.
Let $d\in F^\times$ and $\gamma\in F^\times$ with $\tau(d)=d\gamma^2$ and $\Nm_{F/k}(\gamma)=-1$. Then
$A=\Res_{F/k}E_d$ satisfies $\End_k(A)\cong\Lambda(q,R')$.
\end{proposition}

\begin{proof}
Since $f$ has rational coefficients, $E_d^\tau=E_{\tau(d)}$. The map $\mu\colon E_{\tau(d)}\to E_d$,
$(x,Y)\mapsto(x,\gamma Y)$, is an isomorphism over $F$: $d(\gamma Y)^2=\tau(d)Y^2=f(x)$. Hence
$\Hom_F(E_d^\tau,E_d)=\mu\circ\End_F(E_d^\tau)=R'\mu$, and by Lemma~\ref{B:l:weil}, $\End_k(A)=R'\oplus R'\mu$
additively. Now $\mu^\tau\colon E_d\to E_{\tau(d)}$ is $(x,Y)\mapsto(x,\tau(\gamma)Y)$, so
$\mu\mu^\tau=[\gamma\tau(\gamma)]=[-1]$, and the element $u=(0,\mu)$ satisfies $u^2=(\mu\mu^\tau,0)=-1$. For
$\alpha\in R'$, $\mu\alpha^\tau\mu^{-1}$ acts on $\Lie(E_d)$ by $\tau(\iota(\alpha))=\iota(\bar\alpha)$, hence equals
$\bar\alpha$; thus $u\alpha=(0,\mu\alpha^\tau)=(0,\bar\alpha\mu)=\bar\alpha u$. So $\End_k(A)=R'\oplus R'u$ with the
relations of $\Lambda(q,R')$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:surface}]
The equivalence of the hypotheses: $B_q\otimes k=(-q,-1)_k$ splits if and only if $-1$ is a norm from
$k(\sqrt{-q})$. If $c^2\neq-1$, put $d=1+c^2$; since $\tau(c)=-c^{-1}$, $\tau(d)=1+c^{-2}=d\,c^{-2}$, so
Proposition~\ref{B:p:crossed} applies with $\gamma=c^{-1}$. If $c^2=-1$ then $\tau(c)=-c^{-1}=c$, so $i=\pm c\in k$;
with $d=\sqrt{-q}$ we have $\tau(d)=-d=d\,i^2$, and Proposition~\ref{B:p:crossed} applies with $\gamma=i$. So
$\End_k(A)\cong\Lambda(q,R')$, which is not Hermite by Lemma~\ref{B:l:orders}. The mechanism of
Section~\ref{s:mechanism} gives $x=[I\otimes_\Lambda A]-[A]\neq0$, $x^2=0$ for any non-principal locally principal
right ideal $I$.

For the converse, let $A$ be an abelian surface over $k$ with $B\subseteq\End^0_k(A)$. In characteristic~$0$,
$\End^0_k(A)$ acts faithfully on the $k$-vector space $\Lie A$ of dimension $2$, so we get a unital homomorphism
$B\otimes_\QQ k\to\End_k(\Lie A)=M_2(k)$. Its source is central simple of dimension $4$, so it is an isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:fields}]
Case (a) is Theorem~\ref{B:t:surface}; note $(-1,-q)_k=1$ if and only if $-1=x^2+qy^2$ has a solution in $k$.

Case (b). Put $M=k(i,\sqrt{-q})$. The hypotheses say that $i,\sqrt{-q},\sqrt q\notin k$, so $M/k$ is biquadratic with
group $\{1,\tau,\sigma,\tau\sigma\}$, where $\tau$ fixes $k(i)$ and negates $\sqrt{-q}$, and $\sigma$ fixes
$\sqrt{-q}$ and acts on $k(i)$ as conjugation $z\mapsto\bar z$. By Kummer theory
$k^\times\cap M^{\times2}=k^{\times2}\langle-1,-q\rangle$. Let $\delta\in k(i)^\times$ with $s=\delta\bar\delta\notin
k^{\times2}\langle-1,-q\rangle$, put $d=\delta\sqrt{-q}\in M$, and $X=E_d$ over $M$, $A=\Res_{M/k(i)}X$,
$R=\Res_{M/k}X=\Res_{k(i)/k}A$.

Since $\tau(d)=-d=d\,i^2$ and $\Nm_{M/k(i)}(i)=i^2=-1$ (as $i\in k(i)$ is $\tau$-fixed), Proposition~\ref{B:p:crossed}
over $M/k(i)$ gives $\End_{k(i)}(A)=\Lambda(q,R')$. By Lemma~\ref{B:l:weil} for $k(i)/k$,
$\End_k(R)\cong\End_{k(i)}(A)\oplus\Hom_{k(i)}(A^\sigma,A)$, and the second summand embeds into
$\Hom_M(A^\sigma_M,A_M)=\bigoplus\Hom_M(E_{g(d)},E_{h(d)})$, with $g\in\{\sigma,\tau\sigma\}$ and $h\in\{1,\tau\}$.
The ratios $h(d)/g(d)$ are, up to the squares $(\pm1)$, $\pm\delta/\bar\delta=\pm\delta^2/s$, which lie in
$sM^{\times2}$ since $-1=i^2\in M^{\times2}$. As $s\notin M^{\times2}$, Lemma~\ref{B:l:twist} kills every summand. So
$\End_k(R)$ is the image of the injective ring map $\Res\colon\End_{k(i)}(A)\to\End_k(R)$, i.e.\
$\End_k(R)\cong\Lambda(q,R')$, and $\dim R=4$. Conclude by Lemma~\ref{B:l:orders} and the mechanism.

If $k$ is a number field with $i\notin k$ and $\sqrt{-q}\notin k(i)$, then only finitely many rational primes $p$ lie in
$k^{\times2}\langle-1,-q\rangle$ (such a $p$ puts one of $\sqrt{\pm p},\sqrt{\pm qp}$ into $k$, and $k$ has only
finitely many quadratic subfields), so some prime $p\equiv1\pmod4$, $p=\delta\bar\delta$ with $\delta\in\ZZ[i]$, is as
required (for $\delta\in\QQ(i)$, $\Nm_{k(i)/k}(\delta)=\delta\bar\delta$ because $i\notin k$). If $\QQ$ is algebraically
closed in $k$, then $\QQ^\times\cap k^{\times2}=\QQ^{\times2}$ (a square root in $k$ of a rational number is algebraic,
hence rational), so $2\in k^{\times2}\langle-1,-q\rangle$ would force $2\in\QQ^{\times2}\langle-1,-q\rangle$, which is false;
take $\delta=1+i$, $s=2$.
\end{proof}

\begin{remark}\label{B:r:pythagorean}
If $k$ is Pythagorean (every sum of two squares is a square), then for every $\delta$ the twist ratios are squares
in $M$, the summands $\Hom_M(E_{g(d)},E_{h(d)})$ above are non-zero, and $\End_k(R)\supsetneq\Lambda(q,R')$. An example
where (b) holds although no $\delta\in\QQ(i)$ works is $k=\QQ(\sqrt2,\sqrt p:p\equiv1\bmod 4)$, $q=11$: every norm from
$\QQ(i)$ is a square in $k$, but $3=\Nm(1+\sqrt2\,i)\notin k^{\times2}\langle-1,-11\rangle$, because
$\QQ^\times\cap k^{\times2}$ is generated by $\QQ^{\times2}$, $2$ and the primes $p\equiv1\pmod4$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{B:t:fourfoldQ}]
This is Theorem~\ref{B:t:fields}(b) for $k=\QQ$, $q=11$, $R'=\OO_{K'}$ and $\delta=1+i$: $s=2\notin
\QQ^{\times2}\langle-1,-11\rangle$. Explicitly, $\mathrm{Gal}(L_1/\QQ)$ has the four elements above; the summands
with $g\in\{\sigma,\tau\sigma\}$ have twist ratios $\pm(1+i)/(1-i)=\pm i$, whose square roots are primitive eighth
roots of unity, not in $L_1$ because $\sqrt2\notin L_1$. So $\End_\QQ(R)=\OO_{11}$, maximal of reduced discriminant
$11$ with class number $2$ \cite[Example~42.3.11]{Voight21}, and $x\neq0$, $x^2=0$ by the mechanism.

Over $\Qbar$, $R_{\Qbar}\cong\prod_gE_{g(d)}$ over the four $g\in\mathrm{Gal}(L_1/\QQ)$, and $E_{g(d)}\cong E_0$
over $\Qbar$ via $(x,Y)\mapsto(x,\sqrt{g(d)}\,Y)$. So $R_{\Qbar}\cong E_{0,\Qbar}^4$ as abelian varieties, and $\End(R_{\Qbar})=M_4(\OO_{K'})$, an order in $M_4(K')$, which satisfies the
Eichler condition and is therefore Hermite (Section~\ref{s:prelim}). Over $\RR$, $\End_\RR(R_\RR)$ is Hermite by
Theorem~\ref{B:t:real}(b), since $\dim R=4\leq7$. In either case let $k'\in\{\Qbar,\RR\}$ and
$\Lambda'=\End_{k'}(R_{k'})\supseteq\OO_{11}$. Then $(I\otimes_{\OO_{11}}R)_{k'}\cong(I\otimes_{\OO_{11}}\Lambda')\otimes_{\Lambda'}R_{k'}$, and
$I\otimes_{\OO_{11}}\Lambda'$ is stably free (apply $-\otimes\Lambda'$ to $I\oplus\OO_{11}\cong\OO_{11}^2$), hence free.
So $(I\otimes R)_{k'}\cong R_{k'}$ and $x$ maps to $0$. Over $\QQ_2$: $-1,-11,11\equiv7,5,3\pmod 8$ are not squares in
$\QQ_2$, so $\QQ_2\cap L_1=\QQ$, and the quadratic subextensions of $\QQ_2L_1/\QQ_2$ are $\QQ_2(\sqrt{-1})$,
$\QQ_2(\sqrt{-11})$, $\QQ_2(\sqrt{11})$, none of which contains $\sqrt{\pm2}$ (odd valuation). Hence
Theorem~\ref{B:t:fields}(b) holds for $k=\QQ_2$ with the same $\delta$, and $\End_{\QQ_2}(R_{\QQ_2})=\OO_{11}$.
\end{proof}

The proof gives more: an explicit infinite family of Hom-orthogonal witnesses over $\QQ$.

\begin{corollary}[explicit nilpotents of every order over $\QQ$]\label{B:c:everyorder}
For $r\in\{1\}\cup\{\text{odd primes}\neq11\}$ let $R_r=\Res_{L_1/\QQ}E_{(1+i)r\sqrt{-11}}$ (so $R_1=R$). Then
$\End_\QQ(R_r)=\OO_{11}$ and $\Hom_\QQ(R_r,R_{r'})=0$ for $r\neq r'$. If $x_r=[I\otimes R_r]-[R_r]$, then the $x_r$ are
linearly independent, and for distinct $r_1,\dots,r_n$ the element $z=x_{r_1}+\dots+x_{r_n}$ of $\KVar{\QQ}$ satisfies
$z^{n+1}=0\neq z^n$.
\end{corollary}

\begin{proof}
With $\delta=(1+i)r$, $\delta/\bar\delta=i$ does not depend on $r$, so $\End_\QQ(R_r)=\OO_{11}$ as before. By
Lemma~\ref{B:l:weil}, $\Hom_\QQ(R_r,R_{r'})$ embeds in $\bigoplus_g\Hom_{L_1}(E_{g(d_r)},E_{d_{r'}})$, $d_r=(1+i)r\sqrt{-11}$,
with twist ratios $\pm rr'$ and $\pm i\,rr'$ up to squares. As $\QQ^\times\cap L_1^{\times2}=\QQ^{\times2}\langle-1,-11\rangle$
and $i=(1+i)^2/2$, these are non-squares in $L_1$ ($rr'$ is a product of one or two primes $\neq2,11$, and $2rr'$ has odd
$2$-adic valuation), so $\Hom=0$ by Lemma~\ref{B:l:twist}; hence also $\Hom_\QQ(I\otimes R_r,R_{r'})=0$, etc.

Then $z^{n+1}=0$ and $z^n=n!\,x_{r_1}\cdots x_{r_n}=n!\sum_S(-1)^{n-|S|}[Y_S]$ with
$Y_S=\prod_{j\in S}(I\otimes R_{r_j})\times\prod_{j\notin S}R_{r_j}$. An isomorphism $Y_S\cong Y_{S'}$ is block diagonal
for the Hom-orthogonal decomposition, so $S=S'$ (as $I\otimes R_{r_j}\not\cong R_{r_j}$); since stably birational abelian
varieties are isomorphic (Section~\ref{s:prelim}), the $\SB(Y_S)$ are $2^n$ distinct basis elements of
$\ZZ^{(\SB_\QQ)}$, and $\sbm(z^n)\neq0$. Linear independence of the $x_r$ follows in the same way.
\end{proof}

\subsection{Number fields, local fields, change of field}\label{B:ss:local}

\begin{corollary}[local fields]\label{B:c:padic}
Let $p$ be a prime. Suppose some $(q,R')\in\mathcal Q$ has $q\neq p$ and $-q\notin\QQ_p^{\times2}$ (for $p$ odd:
$\bigl(\frac{-q}{p}\bigr)=-1$; for $p=2$: $q\not\equiv7\pmod8$). Then $\QQ_p$ has an abelian surface witness with
endomorphism ring $\Lambda(q,R')$, and $\wdim(\QQ_p)=2$. This holds for every $p$ except the odd primes
$p\notin\{3,7,11,19,43,67,163\}$ that split completely in $\QQ(\sqrt{-3},\sqrt{-7},\dots,\sqrt{-163})$, a set of
density $2^{-7}$. Explicitly (with $c$ as in Theorem~\ref{B:t:surface}, all square roots taken in $\QQ_p$):
\begin{center}
\resizebox{\textwidth}{!}{\begin{tabular}{llll}
$p$ & $(q,R')$ & $F=\QQ_p(\sqrt{-q})$ & $c\in F$ with $\Nm(c)=-1$\\ \hline
$2$ & $(11,\OO_{K'})$ & unramified & $(\sqrt{-15}+\sqrt{-11})/2$\\
$3$ & $(19,\OO_{K'})$ or $(7,\ZZ[\sqrt{-7}])$ & unramified & $\sqrt{-20}+\sqrt{-19}$, resp.\ $\sqrt{-8}+\sqrt{-7}$\\
$5$ & $(q,\OO_{K'})$ for $q=43,67,163$; $(3,\ZZ[3\omega])$; $(7,\ZZ[\sqrt{-7}])$ & unramified & $i$\\
$7$ & $(11,\OO_{K'})$ & unramified & $\sqrt{-12}+\sqrt{-11}$\\
$11$ & $(3,\ZZ[3\omega])$ & unramified & $\sqrt{-13}+2\sqrt{-3}$
\end{tabular}}
\end{center}
\end{corollary}

\begin{proof}
If $p\neq q$ and $-q$ is not a square, $F=\QQ_p(\sqrt{-q})$ is the unramified quadratic extension ($p\nmid2q$ and
$-q$ a non-square unit, or $p=2$ and $-q\equiv5\pmod8$), in which every unit is a norm; so $-1\in\Nm(F^\times)$ and
Theorem~\ref{B:t:surface} applies. The lower bound $\wdim\geq2$ is Theorem~\ref{B:t:mindim}. For $p$ odd the hypothesis
fails for all seven $q$ exactly when $\bigl(\frac{-q}{p}\bigr)=1$ for all $q\neq p$ in the list. If $p$ is in the list
one checks directly that some other $q$ works: $p=3$: $q=7$; $p=7$: $q=11$; $p=11$: $q=3$; $p=19$: $q=7$
($-7\equiv12$ is not a square modulo $19$); $p=43$: $q=11$; $p=67$: $q=19$; $p=163$: $q=43$ (one checks
$\bigl(\frac{163}{43}\bigr)=\bigl(\frac{34}{43}\bigr)=-1$). Otherwise the condition is that $p$ splits completely in the
multiquadratic field, which has degree $2^7$; Chebotarev gives the density. The entries of the table: in each case
$c=x+\sqrt{-q}\,y$ with $x^2+qy^2=-1$; $-15\equiv1\pmod 8$, $-20\equiv-8\equiv1\pmod3$, $-12\equiv2\equiv3^2\pmod7$,
for $p=11$, $x^2+3\cdot2^2=-1$ with $-13\equiv9\equiv3^2\pmod{11}$; these are squares by Hensel's lemma; for $p=5$, $i\in\QQ_5$ and
$-43,-67,-163,-3,-7$ are non-squares modulo $5$.
\end{proof}

At the exceptional primes we do not know $\wdim(\QQ_p)$; a witness exists by Section~\ref{s:allfields}, and
also by Remark~\ref{B:r:grouprings} in dimension $2(p+1)$.

\begin{corollary}[number fields]\label{B:c:numberfields}
Let $k$ be a number field.
\begin{enumerate}
\item[(a)] If for some $(q,R')\in\mathcal Q$, $\sqrt{-q}\notin k$, $k$ is totally imaginary, and every place $v\mid q$
  of $k$ has even local degree $[k_v:\QQ_q]$, then $\wdim(k)=2$. Example: $k=\QQ(\sqrt{-2})$ with $q=7$ ($7$ is inert,
  as $\bigl(\frac{-2}7\bigr)=-1$), giving a surface with endomorphism ring $\Lambda_{28}$; and every $k\ni i$ not
  containing all seven $\sqrt{-q}$.
\item[(b)] If $i\notin k$ and $\sqrt{-q}\notin k(i)$ for some $(q,R')\in\mathcal Q$, then $k$ has a witness of
  dimension $4$; if moreover $k$ has a real place, $\wdim(k)=4$.
\end{enumerate}
A number field not covered by (a) or (b) contains $i$ and all seven $\sqrt{-q}$, or contains, for each of the seven
$q$, one of $\sqrt q,\sqrt{-q}$ and fails (a); such fields have witnesses by Section~\ref{s:allfields}.
\end{corollary}

\begin{proof}
(a) $(-1,-q)_k=1$ if and only if all local symbols vanish. At real places $(-1,-q)_\RR=-1$; at places over $q$,
$B_q\otimes k_v$ splits if and only if $[k_v:\QQ_q]$ is even; elsewhere $B_q$ is already split. Apply
Theorem~\ref{B:t:fields}(a). (b) Theorem~\ref{B:t:fields}(b), and $\wdim\geq4$ for orderable fields
(Proposition~\ref{B:p:lowdim}).
\end{proof}

\begin{remark}[change of field]\label{B:r:changefield}
(1) If $k_0\subseteq k$ with $k_0$ algebraically closed in $k$, then $\End_k(A_k)=\End_{k_0}(A)$ for every abelian
variety $A$ over $k_0$: geometric endomorphisms do not change under extension of algebraically closed fields of
characteristic~$0$, and $\mathrm{Gal}(\bar k/k)\to\mathrm{Gal}(\bar k_0/k_0)$ is surjective. So witnesses over $k_0$ stay
witnesses over $k$ (the mechanism of Section~\ref{s:mechanism}, part (iv)), and $\wdim(k)\leq\wdim(\Qbar\cap k)$.
(2) Under algebraic extensions witnesses die: the explicit $x\in\KVar{\QQ}$ of Theorem~\ref{B:t:fourfoldQ} vanishes over
$\RR$ and over $\Qbar$. Among the fields $\QQ_p$, the fourfold $R_{\QQ_p}$ keeps endomorphism ring $\OO_{11}$
only for $p=2$: for odd $p\neq11$ there are at least two places of $L_1$ above $p$ (the decomposition group is
cyclic), so $R_{\QQ_p}$ is a non-trivial product and $\End^0_{\QQ_p}(R_{\QQ_p})$ contains idempotents, hence strictly
contains $B_{11}$; for $p=11$, $2\in\QQ_{11}^{\times2}\langle-1,-11\rangle$, so $\pm i=\pm(1+i)^2/2$ are squares in
$\QQ_{11}L_1$ and the twist summands are non-zero. Whether $x$ vanishes in $\KVar{\QQ_p}$ for these $p$ we do not know.
\end{remark}

\begin{remark}[group rings]\label{B:r:grouprings}
A second mechanism, independent of quaternion orders: if $L/k$ is Galois with group $G$ and $E/k$ is an elliptic
curve with $\End_{\bar k}(E)=\ZZ$ (e.g.\ $y^2=x^3+x+1$, $j=6912/31\notin\ZZ$), then $\End_k(\Res_{L/k}E_L)=\ZZ[G]$ by the
adjunction, so $\Res_{L/k}E_L$ is a witness of dimension $|G|$ whenever $\ZZ[G]$ is not Hermite. By Swan \cite{Swan83}
(see \cite{Nicholson21}), $\ZZ[Q_{4n}]$ is not Hermite for $n\geq6$. For $p\geq11$ the tame quotient of $\mathrm{Gal}(\bar\QQ_p/\QQ_p)$, generated by $\sigma,\tau$ with
$\sigma\tau\sigma^{-1}=\tau^p$ \cite{NSW08}, surjects onto $Q_{2(p+1)}=\langle x,y\mid x^{p+1}=1,\
y^2=x^{(p+1)/2},\ yxy^{-1}=x^{-1}\rangle$ ($\tau\mapsto x$, $\sigma\mapsto y$; note $x^p=x^{-1}$, $p\nmid p+1$), so
every $\QQ_p$ with $p\geq11$, including the exceptional primes of Corollary~\ref{B:c:padic}, has a witness of
dimension $2(p+1)$.
\end{remark}
\subsection{Lower bounds}\label{B:ss:lower}

\begin{lemma}[structure of witnesses]\label{B:l:structure}
Let $A$ be a witness over $k$ ($\operatorname{char}k=0$). Then $A$ has a $k$-simple isogeny factor $A_1$ of
multiplicity one such that $\mathcal{D}=\End^0_k(A_1)$ is a simple factor of $\End^0_k(A)$ and is a totally definite
quaternion algebra over a totally real field $F$. Moreover $4[F:\QQ]$ divides $2\dim A_1$.
\end{lemma}

\begin{proof}
Write $A\sim\prod_iA_i^{n_i}$ over $k$ with $A_i$ $k$-simple and pairwise non-isogenous; then
$\End^0_k(A)=\prod_iM_{n_i}(\mathcal{D}_i)$ with $\mathcal{D}_i=\End^0_k(A_i)$ division algebras. Since $\End_k(A)$ is not Hermite,
$\End^0_k(A)$ fails the Eichler condition (Jacobinski \cite[Theorem~4.1]{Jacobinski68}; Section~\ref{s:prelim}), so some factor $M_{n_i}(\mathcal{D}_i)$ is a
totally definite quaternion algebra over its centre; being a division algebra, it has $n_i=1$. Put $A_1=A_i$,
$\mathcal{D}=\mathcal{D}_i$. The variety $A_1$ and the finitely many generators of $\End_k(A_1)$ are defined over a finitely generated
subfield $k_1\subseteq k$, which embeds into $\CC$; then $\mathcal{D}\subseteq\End^0(A_{1,\CC})$ acts on $H_1(A_1(\CC),\QQ)$, a
vector space of dimension $2\dim A_1$ over $\QQ$ and hence a free module over the division algebra $\mathcal{D}$ of
$\QQ$-dimension $4[F:\QQ]$.
\end{proof}

\begin{lemma}\label{B:l:nosurface}
No abelian surface $S$ over an algebraically closed field $k$ of characteristic~$0$ has $\End^0(S)$ equal to a
definite quaternion algebra over $\QQ$.
\end{lemma}

\begin{proof}
Endomorphisms do not change under extension of algebraically closed fields of characteristic~$0$, and $S$ with its
endomorphisms descends to a countable algebraically closed subfield, which embeds into $\CC$; so we may take $k=\CC$.
Suppose $\End^0(S)=B$, definite. Then $V=H_1(S,\QQ)$ is a $B$-module of dimension $4$, so $V\cong B$ with $B$ acting by
left multiplication, and the complex structure $J$ on $V_\RR=B\otimes\RR=\mathbb{H}$ commutes with $B$, hence is right
multiplication by some $s\in\mathbb{H}$ with $s^2=-1$. Let $E$ be the Riemann form of a polarization and $\dagger$
its Rosati involution, a positive involution of $\End^0(S)=B$. The canonical involution is the only positive
involution of $B$: any other involution is $x\mapsto a\bar xa^{-1}$ with $a$ pure, and for a pure $b$ with $ab=-ba$ one
gets $b^\dagger=-aba^{-1}=b$, so $\trd(bb^\dagger)=\trd(b^2)=-2\nrd(b)<0$. Thus $E(bx,y)=E(x,\bar by)$, which forces
$E(x,y)=\trd(xt\bar y)$ for a unique $t\in B$, necessarily pure because $E$ is alternating. Since $J$ preserves $E$,
$\trd(xst\bar s\bar y)=\trd(xt\bar y)$ for all $x,y$, i.e.\ $sts^{-1}=t$ (note $\bar s=s^{-1}$). Hence right
multiplication $R_t$ by $t$ commutes with $J$; it is a rational endomorphism of $V$, so $R_t\in\End^0(S)$. But $R_t$ is
not left multiplication by any $b\in B$ (evaluating at $1$ gives $b=t$, and $L_t=R_t$ would make $t$ central), a
contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{B:p:lowdim}]
Let $A_1$, $\mathcal{D}$, $F$ be as in Lemma~\ref{B:l:structure}. Then $4[F:\QQ]\mid2\dim A_1\leq6$, so $F=\QQ$ and $\dim A_1=2$,
and $B=\mathcal{D}=\End^0_k(A_1)$ is a definite quaternion algebra over $\QQ$. By the converse part of
Theorem~\ref{B:t:surface}, $B\otimes_\QQ k$ is split. If $k$ is algebraically closed this contradicts
Lemma~\ref{B:l:nosurface}. If $k$ has an ordering, let $k^{\mathrm{rc}}$ be a real closure; then $B\otimes_\QQ k^{\mathrm{rc}}$
is the algebra of Hamilton quaternions over $k^{\mathrm{rc}}$, a division algebra since a sum of four squares in a
real closed field vanishes only trivially, so $B\otimes k\subseteq B\otimes k^{\mathrm{rc}}$ is not split. In both cases
$\End_k(A)$ is Hermite for every $A$ of dimension $\leq3$. An isomorphism $A\times A\cong A\times A'$ with $A'\not\cong A$ would make $\Hom_k(A,A')$ a stably free non-free $\End_k(A)$-module
(Section~\ref{s:nilradical}), which is excluded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:mindim}]
If $\dim A=1$, $\End_k(A)$ is a commutative order, and commutative orders are Hermite (Section~\ref{s:prelim}); so
$\wdim(k)\geq2$. The assertion about $\wdim(k)\leq3$ is Proposition~\ref{B:p:lowdim}.

(a) $\wdim(k)\geq4$ by Proposition~\ref{B:p:lowdim}. Over $\Qbar$, Section~\ref{s:allfields} gives a witness of dimension
$4[\Qbar F:\Qbar]=4$. If $k$ is algebraically closed, $\Qbar\subseteq k$ is algebraically closed in $k$, and
Remark~\ref{B:r:changefield}(1) transfers the witness.

(b) $\wdim(k)\geq4$ by Proposition~\ref{B:p:lowdim} and $\wdim(k)\leq4$ by Theorem~\ref{B:t:fields}(b). A number field
$k$ with a real place does not contain $i$ or any $\sqrt{-q}$, so $\sqrt{-q}\in k(i)$ if and only if $\sqrt q\in k$; the
remaining assertions are in Theorem~\ref{B:t:fields}.

(c) Theorem~\ref{B:t:fields}(a) and Corollary~\ref{B:c:padic}; for $\QQ(i)$ take $q=11$.

(d) The lower bound $8$ over real closed subfields of $\RR$ is Theorem~\ref{B:t:real}(b), and the upper bound over $\RR$
is Theorem~\ref{B:t:real}(a). Let $R$ be any real closed field; the algebraic closure of $\QQ$ in $R$ is a real closed
field isomorphic to $\Ralg$, and it is algebraically closed in $R$. Section~\ref{s:allfields} gives a witness over $\Ralg$
of dimension $4[\Ralg F:\Ralg]\leq8$, and Remark~\ref{B:r:changefield}(1) transfers it to $R$. So $\wdim(R)\leq8$, with
equality if $R\subseteq\RR$; and $\wdim(R)\geq4$ because $R$ is ordered.
\end{proof}

\begin{remark}\label{B:r:scope}
The numbers $\wdim(k)$ concern differences of two abelian varieties. Over an algebraically closed field, if $A$ is
abelian and $Y$ smooth projective connected with $[A]-[Y]$ nilpotent, then $Y$ is abelian and $A\times A\cong A\times Y$
(Section~\ref{s:nilradical}). Over a non-closed field this argument is not available (a smooth projective $Y$ with
$Y_{\bar k}$ abelian may be a torsor without rational points), and we make no claim about such $Y$. Whether $\KVar{k}$
has non-zero nilpotents supported on varieties of dimension $\leq3$ not of this form is open.
\end{remark}

\begin{question}\label{B:q:mindim}
(1) Is $\wdim(k)\neq3$ for every field $k$ of characteristic~$0$? (A three-dimensional witness contains, by
Proposition~\ref{B:p:lowdim}, a surface $A_1$ with $\End^0_k(A_1)$ a definite quaternion algebra, but $\End_k(A_1)$ might
be Hermite.) (2) What is $\wdim(\QQ_p)$ for the exceptional primes of Corollary~\ref{B:c:padic}? (3) What is $\wdim(k)$ for
ordered fields where Theorem~\ref{B:t:fields}(b) fails, e.g.\ Pythagorean fields that are not real closed, or real number
fields containing $\sqrt3,\sqrt7,\sqrt{11},\sqrt{19},\sqrt{43},\sqrt{67},\sqrt{163}$? Is it always $4$ or $8$?
(4) Is $\wdim(R)=8$ for every real closed field $R$, including non-archimedean ones?
\end{question}

\subsection{The real case}\label{B:ss:real}

Let $A$ be an abelian variety over $\RR$. Complex conjugation on $A(\CC)$ is an anti-holomorphic group automorphism
fixing $0$; it induces a $\QQ$-linear involution $c$ of $V=H_1(A(\CC),\QQ)$ with $cJ=-Jc$ on $V_\RR$ ($J$ the complex
structure), and $c$ commutes with every element of $\End_\RR(A)$. A complex endomorphism $\varphi$ of $A_\CC$ is
defined over $\RR$ if and only if it commutes with $c$ on $V$. If $L$ is an ample line bundle defined over $\RR$, its
Riemann form $E$ satisfies $E(cx,cy)=-E(x,y)$, because complex conjugation pulls $L$ back to the complex conjugate
bundle, whose first Chern class is $-c_1(L)$.

\begin{lemma}\label{B:l:realeigen}
Let $A$ be an abelian variety over $\RR$ and $A_1$, $\mathcal{D}$, $F$ as in Lemma~\ref{B:l:structure} for $k=\RR$. Then
$4[F:\QQ]$ divides $\dim A_1$.
\end{lemma}

\begin{proof}
Let $V^\pm\subseteq H_1(A_1(\CC),\QQ)$ be the $\pm1$-eigenspaces of $c$. Since $J$ anticommutes with $c$, it maps
$V^+_\RR$ isomorphically onto $V^-_\RR$, so $\dim_\QQ V^\pm=\dim A_1$. Since $c$ commutes with $\mathcal{D}$, the $V^\pm$ are
$\mathcal{D}$-modules, and $\dim_\QQ \mathcal{D}=4[F:\QQ]$ divides their dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:real}(c)]
Let $A$ be an abelian fourfold over $\RR$ with $B\subseteq\End^0_\RR(A)$; we show that $\End^0_\RR(A)=B$ is impossible.
Suppose it holds. Let $E$ be the Riemann form of a polarization defined over $\RR$, scaled to be rational on
$V=H_1(A(\CC),\QQ)$, with $E(Jx,Jy)=E(x,y)$, $E(x,Jx)>0$ for $x\neq0$ and $E(cx,cy)=-E(x,y)$. Its Rosati involution
preserves $\End^0_\RR(A)=B$ and is positive, hence is the canonical involution (proof of Lemma~\ref{B:l:nosurface}).
Thus $E(bx,y)=E(x,\bar by)$, and there is a unique $B$-valued form $T$ on $V$ with $E=\trd\circ T$, $T(bx,y)=bT(x,y)$,
$T(x,by)=T(x,y)\bar b$ and $T(y,x)=-\overline{T(x,y)}$: define $T(x,y)$ by $\trd(bT(x,y))=E(bx,y)$ for all $b\in B$. By
uniqueness, $T(cx,cy)=-T(x,y)$.

The eigenspaces $V^\pm$ of $c$ are $B$-submodules of $\QQ$-dimension $4$ (Lemma~\ref{B:l:realeigen}), i.e.\ $B$-lines,
and $T(V^\pm,V^\pm)=0$ since $T(x,y)=-T(cx,cy)=-T(x,y)$ for $x,y\in V^+$ (or $V^-$). As $T$ is non-degenerate, we can
choose $e_1\in V^+$ and $e_2\in V^-$ with $T(e_1,e_2)=1$. Writing $z=xe_1+x'e_2$ ($x,x'\in B$) we get
\[T(z,w)=x\bar y'-x'\bar y\qquad(w=ye_1+y'e_2),\qquad c(z)=(x,x')C,\ C=\operatorname{diag}(1,-1).\]
The complex structure $J$ commutes with the left action of $B$, so $J(z)=(x,x')M$ for some $M\in M_2(\mathbb{H})$. From
$Jc=-cJ$ we get $CM=-MC$, so $M=\left(\begin{smallmatrix}0&\alpha\\\beta&0\end{smallmatrix}\right)$, and $J^2=-1$ gives
$\beta=-\alpha^{-1}$. Since $zM=(x'\beta,x\alpha)$,
\[T(zM,wM)=x'\beta\bar\alpha\bar y-x\alpha\bar\beta\bar y'.\]
Comparing the terms in $x,\bar y'$ of $\trd T(zM,wM)=\trd T(z,w)$ gives $\alpha\bar\beta=-1$, i.e.\
$\beta=-\bar\alpha^{-1}$; with $\beta=-\alpha^{-1}$ this gives $\bar\alpha=\alpha$, so $\alpha\in\RR^\times$. Hence $M$ has real
entries. For $b\in B$ let $\rho_b(z)=(xb,x'b)$. Then $\rho_b\in\End_\QQ(V)$ commutes with $J$ and with $c$ (both are right
multiplications by real matrices), so $\rho_b\in\End^0_\RR(A)$. For $b\notin\QQ$, $\rho_b$ is not left multiplication by an
element of $B$ (evaluate at $e_1$), so $\End^0_\RR(A)\supsetneq B$, a contradiction.
\end{proof}

\begin{remark}\label{B:r:Efour}
The proof used $\End^0_\RR(A)=B$ only to know that a Rosati involution preserves $B$. If this holds for some
polarization defined over $\RR$, the computation shows that $\End^0_\RR(A)$ contains $B$ and the commuting maps
$\rho_b$, which generate $B\otimes B^{\mathrm{op}}\cong M_4(\QQ)$; so $A$ is $\RR$-isogenous to $E^4$ for an elliptic curve
$E$ over $\RR$. For instance $\End_\QQ(R)=\OO_{11}$ for the fourfold of Theorem~\ref{B:t:fourfoldQ}, but $\End_\RR(R_\RR)$ is
Hermite.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{B:t:real}(b)]
Let $R_0\subseteq\RR$ be real closed. Then $R_0$ is algebraically closed in $\RR$ (a finite extension of $R_0$ inside $\RR$
is real, hence trivial), so $\End_{R_0}(A)=\End_\RR(A_\RR)$ by Remark~\ref{B:r:changefield}(1), and we may take
$R_0=\RR$. If $\End_\RR(A)$ is not Hermite, Lemmas~\ref{B:l:structure} and~\ref{B:l:realeigen} give $A_1$ with
$4[F:\QQ]\mid\dim A_1\leq7$, so $F=\QQ$, $\dim A_1=4$ and $\End^0_\RR(A_1)=\mathcal{D}$ a definite quaternion algebra over $\QQ$,
contradicting part (c).
\end{proof}

\begin{remark}\label{B:r:simple}
The proofs of Lemmas~\ref{B:l:structure} and~\ref{B:l:realeigen}, of Proposition~\ref{B:p:lowdim} and of
Theorem~\ref{B:t:real}(b) use about $A_1$ only that it is $k$-simple with $\End^0_k(A_1)$ a totally definite
quaternion algebra over a totally real field $F$. Hence every such $A_1$ satisfies $4[F:\QQ]\mid2\dim A_1$, so
$\dim A_1\geq2$; $\dim A_1\geq4$ if $k$ is algebraically closed or admits an ordering; and $\dim A_1\geq8$ if $k$ is
a real closed subfield of $\RR$. These are the bounds on the least dimension of a $k$-simple abelian variety with
totally definite quaternion endomorphism algebra used in Section~\ref{s:rings}.
\end{remark}

For part (a) we use the family $A_g$ of Section~\ref{s:mechanism} with $B=B_{11}=(-1,-11)_\QQ$, $\Lambda=\OO$ the image of
$\OO_{11}$ under an isomorphism $(-11,-1)_\QQ\cong(-1,-11)_\QQ$ (a maximal order with $h(\OO)=2$), $m=2$ and $T=\operatorname{diag}(i,j)$: $V=B^2$ (row vectors), $E(v,w)=\trd(vTw^*)$,
$G_1=\{g\in GL_2(B):gTg^*=T\}$ with Lie algebra $\mathfrak g$, which is a simple $\QQ$-Lie algebra because
$\nrd(i)\nrd(j)=11\notin\QQ^{\times2}$. Here $J_g$ is right multiplication by $S_g\in\mathfrak g_\RR$ for $g\in G_1(\RR)^0$, and
$A_g=(V_\RR,J_g)/\OO^2$. The complex conjugate variety is $\bar A_g=(V_\RR,-J_g)/\OO^2$, so
\[\Hom(\bar A_g,A_g)\otimes\QQ=\{f\in\End_\QQ(V):fJ_g=-J_gf\}.\]

\begin{lemma}\label{B:l:anti}
For $0\neq f\in\End_\QQ(V)$ the set $Z^-_f=\{g\in G_1(\RR)^0:fJ_g=-J_gf\}$ is closed with empty interior.
\end{lemma}

\begin{proof}
$Z^-_f$ is the zero set of a real-analytic map on the connected manifold $G_1(\RR)^0$. If it had an interior point, it
would be all of $G_1(\RR)^0$ by the identity principle, so $fR_X=-R_Xf$ for every $X$ in the real span $\mathfrak h$ of
the $S_g$ ($R_X$ denoting right multiplication). The space $K^-=\{X\in\mathfrak g:fR_X=-R_Xf\}$ is defined over $\QQ$ and
$K^-_\RR\supseteq\mathfrak h$. As shown in Section~\ref{s:mechanism} (proof of the commutant lemma), the smallest rational
subspace of $\mathfrak g$ whose real span contains $\mathfrak h$ is a non-zero ideal, hence equals $\mathfrak g$; so
$K^-=\mathfrak g$. For $X,Y\in\mathfrak g$, $fR_XR_Y=-R_XfR_Y=R_XR_Yf$, so $f$ commutes with $R_XR_Y-R_YR_X=-R_{[X,Y]}$;
since $[\mathfrak g,\mathfrak g]=\mathfrak g$, $f$ commutes and anticommutes with every $R_Z$, $Z\in\mathfrak g$, so
$fR_Z=0$. Now $Z=\operatorname{diag}(i,j)$ lies in $\mathfrak g$, because $ZT+TZ^*=\operatorname{diag}(t^2+t\bar t)_{t=i,j}$ and
$t^2+t\bar t=-\nrd(t)+\nrd(t)=0$ for pure $t$; and $R_Z$ is invertible, so $f=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:real}(a)]
For $f\in\End_\QQ(V)\smallsetminus B$ the sets $Z_f=\{g:fJ_g=J_gf\}$ are closed and nowhere dense (Section~\ref{s:mechanism}),
and so are the $Z^-_f$, $f\neq0$ (Lemma~\ref{B:l:anti}). There are countably many, so by Baire there is $g\in G_1(\RR)^0$
outside all of them. Then $\End(A_g)=\OO$ (Section~\ref{s:mechanism}) and $\Hom(\bar A_g,A_g)=0$. Let $R=\Res_{\CC/\RR}A_g$, an
abelian eightfold over $\RR$. By Lemma~\ref{B:l:weil} with $F=\CC$, $\tau$ complex conjugation and $A_g^\tau=\bar A_g$,
$\End_\RR(R)\cong\End(A_g)\oplus\Hom(\bar A_g,A_g)=\OO$, and the isomorphism is the inverse of the ring map $\Res$. Since
$h(\OO)=2$, the mechanism of Section~\ref{s:mechanism} gives $x\neq0$, $x^2=0$ in $\KVar{\RR}$.
\end{proof}

\begin{remark}\label{B:r:realforms}
The Weil restriction from $\CC$ costs a factor $2$ in dimension; by part (b) this is unavoidable over $\RR$.
\end{remark}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Zar}{\operatorname{Zar}}
\providecommand{\Qbar}{\overline{\QQ}}
\providecommand{\Grass}{\mathbf{G}}

\section{Every field of characteristic zero}\label{s:allfields}

Throughout this section $B=(-1,-11)_\QQ$, the definite quaternion algebra ramified exactly at $\{11,\infty\}$, $\OO$ is
a maximal order of $B$ (so $h(\OO)=2$), and $I$ is a non-principal right $\OO$-ideal. As in
Section~\ref{s:prelim}, abelian varieties carry a left action of their endomorphism ring, $A_I=I\otimes_\OO A$, and
$x=x_I=[A_I]-[A]$. For a field $k$ of characteristic $0$ we fix an algebraic closure $\bar k$ and write $\Qbar$ for the
algebraic closure of $\QQ$ in $\bar k$; for a number field $F$, an embedding $\alpha\colon F\to\Qbar$ and an abelian
variety $A$ over $F$ we put $A^\alpha=A\otimes_{F,\alpha}\Qbar$.

Sections~\ref{s:mechanism} and~\ref{s:fields} produce nilpotents over $\CC$, over algebraically closed fields of
infinite transcendence degree, and over many fields with an explicit witness. None of these covers an arbitrary field:
the witness over $\QQ$ of Section~\ref{s:fields} dies over $\Qbar$, and a witness over $\CC$ need not descend. The
point of this section is that a single arithmetic object, an abelian fourfold over one number field $F$ whose
Galois conjugates are pairwise totally unrelated, serves every field of characteristic $0$ at once, through Weil
restriction.

\subsection{Results}\label{C:ss:results}

\begin{theorem}[$\KVar{k}$ is not reduced for every field $k$ of characteristic $0$]\label{C:t:main}
There is a number field $F$ with the following property. For every field $k$ of characteristic~$0$ there is an
abelian variety $R$ over $k$ with
\[\End_k(R)\cong\OO,\qquad \dim R=4\,[kF:k]\le4\,[F:\QQ],\]
where $kF\subseteq\bar k$ is a compositum. Consequently $x=[I\otimes_\OO R]-[R]\in\KVar{k}$ satisfies
\[x\neq0,\qquad x^2=0,\qquad x\notin\LL\cdot\KVar{k}.\]
\end{theorem}

The theorem rests on the following arithmetic statement, which is the real content of the section.

\begin{theorem}[a Galois-generic fourfold]\label{C:t:arith}
There is an integer $e\geq1$ and there are number fields $F_1,F_2,\dots$ of degree $e$ over $\QQ$ and abelian
fourfolds $A_i$ over $F_i$ such that, for all $i,i'$:
\begin{enumerate}
\item[(a)] $\End_{F_i}(A_i)=\End_{\Qbar}(A_i^\alpha)=\OO$ for every embedding $\alpha\colon F_i\to\Qbar$, the action
  of $\OO$ being defined over $F_i$;
\item[(b)] $\Hom_{\Qbar}(A_i^\alpha,A_{i'}^{\beta})=0$ for all embeddings $\alpha\colon F_i\to\Qbar$,
  $\beta\colon F_{i'}\to\Qbar$ with $(i,\alpha)\neq(i',\beta)$.
\end{enumerate}
In particular ($i=i'=1$) there is an abelian fourfold $A$ over a number field $F$ with
$\End_F(A)=\End_{\Qbar}(A)=\OO$ and $\Hom_{\Qbar}(A^\alpha,A^\beta)=0$ for $\alpha\neq\beta$.
\end{theorem}

The first proof of Theorem~\ref{C:t:arith} (Subsection~\ref{C:ss:proof}) uses Deligne's theorem of the fixed part and
a short argument with the bimodule algebra $B\otimes_\QQ B^{\mathrm{op}}\cong M_4(\QQ)$; the second
(Subsection~\ref{C:ss:second}) replaces these by André's normality theorem and Goursat's lemma. Both end with
Hilbert irreducibility over $\QQ$, in the $\ell$-adic form proved in Lemma~\ref{C:l:hit}.

Hom-orthogonal witnesses give nilpotents of every order, and more:

\begin{corollary}[a polynomial ring of square-zero elements]\label{C:c:poly}
Let $k$ be a field of characteristic~$0$, let $R_i$ be the abelian variety over $k$ attached to $A_i$ by
Proposition~\ref{C:p:weil}, and put $x_i=[I\otimes_\OO R_i]-[R_i]$. Then $X_i\mapsto x_i$ defines an injective ring
homomorphism
\[\ZZ[X_1,X_2,\dots]/(X_1^2,X_2^2,\dots)\hookrightarrow\KVar{k},\]
and $\sbm$ (Section~\ref{s:prelim}) is injective on its image. In particular:
\begin{enumerate}
\item[(i)] for every $n\geq1$, $z_n=x_1+\dots+x_n$ satisfies $z_n^{n+1}=0$ and $z_n^n=n!\,x_1\cdots x_n\neq0$;
\item[(ii)] the nilradical of $\KVar{k}$ is not a nilpotent ideal and is not finitely generated;
\item[(iii)] the nilradical of $\KVar{k}$ has infinite rank as an abelian group; its rank is exactly $\aleph_0$ when $k$
  is countable.
\end{enumerate}
\end{corollary}

Over $\CC$ the rank is $2^{\aleph_0}$ (Theorem~\ref{D:t:units}(a)); (iii) is the statement valid over every field of
characteristic $0$.

\begin{corollary}[dimension four]\label{C:c:dimfour}
Let $A/F$ be as in Theorem~\ref{C:t:arith}. If $k$ is a field of characteristic $0$ into which $F$ embeds, then
$\End_k(A\otimes_{F}k)=\OO$ for every embedding $F\hookrightarrow k$, and $x=[I\otimes_\OO A_k]-[A_k]$ is a non-zero
square-zero element of $\KVar{k}$. In particular every algebraically closed field of characteristic $0$, for instance
$\Qbar$, carries such an element coming from a fourfold defined over $\Qbar$.
\end{corollary}

By Remark~\ref{A:r:lowdim} and Proposition~\ref{B:p:lowdim}, no abelian variety of dimension at most $3$ over an
algebraically closed field of characteristic~$0$ has a non-Hermite endomorphism ring, so dimension $4$ is optimal
there.

\begin{remark}[the field $F$ is totally imaginary; real closed fields]\label{C:r:real}
No embedding of $F$ into $\RR$ exists. Otherwise $A_\RR$ would be an abelian fourfold over $\RR$ with
$\OO\subseteq\End_\RR(A_\RR)\subseteq\End_\CC(A_\CC)=\OO$, contradicting Theorem~\ref{B:t:real}(b): no real abelian
variety of dimension $\le7$ has a non-Hermite endomorphism ring. If $R_0$ is real closed, $F$ does
not embed in $R_0$ either: the image would lie in the real closed field $R_0\cap\Qbar$, which is algebraic over $\QQ$
and hence isomorphic to the field of real algebraic numbers, a subfield of $\RR$. So $R_0F=R_0(\sqrt{-1})$, and
Theorem~\ref{C:t:main} gives a witness of dimension exactly $8$ over $R_0$; over $\RR$ this is the minimum
(Theorem~\ref{B:t:mindim}(d)).
\end{remark}

\paragraph{Prior work.} Larsen and Lunts work over $\CC$ \cite{LarsenLunts03}; over an arbitrary field
of characteristic~$0$ we use only the existence of the group homomorphism $\sbm$ of Proposition~\ref{A:p:sb}, which
follows from Bittner's presentation \cite[Theorem~3.1]{Bittner04}. Poonen showed that $\KVar{k}$ is not a domain for every field $k$ of
characteristic $0$, using an abelian surface over $\QQ$ with real multiplication whose endomorphism ring does not grow
over $\bar k$ \cite{Poonen02}. A nilpotent difference of two abelian varieties needs a totally definite quaternion
factor in the endomorphism algebra (Theorem~\ref{D:t:endo}(a)); as a geometric endomorphism ring a definite
quaternion order over $\QQ$ occurs only in positive-dimensional families of type~III and never at a CM
point, so there is no rigid arithmetic model to descend, and a Galois-theoretic argument is needed. That the
endomorphism ring of a Galois-generic specialisation equals the generic one is a theme of Serre, Noot and Masser
\cite{Noot95,Masser96}; Weil restriction needs in addition the vanishing of homomorphisms between the
\emph{conjugates} of the specialisation (Theorem~\ref{C:t:arith}(b)). This vanishing is also what makes $x$ persist
under every extension of $k$ (Corollary~\ref{C:c:persist}), in contrast with the explicit fourfold over $\QQ$ of
Section~\ref{s:fields}, whose nilpotent dies over $\Qbar$.\label{C:r:kbar}

\paragraph{Organisation.} Subsection~\ref{C:ss:weil} deduces Theorem~\ref{C:t:main} and the corollaries from
Theorem~\ref{C:t:arith}. Subsection~\ref{C:ss:inputs} collects the inputs and proves the transport of monodromy to
conjugate components and Hilbert irreducibility for $\ell$-adic representations. Subsection~\ref{C:ss:proof} proves
Theorem~\ref{C:t:arith}; Subsection~\ref{C:ss:second} gives a second proof of its key step.
\subsection{From one number field to every field}\label{C:ss:weil}

We use three facts from Sections~\ref{s:prelim} and~\ref{s:mechanism}, valid over every field $k$ of
characteristic~$0$:
\begin{enumerate}
\item[(K1)] there is a group homomorphism $\sbm\colon\KVar{k}\to\ZZ^{(\SB_k)}$ with $\sbm[X]=\SB(X)$ for every
  non-empty connected smooth projective $X$, and $\LL\cdot\KVar{k}\subseteq\ker\sbm$ (it is defined using
  Bittner's presentation \cite[Theorem~3.1]{Bittner04});
\item[(K2)] stably birational abelian varieties over $k$ are isomorphic; so $\SB$ is injective on isomorphism classes of
  abelian varieties;
\item[(K3)] if $\End_k(R)=\OO$, then $\Hom_k(I\otimes_\OO R,J\otimes_\OO R)\cong\{b\in B:bI\subseteq J\}$, so
  $I\otimes_\OO R\not\cong R$ for $I$ non-principal, and $I\oplus\OO\cong\OO^2\cong I\oplus I$; hence
  $x=[I\otimes_\OO R]-[R]$ satisfies $x^2=0$ and $\sbm(x)=\SB(I\otimes_\OO R)-\SB(R)\neq0$ (the mechanism theorem of
  Section~\ref{s:mechanism}).
\end{enumerate}

\begin{proposition}[Weil restriction]\label{C:p:weil}
Let $k$ be a field of characteristic $0$, $F$ a number field and $A$ an abelian variety over $F$. Fix
$\iota\colon F\to\Qbar\subseteq\bar k$, let $k'=k\,\iota(F)\subseteq\bar k$ and $R=\Res_{k'/k}(A\otimes_{F,\iota}k')$.
\begin{enumerate}
\item[(a)] $R$ is an abelian variety over $k$ of dimension $[k':k]\dim A$, and
  $R_{\bar k}\cong\prod_{\sigma}(A^{\sigma\iota})_{\bar k}$, the product over the $k$-embeddings
  $\sigma\colon k'\to\bar k$; the map $\sigma\mapsto\sigma\circ\iota$ is injective.
\item[(b)] Suppose $\End_F(A)=\End_{\Qbar}(A^{\iota})=\OO$ and $\Hom_{\Qbar}(A^\alpha,A^\beta)=0$ for all embeddings
  $\alpha\neq\beta\colon F\to\Qbar$. Then $\Res_{k'/k}\colon\OO=\End_{k'}(A_{k'})\to\End_k(R)$ is a ring
  isomorphism.
\item[(c)] Let $A'$ be an abelian variety over a number field $F'$, $\iota'\colon F'\to\Qbar$, and $R'$ the analogous
  Weil restriction. If $\Hom_{\Qbar}(A^\alpha,A'^{\beta})=0$ for all $\alpha,\beta$, then $\Hom_k(R,R')=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Weil restriction along the finite separable extension $k'/k$ represents $T\mapsto A(T\times_kk')$; it is an
abelian variety of dimension $[k':k]\dim A$, and $R_{\bar k}$ is the product of the conjugates
$A_{k'}\otimes_{k',\sigma}\bar k$ \cite[\S1]{Milne72}. Since $k'$ is generated over $k$ by $\iota(F)$, a $k$-embedding
$\sigma$ is determined by $\sigma\circ\iota$; the latter has image algebraic over $\QQ$, hence in $\Qbar$, and
$A_{k'}\otimes_{k',\sigma}\bar k=A\otimes_{F,\sigma\iota}\bar k=(A^{\sigma\iota})_{\bar k}$.

(b) Homomorphisms of abelian varieties over an algebraically closed field of characteristic~$0$ do not change under
extension to a larger algebraically closed field (rigidity, \cite{Mumford70}). Hence
$\End_{k'}(A_{k'})\subseteq\End_{\bar k}(A^\iota_{\bar k})=\End_{\Qbar}(A^\iota)=\OO$, with equality because $\OO$
acts over $F$. The representing property gives $\Hom_k(X,R)=\Hom_{k'}(X_{k'},A_{k'})$ for every $k$-variety $X$; with
$X=R$ and (a),
\begin{multline*}\End_k(R)=\Hom_{k'}(R_{k'},A_{k'})\hookrightarrow\Hom_{\bar k}\Bigl(\prod_\sigma A^{\sigma\iota}_{\bar k},
A^{\iota}_{\bar k}\Bigr)\\ =\bigoplus_\sigma\Hom_{\Qbar}(A^{\sigma\iota},A^\iota)=\End_{\Qbar}(A^\iota)=\OO,\end{multline*}
since only the inclusion $\sigma_0\colon k'\subseteq\bar k$ has $\sigma_0\iota=\iota$. Call this injection $\theta$.
For $\lambda\in\OO$ the counit $\varepsilon\colon R_{k'}\to A_{k'}$ satisfies
$\varepsilon\circ\Res(\lambda)_{k'}=\lambda\circ\varepsilon$, and $\varepsilon_{\bar k}$ is the projection onto the
factor $\sigma_0$; so $\theta\circ\Res=\mathrm{id}_\OO$. An injective map with a right inverse is bijective, so
$\Res$ is a ring isomorphism $\OO\cong\End_k(R)$.

(c) $\Hom_k(R,R')\hookrightarrow\Hom_{\bar k}(R_{\bar k},R'_{\bar k})=\bigoplus_{\sigma,\sigma'}
\Hom_{\Qbar}(A^{\sigma\iota},A'^{\sigma'\iota'})=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:main}, assuming Theorem~\ref{C:t:arith}]
Let $A/F$ be as in the last sentence of Theorem~\ref{C:t:arith}, fix $\iota\colon F\to\Qbar$ and let $R$ be as in
Proposition~\ref{C:p:weil}. By Proposition~\ref{C:p:weil}(b), $\End_k(R)\cong\OO$, and $\dim R=4[k':k]$ with
$k'=k\,\iota(F)$; clearly $[k':k]\le[\iota(F):\QQ]=[F:\QQ]$. By (K3), $x^2=0$ and $\sbm(x)\neq0$; so $x\neq0$ and,
by (K1), $x\notin\LL\cdot\KVar{k}$.
\end{proof}

\begin{corollary}[persistence under every extension]\label{C:c:persist}
Let $k$, $R$ and $x$ be as in Theorem~\ref{C:t:main}, built from the fourfold $A/F$ of Theorem~\ref{C:t:arith}. For
every field extension $K/k$ the image $x_K$ of $x$ in $\KVar{K}$ satisfies $x_K\neq0$, $x_K^2=0$ and
$x_K\notin\LL\cdot\KVar{K}$. Likewise the homomorphism of Corollary~\ref{C:c:poly} stays injective after composing
with $\KVar{k}\to\KVar{K}$.
\end{corollary}

\begin{proof}
Base change is a ring homomorphism, so $x_K^2=0$; and $\KVar{K}\to\KVar{\bar K}$ maps $\LL\cdot\KVar{K}$ into
$\LL\cdot\KVar{\bar K}$, so it suffices to treat $K=\bar K$ algebraically closed, containing $\bar k$. By
Proposition~\ref{C:p:weil}(a), $R_{\bar K}\cong\prod_\sigma(A^{\sigma\iota})_{\bar K}$, and by the base-change
property of the Serre tensor construction (Section~\ref{s:prelim}) $(I\otimes_\OO R)_{\bar K}\cong\prod_\sigma
I\otimes_\OO(A^{\sigma\iota})_{\bar K}$. By rigidity and Theorem~\ref{C:t:arith},
$\End_{\bar K}(A^{\alpha}_{\bar K})=\OO$ and $\Hom_{\bar K}(A^\alpha_{\bar K},A^\beta_{\bar K})=0$ for $\alpha\neq\beta$.
So the two products are abelian varieties with pairwise Hom-orthogonal factors, an isomorphism between them would be
block diagonal and give $I\otimes_\OO A^\alpha_{\bar K}\cong A^\alpha_{\bar K}$, contradicting (K3); by (K2),
$\sbm(x_{\bar K})=\SB((I\otimes_\OO R)_{\bar K})-\SB(R_{\bar K})\neq0$, and (K1) gives the claim. For
Corollary~\ref{C:c:poly}, the proof given below runs verbatim over $\bar K$ with $Z_i^a$ replaced by the products
$(Z_i^a)_{\bar K}$, whose factors $A_i^\alpha$, $I\otimes_\OO A_i^\alpha$ are pairwise Hom-orthogonal over $\bar K$ by
Theorem~\ref{C:t:arith}(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C:c:dimfour}]
If $\iota(F)\subseteq k$ then $k'=k$ and $R=A\otimes_{F,\iota}k$; apply Proposition~\ref{C:p:weil}(b) and (K3).
\end{proof}

\begin{corollary}[Hom-orthogonal witnesses]\label{C:c:orthogonal}
Let $k$ be a field of characteristic~$0$. There are abelian varieties $R_1,R_2,\dots$ over $k$, with
$\dim R_i\le4e$, such that $\End_k(R_i)\cong\OO$ (a non-Hermite maximal order of the definite quaternion algebra
$B=(-1,-11)_\QQ$) for every $i$ and $\Hom_k(R_i,R_{i'})=0$ for $i\neq i'$. Moreover
$\Hom_{\bar K}((R_i)_{\bar K},(R_{i'})_{\bar K})=0$ for $i\neq i'$ and every extension $K/k$.
\end{corollary}

\begin{proof}
Let $R_i$ be the Weil restriction of Proposition~\ref{C:p:weil} for $(F_i,A_i,\iota_i)$ from
Theorem~\ref{C:t:arith}. Proposition~\ref{C:p:weil}(b) gives $\End_k(R_i)\cong\OO$, and (c), applicable by
Theorem~\ref{C:t:arith}(b), gives $\Hom_k(R_i,R_{i'})=0$; $\dim R_i=4[k\iota_i(F_i):k]\le4e$. Over $\bar K$,
$(R_i)_{\bar K}\cong\prod_\sigma(A_i^{\sigma\iota_i})_{\bar K}$ and Theorem~\ref{C:t:arith}(b) with rigidity gives the
last claim. $\OO$ is non-Hermite since $h(\OO)=2$ (Section~\ref{s:prelim}).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C:c:poly}]
Let $R_i$ be as in Corollary~\ref{C:c:orthogonal}, so $\End_k(R_i)\cong\OO$ and $\Hom_k(R_i,R_{i'})=0$ for
$i\neq i'$. Put $Z_i^1=I\otimes_\OO R_i$ and $Z_i^0=R_i$. Since $I$ is a direct summand of
$\OO^2$, $Z_i^1$ is a direct summand of $R_i^2$, so $\Hom_k(Z_i^a,Z_{i'}^{b})=0$ for $i\neq i'$; and
$Z_i^1\not\cong Z_i^0$ by (K3). The relations $x_i^2=0$ hold by (K3), so $X_i\mapsto x_i$ defines a ring
homomorphism $\phi$ from $\ZZ[X_1,X_2,\dots]/(X_1^2,X_2^2,\dots)$, which is free over $\ZZ$ on the monomials
$X_S=\prod_{i\in S}X_i$ ($S$ finite). Expanding,
\[x_S:=\phi(X_S)=\sum_{T\subseteq S}(-1)^{|S|-|T|}\,[Y_{S,T}],\qquad Y_{S,T}=\prod_{i\in T}Z_i^1\times
\prod_{i\in S\smallsetminus T}Z_i^0,\]
with $Y_{\emptyset,\emptyset}=\operatorname{Spec}k$. Each $Y_{S,T}$ is an abelian variety. We claim that
$Y_{S,T}\cong Y_{S',T'}$ implies $(S,T)=(S',T')$. An isomorphism of varieties composed with a translation is an
isomorphism $\psi$ of abelian varieties. If $i\in S\smallsetminus S'$, the restriction of $\psi$ to the factor
$Z_i^{a}$ is a homomorphism $Z_i^a\to\prod_{i'\in S'}Z_{i'}^{b_{i'}}$, hence zero; this contradicts injectivity. So
$S=S'$, $\psi$ is block diagonal, and $Z_i^1\not\cong Z_i^0$ forces $T=T'$. By (K1) and (K2),
\[\sbm(x_S)=\sum_{T\subseteq S}(-1)^{|S|-|T|}\,\SB(Y_{S,T}),\]
a combination of pairwise distinct basis vectors, and the supports for different $S$ are disjoint. So the
$\sbm(x_S)$ are linearly independent; hence $\sbm\circ\phi$ is injective, and so is $\phi$.

(i) Since the $x_i$ commute and square to zero, $z_n^{n+1}=0$ and $z_n^n=n!\,x_1\cdots x_n$, which is non-zero
because $\phi$ is injective and the target of $\sbm$ is torsion free. (ii) The $z_n$ are nilpotent of unbounded index,
so the nilradical is not nilpotent; a finitely generated nil ideal of a commutative ring is nilpotent. (iii) The
$x_i$ are linearly independent nilpotents. If $k$ is countable, $\KVar{k}$ is countable, so the rank is at most
$\aleph_0$.
\end{proof}

\begin{remark}\label{C:r:uniform}
The degree $e=\deg\bar M$ of Theorem~\ref{C:t:arith} is the degree of a projective model of a Shimura curve; it is
not explicit (Question~\ref{C:q:bound}).
\end{remark}
\subsection{Inputs}\label{C:ss:inputs}

\paragraph{The family.} Recall from Section~\ref{s:mechanism}: $V=B^2$ (row vectors, $B$ acting on the left),
$L=\OO^2$, $T=\operatorname{diag}(i,j)$ with $i^2=-1$, $j^2=-11$, $E(v,w)=\trd(vTw^*)$,
$G_1=\{g\in GL_2(B):gTg^*=T\}$ acting on $V$ on the right, with Lie algebra $\mathfrak{g}=\{X\in M_2(B):XT+TX^*=0\}$,
and the complex abelian fourfolds $A_g=(V_\RR,J_g)/L$, $g\in G_1(\RR)^0$, polarized by $NE$ for a fixed integer
$N\geq1$, with $\OO$ acting by left multiplication. Let $G=G_1^0$ be the identity component of the algebraic group
$G_1$; its Lie algebra is $\mathfrak{g}$.

\begin{lemma}\label{C:l:G}
\begin{enumerate}
\item[(a)] $\mathfrak{g}$ is a simple $\QQ$-Lie algebra of dimension $6$ and $G$ is a connected semisimple $\QQ$-group.
\item[(b)] For every field $\Omega\supseteq\QQ$, the commutant of $G_\Omega$ in $\End_\Omega(V\otimes\Omega)$ is
  $B\otimes\Omega$, acting by left multiplication.
\item[(c)] $\mathfrak{g}\otimes\RR\cong\mathfrak{sl}_2(\RR)\oplus\mathfrak{su}(2)$; in particular $G(\RR)$ is not
  compact.
\item[(d)] There are infinitely many primes $\ell$ such that $\mathfrak{g}\otimes\QQ_\ell$ is a simple
  $\QQ_\ell$-Lie algebra.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Simplicity is Lemma~\ref{A:l:simple}, which uses that $\nrd(i)\nrd(j)=11$ is not a square; $\dim
\mathfrak{g}=6$ and $\mathfrak{g}\otimes\CC\cong\mathfrak{so}_4(\CC)$ are computed in the proof of Lemma~\ref{A:l:commutant}. A connected algebraic group
in characteristic $0$ with semisimple Lie algebra is semisimple. (b) Since $G$ is connected, its commutant is that of
$\mathfrak{g}$, and the proof of Lemma~\ref{A:l:commutant} shows that the commutant of $\{R_X:X\in\mathfrak{g}\otimes\CC\}$ in
$\End_\CC(V_\CC)$ is $B\otimes\CC$. The commutant is cut out by linear equations with coefficients in $\QQ$, so for
every $\Omega$ it is $(\text{commutant over }\QQ)\otimes\Omega$, and the commutant over $\QQ$ has dimension
$\dim_\CC(B\otimes\CC)=4$ and contains $B$. (c) Over $\RR$, every non-degenerate skew-hermitian form on
$\mathbb{H}^2$ is isometric to the hyperbolic form $T_0=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$
(diagonalise; a pure quaternion $u$ satisfies $aua^{-1}\in\RR_{>0}\,i$ for suitable $a\in\mathbb{H}^\times$; and
$T_0$ is itself skew-hermitian of rank $2$). For $T_0$, writing out $XT_0+T_0X^*=0$ gives
\[\mathfrak{g}_\RR\cong\Bigl\{\begin{pmatrix}a&\beta\\\gamma&-\bar a\end{pmatrix}:a\in\mathbb{H},\
\beta,\gamma\in\RR\Bigr\}=\Bigl\{\begin{pmatrix}a_0&\beta\\\gamma&-a_0\end{pmatrix}\Bigr\}\oplus
\{a'\cdot1_2:\ \bar a'=-a'\},\]
two commuting ideals isomorphic to $\mathfrak{sl}_2(\RR)$ and $\mathfrak{su}(2)$. (d) The centroid
$E=\End_{\mathfrak{g}}(\mathfrak{g})$ of the simple Lie algebra $\mathfrak{g}$ is a number field, $\mathfrak{g}$ is
central simple over $E$, and $\mathfrak{g}\otimes_\QQ\CC=\bigoplus_{E\to\CC}\mathfrak{g}\otimes_E\CC$. Since
$\mathfrak{g}\otimes\CC\cong\mathfrak{sl}_2(\CC)^2$ has two simple factors, $[E:\QQ]=2$. For each of the infinitely
many primes $\ell$ inert in $E$, $E_\ell=E\otimes\QQ_\ell$ is a field and $\mathfrak{g}\otimes\QQ_\ell$ is central
simple over $E_\ell$, hence simple over $\QQ_\ell$.
\end{proof}

\paragraph{The moduli scheme.} The following is the standard theory of PEL moduli schemes and their complex
uniformisation \cite{Mumford65,Shimura63,Kottwitz92,Lan13,Milne17}; we state exactly what is used, and say after the
statement what is cited from where.

\begin{proposition}\label{C:p:moduli}
Fix $n\geq3$. There are a smooth quasi-projective $\QQ$-scheme $\mathcal{M}$ and an abelian scheme
$f\colon\mathcal{A}\to\mathcal{M}$ of relative dimension $4$, with a polarization and an action
$\iota\colon\OO\to\End_{\mathcal{M}}(\mathcal{A})$, such that:
\begin{enumerate}
\item[(M1)] (fine moduli) the fibre map is a bijection from $\mathcal{M}(\CC)$ onto the set of isomorphism classes of
  quadruples $(X,\lambda_X,\iota_X,\alpha_X)$, where $X$ is a complex abelian fourfold, $\lambda_X$ a polarization of
  the degree of $NE$, $\iota_X\colon\OO\to\End(X)$ a homomorphism whose image is stable under the Rosati involution,
  which acts on it as $b\mapsto\bar b$, and $\alpha_X$ a full level-$n$ structure;
\item[(M2)] (uniformisation) there are a connected component $S_1$ of $\mathcal{M}_\CC$, a point $s_0\in S_1(\CC)$
  and $g_0\in G_1(\RR)^0$ with $(\mathcal{A}_{s_0},\lambda,\iota)\cong(A_{g_0},NE,\OO)$, such that, under
  $H_1(\mathcal{A}_{s_0},\ZZ)=L$, the monodromy group $\Gamma\subseteq GL(L)$ of $R_1f_*\ZZ$ on $S_1(\CC)$ lies in
  $G_1(\QQ)$ and $\Gamma\cap G(\QQ)$ is an arithmetic subgroup of $G$.
\end{enumerate}
\end{proposition}

The inclusion $\Gamma\subseteq G_1(\QQ)$ is elementary: monodromy preserves $L$, the Riemann form $NE$ and the
flat action of $\OO$; a $\QQ$-linear automorphism of $V$ commuting with left multiplication by $B$ is right
multiplication by some $\gamma\in GL_2(B)$, and $E(v\gamma,w\gamma)=E(v,w)$ for all $v,w$ means
$\gamma T\gamma^*=T$. Arithmeticity comes from the uniformisation $S_1(\CC)\cong\Gamma\backslash D^0$, where $D^0$
is the $G(\RR)^0$-orbit of $J_{g_0}$ and $\Gamma$ the group of elements of $G_1(\QQ)$ preserving $L$ and $D^0$ and
trivial on $L/nL$ \cite{Shimura63}; in adelic form this is \cite[Lemma~5.13]{Milne17}, which writes
$\mathrm{Sh}_K(G,X)(\CC)$ as a finite disjoint union of quotients $\Gamma_g\backslash X^+$ with
$\Gamma_g=gKg^{-1}\cap G(\QQ)_+$ a congruence subgroup. Here $\Gamma\cap G(\QQ)$ is the stabiliser of $D^0$ in the
principal congruence subgroup of level $n$ defined by $L$, of finite index in it because $G(\RR)$ has finitely many
components \cite[Corollary~5.3]{Milne17}; so it is commensurable with $G(\QQ)\cap GL(L)$, i.e.\ arithmetic in the sense
of \cite[p.~33]{Milne17} (congruence subgroups: \cite[p.~42]{Milne17}). By Lemma~\ref{C:l:G}(c), $D^0$ is the upper half
plane and $\dim S_1=1$.

\emph{Sources for (M1).} The moduli interpretation of the complex points is \cite[Theorem~8.17]{Milne17}, which
assumes $G$ connected; for disconnected $G$, \cite[p.~88, footnote~54]{Milne17} says that much of the theory goes
through, and \cite[p.~95]{Milne17} states without proof that there is an algebraic variety $M_K$ over $\CC$
classifying the quadruples subject to conditions (a), (b) of \cite[Remark~8.18]{Milne17}, which is in general a finite
disjoint union of Shimura varieties. Condition (a) is the Rosati condition in (M1). Condition (b), the trace
condition on $\mathrm{Lie}\,X$, is automatic here: $B\otimes\CC\cong M_2(\CC)$, and every $4$-dimensional
$M_2(\CC)$-module is $(\CC^2)^2$. Milne's notes do not state representability over $\QQ$, smoothness, or
quasi-projectivity. These are \cite{Lan13}, applied with the empty set of primes $\Box=\emptyset$, which is a set of
good primes in the sense of \cite[Definition~1.4.1.1]{Lan13} for every $n$. Then $S_0=\operatorname{Spec}\QQ$, the
reflex field being $\QQ$ here. By \cite[Theorem~1.4.1.12 and Corollary~1.4.1.13]{Lan13}, the moduli problem $\mathsf{M}_n$
(abelian schemes with $\OO$-structure, polarization, Kottwitz determinantal condition and principal level-$n$
structure, up to isomorphism, Definition~1.4.1.2) is representable by a smooth separated algebraic stack of finite type
over $S_0$, and by an algebraic space if $n\geq3$. For $n\geq3$, objects have no non-trivial automorphisms
(\cite[Remark~1.4.1.9, Corollary~1.4.1.11]{Lan13}, from \cite[\S21, Theorem~5]{Mumford70}). By
\cite[Corollary~7.2.3.10]{Lan13}, $\mathsf{M}_n$ is then a quasi-projective scheme. We take $\mathcal{M}=\mathsf{M}_n$.
Lan normalises the polarization only up to $\ZZ_{(\Box)}^\times=\QQ^\times$. This does not affect what is used below:
the parallel transport in Step~4 of Proposition~\ref{C:p:key} preserves the polarization itself. Mumford's
construction for the Siegel case \cite{Mumford65} and its PEL form \cite{Kottwitz92} are the older sources. The level
$n\geq3$ is what makes the quadruples rigid, so that the moduli problem is fine. Of (M1) only two consequences
are used: $\mathcal{M}$ is smooth (in characteristic~$0$ this can also be read off from the uniformisation, which
shows that $\mathcal{M}(\CC)$ is a complex manifold), and the fibre map is injective on $\mathcal{M}(\CC)$; finiteness
of its fibres would suffice for Step~4 of Proposition~\ref{C:p:key}. The group $G_1$ is disconnected (type~III); the
moduli scheme exists for it all the same, although its complex points are a union of Shimura varieties for $G$
rather than a single one; only the component $S_1$ and its Galois conjugates are used below.

Let $M$ be the connected component of $\mathcal{M}$ with $S_1\subseteq M_\CC$. It is a smooth, irreducible,
quasi-projective $\QQ$-variety; put $d=\dim M\geq1$. Its base change decomposes as
$M_\CC=S_1\sqcup\dots\sqcup S_r$ into connected components, and $\mathrm{Aut}(\CC)$, acting on
$M_\CC=M\times_\QQ\CC$ through the second factor, permutes them transitively (they are the base changes of the
components of $M_{\Qbar}$, on which $\Gal(\Qbar/\QQ)$ acts transitively because $M$ is connected). The action lifts
to $\mathcal{A}_{M_\CC}$ and commutes with $\iota$, because $\mathcal{A}$ and $\iota$ are defined over $\QQ$. By
(M1), distinct points of $M(\CC)$ carry non-isomorphic quadruples.

\paragraph{Comparison and density.} We use: (C) for a connected complex variety $X$ and $x\in X(\CC)$, finite étale
covers of $X$ are the finite covering spaces of $X(\CC)$ (Riemann existence), so $\pi_1^{\mathrm{et}}(X,x)$ is the
profinite completion of $\pi_1(X(\CC),x)$; and for a connected variety $X_0$ over $\Qbar$,
$\pi_1^{\mathrm{et}}(X_0)\to\pi_1^{\mathrm{et}}(X_{0,\CC})$ is an isomorphism \cite{Grothendieck71}. For an abelian scheme
$\mathcal{X}\to X$ the covering space $\mathcal{X}[\ell^m](\CC)\to X(\CC)$ has fibres $H_1(\mathcal{X}_x,\ZZ)/\ell^m$,
so the $\ell$-adic monodromy group on $T_\ell(\mathcal{X}_x)=H_1(\mathcal{X}_x,\ZZ)\otimes\ZZ_\ell$ is the
$\ell$-adic closure of the topological one. Since Zariski closed sets are $\ell$-adically closed, and the Zariski
closure over $\QQ_\ell$ of a set of $\QQ$-points is the base change of its closure over $\QQ$, the two monodromy
groups have Zariski closures $Z$ and $Z\otimes\QQ_\ell$. (Bo) (Borel density \cite{Borel60}, in the form for
arithmetic groups \cite[Theorem~3.19]{Milne17}) an arithmetic subgroup of a connected semisimple $\QQ$-group none of
whose $\QQ$-simple factors has compact real points (``noncompact type'', \cite[Definition~3.18]{Milne17}) is Zariski
dense. (A compact factor of the real group, such as
$\mathfrak{su}(2)$ in Lemma~\ref{C:l:G}(c), is allowed; only $\QQ$-simple factors matter.)

\begin{lemma}[transport to conjugate components]\label{C:l:transport}
For $x\in M(\CC)$ let $V_x=H_1(\mathcal{A}_x,\QQ)$, with $B$ acting through $\iota$, let $\Gamma_x\subseteq GL(V_x)$
be the monodromy group of $R_1f_*\QQ$ on the component of $M_\CC$ containing $x$, and $G_x=\Zar(\Gamma_x)^0$. Then:
\begin{enumerate}
\item[(a)] for every prime $\ell$ there is a $B$-linear isomorphism $V_x\otimes\QQ_\ell\cong V\otimes\QQ_\ell$
  carrying $G_x\otimes\QQ_\ell$ onto $G\otimes\QQ_\ell$;
\item[(b)] $G_x$ is semisimple and non-trivial, its commutant in $\End_\QQ(V_x)$ is $B$, and $V_x$ is an irreducible
  $G_x$-module;
\item[(c)] $\Lie G_x$ is a simple $\QQ$-Lie algebra.
\end{enumerate}
\end{lemma}

\begin{proof}
For $x=s_0$: $\Gamma\cap G(\QQ)$ is arithmetic in $G$, which is $\QQ$-simple with non-compact real points
(Lemma~\ref{C:l:G}), so it is Zariski dense in $G$ by (Bo); as $\Gamma\subseteq G_1(\QQ)$ and $[G_1:G]<\infty$,
$G_{s_0}=G$. Monodromy groups at two points of one component are conjugate by parallel transport, which is
$B$-linear; so (a) holds with $\QQ$ in place of $\QQ_\ell$ for $x\in S_1(\CC)$.

Let $x\in S_c(\CC)$ and choose $\tau\in\mathrm{Aut}(\CC)$ whose action $c_\tau$ on $M_\CC$ maps $S_1$ onto $S_c$.
Then $c_\tau\colon S_1\to S_c$ is an isomorphism of schemes (not over $\CC$) covered by an isomorphism of the abelian
schemes compatible with $\iota$. It induces an isomorphism of étale fundamental groups and, for $y\in S_1(\CC)$ with
image $y'=c_\tau(y)$, a $\ZZ_\ell$-linear, $\OO$-linear isomorphism $T_\ell(\mathcal{A}_y)\to
T_\ell(\mathcal{A}_{y'})$ (apply $\tau$ to coordinates of torsion points) intertwining the two monodromy actions. So the
$\ell$-adic monodromy groups at $y$ and $y'$ are conjugate by an $\OO$-linear isomorphism, and by (C) so are
$\Zar(\Gamma_y)\otimes\QQ_\ell$ and $\Zar(\Gamma_{y'})\otimes\QQ_\ell$. Combining with parallel transport in $S_1$ and
in $S_c$ gives (a).

(b) By (a), $G_x\otimes\QQ_\ell\cong G\otimes\QQ_\ell$, which is semisimple and non-trivial; so is $G_x$. The commutant
$C_x$ of $G_x$ satisfies $C_x\otimes\QQ_\ell\cong B\otimes\QQ_\ell$ by (a) and Lemma~\ref{C:l:G}(b), so
$\dim_\QQ C_x=4$; and $B\subseteq C_x$ because $\iota(\OO)$ consists of endomorphisms of the abelian scheme, which
commute with monodromy. So $C_x=B$. A representation of a semisimple group in characteristic $0$ is completely
reducible; a non-trivial decomposition of $V_x$ would give a non-trivial idempotent in the division algebra $B$. So
$V_x$ is irreducible. (c) $\Lie G_x\otimes\QQ_\ell\cong\mathfrak{g}\otimes\QQ_\ell$ is simple for the primes of
Lemma~\ref{C:l:G}(d); a decomposition of $\Lie G_x$ into two non-zero ideals over $\QQ$ would persist over $\QQ_\ell$.
\end{proof}

\paragraph{Hilbert irreducibility.} Let $K$ be a number field and $X$ an irreducible $K$-variety. A subset of $X(K)$ is
\emph{thin} if it is contained in a finite union of sets of the form $Z(K)$, $Z\subsetneq X$ closed, and
$\pi(Y(K))$, $\pi\colon Y\to X$ a dominant generically finite morphism of degree $\geq2$ from an irreducible variety
\cite[Definition~3.1.1]{Serre92}. Hilbert's irreducibility theorem states that $\mathbb{P}^D(K)$ is not thin
\cite[Theorem~3.4.1]{Serre92}. Thin sets restrict to thin sets on dense open subsets and pull back along birational maps,
so $U(K)$ is not thin for every non-empty open subset $U$ of a $K$-variety birational to $\mathbb{P}^D$.

For a geometrically irreducible normal $K$-variety $U$ with geometric point $\bar u$ and $u\in U(K)$, let
$s_u\colon G_K\to\pi_1^{\mathrm{et}}(U,\bar u)$ be the homomorphism induced by $u$, well defined up to conjugation.
If $Y\to U$ is the connected finite étale cover attached to an open subgroup $\Pi'$, the fibre $Y_u$ is the
$G_K$-set $\pi_1^{\mathrm{et}}(U,\bar u)/\Pi'$ with $G_K$ acting through $s_u$; so $u$ lifts to $Y(K)$ if and only
if $s_u(G_K)$ is contained in a conjugate of $\Pi'$.

\begin{lemma}[Serre]\label{C:l:hit}
Let $U$ be a smooth geometrically irreducible variety over a number field $K$, birational to $\mathbb{P}^D_K$, and
$\rho\colon\pi_1^{\mathrm{et}}(U,\bar u)\to GL_m(\ZZ_\ell)$ a continuous homomorphism. Then the set of $u\in U(K)$
with $\rho(s_u(G_K))\neq\rho(\pi_1^{\mathrm{et}}(U,\bar u))$ is thin; in particular its complement in $U(K)$ is
non-empty, indeed Zariski dense.
\end{lemma}

\begin{proof}
Let $\mathcal{G}=\rho(\pi_1^{\mathrm{et}}(U,\bar u))$, a closed subgroup of $GL_m(\ZZ_\ell)$, and
$\mathcal{G}_1=\mathcal{G}\cap\ker(GL_m(\ZZ_\ell)\to GL_m(\ZZ/\ell^2))$, an open normal pro-$\ell$ subgroup. Closed
subgroups of $GL_m(\ZZ_\ell)$ are topologically finitely generated \cite{Dixon99}, so the Frattini subgroup
$\Phi=\Phi(\mathcal{G}_1)$ is open in $\mathcal{G}_1$; it is characteristic in $\mathcal{G}_1$, hence normal and open
in $\mathcal{G}$. Let $\mathcal{H}\subseteq\mathcal{G}$ be closed with $\mathcal{H}\Phi=\mathcal{G}$. For
$g\in\mathcal{G}_1$ write $g=h\varphi$ with $h\in\mathcal{H}$, $\varphi\in\Phi\subseteq\mathcal{G}_1$; then
$h\in\mathcal{H}\cap\mathcal{G}_1$, so $(\mathcal{H}\cap\mathcal{G}_1)\Phi=\mathcal{G}_1$. A proper closed subgroup
of a pro-$\ell$ group lies in a maximal open subgroup, which contains the Frattini subgroup; hence
$\mathcal{H}\cap\mathcal{G}_1=\mathcal{G}_1$, $\mathcal{H}\supseteq\Phi$, and $\mathcal{H}=\mathcal{G}$. So
$\rho(s_u(G_K))=\mathcal{G}$ as soon as $s_u(G_K)$ surjects onto the finite group $Q=\mathcal{G}/\Phi$.

The surjection $\pi_1^{\mathrm{et}}(U,\bar u)\to Q$ defines a connected Galois cover $Y\to U$ with group $Q$. If the
image of $s_u(G_K)$ in $Q$ is a proper subgroup, it lies in a maximal subgroup $Q'$ (up to conjugation), and $u$
lifts to a $K$-point of $Y/Q'$, a connected normal, hence irreducible, finite étale cover of $U$ of degree
$[Q:Q']\geq2$. So the bad set is contained in the finite union of the images of $(Y/Q')(K)$, which is thin
(this is the argument of \cite[Proposition~3.3.1]{Serre92}). The
complement of a thin set is Zariski dense, since a thin set together with a proper closed subset is thin and $U(K)$ is
not thin.
\end{proof}

The lemma is due to Serre; for the $\ell$-adic representation of an abelian scheme over a normal absolutely
irreducible variety it is \cite[Proposition~1.3]{Noot95}, whose proof shows that the exceptional points form a thin set
after an étale map to affine space, and \cite[Corollary~1.5]{Noot95} deduces the equality of endomorphism rings. We
need it for the direct sum of such a representation with a Galois module, hence the self-contained proof above.
\subsection{Proof of Theorem~\ref{C:t:arith}}\label{C:ss:proof}

\paragraph{Linear sections.} Embed $M$ in some $\mathbb{P}^N_\QQ$ and let $\bar M$ be its closure, of degree $e$. Let
$\Grass$ be the Grassmannian of linear subspaces $P\subseteq\mathbb{P}^N$ of codimension $d$, a rational $\QQ$-variety
of dimension $n_\Grass=d(N+1-d)$. Let $U\subseteq\Grass$ be the open set of $P$ that meet $\bar M$ transversally and
only in points of $M$; it is non-empty (Bertini; $\dim(\bar M\smallsetminus M)<d$). Put
\[Y=\{(P,x)\in\Grass\times M:x\in P\},\qquad \pi\colon Y_U=Y\cap(U\times M)\to U.\]
$Y\to M$ is a Grassmann bundle, so $Y$ is smooth and irreducible of dimension $n_\Grass$, and so is the non-empty open
subset $Y_U$. The morphism $\pi$ is finite (it is the restriction of the proper map $Y\cap(U\times\bar M)\to U$, since
$P\cap\bar M\subseteq M$ for $P\in U$), quasi-finite with reduced fibres of degree $e$ between smooth varieties of the
same dimension, hence flat and étale. Thus $\pi$ is a finite étale cover of degree $e$ with $Y_U$ irreducible, and the
arithmetic fundamental group of $U$ acts transitively on its geometric fibres.

For $P\in U(\CC)$ the fibre of $\pi$ is $P\cap M(\CC)$, and the local system
$\mathbb{V}=\pi_*\mathrm{pr}_M^*R_1f_*\QQ$ on $U(\CC)$ has fibre $\mathbb{V}_P=\bigoplus_{x\in P\cap M(\CC)}V_x$. Let
$\rho_B\colon\pi_1(U(\CC),P)\to GL(\mathbb{V}_P)$ be its monodromy, $H$ the Zariski closure of the image and $H^0$
its identity component. An element $g$ of $\pi_1$ maps $V_x$ onto $V_{g x}$; the block-monomial matrices form a
Zariski closed set whose components are indexed by permutations of the blocks, so $H^0$ is block diagonal and
$\rho_B^{-1}(H^0)$ fixes every point of $P\cap M(\CC)$.

\begin{lemma}\label{C:l:blocks}
For $x\in P\cap M(\CC)$ the image of $H^0$ in $GL(V_x)$ is $G_x$. Hence $V_x$ is an irreducible $H^0$-module and
$\End_{H^0}(V_x)=B$.
\end{lemma}

\begin{proof}
Let $S_c$ be the component of $M_\CC$ containing $x$ and $Y^c=\{(P',x')\in U(\CC)\times S_c(\CC):x'\in P'\}$, a
union of sheets of $\pi$. It is a non-empty Zariski open subset of the Grassmann bundle
$\{(P',x')\in\Grass(\CC)\times S_c(\CC):x'\in P'\}$ over $S_c$, whose fibres are Grassmannians, connected and
simply connected; so $Y^c$ is connected and $\pi_1(Y^c,(P,x))\to\pi_1(S_c(\CC),x)$ is surjective (removing a proper
Zariski closed subset from a smooth connected variety does not disconnect it and induces a surjection on $\pi_1$). The
stabiliser of $x$ in $\pi_1(U(\CC),P)$ is the image of $\pi_1(Y^c,(P,x))$, a subgroup of finite index, and it acts on
$V_x$ through $\pi_1(S_c(\CC),x)$, i.e.\ through $\Gamma_x$. The identity component of the Zariski closure of a
finite-index subgroup of $\rho_B(\pi_1)$ is $H^0$, and the image of an algebraic group under a homomorphism is closed;
so the image of $H^0$ in $GL(V_x)$ is $\Zar(\Gamma_x)^0=G_x$. Lemma~\ref{C:l:transport}(b) gives the rest.
\end{proof}

\begin{proposition}[key step]\label{C:p:key}
For $P\in U(\CC)$ and distinct $x,y\in P\cap M(\CC)$, $\Hom_{H^0}(V_x,V_y)=0$.
\end{proposition}

\begin{proof}
Suppose $\Hom_{H^0}(V_x,V_y)\neq0$.

\emph{Step 1: a cover with sections.} Let $T\to U_\CC$ be the connected finite étale cover attached to the
finite-index subgroup $\Pi^0=\rho_B^{-1}(H^0)$; it is an algebraic variety by (C). Since $\Pi^0$ fixes every sheet,
$Y_U\times_UT\to T$ is a trivial cover, and its sheets through $x$ and $y$ give morphisms $f_x,f_y\colon T\to M_\CC$
with $f_x(t)\neq f_y(t)$ and $f_x(t),f_y(t)\in P_t$ for all $t\in T$, where $P_t$ is the image of $t$ in $U$. Let
$\mathcal{X}=f_x^*\mathcal{A}$ and $\mathcal{Y}=f_y^*\mathcal{A}$, polarized abelian schemes over $T$ with
$\OO$-actions. The monodromy group of $H_1(\mathcal{X})\oplus H_1(\mathcal{Y})$ on $T$ is the image of
$\rho_B(\Pi^0)=\rho_B(\pi_1)\cap H^0$ in $GL(V_x\oplus V_y)$; the Zariski closure of $\rho_B(\Pi^0)$ is $H^0$. Hence the space of flat global sections
\[W=H^0\bigl(T,\mathcal{H}om(H_1(\mathcal{X},\QQ),H_1(\mathcal{Y},\QQ))\bigr)\]
is $\Hom_{H^0}(V_x,V_y)$ (invariants of a group are those of its Zariski closure). By Lemma~\ref{C:l:blocks} and
Schur's lemma every non-zero $w\in W$ is an isomorphism, and $W=w_0\circ\End_{H^0}(V_x)=w_0B$ for any
$w_0\neq0$; so $\dim_\QQ W=4$.

\emph{Step 2: $W$ is a Hodge structure.} The polarization of $\mathcal{Y}$ identifies $H_1(\mathcal{Y},\QQ)$ with
$H^1(\mathcal{Y},\QQ)(1)$ as variations of Hodge structure, and the Künneth formula makes
\[\mathcal{H}om(H_1(\mathcal{X}),H_1(\mathcal{Y}))\cong H^1(\mathcal{X})\otimes H^1(\mathcal{Y})(1)\]
a flat direct summand of $R^2h_*\QQ(1)$, $h\colon\mathcal{X}\times_T\mathcal{Y}\to T$, which is a sub-Hodge structure
in every fibre. Since $T$ is a smooth connected variety and $h$ is proper and smooth, Deligne's theorem of the fixed
part \cite[Corollaire~4.1.2]{Deligne71} (stated there for $f$ proper and smooth over a reduced, connected, separated
base) says that the largest constant sub-local system of $R^2h_*\QQ$ is, in each fibre, a sub-Hodge structure. A flat section of $R^2h_*\QQ(1)$ that lies in the flat summand at one point lies in it
everywhere; so for every $t\in T$ the image $W_t$ of $W$ in $\Hom(H_1(\mathcal{X}_t),H_1(\mathcal{Y}_t))$ is the
intersection of two sub-Hodge structures, hence a sub-Hodge structure of weight $0$, and $W\to W_t$ is bijective.

\emph{Step 3: $W$ is of type $(0,0)$.} For $b,c\in B$ and $w\in W$ put $(b\otimes c)\cdot w=\iota(b)\circ w\circ
\iota(c)$. The endomorphisms $\iota(b)$ are flat, so this is an action of $B\otimes_\QQ B^{\mathrm{op}}$ on $W$; at
every $t$ they are endomorphisms of abelian varieties, hence morphisms of Hodge structures, so the action on $W_t$ is
by morphisms of Hodge structures. Now $B\otimes_\QQ B^{\mathrm{op}}\cong\End_\QQ(B)\cong M_4(\QQ)$, and a non-zero
$M_4(\QQ)$-module of dimension $4$ is simple; so $W_t\otimes\CC$ is a simple $M_4(\CC)$-module. Each Hodge summand
$W_t^{p,-p}$ is an $M_4(\CC)$-submodule, so $W_t\otimes\CC=W_t^{p,-p}$ for a single $p$; complex conjugation maps
$W_t^{p,-p}$ onto $W_t^{-p,p}$, so $p=0$. Thus every element of $W_t$ is a Hodge class in
$\Hom(H_1(\mathcal{X}_t,\QQ),H_1(\mathcal{Y}_t,\QQ))$, i.e.\ an element of $\Hom(\mathcal{X}_t,\mathcal{Y}_t)\otimes\QQ$
(Riemann). In particular $w_0$ is, at every $t\in T$, a rational multiple of an isogeny
$\mathcal{A}_{f_x(t)}\to\mathcal{A}_{f_y(t)}$.

\emph{Step 4: a dimension count.} Choose a small ball $\Delta\subseteq U(\CC)$ over which $T$ and $Y_U$ are trivial,
and a lift $\Delta\to T$. The sheets give holomorphic maps $\xi,\eta\colon\Delta\to M(\CC)$ with $\xi\neq\eta$
pointwise and $\xi(P'),\eta(P')\in P'$. Let $\Omega,\Omega'\subseteq M(\CC)$ be simply connected neighbourhoods of
$\xi(\Delta)$ and $\eta(\Delta)$ (shrink $\Delta$). Parallel transport of $w_0$ defines, for $(u,v)\in\Omega\times
\Omega'$, an isomorphism $w_{u,v}\colon V_u\to V_v$, and by Step~3 the map $\Phi=(\xi,\eta)\colon\Delta\to\Omega\times
\Omega'$ takes values in
\[C=\{(u,v)\in\Omega\times\Omega':w_{u,v}\ \text{is a morphism of Hodge structures}\}.\]
Since the Hodge filtrations vary holomorphically, $C$ is a closed analytic subset. For each $u$ there is at most one
$v$ with $(u,v)\in C$: if $(u,v_1),(u,v_2)\in C$, then $w_{u,v_2}\circ w_{u,v_1}^{-1}\colon V_{v_1}\to V_{v_2}$ is
parallel transport in $\Omega'$, which preserves the integral lattice, the polarization, the action of $\OO$ and the
level structure; being a morphism of Hodge structures, it is induced by an isomorphism of quadruples, and (M1) gives
$v_1=v_2$. So $C\to\Omega$ has finite fibres and $\dim C\leq d$. Let $r$ be the generic rank of $\Phi$. By the rank
theorem the image of a neighbourhood of a generic point is an $r$-dimensional submanifold contained in $C$, so
$r\leq d$, and the fibres of $\Phi$ there have dimension $n_\Grass-r\geq n_\Grass-d$. But a fibre $\Phi^{-1}(u,v)$
with $u\neq v$ lies in $\{P'\in\Grass(\CC):u,v\in P'\}$, which has codimension $2d$ (the codimension-$d$ subspaces
containing a fixed line). Since $d\geq1$, $n_\Grass-2d<n_\Grass-d$: a contradiction.
\end{proof}

\paragraph{Specialisation.} Let $\mathcal{T}_\ell=\pi_*\mathrm{pr}_M^*T_\ell(\mathcal{A})$, a lisse $\ZZ_\ell$-sheaf
on $U$. Let $\mathcal{W}$ be a finitely generated free $\ZZ_\ell$-module with a continuous action of $G_\QQ$ (possibly $0$),
viewed as a lisse sheaf on $U$ through $\pi_1^{\mathrm{et}}(U)\to G_\QQ$. For $P\in U(\QQ)$ take the base point
$\bar P$ over $P$ and let $\rho\colon\pi_1^{\mathrm{et}}(U,\bar P)\to GL(\mathcal{T}_{\ell,\bar P}\oplus\mathcal{W})$.

\begin{proposition}\label{C:p:endgame}
Let $P\in U(\QQ)$ with $\rho(s_P(G_\QQ))=\rho(\pi_1^{\mathrm{et}}(U,\bar P))$. Then $P\cap M=\operatorname{Spec}F$
for a number field $F$ of degree $e$. Let $A$ be the fibre of $\mathcal{A}$ at this $F$-point, with its $\OO$-action.
Then $A$ satisfies (a) and (b) of Theorem~\ref{C:t:arith} (with $i=i'$), and for every finite extension $L/\QQ$ and
every embedding $\alpha\colon F\to\Qbar$, $\Hom_{G_L}(V_\ell(A^\alpha),\mathcal{W}\otimes\QQ_\ell)=0$ and
$\Hom_{G_L}(\mathcal{W}\otimes\QQ_\ell,V_\ell(A^\alpha))=0$.
\end{proposition}

\begin{proof}
The permutation action on the geometric fibre $Y_{U,\bar P}$ can be read off from $\rho$ (an element maps the block
$T_\ell(\mathcal{A}_x)$ onto $T_\ell(\mathcal{A}_{gx})$). Since $\pi_1^{\mathrm{et}}(U)$ is transitive, so is $G_\QQ$;
hence $Y_{U,P}=P\cap M$ is a single closed point $\operatorname{Spec}F$ with $[F:\QQ]=e$, its geometric points are the
embeddings $\alpha\colon F\to\Qbar$, and $\mathcal{T}_{\ell,\bar P}=\bigoplus_\alpha T_\ell(A^\alpha)$ with $G_\QQ$
acting through its action on $\Qbar$-points.

By (C), the image of the geometric fundamental group $\pi_1^{\mathrm{et}}(U_{\Qbar},\bar P)$ acts trivially on
$\mathcal{W}$, and on $\mathcal{T}_{\ell,\bar P}$ through the $\ell$-adic closure of $\rho_B(\pi_1(U(\CC),P))$; its
Zariski closure is $(H\otimes\QQ_\ell)\times\{1\}$. Let $L\supseteq\QQ$ be finite. Then $\rho(s_P(G_L))$ has finite index
in $\rho(s_P(G_\QQ))=\rho(\pi_1^{\mathrm{et}}(U))$, so its Zariski closure contains the identity component of
$\Zar\rho(\pi_1^{\mathrm{et}}(U))$, which contains $H^0\otimes\QQ_\ell\times\{1\}$.

Enlarge $L$ so that it contains the Galois closure of $F$ and all homomorphisms between the $A^\alpha$ are defined over
$L$. For $\alpha\neq\beta$ the blocks of $\alpha,\beta$ correspond to distinct points $x\neq y$ of $P\cap M(\CC)$, and
\[\Hom_{\Qbar}(A^\alpha,A^\beta)\otimes\QQ_\ell\hookrightarrow\Hom_{G_L}(V_\ell A^\alpha,V_\ell A^\beta)\subseteq
\Hom_{H^0}(V_x,V_y)\otimes\QQ_\ell=0\]
by the injectivity of $\Hom\otimes\QQ_\ell\to\Hom(V_\ell,V_\ell)$ \cite{Mumford70} and
Proposition~\ref{C:p:key}. Likewise $\End_{\Qbar}(A^\alpha)\otimes\QQ_\ell\subseteq\End_{H^0}(V_x)\otimes\QQ_\ell=
B\otimes\QQ_\ell$ (Lemma~\ref{C:l:blocks}); as $\OO$ acts, $\End^0_{\Qbar}(A^\alpha)=B$, and $\End_{\Qbar}(A^\alpha)$
is an order of $B$ containing the maximal order $\OO$, hence equal to it. Since $\OO$ acts over $F$,
$\End_F(A)=\OO$. Finally $H^0\times1$ acts on $V_x\otimes\QQ_\ell$ through $G_x\otimes\QQ_\ell$ and trivially on
$\mathcal{W}\otimes\QQ_\ell$, so both $\Hom$ spaces of the last assertion lie in
$\Hom_{H^0}(V_x,\QQ)\otimes\Hom(\QQ,\mathcal{W}\otimes\QQ_\ell)$, resp.\ its dual analogue (invariants of the
$\QQ$-group $H^0$ commute with extension of scalars). Since $V_x$ is an irreducible non-trivial $H^0$-module over
$\QQ$ (Lemma~\ref{C:l:blocks}), $\Hom_{H^0}(V_x,\QQ)=\Hom_{H^0}(\QQ,V_x)=0$. (Over $\QQ_\ell$ the module
$V_x\otimes\QQ_\ell$ may be reducible, since $B\otimes\QQ_\ell$ may split; this is not used.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:arith}]
We construct $A_1,A_2,\dots$ inductively. Suppose that the varieties $A_{i'}/F_{i'}$ for $i'<i$ have been found, and put
$\mathcal{W}=\bigoplus_{i'<i}T_\ell(\Res_{F_{i'}/\QQ}A_{i'})$, a $G_\QQ$-module whose restriction to $G_L$, for $L$
containing the Galois closures of the $F_{i'}$, is $\bigoplus_{i',\beta}T_\ell(A_{i'}^\beta)$ ($\mathcal{W}=0$ for
$i=1$). The variety $U$ is open in the rational variety $\Grass$, so Lemma~\ref{C:l:hit} applied to $\rho$ gives
$P\in U(\QQ)$ as in Proposition~\ref{C:p:endgame}; let $F_i=F$ and $A_i=A$. Then (a) and (b) hold for $i=i'$, and for
$i'<i$ the last assertion of Proposition~\ref{C:p:endgame}, with $L$ so large that all homomorphisms between the
varieties $A_{i}^\alpha$, $A_{i'}^\beta$ are defined over $L$, gives
\[\Hom_{\Qbar}(A_i^\alpha,A_{i'}^\beta)\otimes\QQ_\ell\hookrightarrow\Hom_{G_L}(V_\ell A_i^\alpha,V_\ell A_{i'}^\beta)
=0\]
and the same in the other direction. All $F_i$ have degree $e$.
\end{proof}

\begin{remark}\label{C:r:repairs}\label{C:r:hecke}
The sheets of $\pi$ lie on all components $S_c$ of $M_\CC$, while monodromy is computed only on $S_1$; this is why
Lemma~\ref{C:l:transport} is needed. Step~4 uses neither very general linear sections nor finiteness of Hecke
correspondences, which is why Proposition~\ref{C:p:key} holds for every $P\in U(\CC)$: a non-zero flat isogeny over a
ball of linear sections would make the pairs of sheet points vary in a set of dimension $\le d$, while they visibly
move in dimension $2d$.
\end{remark}
\subsection{A second proof of the key step, and complements}\label{C:ss:second}

The only Hodge-theoretic input of Proposition~\ref{C:p:key} is Steps~2--3: every flat $H^0$-equivariant map
$V_x\to V_y$ is a Hodge class. Here is an independent proof of this, through Mumford--Tate groups. It uses the
$\QQ$-simplicity of Lemma~\ref{C:l:transport}(c), which the first proof did not need.

\begin{proposition}\label{C:p:andre}
In the situation of Step~1 of the proof of Proposition~\ref{C:p:key}, every $w\in W$ is a Hodge class in
$\Hom(H_1(\mathcal{X}_t,\QQ),H_1(\mathcal{Y}_t,\QQ))$ for every $t\in T$.
\end{proposition}

\begin{proof}
Let $\mathbb{U}=H_1(\mathcal{X},\QQ)\oplus H_1(\mathcal{Y},\QQ)$, a polarizable variation of Hodge structure on the
smooth connected variety $T$. Its local system is semisimple, since it is a direct factor of the higher direct images of a
proper smooth morphism \cite[Proposition~4.2.5(iii) and Théorème~4.2.6]{Deligne71}; so $\mathbb{U}$ is a polarizable
semisimple variation over an algebraic base, hence good in the sense of Steenbrink--Zucker \cite[\S4, p.~9, class~(1)]{Andre92}.
Let $H'\subseteq G_x\times G_y$ be its connected monodromy group, the image of $H^0$;
it projects onto $G_x$ and onto $G_y$ (Lemma~\ref{C:l:blocks}). For $t\in T$ let $MT_t$ be the Mumford--Tate group of
$\mathbb{U}_t$ and $N_t$ its derived group. André's normality theorem \cite[\S5, Theorem~1]{Andre92} (for a
graded-polarizable good variation of mixed Hodge structure over a smooth connected algebraic variety) states that $H'$
is a normal subgroup of $N_t$ for every $t$ in the set $\mathring{T}$ of \cite[Lemma~4]{Andre92}: the complement of
the countable union of those projections of Hodge loci of flat tensors that are not all of $T$, a meagre set, so that
$\mathring{T}$ is dense. Fix $t\in\mathring{T}$.

(i) \emph{$N_t\subseteq G_x\times G_y$, with surjective projections.} The projection $p_x(N_t)$ is connected and
semisimple, normalises $p_x(H')=G_x$, and commutes with $B$ (endomorphisms are Hodge). Since $G_x$ is semisimple, the
identity component of its normaliser in $GL(V_x)$ is $G_x\cdot C(G_x)$, where the centraliser $C(G_x)$ is the unit
group of the commutant $B$ (Lemma~\ref{C:l:transport}(b)). An element $gb$ ($g\in G_x$, $b\in B^\times$) commuting with
$B$ has $b$ central, i.e.\ $b\in\QQ^\times$. So $p_x(N_t)\subseteq G_x\cdot\mathbb{G}_m$, and being semisimple,
$p_x(N_t)\subseteq G_x$; as $G_x=p_x(H')\subseteq p_x(N_t)$, equality holds. Likewise for $y$.

(ii) \emph{Goursat.} Let $\mathfrak{h}=\Lie H'$ and $\mathfrak{n}=\Lie N_t$, subalgebras of
$\mathfrak{g}_x\times\mathfrak{g}_y$ projecting onto both factors, which are simple by Lemma~\ref{C:l:transport}(c).
For such a subalgebra $\mathfrak{s}$, $\mathfrak{s}\cap(\mathfrak{g}_x\times0)$ is an ideal of $\mathfrak{g}_x$; so
$\mathfrak{s}$ is either the product or the graph of an isomorphism $\mathfrak{g}_x\cong\mathfrak{g}_y$. If
$\mathfrak{h}$ were the product, then $H'=G_x\times G_y$, and $G_x\times1$ acts irreducibly and non-trivially on $V_x$
and trivially on $V_y$, so $W=\Hom_{H'}(V_x,V_y)=0$; hence $\mathfrak{h}$ is a graph. It is an ideal of $\mathfrak{n}$.
The ideals of $\mathfrak{g}_x\times\mathfrak{g}_y$ are $0$, the two factors and the product; a graph is none of them,
so $\mathfrak{n}$ is not the product. Thus $\mathfrak{n}$ is a graph containing the graph $\mathfrak{h}$, they have the
same dimension, and $N_t=H'$.

(iii) \emph{The centre.} $MT_t$ is reductive, $MT_t=Z\cdot N_t$ with $Z$ its connected centre. As in (i), $p_x(Z)$
commutes with $G_x$ and with $B$, so $p_x(Z)\subseteq\mathbb{G}_m$; likewise for $y$, so $Z$ consists of pairs of
scalars $(a,b)$. The character $\psi=\det_{V_x}/\det_{V_y}$ is trivial on the Deligne torus (both $V_x$ and $V_y$ have
Hodge numbers $h^{-1,0}=h^{0,-1}=4$), hence on $MT_t$; on $Z$ it is $(a,b)\mapsto(a/b)^8$, so the connected group $Z$
lies in the diagonal and acts trivially on $\Hom(V_x,V_y)$. Therefore the Hodge classes in $\Hom(V_{x},V_{y})$
(weight $0$) are the $MT_t$-invariants, which are the $N_t=H'$-invariants, i.e.\ $W$.

So every $w\in W$ is a Hodge class at every $t\in\mathring{T}$. The locus where a flat section is of type $(0,0)$ is
a closed analytic subset of $T$; containing a dense set, it is all of $T$.
\end{proof}

With Proposition~\ref{C:p:andre} in place of Steps~2--3, Step~4 and the rest of Subsection~\ref{C:ss:proof} apply
unchanged. The two proofs share only the moduli input (M1)--(M2), Borel density, the comparison theorems and
Lemma~\ref{C:l:hit}.

\begin{remark}[other orders and other quaternion algebras]\label{C:r:orders}
Let $B$ be any definite quaternion algebra over $\QQ$, $\Lambda\subset B$ any order, and use the family of
Section~\ref{s:mechanism} with lattice $\Lambda^2$ and $T=\operatorname{diag}(t_1,t_2)$, $\nrd(t_1)\nrd(t_2)\notin
\QQ^{\times2}$ (always possible). The proof goes through verbatim, except for the last step of the computation of
$\End_{\Qbar}(A^\alpha)$: there $\End^0_{\Qbar}(A^\alpha)=B$ as before, and $\End_{\Qbar}(A^\alpha)$ does not depend on
$\alpha$ (conjugation by an element of $\mathrm{Aut}(\Qbar)$ fixes the $\Lambda$-action, which is defined over $F$); choosing $\alpha$ whose point lies on $S_1$, where $H_1\cong\Lambda^2$ as left $\Lambda$-modules, gives
$\End_{\Qbar}(A^\alpha)=\{b\in B:b\Lambda^2\subseteq\Lambda^2\}=\Lambda$. Hence Theorem~\ref{C:t:arith},
Proposition~\ref{C:p:weil} and Corollary~\ref{C:c:poly} hold for $(B,\Lambda)$ in place of $(B,\OO)$. If $\Lambda$ is
not Hermite and $P$ is a right $\Lambda$-module with $P\oplus\Lambda\cong\Lambda^2$ and $P\not\cong\Lambda$, the mechanism
theorem of Section~\ref{s:mechanism} gives a non-zero square-zero $[P\otimes_\Lambda R]-[R]$ in $\KVar{k}$ for every
field $k$ of characteristic~$0$.
\end{remark}

\begin{remark}[what is not explicit]\label{C:r:explicit}
The field $F$, the fourfold $A$ and the integer $e$ are not explicit. Masser's theorem \cite{Masser96} bounds the
exceptional points for the endomorphism ring of a specialisation, but says nothing about homomorphisms between
conjugates, which is what Weil restriction needs.
\end{remark}

\begin{question}\label{C:q:bound}
Is there an abelian fourfold $A$ over an imaginary quadratic field $F$ with $\End_{\Qbar}(A)=\OO$ and
$\Hom_{\Qbar}(A,A^c)=0$, $c$ the non-trivial automorphism? By Proposition~\ref{C:p:weil} every field of
characteristic~$0$ would then carry a witness of dimension $\le8$, which is optimal in general because of real closed
fields (Remark~\ref{C:r:real}). More generally, what is the least degree $[F:\QQ]$ in Theorem~\ref{C:t:arith}?
\end{question}

\begin{question}\label{C:q:mindim}
What is the least dimension $d(k)$ of a witness (Section~\ref{s:fields}) over an arbitrary field $k$ of
characteristic~$0$? By Theorems~\ref{B:t:mindim} and~\ref{C:t:main}, $2\le d(k)\le4[kF:k]$; compare
Question~\ref{B:q:mindim}.
\end{question}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\Alb}{\operatorname{Alb}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\SF}{\operatorname{SF}_1}
\providecommand{\LF}{\operatorname{LF}}
\providecommand{\add}{\operatorname{add}}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\GL}{\mathrm{GL}}

\section{The abelian part of the nilradical}\label{s:nilradical}

Sections~\ref{s:mechanism}--\ref{s:allfields} produce nilpotents of $\KVar{k}$ of the form $x_P=[P\otimes_\Lambda
A]-[A]$. This section asks how much of the nilradical arises in this way, and answers the question completely for
the subring generated by abelian varieties. Every nilpotent difference $[A]-[B]$ of two abelian varieties is such
a Serre twist, over every field, with no Hodge theory; the twisting modules are exactly the stably free modules
of rank one over $\End_k(A)$; the powers of the nilradical of $\ZZ[\AV_k]$ decrease strictly and intersect in
$0$; over an algebraically closed field the Albanese measure retracts $\KVar{k}$ onto the monoid ring of
abelian varieties, so this ``abelian part'' is a direct summand of the nilradical; and an abelian variety cannot be
cut and pasted into a nilpotent relation with a connected smooth projective variety that is not itself abelian.
As by-products the unit group of $\KVar{k}$ is not finitely generated, and $\KVar{k}$ contains square-zero ideals
of full rank. The point is that the construction of Section~\ref{s:mechanism} is not one example among many: on
abelian varieties it is the only source of nilpotents.

Conventions are those of Section~\ref{s:prelim}: modules over orders are right modules, $\End_k(A)$ acts on the
left, $A_P=P\otimes_\Lambda A$ is the Serre tensor construction, $A\,\rho\,B$ means $A\times A\cong A\times
B\cong B\times B$, and $\sbm\colon\KVar{k}\to\ZZ^{(\SB_k)}$ is the stable-birational homomorphism. For an order
$\Lambda$ we write $\SF(\Lambda)$ for the set of isomorphism classes of right $\Lambda$-modules $P$ with
$P\oplus\Lambda\cong\Lambda^2$ (stably free of rank one), $\add(A)$ for the abelian varieties that are direct
factors of some $A^n$, and $\iota\colon\ZZ[\AV_k]\to\KVar{k}$ for the natural ring homomorphism, which is
injective in characteristic~$0$ (Proposition~\ref{A:p:avsub}). A \emph{definite factor} of an abelian variety $Y$ over
$k$ is a $k$-simple isogeny factor $S$ of $Y$ with $\End^0_k(S)$ a totally definite quaternion algebra over a
totally real field; $\tau(Y)$ is the number of isogeny classes of definite factors that occur in $Y$ with
multiplicity exactly one.

\subsection{Main results}\label{D:ss:main}

\begin{theorem}[classification]\label{D:t:class}
Let $k$ be any field, $A,B$ abelian varieties over $k$ and $\Lambda=\End_k(A)$. The following are equivalent:
\begin{enumerate}
\item[(1)] $[A]-[B]$ is nilpotent in $\ZZ[\AV_k]$;
\item[(2)] $A\times A\cong A\times B$;
\item[(3)] $A\,\rho\,B$;
\item[(4)] $B\cong P\otimes_\Lambda A$ for some $P\in\SF(\Lambda)$;
\item[(5)] $B\cong P\otimes_\Lambda A$ for a locally free right $\Lambda$-module $P$ of rank one whose class in
  the locally free class group $\Cl(\Lambda)$ is trivial.
\end{enumerate}
If they hold, then $([A]-[B])^2=0$ and one may take $P=\Hom_k(A,B)$. The map $P\mapsto P\otimes_\Lambda A$ is a
bijection from $\SF(\Lambda)$ onto the $\rho$-class of $A$. If $\operatorname{char}k=0$, (1)--(5) are also
equivalent to
\begin{enumerate}
\item[(6)] $[A]-[B]$ is nilpotent in $\KVar{k}$.
\end{enumerate}
\end{theorem}

Consequently (Corollary~\ref{D:c:nilAV}) $\Nil(\ZZ[\AV_k])$ is spanned by the square-zero differences $[B]-[A]$,
$B\,\rho\,A$, and $\ZZ[\AV_k]$ is reduced if and only if every $\End_k(A)$ is Hermite. By Theorem~\ref{D:t:endo}
only definite factors of multiplicity one contribute, and for $\End_k(A)$ a maximal order of a definite quaternion
algebra over $\QQ$ the $\rho$-class of $A$ has exactly $h(\OO)$ members.

\begin{theorem}[the Nil-power filtration]\label{D:t:filt}
Let $k$ be any field and $N=\Nil(\ZZ[\AV_k])$.
\begin{enumerate}
\item[(a)] For every $m\geq1$, $N^m$ is contained in the span $F_m$ of the classes $[Y]$ with $\tau(Y)\geq m$. In
  particular $\bigcap_m N^m=0$.
\item[(b)] Every $f\in N$ satisfies $f^{t+1}=0$, where $t$ is the number of isogeny classes of definite factors of
  multiplicity one in members of the support of $f$. The bound is attained.
\item[(c)] If $\operatorname{char}k=0$, then $N^n\neq N^{n+1}$ for every $n\geq1$.
\item[(d)] If $k$ is algebraically closed of characteristic~$0$, or more generally $k\supseteq\Qbar$, then
  $\Nil(\KVar{k})^n\neq\Nil(\KVar{k})^{n+1}$ for every $n\geq1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Albanese retraction]\label{D:t:alb}
Let $k$ be algebraically closed of characteristic~$0$, and let $\psi\colon\KVar{k}\to\ZZ[\AV_k]$ be the
Albanese ring homomorphism, $\psi[X]=[\Alb X]$ for $X$ smooth projective connected (Poonen, Joshi;
Proposition~\ref{D:p:alb}). Then $\psi\circ\iota=\mathrm{id}$, $\psi(\LL)=0$, and
\[\psi\bigl(\Nil\KVar{k}\bigr)=\Nil\ZZ[\AV_k],\]
\[\Nil\KVar{k}=\iota\bigl(\Nil\ZZ[\AV_k]\bigr)\oplus\bigl(\Nil\KVar{k}\cap\ker\psi\bigr),\]
and both summands are non-zero.
\end{theorem}

\begin{theorem}[rigidity]\label{D:t:rigid}
Let $k$ be algebraically closed of characteristic~$0$.
\begin{enumerate}
\item[(a)] Let $A$ be an abelian variety and $Y$ a connected smooth projective variety. Then $[A]-[Y]$ is
  nilpotent in $\KVar{k}$ if and only if $Y$ is an abelian variety with $A\times A\cong A\times Y$. In
  particular, if $\dim A\leq3$ or $\dim Y\leq 3$, then $[A]-[Y]$ is nilpotent only if $Y\cong A$.
\item[(b)] The subgroup of $\KVar{k}$ generated by the classes of varieties of dimension at most one contains no
  non-zero nilpotent. In particular $[C]-[C']$ is nilpotent for smooth projective curves only if $C\cong C'$.
\end{enumerate}
\end{theorem}

For surfaces see Proposition~\ref{D:p:surfaces} (uniruled surfaces and surfaces birational to abelian surfaces;
the general case is open).

\begin{theorem}[square-zero ideals and units]\label{D:t:units}
Let $k$ be a field of characteristic~$0$ and $x=[A_P]-[A]\neq0$ with $A$ a $k$-simple abelian variety and
$P\in\SF(\End_kA)$ (such $x$ exist for every $k$, Theorem~\ref{C:t:main}).
\begin{enumerate}
\item[(a)] $x\cdot\KVar{k}$ is a square-zero ideal whose rank as an abelian group is $|k|$, the rank of
  $\KVar{k}$.
\item[(b)] $1+x\cdot\KVar{k}$ is a subgroup of $\KVar{k}^\times$ isomorphic to $(x\cdot\KVar{k},+)$. Hence
  $\KVar{k}^\times\supseteq\{\pm1\}\times\ZZ^{(|k|)}$; in particular it is not finitely generated.
\item[(c)] $\ZZ[\AV_k]^\times=\pm\bigl(1+\Nil\ZZ[\AV_k]\bigr)$. If $k$ is algebraically closed, $\psi$ maps
  $\KVar{k}^\times$ onto $\ZZ[\AV_k]^\times$, split by $\iota$.
\item[(d)] The torsion subgroup of $\KVar{k}$ lies in $\LL\cdot\KVar{k}$, and for $k$ algebraically closed also in
  $\ker\psi$; every non-zero element of $\iota(\Nil\ZZ[\AV_k])$ has infinite additive order.
\end{enumerate}
\end{theorem}

Theorem~\ref{D:t:units}(a) gives rank $2^{\aleph_0}$ for $k=\CC$ and $\aleph_0$ for countable $k$; over every
field of characteristic~$0$ the nilradical has infinite rank.

\paragraph{Organisation.} \S\ref{D:ss:monoid}: monoid rings; \S\ref{D:ss:class}: locally free modules and
Theorem~\ref{D:t:class}; \S\ref{D:ss:endo}: endomorphism rings; \S\ref{D:ss:absorb}: absorption and
Theorem~\ref{D:t:filt}; \S\ref{D:ss:alb}: the Albanese retraction; \S\ref{D:ss:rigid}: rigidity;
\S\ref{D:ss:units}: units; \S\ref{D:ss:questions}: questions.

\paragraph{Prior art.} The reducedness criterion for monoid rings (Proposition~\ref{D:p:monoid}) is classical in
substance (Hewitt--Zuckerman \cite{HewittZuckerman56}, Parker--Gilmer \cite{ParkerGilmer75}, Gilmer's book
\cite{Gilmer84}); its semigroup input, that a separative commutative semigroup is a semilattice of cancellative
archimedean components, is in Petrich \cite[Proposition~1, Theorems~2--3]{Petrich64}, who credits Hewitt--Zuckerman
and Tamura--Kimura. We include a short self-contained proof. Ekedahl
\cite[Proposition~3.6]{Ekedahl09} proved that $A\times C\cong B\times C$ forces $B\cong I\otimes_{\End A}A$ with
$I$ locally free of rank one, using the Tate conjecture for homomorphisms over finitely generated fields
(Faltings); Lemma~\ref{D:l:genus} gives
an elementary proof over every field. Jacobinski's cancellation theorem \cite[Theorem~4.1]{Jacobinski68}, and the description
of locally free modules by reduced norms due to Fröhlich and Swan \cite{Frohlich75,Swan80}, are the arithmetic
input; the absorption lemma is a form of Jacobinski's argument. The Albanese ring homomorphism over an
algebraically closed field of characteristic~$0$ is implicit in Poonen \cite[\S4]{Poonen02} (as the composite
$\KVar{k}\to\ZZ[\SB_k]\to\ZZ[\AV_k]$) and is stated by Joshi \cite[Theorem~2.2.1]{Joshi18}; that it has the
natural section $\iota$ is observed by Bot, Cangini and van Santen \cite{BCvS25} for the blow-up ring in positive
characteristic. The resulting decomposition of the nilradical in Theorem~\ref{D:t:alb} is, as far as we know, new.
We are not aware of earlier results on the units of $\KVar{k}$ (Theorem~\ref{D:t:units}(b),(c)). For the
\emph{equality} $[X]=[Y]$ over an algebraically closed field of characteristic~$0$, Liu and Sebag
\cite{LiuSebag10} proved piecewise isomorphism for $\dim X\leq1$ (Propositions~5,~6), smooth projective surfaces
(Theorem~4) and varieties with finitely many rational curves (Theorem~5), and birational cancellation results
(Theorem~2, Corollary~1, Lemma~9) that we use in \S\ref{D:ss:rigid}. Theorem~\ref{D:t:rigid} and
Proposition~\ref{D:p:surfaces} concern the weaker hypothesis that $[X]-[Y]$ is nilpotent.

\subsection{Nilradicals of monoid rings}\label{D:ss:monoid}

Let $M$ be a commutative monoid, written additively; we write the basis element of $s\in M$ in $\ZZ[M]$ as $s$.
$M$ is \emph{separative} if $2s=s+t=2t$ implies $s=t$.

\begin{proposition}[classical]\label{D:p:monoid}
$\ZZ[M]$ is reduced if and only if $M$ is separative. In particular the group ring $\ZZ[G]$ of an abelian group $G$
is reduced.
\end{proposition}

\begin{proof}
If $2s=s+t=2t$ and $s\neq t$, then $(s-t)^2=0\neq s-t$. Conversely let $M$ be separative; as
$\ZZ[M]\subseteq\QQ[M]$, it suffices to show that $\QQ[M]$ is reduced.

\emph{Archimedean components.} Write $a\mid b$ if $b\in a+M$, and $a\sim b$ if $a\mid nb$ and $b\mid na$ for some
$n\geq1$. This is an equivalence relation (if $nb=a+u$ and $mc=b+w$ then $nmc=a+u+nw$) compatible with addition
(if $nb=a+u$ then $n(b+c)=(a+c)+u+(n-1)c$), and $a\sim2a$. So $Y=M/{\sim}$ is a semilattice; for
$\alpha,\beta\in Y$ put $\beta\geq\alpha$ if $\alpha+\beta=\alpha$. Each class $M_\alpha$ is closed under addition.

\emph{Claim: if $M$ is separative, each $M_\alpha$ is cancellative} (\cite[Proposition~1, Theorem~2]{Petrich64}). Let $a,b,c\in M_\alpha$ with $a+c=b+c$.
Choose $n\geq1$ with $na=c+u$ and $nb=c+v$. Then $a+na=a+c+u=b+c+u=b+na$, and symmetrically. Let
$(1_m)$ be the relation $(m+1)a=b+ma$ and $(2_m)$ the relation $(m+1)b=a+mb$. Relation $(1_m)$ implies $(1_{m'})$
for $m'\geq m$, i.e.\ in any sum with at least $m+1$ copies of $a$ one copy may be replaced by $b$. Suppose
$(1_m)$, $(2_m)$ hold with $m\geq2$, and put $P=ma$, $Q=(m-1)a+b$. Then $P+Q=(2m-1)a+b=2P$ (replace one of the
$2m$ copies of $a$ in $2P$), and $2Q=(2m-2)a+2b=P+Q$ (replace one of the $2m-1\geq m+1$ copies of $a$ in $P+Q$).
Separativity gives $P=Q$, which is $(1_{m-1})$; symmetrically $(2_{m-1})$. Descending to $m=1$ we get
$2a=a+b=2b$, hence $a=b$. Let $G_\alpha$ be the group of differences of $M_\alpha$.

\emph{Filters.} Let $0\neq f\in\QQ[M]$ be nilpotent. Among the finitely many components meeting the support of $f$
choose $\alpha$ maximal for $\geq$, and put $F_\alpha=\bigcup_{\beta\geq\alpha}M_\beta$. If $\sigma,\tau$ are the
components of $s,t$, then $s+t\in F_\alpha$ if and only if $s,t\in F_\alpha$: if $\alpha+\sigma+\tau=\alpha$ then
$\alpha+\sigma=(\alpha+\sigma+\tau)+\sigma=\alpha$. Hence $\QQ[M]\to\QQ[F_\alpha]$, killing the basis elements
outside $F_\alpha$, is a ring homomorphism (note $0\in F_\alpha$). By maximality the image of $f$ is its
$M_\alpha$-part $f_\alpha\neq0$, which is nilpotent in $\QQ[M_\alpha]\subseteq\QQ[G_\alpha]$.

\emph{Group rings.} $f_\alpha$ lies in $\QQ[G_0]$ for a finitely generated subgroup $G_0\cong\ZZ^r\times F$, $F$
finite. By Maschke's theorem $\QQ[F]$ is a finite product of fields $L_i$, and
$\QQ[G_0]\cong\prod_iL_i[x_1^{\pm1},\dots,x_r^{\pm1}]$ is reduced, a contradiction.
\end{proof}

\begin{corollary}\label{D:c:monoidnil}
Let $M$ be a commutative monoid and $\rho_M=\{(s,t):s-t\text{ is nilpotent in }\ZZ[M]\}$. Then $\rho_M$ is the
least congruence on $M$ with separative quotient, and
\[\Nil\ZZ[M]=\ker\bigl(\ZZ[M]\to\ZZ[M/\rho_M]\bigr)=\bigoplus_\kappa\ZZ[\kappa]^0,\]
the sum over the $\rho_M$-classes $\kappa$ of the augmentation-zero parts; it is free abelian on
$\{s-s_\kappa\}$, for chosen $s_\kappa\in\kappa$.
\end{corollary}

\begin{proof}
$\rho_M$ is an equivalence relation because sums of nilpotents are nilpotent, and a congruence because
$(s+u)-(t+u)=u(s-t)$. If $2a\,\rho_M\,(a+b)\,\rho_M\,2b$, then $(a-b)^2=(2a-(a+b))-((a+b)-2b)$ is nilpotent, so
$a\,\rho_M\,b$; thus $M/\rho_M$ is separative and $\ZZ[M/\rho_M]$ is reduced. The kernel of $\ZZ[M]\to\ZZ[M/\rho_M]$
is spanned by the differences $s-t$ with $s\,\rho_M\,t$, which are nilpotent; and it contains every nilpotent. If
$\sim$ is a congruence with separative quotient, nilpotent differences die in the reduced ring $\ZZ[M/{\sim}]$, so
$\rho_M\subseteq{\sim}$.
\end{proof}

\begin{lemma}\label{D:l:monomial}
If $s\neq t$ and $s-t$ is nilpotent in $\ZZ[M]$, then there are $1\leq i\leq n$ with $ns=(n-i)s+it$.
\end{lemma}

\begin{proof}
If $(s-t)^n=0$, the coefficient of the basis element $ns$ in $\sum_i(-1)^i\binom ni[(n-i)s+it]$ is the sum of
$(-1)^i\binom ni$ over the $i$ with $(n-i)s+it=ns$. It contains the term $1$ for $i=0$ and vanishes, so some
$i\geq1$ occurs.
\end{proof}
\subsection{Locally free modules and the classification}\label{D:ss:class}

Let $\Lambda$ be an order in a semisimple $\QQ$-algebra $E$, with centre $Z(E)$. Put
$\hat\Lambda=\Lambda\otimes\hat\ZZ$, $\hat E=E\otimes\mathbb A_f$, and let $\nrd\colon\hat E^\times\to\hat
Z(E)^\times$ be the reduced norm. A \emph{$\Lambda$-lattice} is a finitely generated right $\Lambda$-module that
is torsion-free as an abelian group. We use three classical inputs.
\begin{enumerate}
\item[(KS)] Krull--Schmidt for finitely generated modules over $\Lambda_\ell=\Lambda\otimes\ZZ_\ell$, a ring that is
  finite over the complete local ring $\ZZ_\ell$ \cite{CurtisReiner81}.
\item[(N)] $\nrd\GL_r(E)=\nrd E^\times$ (Hasse--Schilling--Maass \cite{Reiner75}) and
  $\nrd\GL_r(\Lambda_\ell)=\nrd\Lambda_\ell^\times$, $\nrd\GL_r(E_\ell)=\nrd E_\ell^\times$, because $\Lambda_\ell$
  and $E_\ell=E\otimes\QQ_\ell$ are semilocal, so $\GL_r$ of them is generated by elementary matrices and
  $\operatorname{diag}(u,1,\dots,1)$, $u$ a unit \cite{Bass68}.
\item[(SA)] Strong approximation (Kneser, Platonov \cite{PlatonovRapinchuk94}): if $E$ satisfies the Eichler
  condition, then $\SL_1(E)\cdot W=\SL_1(\hat E)$ for every open subgroup $W\subseteq\SL_1(\hat E)$. (Indeed
  $\SL_1(E)=\prod_i\mathrm{R}_{Z_i/\QQ}\SL_{1,E_i}$ over the simple factors $E_i$ is simply connected, and a factor
  has compact real points exactly when $E_i$ is a totally definite quaternion algebra; commutative factors
  contribute the trivial group.)
\end{enumerate}
A lattice $M$ is \emph{locally free of rank $r$} if $M_\ell\cong\Lambda_\ell^r$ for all $\ell$. Such an $M$ can be
written $M=g\hat\Lambda^r\cap E^r$ with $g\in\GL_r(\hat E)$, and $M\cong g'\hat\Lambda^r\cap E^r$ if and only if
$g'\in\GL_r(E)\,g\,\GL_r(\hat\Lambda)$. The \emph{locally free class group} is
\[\Cl(\Lambda)=\nrd(\hat E^\times)\big/\bigl(\nrd(E^\times)\cdot\nrd(\hat\Lambda^\times)\bigr),\]
and by (N) the \emph{class} $[M]=\nrd(g)\in\Cl(\Lambda)$ is well defined.

\begin{proposition}[Jacobinski, Fröhlich, Swan]\label{D:p:genus}
Let $M$ be a $\Lambda$-lattice, $E_M=\End_E(M\otimes\QQ)$, $U=\operatorname{Aut}(\hat M)$, and suppose $E_M$
satisfies the Eichler condition. Then two lattices $hM$, $gM$ ($g,h\in\hat E_M^\times$, meaning $g\hat M\cap
M\otimes\QQ$) in the genus of $M$ are isomorphic if and only if $\nrd(h)\in\nrd(E_M^\times)\nrd(g)\nrd(U)$.
Consequently:
\begin{enumerate}
\item[(a)] for $r\geq2$, locally free modules of rank $r$ are classified by their class in $\Cl(\Lambda)$;
\item[(b)] the class is multiplicative under $\oplus$, and every class is the class of a locally free module of
  rank one;
\item[(c)] if $E$ satisfies the Eichler condition, locally free modules of rank one are classified by their
  class.
\end{enumerate}
\end{proposition}

\begin{proof}
Lattices $N$ with $N_\ell\cong M_\ell$ for all $\ell$ are the $g\hat M\cap M\otimes\QQ$, $g\in\hat E_M^\times$, with
isomorphism classes $E_M^\times\backslash\hat E_M^\times/U$. ``Only if'' is clear. Conversely, given
$\nrd(h)=\nrd(\gamma)\nrd(g)\nrd(u)$ with $\gamma\in E_M^\times$, $u\in U$, put $h'=\gamma^{-1}hu^{-1}$; then
$h'g^{-1}\in\SL_1(\hat E_M)$, and (SA) with $W=gUg^{-1}\cap\SL_1(\hat E_M)$ gives $h'g^{-1}=\delta gu'g^{-1}$ with
$\delta\in\SL_1(E_M)$, $u'\in U$, so $h\in E_M^\times gU$. For (a) take $M=\Lambda^r$: $E_M=M_r(E)$ satisfies the
Eichler condition since $r\geq2$, $U=\GL_r(\hat\Lambda)$, and (N) identifies the double coset of reduced norms
with $\Cl(\Lambda)$. (b): block-diagonal matrices, and $g\hat\Lambda\cap E$ for $g\in\hat E^\times$. (c): $M=\Lambda$.
For comparison: (a) contains Jacobinski's cancellation theorem \cite[Theorem~4.1]{Jacobinski68} for locally free
modules, and his formula (4$'$) gives the decomposition $X\cong\Lambda^{r-1}\oplus X_1$, $X_1$ locally free of rank
one, of every locally free $X$ of rank $r$; the description by reduced norms is due to Fröhlich and Swan
\cite{Frohlich75,Swan80}.
\end{proof}

We write $\LF(\Lambda)$ for the monoid (under $\oplus$) of isomorphism classes of locally free modules of all ranks,
including $0$. By Proposition~\ref{D:p:genus}, $X\mapsto(\operatorname{rk}X,[X])$ is a monoid homomorphism
$\LF(\Lambda)\to\{0\}\cup(\ZZ_{\geq1}\times\Cl(\Lambda))$, the target with $(r,c)+(r',c')=(r+r',cc')$.

The next lemma is the field-free replacement for the Tate-module argument of Ekedahl
\cite[Proposition~3.6]{Ekedahl09}, which uses the Tate conjecture for homomorphisms over finitely generated fields.

\begin{lemma}[Ekedahl's lemma over every field]\label{D:l:genus}
Let $A,B,C$ be abelian varieties over an arbitrary field $k$ with $A\times C\cong B\times C$. Put
$\Lambda=\End_k(A)$, $H=\Hom_k(A,B)$, $M=\Hom_k(A,C)$, right $\Lambda$-modules by precomposition. Then
\begin{enumerate}
\item[(a)] $H$ is locally free of rank one, hence projective;
\item[(b)] the evaluation map $H\otimes_\Lambda A\to B$ is an isomorphism;
\item[(c)] $\Lambda\oplus M\cong H\oplus M$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $D=A\times B\times C$ and $\Gamma=\End_k(D)$, an order in $\End^0_k(D)$. The category of abelian varieties
over $k$ is additive and idempotent complete (for $e^2=e\in\End(X)$, $X\cong\ker(1-e)\times\ker e$), so
$P=\Hom_k(D,-)$ is an equivalence from $\add(D)$ onto finitely generated projective right $\Gamma$-modules, with
$\Hom_\Gamma(P_X,P_Y)=\Hom_k(X,Y)$. From $P_A\oplus P_C\cong P_B\oplus P_C$ and (KS) we get an isomorphism
$u\colon P_A\otimes\ZZ_\ell\to P_B\otimes\ZZ_\ell$ for each $\ell$. Since Hom between finitely generated projective
modules commutes with the flat extension $\ZZ\to\ZZ_\ell$, $H\otimes\ZZ_\ell=\Hom_{\Gamma_\ell}(P_{A,\ell},P_{B,\ell})
=u\Lambda_\ell\cong\Lambda_\ell$. To see that $H$ is projective, choose a surjection $\pi\colon\Lambda^n\to H$; it
splits if and only if $\pi_*\colon\Hom_\Lambda(H,\Lambda^n)\to\Hom_\Lambda(H,H)$ is onto. This is a map of finitely
generated abelian groups which commutes with $\otimes\ZZ_\ell$ ($H$ is finitely presented over the noetherian ring
$\Lambda$), and it is onto after $\otimes\ZZ_\ell$ for all $\ell$ because $H_\ell$ is free; hence it is onto.
(b) The map $H\otimes_\Lambda P_A\to P_B$, $h\otimes p\mapsto h\circ p$, becomes $u$ after $\otimes\ZZ_\ell$, so its
kernel and cokernel are finitely generated abelian groups killed by every $\otimes\ZZ_\ell$, hence $0$; since
$H\otimes_\Lambda P_A=P(H\otimes_\Lambda A)$ (true for $H=\Lambda$, and both sides are additive), (b) follows.
(c) Apply $\Hom_k(A,-)$ to $A\times C\cong B\times C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:class}]
(4)$\Leftrightarrow$(5). If $P\oplus\Lambda\cong\Lambda^2$, then $P$ is locally free of rank one by (KS), and
$[P]=[P\oplus\Lambda]=[\Lambda^2]=1$. Conversely if $[P]=1$, then $P\oplus\Lambda$ and $\Lambda^2$ are locally free
of rank two with the same class, hence isomorphic (Proposition~\ref{D:p:genus}(a)).

(4)$\Rightarrow$(3). $P\oplus P$ is locally free of rank two with class $[P]^2=1$, so $P\oplus P\cong\Lambda^2$.
Applying the Serre tensor construction, $A\times B\cong(\Lambda\oplus P)\otimes_\Lambda A\cong A^2$ and $B\times
B\cong(P\oplus P)\otimes_\Lambda A\cong A^2$. (3)$\Rightarrow$(2) is trivial, and (3)$\Rightarrow$(1) because
$([A]-[B])^2=[A^2]-2[A\times B]+[B^2]=0$.

(2)$\Rightarrow$(4). $B$ is a direct factor of $A\times B\cong A^2$, so $B\in\add(A)$ and $B\cong P\otimes_\Lambda A$
with $P=\Hom_k(A,B)$ projective: $B\cong e(A^2)$ for an idempotent $e\in M_2(\Lambda)=\End_k(A^2)$, so
$B\cong A_{e\Lambda^2}$ (\S\ref{A:ss:serre}), and $\Hom_k(A,A_Q)\cong\Hom_\Lambda(\Lambda,Q)=Q$ for projective $Q$ by
Proposition~\ref{A:p:serre}(c). Applying $\Hom_k(A,-)$ to $A\times B\cong A\times A$ gives $\Lambda\oplus P\cong\Lambda^2$.

(1)$\Rightarrow$(5). The ring homomorphism $\ZZ[\AV_k]\to\ZZ[K(\AV_k)]$ to the group ring of the group completion
has reduced target (Proposition~\ref{D:p:monoid}), so $[A]=[B]$ in $K(\AV_k)$, i.e.\ $A\times C\cong B\times C$ for
some $C$. By Lemma~\ref{D:l:genus}, $B\cong H\otimes_\Lambda A$ with $H$ locally free of rank one. The monoid map
$V(\Lambda)\to\AV_k$, $P\mapsto P\otimes_\Lambda A$, from finitely generated projective modules is injective
(full faithfulness), so $\ZZ[V(\Lambda)]\to\ZZ[\AV_k]$ is injective and $\Lambda-H$ is nilpotent in
$\ZZ[V(\Lambda)]$, hence in its subring $\ZZ[\LF(\Lambda)]$. The homomorphism $(\operatorname{rk},[\,\cdot\,])$
induces a ring homomorphism $\ZZ[\LF(\Lambda)]\to\ZZ[\Cl(\Lambda)][t]$, whose target is reduced; it sends
$\Lambda-H$ to $t(1-[H])$, which is therefore $0$. So $[H]=1$.

The equivalences being proved, $P\cong\Hom_k(A,P\otimes_\Lambda A)$, and $P\otimes A\cong P'\otimes A$ if and only
if $P\cong P'$, which gives the bijection $\SF(\Lambda)\to\rho$-class of $A$.

(1)$\Leftrightarrow$(6) for $\operatorname{char}k=0$: $\iota$ is an injective ring homomorphism (Section~\ref{s:prelim}),
and an element of a subring is nilpotent in the subring if and only if it is nilpotent in the ring.
\end{proof}

\begin{corollary}\label{D:c:nilAV}
Let $k$ be any field. The relation $\rho$ is the least separative congruence on $\AV_k$, each $\rho$-class
$\kappa$ satisfies $I_\kappa^2=0$ for $I_\kappa=\ZZ[\kappa]^0$, and
$\Nil\ZZ[\AV_k]=\bigoplus_\kappa I_\kappa$ is free abelian on the differences $[B]-[A_\kappa]$. Every nilpotent of
$\ZZ[\AV_k]$ is a sum of square-zero elements, and $\ZZ[\AV_k]$ is reduced if and only if $\End_k(A)$ is Hermite
for every abelian variety $A$ over $k$. If $\operatorname{char}k=0$, $\ZZ[\AV_k]$ is not reduced.
\end{corollary}

\begin{proof}
By Theorem~\ref{D:t:class}, $\rho=\rho_{\AV_k}$, so Corollary~\ref{D:c:monoidnil} applies. For $B,B',C,C'\in\kappa$
all four products $B\times C,\dots$ are isomorphic to $A_\kappa^2$, so $I_\kappa^2=0$. The Hermite criterion is the
bijection $\SF(\Lambda)\leftrightarrow\rho$-class. In characteristic~$0$ non-Hermite endomorphism rings occur over
every field (Theorem~\ref{C:t:main}).
\end{proof}

\begin{remark}[weaker relations]\label{D:r:weaker}
Condition (2) is not visibly symmetric but forces $B^2\cong A^2$. The relation $A^n\cong B^n$ is strictly weaker:
Poonen's surfaces with $\End=\ZZ[\sqrt{10}]$ satisfy $A^2\cong A_I^2$ with $A_I\not\cong A$
\cite[Lemma~3]{Poonen02}, but $\ZZ[\sqrt{10}]$ is commutative, hence Hermite (take determinants:
$\wedge^2(P\oplus R)\cong P$), so $[A]-[A_I]$ is not nilpotent. So is stable isomorphism $A\times C\cong B\times
C$: Proposition~\ref{D:p:genus} with $M=\ZZ[3i]\oplus\ZZ[i]$ shows that $\CC/\ZZ[3i]$ and $\CC/\mathfrak a$, for
$\mathfrak a$ a non-principal invertible $\ZZ[3i]$-ideal, become isomorphic after multiplying by $\CC/\ZZ[i]$.
\end{remark}

\subsection{Which endomorphism rings give nilpotents}\label{D:ss:endo}

\begin{theorem}\label{D:t:endo}
Let $A$ be an abelian variety over a field $k$, $\Lambda=\End_k(A)$, $E=\Lambda\otimes\QQ$.
\begin{enumerate}
\item[(a)] The $\rho$-class of $A$ is non-trivial if and only if $\Lambda$ is not Hermite. In that case $E$
  violates the Eichler condition, i.e.\ $A$ has a definite factor of multiplicity one.
\item[(b)] If $A\cong\prod_{i=1}^rA_i$ with $\Hom_k(A_i,A_j)=0$ for $i\neq j$, then the $\rho$-class of $A$ is
  $\{\prod_iB_i: B_i\,\rho\,A_i\}$, of cardinality $\prod_i\#\SF(\End_kA_i)$; a factor $A_i$ with
  $\End^0_k(A_i)\cong M_{n_i}(D_i)$, $n_i\geq2$, contributes only itself.
\item[(c)] If $\Lambda=\OO$ is a maximal order in a totally definite quaternion algebra $\mathcal D$ over a totally real
  field $F$, then $\Cl(\OO)\cong\Cl^+(F)$ and the $\rho$-class of $A$ has exactly
  $\#\{[I]\in\Cls\OO:\nrd(I)\text{ trivial in }\Cl^+(F)\}$ members. For $F=\QQ$ this is $h(\OO)$.
\item[(d)] If $\Lambda$ is an Eichler order in a definite quaternion algebra over $\QQ$, then $\Cl(\Lambda)=1$ and
  the $\rho$-class of $A$ has $h(\Lambda)$ members (classes of locally principal right $\Lambda$-ideals).
\item[(e)] For every order $\Lambda$ in a definite quaternion algebra over $\QQ$ there is a complex abelian fourfold
  with $\End=\Lambda$, and its $\rho$-class has $\#\SF(\Lambda)$ members. All but at most $303$ such orders, up to
  ring isomorphism, are non-Hermite, and $\#\SF(\Lambda)$ is unbounded.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Theorem~\ref{D:t:class} identifies the $\rho$-class with $\SF(\Lambda)$, and stably free modules of rank $\geq2$
are free (Lemma~\ref{A:l:rankone}(b)), so Hermite means $\SF(\Lambda)=\{\Lambda\}$. If $E$ satisfies the Eichler
condition, Proposition~\ref{D:p:genus}(c) gives $\SF(\Lambda)=\{\Lambda\}$. The simple factors of
$E=\End^0_k(A)$ are the $M_n(\End^0_kS)$ for $k$-simple $S$ of multiplicity $n$ in $A$, and such a factor is a
totally definite quaternion algebra exactly when $n=1$ and $S$ is a definite factor.

(b) Hom-orthogonality gives $\Lambda=\prod_i\Lambda_i$; modules over $\Lambda$ are tuples, $P\oplus\Lambda\cong\Lambda^2$
if and only if $P_i\oplus\Lambda_i\cong\Lambda_i^2$ for all $i$, and $P\otimes_\Lambda A=\prod_iP_i\otimes A_i$. If
$n_i\geq2$, $\End^0(A_i)$ satisfies the Eichler condition and (a) applies.

(c) By the Hasse--Schilling--Maass norm theorem $\nrd(\mathcal D^\times)=F^\times_{\gg0}$, and $\nrd(\OO_{\mathfrak p}^\times)
=\OO_{F,\mathfrak p}^\times$ at every $\mathfrak p$ ($\OO_{\mathfrak p}$ is $M_2(\OO_{F,\mathfrak p})$ or the
valuation ring of a local division algebra, which contains the integers of an unramified quadratic extension),
while $\nrd(\hat{\mathcal D}^\times)=\hat F^\times$; so $\Cl(\OO)=\hat F^\times/F^\times_{\gg0}\hat\OO_F^\times=\Cl^+(F)$
\cite{Reiner75,Voight21}. Every locally free module of rank one is isomorphic to a right ideal, its class is the
narrow class of $\nrd(I)$, and (5) of Theorem~\ref{D:t:class} gives the count. For $F=\QQ$, $\Cl^+(\QQ)=1$.

(d) At $\ell\mid N$ the order is conjugate to the matrices in $M_2(\ZZ_\ell)$ upper triangular modulo
$\ell^{v_\ell(N)}$, which contain $\operatorname{diag}(u,1)$, $u\in\ZZ_\ell^\times$; elsewhere it is maximal. So
$\nrd(\Lambda_\ell^\times)=\ZZ_\ell^\times$ for all $\ell$ and $\Cl(\Lambda)=\hat\QQ^\times/\QQ_{>0}\hat\ZZ^\times=1$,
and Theorem~\ref{D:t:class}(5) applies.

(e) Existence is proved in Section~\ref{s:mechanism}. Up to ring isomorphism there are exactly $303$ definite
Hermite quaternion orders over all totally real fields \cite[Theorem~1.3]{Smertnig19}. For maximal orders
$\#\SF(\OO)=h(\OO)$ by (c), and $h(\OO)\geq\varphi(D)/12$ by Eichler's mass formula \cite{Voight21}.
\end{proof}

If $A$ is not isomorphic to the product of its isotypic parts, $\Lambda$ is a non-split suborder of
$\prod_i\End(A_i)$ and (b) does not apply; Theorem~\ref{D:t:class} still gives the $\rho$-class as $\SF(\Lambda)$.
\subsection{Absorption, the subring of a witness, and the Nil-power filtration}\label{D:ss:absorb}

\begin{lemma}[absorption, module form]\label{D:l:absorb}
Let $\Gamma$ be an order in a semisimple $\QQ$-algebra $E$, $e\in\Gamma$ an idempotent, and $E=E_1\times E_2$ the
decomposition in which $E_1$ is the product of the simple factors on which $e$ is non-zero. Suppose $E_1$
satisfies the Eichler condition. If $X$ is a right $e\Gamma e$-module with $X\oplus e\Gamma e\cong(e\Gamma e)^2$,
then $(X\otimes_{e\Gamma e}e\Gamma)\oplus(1-e)\Gamma\cong\Gamma$.
\end{lemma}

\begin{proof}
By (KS), $X$ is locally free of rank one over $e\Gamma e$, so $X=h\,(e\hat\Gamma e)\cap eEe$ with
$h\in(e\hat Ee)^\times$. Then $(X\otimes e\Gamma)_\ell=h_\ell\,e\Gamma_\ell$, and $Y=(X\otimes e\Gamma)\oplus(1-e)\Gamma$
equals $g\hat\Gamma\cap E$ with $g=h+(1-e)\in\hat E^\times$ (inverse $h^{-1}+(1-e)$). Thus $Y\cong\Gamma$ if and only
if $g\in E^\times\hat\Gamma^\times$. Stable freeness of $X$ means
$\operatorname{diag}(h,1)\in\GL_2(eEe)\GL_2(e\hat\Gamma e)$, so by (N)
$\nrd(h)\in\nrd((eEe)^\times)\cdot\nrd((e\hat\Gamma e)^\times)$; the centre of $eEe$ is that of $E_1$. The map
$a\mapsto a+(1-e)$ sends $(eEe)^\times$ into $E_1^\times\times1$ and $(e\hat\Gamma e)^\times$ into the open
subgroup $V=\hat\Gamma^\times\cap(\hat E_1^\times\times1)$, and preserves reduced norms (a block-diagonal element
$a\oplus1$ of a simple algebra has reduced norm $\nrd(a)$). Hence $\nrd(g)=\nrd(\gamma)\nrd(v)$ with
$\gamma\in E_1^\times\times1$, $v\in V$, and $g'=\gamma^{-1}gv^{-1}\in\SL_1(\hat E_1)\times1$. By (SA) for $E_1$,
$g'=\delta w$ with $\delta\in\SL_1(E_1)$ and $w\in V\cap\SL_1(\hat E_1)$. So $g=\gamma\delta\cdot wv\in
E^\times\hat\Gamma^\times$.
\end{proof}

\begin{corollary}[absorption]\label{D:c:absorb}
Let $B,B',D$ be abelian varieties over a field $k$ with $B'\,\rho\,B$. If every definite factor of multiplicity
one in $B$ occurs in $D$, then $B'\times D\cong B\times D$, i.e.\ $([B']-[B])\cdot[D]=0$.
\end{corollary}

\begin{proof}
Let $\Gamma=\End_k(B\times D)$ and $e$ the projection onto $B$, so $e\Gamma e=\End_k(B)$, and
$X=\Hom_k(B,B')\in\SF(\End_kB)$ by Theorem~\ref{D:t:class}. Then $\Hom_k(B\times D,B')\cong X\otimes_{e\Gamma e}e\Gamma$
and $\Hom_k(B\times D,D)=(1-e)\Gamma$. The simple factors of $\End^0_k(B\times D)$ on which $e\neq0$ are the
$M_{m_S}(\End^0_kS)$, $S$ a $k$-simple factor of $B$ and $m_S$ its multiplicity in $B\times D$; by hypothesis none
is a totally definite quaternion algebra. Lemma~\ref{D:l:absorb} and the equivalence $\add(B\times D)\simeq$
projective $\Gamma$-modules give $B'\times D\cong B\times D$ ($B'\in\add(B)$).
\end{proof}

\begin{theorem}[the subring of one witness]\label{D:t:subring}
Let $k$ have characteristic~$0$, and let $A$ be an abelian variety over $k$ with $\End_k(A)=\OO$ a maximal order in
a definite quaternion algebra over $\QQ$, $h=h(\OO)\geq2$. Let $J_1=\OO,J_2,\dots,J_h$ represent $\Cls\OO$, and put
$t=[A]$, $y_i=x_{J_i}=[A_{J_i}]-[A]$.
\begin{enumerate}
\item[(a)] $y_iy_j=0$ and $y_i\cdot[C]=0$ for all $i,j$ and every $C\in\add(A)$ of positive dimension.
\item[(b)] The subring of $\KVar{k}$ generated by the classes of members of $\add(A)$ is
  \[\ZZ[t]\oplus N_A\;\cong\;\ZZ[t,y_2,\dots,y_h]/(y_iy_j,\;ty_i),\qquad N_A=\textstyle\bigoplus_{i=2}^h\ZZ y_i,\]
  with $N_A$ of rank $h-1$, $N_A^2=tN_A=0$, and reduced quotient the polynomial ring $\ZZ[t]$.
\item[(c)] $N_A=\Nil(\KVar{k})\cap(\ZZ[t]\oplus N_A)$, and $N_A$ is exactly the set of nilpotent integral
  combinations of classes of members of the $\rho$-class of $A$.
\end{enumerate}
\end{theorem}

The relations $y_iy_j=0$ are Corollary~\ref{A:c:consequences}(a). Part~(b) sharpens
Corollary~\ref{A:c:consequences}(b), which bounds from below the rank of the ideal of $\KVar{k}$ generated by the
$y_i$ (and gives independence modulo $\LL$), to an exact description of the subring.

\begin{proof}
By Proposition~\ref{A:p:maximalorders}(a), every finitely generated projective right $\OO$-module is $0$, a right
ideal, or free of rank $\geq2$, and $J_i\oplus J_j\cong\OO^2$, $J_i\oplus\OO^r\cong\OO^{r+1}$. The monoid of
projectives is therefore $\{0\}\cup\{J_1,\dots,J_h\}\cup\{\OO^r:r\geq2\}$, embedded in $\AV_k$ by the Serre tensor
construction (Proposition~\ref{A:p:serre}(d)), and in $\KVar{k}$ by Proposition~\ref{A:p:avsub}. The images of the basis elements $0,J_i,\OO^r$ are
$1,\ t+y_i,\ t^r$. The relations $(t+y_i)(t+y_j)=t^2$ and $(t+y_i)t=t^2$ give $ty_i=0$ and then $y_iy_j=0$; the
classes $1,t,t^2,\dots,y_2,\dots,y_h$ are a basis. A member of $\add(A)$ of positive dimension is $P\otimes A$ with
$P=J_l$ or $P=\OO^r$, and $J_i\oplus P\cong\OO\oplus P$, which gives (a). (c): the nilradical of
$\ZZ[t]\oplus N_A$ is $N_A$, and $\sum_ic_i(t+y_i)$ is nilpotent if and only if $\sum c_i=0$.
\end{proof}

\begin{proposition}[several independent witnesses]\label{D:p:indep}
Let $k$ have characteristic~$0$ and $A_1,\dots,A_n$ be as in Theorem~\ref{D:t:subring}, with nilpotent parts $N_i$
and $\Hom_k(A_i,A_j)=0$ for $i\neq j$. The subring $R_n$ of $\KVar{k}$ generated by $\add(A_1\times\dots\times
A_n)$ is $\bigotimes_{i=1}^n(\ZZ[t_i]\oplus N_i)$, $\Nil(R_n)=\sum_iN_iR_n$, and $\Nil(R_n)^n\neq0=\Nil(R_n)^{n+1}$.
\end{proposition}

\begin{proof}
$\End_k(\prod A_i)=\prod\OO_i$, so the monoid of projectives is the product of those of the $\OO_i$, its monoid ring
is the tensor product, and it embeds in $\KVar{k}$ by Proposition~\ref{A:p:avsub}. The quotient by $\sum_iN_iR_n$ is
the domain $\ZZ[t_1,\dots,t_n]$; a product of $n+1$ elements of $\sum N_iR_n$ involves some $N_i$ twice, hence
vanishes; and $N_1\cdots N_n$ is a non-zero direct summand of the free abelian group $R_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:filt}(a)--(c)]
(a) By Corollary~\ref{D:c:nilAV}, $N$ is spanned by differences $[B]-[B']$ with $B\,\rho\,B'$, so $N^m$ is
spanned by products $P=\prod_{j=1}^m([B_j]-[B'_j])$. Members of one $\rho$-class are isogenous
(Proposition~\ref{D:p:genus} and the Serre tensor construction: $P\otimes\QQ\cong\Lambda\otimes\QQ$). Fix $j$ and
expand the other factors: $P=\sum_\varepsilon\pm([B_j]-[B'_j])[D_j(\varepsilon)]$ with
$D_j(\varepsilon)=\prod_{l\neq j}B_l^{(\varepsilon_l)}$, $B_l^{(0)}=B_l$, $B_l^{(1)}=B'_l$, all isogenous. If every
definite factor of multiplicity one in $B_j$ occurs in $D_j(\varepsilon)$, each summand vanishes by
Corollary~\ref{D:c:absorb}. Hence if $P\neq0$, for every $j$ there is a definite factor $S_j$ of multiplicity one in
$B_j$ that occurs in no $B_l$, $l\neq j$. The $S_j$ are pairwise non-isogenous ($S_j$ occurs in $B_j$, $S_l$ does
not), and each occurs with multiplicity one in every $\prod_lB_l^{(\varepsilon_l)}$. So $P\in F_m$. An element of
$\ZZ[\AV_k]$ has finite support, on which $\tau$ is bounded; so $\bigcap_mF_m=0$.

(b) Write $f=\sum_\kappa f_\kappa$, $f_\kappa\in I_\kappa$, and each $f_\kappa$ as a combination of differences of
members of its own support. Then $f^{m}$ is a combination of products $\prod_{j=1}^m([B_j]-[B'_j])$ with
$B_j,B'_j$ in the support of $f$, and the argument of (a) shows that a non-zero such product requires $m$ pairwise
non-isogenous definite factors of multiplicity one in members of the support; so $f^{t+1}=0$. Attainment: see (c).

(c) By Corollary~\ref{C:c:orthogonal}, for every $n$ there are abelian varieties $A_1,\dots,A_n$ over $k$ with
$\End_k(A_i)\cong\OO$, a non-Hermite maximal order in $(-1,-11)_\QQ$, and $\Hom_k(A_i,A_j)=0$ for
$i\neq j$; each $A_i$ is $k$-simple, $\End^0_k(A_i)$ being a division algebra, and is a definite factor of
itself. Choose $A'_i\,\rho\,A_i$ with $A'_i\not\cong A_i$ (Theorem~\ref{D:t:endo}(a)) and put $x_i=[A'_i]-[A_i]$.
Then $x_1\cdots x_n=\sum_\varepsilon\pm[\prod_iA_i^{(\varepsilon_i)}]$, and the $2^n$ products are pairwise
non-isomorphic: an isomorphism between two of them is block-diagonal, because $\Hom_k(A_i^{(\cdot)},A_j^{(\cdot)})=0$
for $i\neq j$, and $A'_i\not\cong A_i$. So $x_1\cdots x_n\neq0$, it lies in $N^n$, and every member of its
support has $\tau=n$; hence $x_1\cdots x_n\notin F_{n+1}\supseteq N^{n+1}$. The element $f=x_1+\dots+x_n$ has
$f^n=n!\,x_1\cdots x_n\neq0$ and $t=n$, so the bound in (b) is attained.
\end{proof}

The bound in (b) is not the exact index in general: for $x_i$ as in (c), $f=x_1x_2+x_3x_4+x_1x_3-x_2x_4$ is
non-zero with $t=4$, yet $f^2=2x_1x_2x_3x_4-2x_1x_2x_3x_4=0$ (Question~\ref{D:q:index}).
\subsection{The Albanese retraction and annihilators}\label{D:ss:alb}

In this subsection and the next, $k$ is algebraically closed of characteristic~$0$, so that $\sbm$ is a ring
isomorphism $\KVar{k}/(\LL)\cong\ZZ[\SB_k]$ onto the monoid ring of stable birational classes
(Section~\ref{s:prelim}). We use the Albanese variety $\Alb X$ of a connected smooth projective $X$, its
universal property for morphisms to abelian varieties sending a base point to $0$, and the facts
$\Alb(X\times Y)\cong\Alb X\times\Alb Y$, $\Alb(\mathbb P^n)=0$, and $\Alb X\cong\Alb X'$ for birational $X,X'$ (a
consequence of Weil's theorem (W) of Section~\ref{s:prelim}: rational maps from smooth varieties to abelian
varieties are morphisms); see
\cite[Lemmas~2.2.2--2.2.3]{Joshi18}.

\begin{proposition}[Poonen, Joshi]\label{D:p:alb}
There is a unique ring homomorphism $\psi\colon\KVar{k}\to\ZZ[\AV_k]$ with $\psi[X]=[\Alb X]$ for every connected
smooth projective $X$.
\end{proposition}

\begin{proof}
If $X\times\mathbb P^a$ and $Y\times\mathbb P^b$ are birational, then $\Alb X\cong\Alb Y$; so $\SB(X)\mapsto\Alb X$
is a well-defined monoid homomorphism $\alpha\colon\SB_k\to\AV_k$. Put $\psi=\ZZ[\alpha]\circ\sbm$. Uniqueness holds
because classes of connected smooth projective varieties generate $\KVar{k}$ \cite[Theorem~3.1]{Bittner04}. This
is Poonen's construction \cite[\S4]{Poonen02}; Joshi derives it from Bittner's presentation
\cite[Theorem~2.2.1]{Joshi18}, and it is the homomorphism of the remark following Proposition~\ref{A:p:avsub}.
\end{proof}

\begin{lemma}\label{D:l:extend}
Let $W$ be a product of an abelian variety and smooth projective curves of genus $\geq1$.
\begin{enumerate}
\item[(a)] A rational map from a smooth variety to $W$ is a morphism, and every morphism from $\mathbb P^1$ to $W$
  is constant.
\item[(b)] If $X,Y$ are two such products and $X\times\mathbb P^a$, $Y\times\mathbb P^b$ are birational, then
  $X\cong Y$.
\end{enumerate}
\end{lemma}

Part (b) is a case of the birational cancellation theorem of Liu--Sebag \cite[Theorem~2(1)]{LiuSebag10}, combined
with (a); we give the short direct proof.

\begin{proof}
(a) For a factor $C$ of genus $\geq1$ compose with an Abel--Jacobi embedding $C\hookrightarrow J(C)$; by (W) the
composite extends to a morphism, whose image lies in the closed subset $C$. A morphism $\mathbb P^1\to J(C)$ or to an
abelian variety is constant. (b) Let $f$ be the birational map and $f^{-1}$ its inverse. By (a),
$\mathrm{pr}_Y\circ f$ is a morphism, constant on each $\{x\}\times\mathbb P^a$, hence of the form $g\circ\mathrm{pr}_X$
with $g\colon X\to Y$; likewise $\mathrm{pr}_X\circ f^{-1}=h\circ\mathrm{pr}_Y$. On a dense open set
$\mathrm{pr}_X=\mathrm{pr}_X\circ f^{-1}\circ f=h\circ g\circ\mathrm{pr}_X$, so $h\circ g=\mathrm{id}$, and symmetrically
$g\circ h=\mathrm{id}$.
\end{proof}

\begin{proposition}[annihilators]\label{D:p:annih}
Let $k'$ be any field of characteristic~$0$, $A$ a $k'$-simple abelian variety with $\Lambda=\End_{k'}(A)$
non-Hermite, $P\in\SF(\Lambda)$ non-free and $x=[A_P]-[A]$.
\begin{enumerate}
\item[(a)] For an abelian variety $B$ over $k'$: $x\cdot[B]=0$ if and only if $\Hom_{k'}(A,B)\neq0$.
\item[(b)] If $k'=k$ is algebraically closed and $X$ is connected smooth projective with $\Hom(A,\Alb X)=0$, then
  $x\cdot[X]\neq0$.
\item[(c)] If $k'=k$ is algebraically closed and $C$ is a smooth projective curve of genus $\geq2$, then
  $x\cdot[C]\neq0$. If $A$ is an isogeny factor of $J(C)$, then $\psi(x\cdot[C])=x\cdot[J(C)]=0$; such curves exist
  for every $A$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{D:t:endo}(a), $\End^0(A)$ is a totally definite quaternion algebra and $A$ is its own unique
definite factor. (a) If $\Hom(A,B)\neq0$, the $k'$-simple $A$ is an isogeny factor of $B$, and
Corollary~\ref{D:c:absorb} gives $x[B]=0$. If $\Hom(A,B)=0$, then $A$ and $B$, hence also $A_P$ and $B$, have no
common isogeny factor and all Hom groups between them vanish in both directions; an isomorphism $A_P\times B\to
A\times B$ would be block-diagonal and give $A_P\cong A$, contrary to Theorem~\ref{D:t:class}. So
$x[B]=[A_P\times B]-[A\times B]\neq0$ in $\ZZ[\AV_{k'}]\subseteq\KVar{k'}$. (b) $\psi(x[X])=x[\Alb X]\neq0$ by (a).
(c) If $\sbm(x[C])=0$, then $A_P\times C$ and $A\times C$ are stably birational, hence isomorphic by
Lemma~\ref{D:l:extend}; let $f=(f_1,f_2)$ be an isomorphism and $h=(h_1,h_2)$ its inverse. A morphism from an
abelian variety to $C$ is constant (it factors through $\Alb$, and $C\subset J(C)$ contains no translate of a
positive-dimensional abelian subvariety), so $f_2(a,c)=\varphi(c)$, $h_2(a,c)=\varphi'(c)$, and
$\varphi'\varphi=\mathrm{id}$. Then $a\mapsto f_1(a,c)$ and $a\mapsto h_1(a,\varphi(c))$ are inverse morphisms
$A_P\leftrightarrows A$, so $A_P\cong A$ as varieties, hence as abelian varieties, a contradiction. Every abelian
variety is a quotient of a Jacobian \cite{Milne86}, so by Poincaré reducibility $A$ is an isogeny factor of some
$J(C)$, and then $g(C)\geq\dim A\geq2$; so $\psi(x[C])=x[J(C)]=0$ by (a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:alb}]
$\psi\iota[A]=[\Alb A]=[A]$, and $\psi(\LL)=\psi[\mathbb P^1]-\psi[\mathrm{pt}]=[0]-[0]=0$. A ring homomorphism maps
nilpotents to nilpotents, so $\psi(\Nil\KVar{k})\subseteq\Nil\ZZ[\AV_k]=\psi\iota(\Nil\ZZ[\AV_k])\subseteq
\psi(\Nil\KVar{k})$. For $f$ nilpotent, $f-\iota\psi(f)$ is nilpotent and lies in $\ker\psi$; and
$\iota(n)\in\ker\psi$ forces $n=\psi\iota(n)=0$. The first summand is non-zero because non-trivial $\rho$-classes
exist over $k$ (Corollary~\ref{C:c:dimfour}), and the second contains the non-zero element $x[C]$ of
Proposition~\ref{D:p:annih}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:filt}(d)]
Let first $k$ be algebraically closed and $x_1\cdots x_n$ as in the proof of part (c). If $x_1\cdots x_n\in
\Nil(\KVar{k})^{n+1}$, then applying $\psi$ gives $x_1\cdots x_n\in\psi\bigl(\Nil(\KVar{k})^{n+1}\bigr)
\subseteq\Nil(\ZZ[\AV_k])^{n+1}$, contradicting part (c). If $k\supseteq\Qbar$, take the witnesses $A_i$ over
$\Qbar$. Homomorphisms of abelian varieties do not change under extension of algebraically closed fields of
characteristic~$0$, so $\End_k(A_i)=\End_{\bar k}(A_i)=\End_\Qbar(A_i)$ and $\Hom_{\bar k}(A_i,A_j)=0$; the
base-change ring homomorphism $\KVar{k}\to\KVar{\bar k}$ maps $\Nil^{n+1}$ into $\Nil^{n+1}$ and $x_1\cdots x_n$ to the
corresponding product over $\bar k$, which is not in $\Nil(\KVar{\bar k})^{n+1}$.
\end{proof}

\begin{remark}
$\Nil\KVar{k'}$ is not prime for any field $k'$ of characteristic~$0$: for Poonen's surface $A$
\cite[Lemma~2]{Poonen02} and $B=A_I$, $([A]+[B])([A]-[B])=0$, while $[A]-[B]$ (Remark~\ref{D:r:weaker}) and
$[A]+[B]$ (positive coefficients) are not nilpotent.
\end{remark}

\subsection{Rigidity: abelian varieties, curves, surfaces}\label{D:ss:rigid}

Besides (W) and the Albanese we use the following standard inputs over $k=\bar k$ of characteristic~$0$.
\begin{enumerate}
\item[(E)] The Hodge--Deligne polynomial $E\colon\KVar{k}\to\ZZ[u,v]$, a ring homomorphism with
  $E[X]=\sum(-1)^{p+q}h^{p,q}(X)u^pv^q$, $h^{p,q}=\dim H^q(X,\Omega^p)$, for smooth projective $X$, and
  $E(\LL)=uv$ \cite{DanilovKhovanskii87}. (For $k\neq\CC$: Hodge numbers are invariant under field extension, so
  the blow-up relation can be checked over $\CC$ after descending to a finitely generated subfield, and
  Bittner's presentation gives $E$.) If $V$ has dimension $d$, $E[V]$ has total degree $2d$ and the
  coefficient of $(uv)^d$ is the number of $d$-dimensional irreducible components of $V$.
\item[(MRC)] Every connected smooth projective $X$ has a maximal rationally connected quotient $R(X)$, a
  non-uniruled variety unique up to birational equivalence; it is a birational invariant, $R(X\times\mathbb P^a)
  \sim R(X)$, and $R(X\times Y)\sim R(X)\times R(Y)$ \cite{KollarMiyaokaMori92,GraberHarrisStarr03}. (For the last:
  the product of the two fibrations has rationally connected general fibres, and a product of non-uniruled
  varieties is non-uniruled, by projecting a covering family of rational curves; by Graber--Harris--Starr a
  rationally connected fibration with non-uniruled base is the MRC fibration.)
\item[($\kappa$)] Kodaira dimension is a birational invariant and $\kappa(X\times Y)=\kappa(X)+\kappa(Y)$
  \cite{Ueno75}.
\item[(U)] (Ueno) If $V$ is a closed subvariety of an abelian variety and a desingularization of $V$ has Kodaira
  dimension $0$, then $V$ is a translate of an abelian subvariety \cite{Ueno75}.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{D:t:rigid}(a)]
``If'' is Theorem~\ref{D:t:class}. Conversely let $g=\dim A$ and $[A]-[Y]$ be nilpotent.

\emph{Step 1.} $E(A)-E(Y)$ is nilpotent in the domain $\ZZ[u,v]$, so $E(Y)=E(A)=(1-u)^g(1-v)^g$; in particular
$\dim Y=g$.

\emph{Step 2.} $\SB(A)-\SB(Y)$ is nilpotent in $\ZZ[\SB_k]$. By Lemma~\ref{D:l:monomial} (or with $n=i=1$ if
$\SB(A)=\SB(Y)$) there are $1\leq i\leq n$ with $A^n\times\mathbb P^a$ birational to $A^{n-i}\times
Y^i\times\mathbb P^b$. Abelian varieties are not uniruled, so (MRC) gives a birational map
$A^{n-i}\times R^i\dashrightarrow A^n$, $R=R(Y)$. Comparing dimensions, $\dim R=g=\dim Y$, so the MRC map
$Y\dashrightarrow R$, dominant with rationally connected (hence one-point) general fibres, is birational.

\emph{Step 3.} By ($\kappa$), $0=\kappa(A^n)=(n-i)\kappa(A)+i\kappa(R)$, so $\kappa(R)=0$.

\emph{Step 4.} Let $\tilde R$ be a smooth projective model of $R$. By (W) the birational map
$\phi\colon A^{n-i}\times\tilde R^i\to A^n$ is a morphism, injective on a dense open $U$. For general $p\in
A^{n-i}\times\tilde R^{i-1}$, $U$ meets $\{p\}\times\tilde R$ in a dense open subset, so $r\mapsto\phi(p,r)$ is a
generically injective morphism $\tilde R\to A^n$, birational onto its image $V$. By (U), $V$ is a translate of an
abelian subvariety $B'$, of dimension $g$. Thus $Y$ is birational to $B'$.

\emph{Step 5.} By (W) the birational map $a\colon Y\to B'$ is a morphism. Let $Z\subseteq B'$ be the closed set
over which $a$ has positive-dimensional fibres. Over $B'\smallsetminus Z$ the morphism $a$ is proper, quasi-finite
and birational onto a normal variety, hence an isomorphism (Zariski's main theorem). If $Z\neq\varnothing$, then
$E(Y)-E(B')=E(a^{-1}Z)-E(Z)$ with $\dim a^{-1}Z>\dim Z$, so by (E) the right-hand side has a non-zero term of degree
$2\dim a^{-1}Z$; but $E(Y)=E(B')$ by Step 1. Hence $Y\cong B'$ is an abelian variety, and $A\times A\cong A\times
Y$ by Theorem~\ref{D:t:class}. If $\dim A\leq3$, no abelian variety of dimension $\leq3$ over $k$ lies in a
non-trivial $\rho$-class (Proposition~\ref{B:p:lowdim}), so $Y\cong A$.
\end{proof}

\begin{remark}\label{D:r:mindim}
By Theorem~\ref{D:t:class}, the minimal dimensions of Section~\ref{s:fields} are minimal for all non-zero nilpotent
differences of two abelian varieties over the respective fields, and over an algebraically closed field of
characteristic~$0$, by Theorem~\ref{D:t:rigid}(a), for all non-zero nilpotent $[A]-[Y]$ with $A$ abelian and $Y$
connected smooth projective. Nilpotents of other shapes in low dimension are not covered.
\end{remark}

\begin{lemma}\label{D:l:factor}
Let $C_1,\dots,C_r$ be smooth projective curves and $D$ a smooth projective curve of genus $\geq2$. Every morphism
$\varphi\colon C_1\times\dots\times C_r\to D$ factors through a projection to some $C_l$.
\end{lemma}

\begin{proof}
Let $j\colon D\hookrightarrow J(D)$ be an Abel--Jacobi embedding. By rigidity of morphisms from products of complete
varieties to abelian varieties \cite{Mumford70}, $j\varphi(c_1,\dots,c_r)=\sum_lu_l(c_l)+\mathrm{const}$ with
$u_l\colon C_l\to J(D)$. Suppose $u_1,u_2$ are non-constant. Fixing $c_2,\dots,c_r$, the irreducible curve
$u_1(C_1)+u_2(c_2)+w$ lies in, hence equals, $j(D)$. So $j(D)+(u_2(c_2)-u_2(c_2'))=j(D)$ for all $c_2,c_2'$, and the
stabilizer of $j(D)$ is a closed subgroup containing the infinite set $u_2(C_2)-u_2(c_2')$; its identity component
$T$ has dimension $\geq1$ and $j(D)$ is a union of $T$-cosets, so $j(D)$ is a translate of the elliptic curve $T$,
contradicting $g(D)\geq2$. So at most one $u_l$ is non-constant, and $\varphi$, $j$ being injective, depends only on
$c_l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:rigid}(b)]
Every variety of dimension $\leq1$ is a disjoint union of locally closed points and smooth affine curves
$C\smallsetminus\{\text{finite set}\}$ with $C$ smooth projective, and $[\mathbb P^1]=1+\LL$. So the subgroup in
question is spanned by $1$, $\LL$ and the $[C]$, $g(C)\geq1$. Let $f=a+b\LL+\sum_Cc_C[C]$ be nilpotent, the $C$
pairwise non-isomorphic of genus $\geq1$. Then $\sbm(f)=a\SB(\mathrm{pt})+\sum c_C\SB(C)$ is nilpotent in
$\ZZ[\SB_k]$, so by Corollary~\ref{D:c:monoidnil} its coefficient sum over each $\rho$-class of $\SB_k$ vanishes. We
claim that $\SB(\mathrm{pt})$ and the $\SB(C)$ lie in pairwise distinct classes. First, $\ZZ[\alpha]$ (proof of
Proposition~\ref{D:p:alb}) maps $\rho$-related classes to $\rho$-related abelian varieties, which have equal
dimension; so $\mathrm{pt}$ is alone, and $\SB(C)\,\rho\,\SB(C')$ forces $g(C)=g(C')$. If $g=1$, then
$C\,\rho\,C'$ in $\AV_k$; $\End(C)$ is commutative, hence Hermite, so $C\cong C'$ (Theorem~\ref{D:t:endo}(a)). If
$g\geq2$ and $C\not\cong C'$, Lemma~\ref{D:l:monomial} gives $C^n\times\mathbb P^a$ birational to $C^{n-i}\times
C'^i\times\mathbb P^b$ with $i\geq1$, so $C^n\cong C^{n-i}\times C'^i$ by Lemma~\ref{D:l:extend}(b). Projecting to a
factor $C'$ gives a surjection $C^n\to C'$, which by Lemma~\ref{D:l:factor} induces a non-constant $C\to C'$; by
Riemann--Hurwitz, equal genus $\geq2$ forces degree one, so $C\cong C'$, a contradiction. Hence $a=0$ and all
$c_C=0$, so $f=b\LL$ and $E(f)^N=b^N(uv)^N=0$ forces $b=0$.
\end{proof}

\begin{proposition}[surfaces]\label{D:p:surfaces}
Let $S,S'$ be connected smooth projective surfaces over $k$ with $[S]-[S']$ nilpotent.
\begin{enumerate}
\item[(a)] $E(S)=E(S')$, $\Alb S\,\rho\,\Alb S'$ (so $\Alb S\cong\Alb S'$ if $q(S)\leq3$), and $S$, $S'$ are both
  uniruled or both non-uniruled; in the non-uniruled case $\kappa(S)=\kappa(S')$, and either $S\sim S'$ or
  $S^n$ is birational to $S^{n-i}\times S'^i$ for some $1\leq i\leq n$.
\item[(b)] If $S$ and $S'$ are birational, then $[S]=[S']$.
\item[(c)] If $S$ is uniruled, or birational to an abelian surface, then $S$ and $S'$ are birational, so
  $[S]=[S']$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $E$ as in Step 1 above; $\psi([S]-[S'])=[\Alb S]-[\Alb S']$ is nilpotent, so Theorem~\ref{D:t:class} and
Proposition~\ref{B:p:lowdim} apply. $\dim R(S)$ depends only on $\SB(S)$; if $\SB(S)\neq\SB(S')$, Lemma~\ref{D:l:monomial}
and (MRC) give $R(S)^n\sim R(S)^{n-i}\times R(S')^i$, so $\dim R(S)=\dim R(S')$, and a surface is uniruled if and
only if $\dim R<2$. In the non-uniruled case $R(S)=S$, $R(S')=S'$, and ($\kappa$) gives $\kappa(S)=\kappa(S')$; if
$\SB(S)=\SB(S')$, then $S\sim S'$ (stably birational smooth projective surfaces are birational,
\cite[Lemma~9]{LiuSebag10}). (b) Birational smooth projective surfaces are connected by blow-ups and
blow-downs of points (Zariski), and $[\Bl_pS]=[S]+\LL$; so $[S]-[S']=m\LL$, and $E(S)=E(S')$ gives $m=0$.
(c) If $S$ is uniruled it is birational to $C\times\mathbb P^1$ for a smooth projective curve $C$, and by (a) so is
$S'$, with a curve $C'$. Then $\SB(C)-\SB(C')$ is nilpotent, and the proof of Theorem~\ref{D:t:rigid}(b) shows
$C\cong C'$. If $S$ is birational to an abelian surface $A$, then $\SB(A)-\SB(S')$ is nilpotent and Steps 2--4 above
show that $S'$ is birational to an abelian surface $B'$; $\psi$ gives $A\,\rho\,B'$, hence $A\cong B'$ (dimension
$2$). In both cases (b) applies.
\end{proof}

For $[S]=[S']$ Liu and Sebag prove much more: $S$ and $S'$ are piecewise isomorphic \cite[Theorem~4]{LiuSebag10},
because then $\SB(S)=\SB(S')$. A nilpotent difference only gives the relation $S^n\sim S^{n-i}\times S'^i$ of
part (a), and their argument does not apply to it. Likewise, in the equality case their Proposition~6 and
Theorem~5 give piecewise isomorphism for curves and for subvarieties of abelian varieties, while
Theorem~\ref{D:t:rigid} treats nilpotent differences. Part (a) cannot give $\Alb S\cong\Alb S'$ in general: smooth complete intersections of two ample divisors in an
abelian fourfold $A$ with a non-trivial $\rho$-class and in $A_I$ have Albanese varieties $A$ and $A_I$ (Lefschetz),
and nothing above excludes a nilpotent difference between two such surfaces.
\subsection{Square-zero ideals, units and torsion}\label{D:ss:units}

\begin{proof}[Proof of Theorem~\ref{D:t:units}]
Since $P$ is not free, $\End_k(A)$ is non-Hermite, so it is not commutative and $\dim A\geq2$; by
Theorem~\ref{D:t:endo}(a), $\End^0_k(A)$ is a totally definite quaternion algebra.

(a) $(xa)(xb)=x^2ab=0$. For each $j\in k$ choose an elliptic curve $C_j$ over $k$ with $j$-invariant $j$; these are
pairwise non-isomorphic. Since $A$ and $A_P$ are $k$-simple of dimension $\geq2$, all homomorphisms between them
and the $C_j$ vanish, so an isomorphism between two of the varieties $A\times C_j$, $A_P\times C_{j'}$ is
block-diagonal; as $A_P\not\cong A$, these classes are pairwise distinct. Hence the elements
$x[C_j]=[A_P\times C_j]-[A\times C_j]$, $j\in k$, have pairwise disjoint supports in $\ZZ[\AV_k]$ and are linearly
independent in $\KVar{k}$ (Proposition~\ref{A:p:avsub}). Conversely $\KVar{k}$ has cardinality at most $|k|$, every
variety being described by finitely many elements of the infinite field $k$.

(b) $(1+xa)(1+xb)=1+x(a+b)$ and $(1+xa)^{-1}=1-xa$, so $xa\mapsto1+xa$ is an isomorphism of groups. If $-1=1+xa$,
then $-2=xa$ would be nilpotent, which it is not (apply $E$, or the Euler characteristic). So
$\KVar{k}^\times\supseteq\{\pm1\}\times(1+x\KVar{k})$, and the latter contains $\{\pm1\}\times\ZZ^{(|k|)}$ by (a).
A finitely generated abelian group has finite rank.

(c) $\ZZ[\AV_k]$ is graded by $\deg[Y]=\dim Y$, with degree-zero part $\ZZ$. In a commutative $\NN$-graded ring $R$
a unit $u=u_0+u_+$ has $u_+$ nilpotent: for each prime $\mathfrak p$ the ideal $\mathfrak p^*$ generated by the
homogeneous elements of $\mathfrak p$ is prime, and units of the graded domain $R/\mathfrak p^*$ are homogeneous of
degree $0$ (compare top-degree terms), so $u_+\in\bigcap_{\mathfrak p}\mathfrak p$. Then $u_0=u-u_+$ is a unit of
$\ZZ$, so $u_0=\pm1$. Since $\Nil\ZZ[\AV_k]$ is spanned by differences of isogenous abelian varieties of positive
dimension (Corollary~\ref{D:c:nilAV}), $\ZZ[\AV_k]^\times=\pm(1+\Nil\ZZ[\AV_k])$. For $k$ algebraically closed,
$\psi$ and $\iota$ map units to units and $\psi\iota=\mathrm{id}$.

(d) $\sbm$ maps $\KVar{k}$ to a free abelian group and $\ker\sbm=\LL\cdot\KVar{k}$ (Proposition~\ref{A:p:sb});
likewise $\psi$ maps to the free abelian group $\ZZ[\AV_k]$. The last assertion holds because $\iota$ is injective
and $\ZZ[\AV_k]$ is torsion-free.
\end{proof}

\subsection{Questions}\label{D:ss:questions}

\begin{question}\label{D:q:units}
Is $\KVar{k}^\times=\pm\bigl(1+\Nil\KVar{k}\bigr)$? Is $\KVar{k}$ torsion-free? (By Theorem~\ref{D:t:units}(d),
both questions concern only the ideal $\LL\cdot\KVar{k}$.)
\end{question}

\begin{question}\label{D:q:filt}
Is $\bigcap_n\Nil(\KVar{k})^n=0$? Is $\Nil(\KVar{\QQ})^n\neq\Nil(\KVar{\QQ})^{n+1}$ for all $n$?
\end{question}

\begin{question}\label{D:q:surfaces}
Is there a non-zero nilpotent $[S]-[S']$ with $S,S'$ smooth projective surfaces over $\CC$ (necessarily
non-uniruled and non-birational, Proposition~\ref{D:p:surfaces})? Does $S^n\sim S^{n-i}\times S'^i$ force $S\sim
S'$? Does the subgroup generated by varieties of dimension $\leq2$, or $\leq3$, contain a non-zero nilpotent?
\end{question}

\begin{question}\label{D:q:ideal}
Let $k$ be algebraically closed of characteristic~$0$. Is $\Nil\KVar{k}$ the ideal generated by
$\iota(\Nil\ZZ[\AV_k])$? Is $\sbm(\Nil\KVar{k})=\Nil\ZZ[\SB_k]$?
\end{question}

\begin{question}\label{D:q:index}
Give a closed formula for the nilpotency index of an element of $\Nil\ZZ[\AV_k]$, and for the $\rho$-classes of
abelian varieties whose endomorphism ring is a non-split suborder of the product of the endomorphism rings of
their isotypic parts.
\end{question}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Nrd}{\operatorname{Nrd}}
\providecommand{\Hdg}{\mathrm{Hdg}_\ZZ}
\providecommand{\Kadd}{K_0^{\oplus}}
\providecommand{\addcat}{\operatorname{add}}
\providecommand{\perf}{\operatorname{perf}}
\providecommand{\Khat}{\widehat{K}_0(\mathrm{Var}_\CC)}

\section{Blindness of realizations and the localisation problem}\label{s:blind}

Let $A$ be an abelian variety over a field $k$, $\Lambda=\End_k(A)$, and $P$ a right $\Lambda$-module with
$P\oplus\Lambda\cong\Lambda^2$, $P\not\cong\Lambda$; put $x=x_P=[A_P]-[A]$. In characteristic~$0$ the element $x$ is
detected by the stable-birational homomorphism $\sbm$ (Theorem~\ref{A:t:mechanism}), but $\sbm(\LL)=0$, so $\sbm$
cannot show that $x$ survives after inverting $\LL$. This section shows that the standard realizations do not
detect $x$ at all, and recasts the survival of $x$ as a question about $\LL$-equivalence. The main results are a
blindness theorem for realizations built from Künneth-type functors, with a catalogue (Theorem~\ref{E:t:blind},
\S\ref{E:ss:catalogue}); integral motives (Theorems~\ref{E:t:chowd}, \ref{E:t:integral}); the classification of
$\LL$-equivalence classes of abelian varieties with arbitrary endomorphism ring (Theorem~\ref{E:t:Lclass}), a
derived-equivalent pair $A,\widehat A$ with $\End(A)=\OO$ that is not $\LL$-equivalent (Theorem~\ref{E:t:dual}),
and the localisation problem as an $\LL$-equivalence problem (Corollary~\ref{E:c:localisation}); square-zero
elements killed by $\LL$, $\LL$ as a zero divisor modulo the nilradical, and explicit pairs with equal classes after
multiplication by $\LL$ that are never piecewise isomorphic (Theorem~\ref{E:t:annL},
Proposition~\ref{E:p:zakharevich}). Whether $x\LL^n\neq0$ for all $n$ remains open (Question~\ref{E:q:loc}). For the main example we fix, as in
Section~\ref{s:mechanism}: $\OO$ a maximal order in a definite quaternion algebra $B$ over $\QQ$, $\End_k(A)=\OO$,
$I$ a non-principal right ideal, $x=[A_I]-[A]$.

\subsection{Exponential functors and the blindness theorem}\label{E:ss:exp}

For an additive category $\mathcal{D}$, $\Kadd(\mathcal{D})$ denotes the Grothendieck group of the split exact
structure; $[X]=[Y]$ in $\Kadd(\mathcal{D})$ if and only if $X\oplus N\cong Y\oplus N$ for some $N$. For an abelian
variety $A$, $\addcat(A)$ is the category of abelian varieties isomorphic to direct factors of some $A^n$; by
Proposition~\ref{A:p:serre}, $Q\mapsto A_Q$ is an equivalence from finitely generated projective right
$\Lambda$-modules to $\addcat(A)$ with inverse $Y\mapsto\Hom_k(A,Y)$.

\begin{lemma}\label{E:l:exp}
Let $\mathcal{C}$ be a category with finite products, $(\mathcal{D},\otimes,\mathbf 1)$ an additive symmetric
monoidal category with $\otimes$ additive in each variable, and $F_n\colon\mathcal{C}\to\mathcal{D}$ ($n\geq0$)
functors (all covariant or all contravariant) with $F_0(X)\cong\mathbf 1$ and isomorphisms
$F_n(X\times Y)\cong\bigoplus_{i+j=n}F_i(X)\otimes F_j(Y)$ for all $X,Y$. If $X\times Z\cong Y\times Z$, then
$[F_nX]=[F_nY]$ in $\Kadd(\mathcal{D})$ for every $n$.
\end{lemma}

\begin{proof}
$\Kadd(\mathcal{D})$ is a commutative ring under $\otimes$ with unit $[\mathbf 1]$. Induction on $n$, the case
$n=0$ being trivial. Applying $F_n$ to $X\times Z\cong Y\times Z$,
$[F_nX]+\sum_{i<n}[F_iX][F_{n-i}Z]=[F_nY]+\sum_{i<n}[F_iY][F_{n-i}Z]$, and the sums agree by induction. No
naturality of the decomposition is used.
\end{proof}

\begin{theorem}[blindness]\label{E:t:blind}
Let $k$ be any field, $A/k$ an abelian variety, and $X,Y\in\addcat(A)$ with $X\times Z\cong Y\times Z$ for some $Z$
(for example $(X,Y)=(A_P,A)$, $Z=A$). Let $\mu\colon\KVar{k}\to G$ be a homomorphism of groups and suppose that
there are functors $F_n$ as in Lemma~\ref{E:l:exp} on abelian varieties over $k$ and a homomorphism
$\tau\colon\Kadd(\mathcal D)\to G$ with $\mu[W]=\tau\bigl(\sum_n[F_nW]\bigr)$ for all abelian varieties $W$ (the sum
being finite for each $W$). Then $\mu[X]=\mu[Y]$. If $\mu$ is a ring homomorphism, it vanishes on the ideal generated
by $[X]-[Y]$, and if $\mu$ extends to $\KVar{k}[\LL^{-1}]$ or to its completion, the
extension kills $([X]-[Y])\LL^{-n}$ for all $n$.
\end{theorem}

\begin{proof}
Lemma~\ref{E:l:exp} gives $[F_nX]=[F_nY]$ for all $n$; apply $\tau$. The rest is multiplicativity.
\end{proof}

Two elementary complements. (a) If $\mu\colon\KVar{k}\to R$ is a ring homomorphism and $R$ is reduced, or
$\mu[A]$ is not a zero divisor, then $\mu(x)=0$: indeed $\mu(x)^2=0$ and $\mu(x)\mu[A]=\mu([A_P\times A]-[A\times A])=0$.
(b) If $\mu[W]$ depends only on the isogeny class of $W$, then $\mu(x)=0$, since $A_P$ is isogenous to $A$
(Proposition~\ref{A:p:serre}(e)).

\subsection{Catalogue}\label{E:ss:catalogue}

In each item, $x=x_P$ is killed, and so is $x\,z$ for every $z$ when the measure is multiplicative.

\emph{(a) Efimov's integral Hodge realization.} Let $k=\CC$ and let $HS_{\ZZ,n}$ be the additive category of
polarizable pure integral Hodge structures of weight $n$. Efimov constructs a homomorphism
$\Hdg\colon\KVar{\CC}[\LL^{-1}]\to\bigoplus_n\Kadd(HS_{\ZZ,n})$ with $\Hdg[W]=\sum_n[H^n(W,\ZZ)]$ for $W$ smooth
projective \cite[(3.1)]{Efimov18}, compatible with Tate twist. For abelian varieties the integral cohomology is
torsion free and the Künneth isomorphism $H^n(W\times W',\ZZ)\cong\bigoplus_{i+j=n}H^i(W,\ZZ)\otimes H^j(W',\ZZ)$ is an
isomorphism of Hodge structures. Theorem~\ref{E:t:blind} with $F_n=H^n(-,\ZZ)$ gives
$[H^n(A_P,\ZZ)]=[H^n(A,\ZZ)]$ for all $n$, so $\Hdg(x\LL^{m})=0$ for all $m\in\ZZ$. Note that
$H^1(A_P,\ZZ)\not\cong H^1(A,\ZZ)$, since otherwise $A_P\cong A$: blindness is a $K_0$-phenomenon. Efimov's
injectivity criterion \cite[Theorem~2.3]{Efimov18} does not apply, because $[P]=[\Lambda]$ in the Grothendieck group of finitely generated $\Lambda$-modules while
$P\not\cong\Lambda$.

\emph{(b) Integral $\ell$-adic cohomology.} Let $k$ be any field and $\ell\neq\operatorname{char}k$. Additivity
gives $T_\ell(A_Q)\cong Q\otimes_\Lambda T_\ell A$ as $\ZZ_\ell[G_k]$-modules, the Galois group acting on the second
factor because $\Lambda=\End_k(A)$. Since $P_\ell\cong\Lambda_\ell$ (Lemma~\ref{A:l:rankone}(a)),
$T_\ell(A_P)\cong T_\ell(A)$ as Galois modules, hence
\[H^\bullet(A_{P,\bar k},\ZZ_\ell)\cong{\textstyle\bigwedge^\bullet}H^1(A_{P,\bar k},\ZZ_\ell)\cong
H^\bullet(A_{\bar k},\ZZ_\ell)\]
as graded rings with $G_k$-action. Every measure computed from Galois $\ell$-adic cohomology, integrally or
rationally (for instance Naumann's measures \cite{Naumann07}), kills $x$; this is stronger than equality of
classes. For $k$ algebraically closed the same holds for Joshi's étale fundamental group measure
\cite[Theorem~3.1]{Joshi18}, as $\pi_1^{\mathrm{et}}(A_P)\cong\prod_\ell T_\ell(A_P)\cong\pi_1^{\mathrm{et}}(A)$.

\emph{(c) Isogeny-invariant measures.} By complement (b): the Hodge--Deligne polynomial, $\chi_c$, point counts of
reductions (by spreading out), and the Gillet--Soulé measure to rational Chow motives \cite{GilletSoule96}
(Theorem~\ref{E:t:chowd}).

\emph{(d) Ekedahl's Picard invariant.} Let $k=\CC$. Ekedahl constructs a homomorphism from the completed ring
$\Khat$ to the group $A_\CC$ generated by commutative algebraic groups whose identity component is an abelian
variety and whose component group is finitely generated, modulo $\{G\times H\}=\{G\}+\{H\}$, sending a smooth proper
$W$ to $\{\operatorname{Pic}W\}$ \cite[Theorem~3.4]{Ekedahl09} (restated as \cite[Theorem~6.2]{IMOU20}). For an abelian
variety $\operatorname{Pic}W\cong\widehat W\times\mathrm{NS}(W)$. Dualising $A_P\times A\cong A\times A$ gives
$\{\widehat{A_P}\}=\{\widehat A\}$, and $\mathrm{NS}(A_P)\cong\ZZ^\rho\cong\mathrm{NS}(A)$ as the Picard number is an
isogeny invariant. So the Picard invariant of $x$ is $0$.

\emph{The detectors.} The homomorphism $\sbm$ (Proposition~\ref{A:p:sb}), the Albanese measure to $\ZZ[\AV_{k}]$ for
$k$ algebraically closed of characteristic $0$ \cite[Theorem~2.2.1]{Joshi18} detect $x$; both send
$\LL=[\mathbb{P}^1]-1$ to $0$. The Burnside ring of Kontsevich and Tschinkel \cite{KontsevichTschinkel19} also
detects the class of $x$, but it receives a homomorphism only from the graded ring $K(\mathrm{Var}^{\dim}_k)$
(Section~\ref{s:rings}), not from $\KVar{k}$. The next proposition explains why the two lists cannot overlap in a
useful way.

\begin{proposition}\label{E:p:profile}
Let $\mu\colon\KVar{k}\to R$ be a ring homomorphism with $\mu(x)\neq0$, where $x=x_I$ as in the standing notation.
Then $\mu(x)$ is a non-zero nilpotent, $\mu[W]\mu(x)=0$ for every non-zero $W\in\addcat(A)$, and if $\mu(\LL)$ is
not a zero divisor of $R$, then $x\LL^n\neq0$ for all $n$.
\end{proposition}

\begin{proof}
$\mu(x)^2=0$. For $0\neq W=A_Q\in\addcat(A)$, $I\oplus Q\cong\OO\oplus Q$ because projective modules of rank $\geq2$
are free (Proposition~\ref{A:p:maximalorders}(a)), so $A_I\times W\cong A\times W$ and $\mu(x)\mu[W]=0$. Finally
$\mu(x\LL^n)=\mu(x)\mu(\LL)^n\neq0$.
\end{proof}

So a ring homomorphism proving $x\LL^n\neq0$ must take values in a non-reduced ring in which no power of $\mu(\LL)$
annihilates $\mu(x)$ (for instance, one in which $\mu(\LL)$ is not a zero divisor); the known detectors are
monoid-ring measures, and they kill $\LL$.
\subsection{Integral motives}\label{E:ss:motives}

Integral Chow motives are not covered by Theorem~\ref{E:t:blind}: integrally, $h(A)$ is not known to decompose as
$\bigoplus_nh^n(A)$ (the Deninger--Murre and Künnemann projectors need denominators). We treat the coefficient
rings $\ZZ[1/d]$ and, integrally, homological, numerical and numerical noncommutative motives; what remains is a
question about torsion cycles (Remark~\ref{E:r:chowZ}).

\begin{lemma}\label{E:l:torsion}
Let $Y$ be an abelian variety over an algebraically closed field of characteristic $0$ and $b\in Y$ a point of order
$n$. Then $n([b]-[0])=0$ in $\mathrm{CH}_0(Y)$, and the translation $t_b$ satisfies $n(t_{b*}-\id)=0$ on
$\mathrm{CH}^*(Y)$.
\end{lemma}

\begin{proof}
Put $u=[b]-[0]$. By Beauville's decomposition $\mathrm{CH}_0(Y)_\QQ=\bigoplus_{s=0}^{\dim Y}\mathrm{CH}_0^{(s)}$ with
$[m]_*=m^s$ on the $s$-th piece \cite{Beauville86}; since $[n]_*u=[nb]-[0]=0$, every component of $u$ vanishes and $u$
is torsion. By Roitman's theorem \cite{Roitman80} the Albanese map is injective on torsion of
$\mathrm{CH}_0(Y)_{\deg 0}$; the torsion class $nu$ has Albanese image $nb=0$, so $nu=0$. For a cycle $Z$,
$t_{b*}Z=m_*([b]\times Z)$ is the Pontryagin product $[b]*Z$, which is bilinear, so $n(t_{b*}Z-Z)=(nu)*Z=0$.
\end{proof}

\begin{theorem}\label{E:t:chowd}
Let $k$ be algebraically closed of characteristic $0$ and $\varphi\colon X\to Y$ an isogeny of degree $d$. Then the
graph $\Gamma_\varphi$ induces an isomorphism $h(X)\cong h(Y)$ of Chow motives with $\ZZ[1/d]$-coefficients. For
$\End(A)=\OO$ and every prime $\ell$ there is an isogeny $A\to A_I$ of degree prime to $\ell$; hence
$h(A_I)\cong h(A)$ in $\mathrm{Chow}(k)_{\ZZ_{(\ell)}}$ for every $\ell$.
\end{theorem}

\begin{proof}
Since $\varphi$ is étale the intersections defining the composites of correspondences are transversal, and
$\Gamma_\varphi\circ{}^t\Gamma_\varphi=d\,\Delta_Y$, ${}^t\Gamma_\varphi\circ\Gamma_\varphi=[X\times_YX]=\sum_{t\in\ker
\varphi}\Gamma_{t_t}$. Here $\Gamma_{t_t}=(t_{(0,t)})_*\Delta_X$ and $t$ has order dividing $d$, so
$\Gamma_{t_t}=\Delta_X$ in $\mathrm{CH}(X\times X)\otimes\ZZ[1/d]$ by Lemma~\ref{E:l:torsion}. Both composites are $d$
times the identity.

For the second claim identify $\Hom(A,A_I)=I$ (Corollary~\ref{A:c:serreideals}). Write $\dim A=2m$; then
$T_\ell A$ is free of rank $m$ over $\OO_\ell$, and an element $a\in I$ acts as an isogeny $A\to A_I$
whose degree has $\ell$-part $[I_\ell T_\ell A:a\,T_\ell A]=|\nrd(a)/\nrd(I)|_\ell^{-2m}$, since left
multiplication by $c\in B_\ell$ on $B_\ell$ has determinant $\nrd(c)^2$. Write $I_\ell=u_\ell\OO_\ell$; as $I$ is dense
in $I_\ell$ we may choose $a\in I\cap u_\ell(1+\ell\OO_\ell)$, and then $\nrd(a)/\nrd(I)\in\ZZ_\ell^\times$.
\end{proof}

For the integral statements we use categories of motives of abelian varieties, which have finitely generated free
Hom groups. Let $\mathcal M_{\hom}$ be the pseudo-abelian category of integral homological motives of complex abelian
varieties: objects $(X,p)$ with $X$ an abelian variety, $\Hom(h(X),h(Y))$ the image of $\mathrm{CH}^{\dim X}(X\times
Y)$ in the torsion-free group $H^{2\dim X}(X\times Y,\ZZ)$; $\mathcal M_{\mathrm{num}}$ is defined with numerical
equivalence. The map $\Hom_{\hom}\to\Hom_{\mathrm{num}}$ is an isomorphism: it is surjective, its source is torsion
free and its kernel is rationally zero because homological and numerical equivalence agree rationally on abelian
varieties \cite{Lieberman68}. Let $\mathcal N$ be the idempotent completion of the category with objects $U(X)$, $X$
an abelian variety, and $\Hom(U(X),U(Y))=K_0(X\times Y)/\!\equiv_{\mathrm{num}}$ (numerical equivalence for the Euler
pairing), composition by convolution of kernels: a full subcategory of the category of integral numerical
noncommutative motives \cite{Tabuada05}. Its Hom groups are torsion free, and finitely generated because the Euler
pairing against finitely many classes spanning them rationally embeds them in some $\ZZ^r$.

The following is a categorical form of Lemma~\ref{D:l:genus}, which treats abelian varieties; we need it for
categories of motives.

\begin{lemma}[genus lemma, categorical form]\label{E:l:genus}
Let $\mathcal A$ be an additive category with split idempotents and finitely generated free Hom groups.
\begin{enumerate}
\item[(a)] A morphism $f\colon M\to N$ that is invertible in $\mathcal A\otimes\ZZ_\ell$ for every prime $\ell$ is
  invertible.
\item[(b)] If $M\otimes\ZZ_\ell\cong N\otimes\ZZ_\ell$ in $\mathcal A\otimes\ZZ_\ell$ for every $\ell$, then
  $\mathfrak N=\Hom(M,N)$ is a locally free right module of rank $1$ over $R=\End(M)$, and evaluation
  $\mathfrak N\otimes_RM\to N$ is an isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The class $c$ of $1$ in the finitely generated group $C=\End(N)/f\circ\Hom(N,M)$ vanishes in $C\otimes\ZZ_\ell$ for
every $\ell$, so $c=0$ and $f$ has a right inverse; likewise a left inverse. (b) If $f_\ell$ is a local isomorphism,
$\mathfrak N_\ell=f_\ell R_\ell$, so $\mathfrak N$ is locally free, hence projective, and $\mathfrak N\otimes_RM$ is a
direct summand of some $M^r$. Evaluation becomes $f_\ell$ after $\otimes\ZZ_\ell$; apply (a).
\end{proof}

\begin{theorem}\label{E:t:integral}
Let $A$ be a complex abelian variety with $\End(A)=\OO$ and $I$ a right ideal. In each of $\mathcal M_{\hom}$,
$\mathcal M_{\mathrm{num}}$ and $\mathcal N$,
\[h(A_I)\oplus h(A)\cong h(A)^{\oplus2}\qquad\text{resp.}\qquad U(A_I)\oplus U(A)\cong U(A)^{\oplus2}.\]
In particular the classes of $h(A_I)$ and $h(A)$ (resp.\ $U(A_I)$ and $U(A)$) agree in $\Kadd$.
\end{theorem}

\begin{proof}
We give the proof in $\mathcal A=\mathcal M_{\hom}$ and indicate the changes afterwards. Put $R=\End(h(A))$, a
$\ZZ$-order in $R_\QQ$. The algebra $R_\QQ$ is semisimple by Jannsen's theorem \cite{Jannsen92} and Lieberman's
theorem, and it acts faithfully on $H_\bullet(A,\QQ)=\bigwedge^\bullet V$, $V=H_1(A,\QQ)$, by the Künneth formula and
Poincaré duality.

\emph{Step 1: local isomorphisms.} For an isogeny $\psi$ of degree $d$ between abelian varieties, the two composites
of $\Gamma_\psi$ and ${}^t\Gamma_\psi$ are $d$ times the identity already in cohomology (translations act trivially on
cohomology). By Theorem~\ref{E:t:chowd} there are isogenies $A\to A_I$ of degree prime to any given $\ell$, so
Lemma~\ref{E:l:genus}(b) applies: $\mathfrak N=\Hom(h(A),h(A_I))$ is locally free of rank one over $R$ and
$h(A_I)\cong\mathfrak N\otimes_Rh(A)$.

\emph{Step 2: the idèle of $\mathfrak N$.} For $b\in B^\times$ write $b=\gamma/n$ with $\gamma\in\OO$, $n\in\ZZ$, and
put $h_*(b)=\gamma_*\circ[n]_*^{-1}\in R_\QQ^\times$; on $\bigwedge^\bullet V$ it acts as $\bigwedge^\bullet b$. Thus
$h_*$ is the restriction to $\QQ$-points of a morphism of algebraic groups $GL_1(B)\to GL_1(R_\QQ)$ (the image of the
Zariski dense subgroup $B^\times$ lies in the closed subgroup $GL_1(R_\QQ)$), it extends to the polynomial map
$b\mapsto\bigwedge^\bullet b$ on $B$, and $h_*(\OO)\subseteq R$. Fix $a\in I$ (an isogeny $\varphi\colon A\to A_I$) and,
for each $\ell$, $a_\ell\in I$ with $\nrd(a_\ell)/\nrd(I)\in\ZZ_\ell^\times$, taking $a_\ell=a$ when $\ell\nmid\deg a$.
Put $\beta_\ell=a^{-1}a_\ell\in B^\times$. Then $\mathfrak N_0:=\varphi_*^{-1}\mathfrak N\subset R_\QQ$ is a right
$R$-lattice isomorphic to $\mathfrak N$, with $\mathfrak N_0\otimes\ZZ_\ell=\alpha_\ell R_\ell$,
$\alpha_\ell=h_*(\beta_\ell)$, and $\alpha_\ell=1$ for almost all $\ell$. By Fröhlich's description of the locally
free class group \cite{Frohlich75} (see also \cite{CurtisReiner87}),
\[\operatorname{Cl}(R)\cong J(C)\big/\bigl(C^\times_+\cdot\Nrd(\textstyle\prod_\ell R_\ell^\times)\bigr),\qquad
[\mathfrak N]\mapsto\Nrd(\alpha),\]
where $C=\prod_jC_j$ is the centre of $R_\QQ=\prod_jR_{\QQ,j}$, $J(C)$ its group of finite idèles and $C^\times_+$ the
elements positive at the real places ramified in $R_\QQ$.

\emph{Step 3: characters.} For each $j$, $\Nrd_j\circ h_*$ is a homomorphism of algebraic groups
$GL_1(B)\to R_{C_j/\QQ}\mathbb G_m$, i.e.\ a character of $GL_1(B\otimes C_j)$ over $C_j$. The characters of
$GL_1(B\otimes C_j)$ kill the derived group $SL_1(B\otimes C_j)$ and are therefore powers of the reduced norm. Hence
there are $k_j\in\ZZ$ with $\Nrd_j(h_*(b))=\nrd(b)^{k_j}$ for all $b\in(B\otimes F)^\times$, for every field
$F\supseteq\QQ$, in particular $F=\QQ_\ell$.

\emph{Step 4: triviality.} Let $t=\nrd(a)/\nrd(I)\in\ZZ_{>0}$ and $q_\ell=\nrd(\beta_\ell)$. Then
$u_\ell:=q_\ell t=\nrd(a_\ell)/\nrd(I)\in\ZZ_\ell^\times$ for every $\ell$ (for $\ell\nmid\deg a$, $q_\ell=1$ and $t$ is an
$\ell$-unit). Hence $\Nrd_j(\alpha)=t^{-k_j}u^{k_j}$ with $u=(u_\ell)\in\widehat\ZZ^\times$. Here
$t^{-k_j}\in\QQ_{>0}\subseteq C_{j,+}^\times$. Since $\OO$ is maximal, $\nrd(\OO_\ell^\times)=\ZZ_\ell^\times$ for all
$\ell$; choose $\gamma\in\prod_\ell\OO_\ell^\times$ with $\nrd(\gamma)=u$. By continuity
$h_*(\OO_\ell)\subseteq\overline{h_*(\OO)}\subseteq R_\ell$, and $h_*$ is multiplicative, so
$h_*(\gamma)\in\prod_\ell R_\ell^\times$ with $\Nrd_j(h_*(\gamma))=u^{k_j}$. Therefore $[\mathfrak N]=0$: $\mathfrak N$
is stably free.

\emph{Step 5: cancellation.} $\mathfrak N\oplus R^r\cong R^{r+1}$ for some $r$, so
$(\mathfrak N\oplus R)\oplus R^{r-1}\cong R^{r+1}$, and Lemma~\ref{A:l:rankone}(b) (Jacobinski's theorem for $M_2(R_\QQ)$,
which satisfies the Eichler condition) gives $\mathfrak N\oplus R\cong R^2$. Apply $-\otimes_Rh(A)$.

The case $\mathcal M_{\mathrm{num}}$ follows, the Hom groups being the same. For $\mathcal N$: for abelian varieties
$X,Y$ the Todd classes are trivial, so by Grothendieck--Riemann--Roch the Chern character identifies
$\Hom_{\mathcal N}(U(X),U(Y))\otimes\QQ$ with $\bigoplus_i\mathrm{CH}^i_{\mathrm{num}}(X\times Y)_\QQ$, compatibly with
composition, and $\operatorname{ch}(\mathcal O_{\Gamma_\psi})=[\Gamma_\psi]$ for a homomorphism $\psi$ (the normal
bundle of its graph is trivial). The composites in Step 1 become $\sum_t[\mathcal O_{\Gamma_{t_t}}]$ and
$\sum_\chi[\Delta_*L_\chi]$ ($L_\chi\in\operatorname{Pic}^0$ torsion), both numerically $d$ times the identity; $h_*(b)$
again acts on $H^\bullet$ as $\bigwedge^\bullet b$; and $R_\QQ=\End(U(A))\otimes\QQ$ is semisimple. For the last point
note that $R_\QQ$ is $\ZZ$-graded by codimension shift, so its Jacobson radical is graded: it is stable under the
algebra automorphisms $\sigma_\lambda$ ($\lambda\in\QQ^\times$) acting by $\lambda^e$ in degree $e$, and a subspace
stable under infinitely many $\sigma_\lambda$ is graded (Vandermonde). A homogeneous radical element $f$ of degree $e$ satisfies
$\deg(f\cdot{}^tg)=\operatorname{str}(g\circ f\mid H^\bullet)=0$ for every homogeneous $g$ of degree $-e$ because
$g\circ f$ is a nilpotent degree-preserving endomorphism, and trivially for $g$ of other degrees; so $f$ is
numerically trivial, as in \cite{Jannsen92}. Steps 2--5 then apply verbatim.
\end{proof}

\begin{remark}\label{E:r:chowZ}
Let $\delta=[h(A_I)]-[h(A)]\in\Kadd(\mathrm{Chow}(\CC)_\ZZ)$. Then $\delta^2=0$, and $\delta$ dies in $\Kadd$ of
$\mathrm{Chow}_{\ZZ_{(\ell)}}$ for every $\ell$ and of $\mathcal M_{\hom}$. If $K_M=\ker(\End_{\mathrm{Chow}}(M)\to
\End_{\hom}(M))$ satisfies $1+K_M\subseteq\End(M)^\times$ for $M=h(A)^{\oplus2}$ and $M=h(A_I)\oplus h(A)$, lifting the
isomorphism of Theorem~\ref{E:t:integral} gives $\delta=0$. By Kimura's nilpotence theorem \cite{Kimura05}
$K_M\otimes\QQ$ is nilpotent, so only torsion correspondences matter. We do not know whether $\delta=0$.
\end{remark}
\subsection{L-equivalence of abelian varieties}\label{E:ss:Lequiv}

Smooth projective $X,Y$ are \emph{$\LL$-equivalent} if $([X]-[Y])\LL^n=0$ for some $n$, i.e.\ $[X]=[Y]$ in
$\KVar{k}[\LL^{-1}]$ \cite{KuznetsovShinder18}. The following lemma is Ekedahl's cancellation proposition
\cite[Proposition~3.6]{Ekedahl09} (restated over $\CC$ in \cite[Proposition~6.3]{IMOU20}), whose proof uses the Tate
conjecture proved by Faltings. An elementary proof over every field is Lemma~\ref{D:l:genus}; we restate it in the
form used here.

\begin{lemma}\label{E:l:ekedahl}
Let $k$ be any field and $A,B,C$ abelian varieties over $k$ with $A\times C\cong B\times C$. Put $\Lambda=\End(A)$,
$M=\Hom(A,B)$, $N=\Hom(A,C)$ (right $\Lambda$-modules). Then $M$ is locally free of rank one, evaluation
$M\otimes_\Lambda A\to B$ is an isomorphism, and $M\oplus N\cong\Lambda\oplus N$. If $\Lambda$ is hereditary, $M$ is
stably free.
\end{lemma}

\begin{proof}
The first three assertions are Lemma~\ref{D:l:genus} of Section~\ref{s:nilradical}, where $M$ and $N$ are called
$H$ and $M$. Over a hereditary order the lattice $N$ is projective, so $[M]=[\Lambda]$ in $K_0(\Lambda)$.
\end{proof}

\begin{theorem}\label{E:t:Lclass}
Let $k$ be algebraically closed of characteristic $0$, and $A,B$ abelian varieties over $k$ with $[A]=[B]$ in
$\KVar{k}[\LL^{-1}]$, or, when $k=\CC$, in the completion $\Khat$. Put $\Lambda=\End(A)$.
\begin{enumerate}
\item[(a)] $B\cong M\otimes_\Lambda A$ with $M=\Hom(A,B)$ locally free of rank one and $M\oplus N\cong\Lambda\oplus N$
  for some lattice $N$.
\item[(b)] If $\Lambda$ is hereditary, then $M\oplus\Lambda\cong\Lambda^2$ and $A\times B\cong A\times A$.
\item[(c)] If $\Lambda=\OO$ is a maximal order in a definite quaternion algebra over $\QQ$, the $\LL$-equivalence class
  of $A$ is contained in the set of Serre twists $A_J$, $[J]\in\Cls\OO$; for $D=11$ it is contained in $\{A,A_I\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $k=\CC$. Since $\KVar{\CC}[\LL^{-1}]$ maps to $\Khat$, assume $[A]=[B]$ in $\Khat$. Ekedahl's Picard invariant
(\S\ref{E:ss:catalogue}(d)) gives $\operatorname{Pic}A\times G\cong\operatorname{Pic}B\times G$ for some $G$; taking
identity components, $\widehat A\times G^0\cong\widehat B\times G^0$, and dualising, $A\times C\cong B\times C$. This is
Ekedahl's argument for Poonen's zero divisors \cite[Corollary~3.5]{Ekedahl09}; Lemma~\ref{E:l:ekedahl} gives (a).

For general $k$, a relation $([A]-[B])\LL^n=0$ involves finitely many varieties and isomorphisms, all defined over a
finitely generated field $k_0\subseteq k$; let $k_1$ be the algebraic closure of $k_0$ in $k$ and embed $k_1$ in $\CC$.
Homomorphisms of abelian varieties do not change under extension of algebraically closed fields of characteristic
$0$, so $\Hom(A_\CC,B_\CC)=\Hom(A,B)=M$ and $\End(A_\CC)=\Lambda$. The evaluation map is defined over $k$ and is an
isomorphism over $\CC$, hence over $k$; the module relation in (a) is purely algebraic.

(b) $N$ is projective, so $M\oplus\Lambda^r\cong\Lambda^{r+1}$, and Lemma~\ref{A:l:rankone}(b) gives
$M\oplus\Lambda\cong\Lambda^2$; tensor with $A$. (c) Locally free rank-one right $\OO$-modules are right ideals; for
$D=11$, $h(\OO)=2$ (Example~\ref{A:ex:B11}).
\end{proof}

For $\End(A)=\ZZ$ this is Efimov's theorem that $\LL$-equivalent abelian varieties are isomorphic
\cite[Theorem~3.1]{Efimov18}; for hereditary $\End(A)$ with cancellation it is \cite[Corollary~6.4,
Remark~6.5]{IMOU20}. When cancellation fails, the theorem says that the $\LL$-class of $A$ lies in its stable class.

\begin{theorem}\label{E:t:dual}
Let $B=(-1,-11)_\QQ$, $\OO=\ZZ\langle i,(1+j)/2\rangle$, and let $A$ be a very general member of the family of
\S\ref{A:ss:family} with $m=2$, $T=\operatorname{diag}(i,j)$, lattice $\OO^2$, so that $\End(A)=\OO$
(Theorem~\ref{A:t:existence}). Then $\widehat A\notin\addcat(A)$. Hence $D^b(A)\simeq D^b(\widehat A)$ but
$[A]\neq[\widehat A]$ in $\Khat$; in particular $A$ and $\widehat A$ are not $\LL$-equivalent.
\end{theorem}

\begin{proof}
$E(v,w)=\trd(v_1i\bar w_1)+\trd(v_2j\bar w_2)$ is integral on $\Lambda=\OO^2$ and is a Riemann form
(Lemma~\ref{A:l:riemann}). The element $j\in\OO$ has $\nrd j=11$ and normalises $\OO$ ($jij^{-1}=-i$,
$j\frac{1+j}2j^{-1}=\frac{1+j}2$), so $\mathfrak P=j\OO=\OO j$ is the two-sided prime over $11$, $\bar{\mathfrak P}=\mathfrak P$,
and the trace dual $\{b:\trd(b\OO)\subseteq\ZZ\}$ of the maximal order is the inverse different $\mathfrak P^{-1}$.
Via the polarization, $H_1(\widehat A,\ZZ)$ is identified with $\Lambda^E=\{w:E(\Lambda,w)\subseteq\ZZ\}$, inside
$V=B^2$ with the same complex structure. Now $w\in\Lambda^E$ iff $i\bar w_1\in\mathfrak P^{-1}$ and $j\bar
w_2\in\mathfrak P^{-1}$, i.e.\ $\Lambda^E=\mathfrak P^{-1}\oplus\mathfrak P^{-2}$. The commutant of the complex
structure in $\End_\QQ(V)$ is $B$ acting on the left, so
$\Hom(A,\widehat A)=\{b\in B:b\OO^2\subseteq\Lambda^E\}=\mathfrak P^{-1}$, and the image of evaluation
$\mathfrak P^{-1}\otimes_\OO A\to\widehat A$ on $H_1$ is $\mathfrak P^{-1}\oplus\mathfrak P^{-1}$, of index $121$ in
$\Lambda^E$. If $\widehat A$ were in $\addcat(A)$, evaluation $\Hom(A,\widehat A)\otimes_\OO A\to\widehat A$ would be an
isomorphism (Proposition~\ref{A:p:serre}). Mukai's theorem \cite{Mukai81} gives $D^b(A)\simeq D^b(\widehat A)$, and
Theorem~\ref{E:t:Lclass}(a) excludes $[A]=[\widehat A]$ in $\Khat$.
\end{proof}

D-equivalent abelian varieties that are not $\LL$-equivalent were found by Efimov and by Ito, Miura, Okawa and
Ueda, with $\End=\ZZ$ \cite[Theorem~3.1]{Efimov18}, \cite[Theorem~1.5]{IMOU20}; we are not aware of earlier examples
with non-commutative endomorphism ring.

\begin{remark}\label{E:r:imou}
The first sentence of \cite[Theorem~1.5]{IMOU20} asserts $[A]\neq[\widehat A]$ in $\Khat$ for every complex abelian
variety with $A\not\cong\widehat A$. The proof given there deduces it from \cite[Corollary~6.4]{IMOU20}, which assumes
$\End(\operatorname{Pic}^0)\cong\ZZ$ (and, by Remark~6.5 there, extends to hereditary rings with cancellation); this
covers the existence statement of the theorem, which is what that paper uses. Theorem~\ref{E:t:Lclass} shows that the
general assertion holds whenever $\widehat A$ is not of the form $M\otimes_{\End A}A$ with $M$ locally free of rank one
and $M\oplus N\cong\End(A)\oplus N$ for some lattice $N$. If $\End(A)=\OO$ and $\widehat A\cong A_J$ with $[J]\neq[\OO]$, the assertion
for $A$ is equivalent to the non-vanishing of $x_J$ in $\Khat$, a case of Question~\ref{E:q:loc}.
\end{remark}

\begin{corollary}\label{E:c:localisation}
Let $k$ be algebraically closed of characteristic $0$, $\End(A)=\OO$ with $D=11$, and $x=[A_I]-[A]$. The following
are equivalent: (i) $x\LL^n\neq0$ for all $n\geq0$; (ii) $A_I$ and $A$ are not $\LL$-equivalent; (iii) every abelian
variety $\LL$-equivalent to $A$ is isomorphic to $A$; (iv) every abelian variety $\LL$-equivalent to $A$ is
D-equivalent to $A$ (for $k=\CC$). If they fail and $n\geq1$ is minimal with $x\LL^n=0$, then $y=x\LL^{n-1}$ satisfies
$y\neq0$, $y^2=0$, $\LL y=0$, and $A_I,A$ are $\LL$-equivalent, non-isomorphic abelian varieties with
non-isomorphic endomorphism rings (and, for $k=\CC$, not D-equivalent). Moreover $x\neq0$ in $\Khat$ implies (i).
\end{corollary}

\begin{proof}
(i)$\Leftrightarrow$(ii) is the definition, and (ii)$\Leftrightarrow$(iii) is Theorem~\ref{E:t:Lclass}(c). For (iv):
$A_I$ is not D-equivalent to $A$ (Corollary~\ref{E:c:AI}), and $A$ is. The rest follows from $x\neq0$, $x^2=0$
and $\End(A_I)\cong\OO_l(I)\not\cong\OO$ (Example~\ref{A:ex:B11}).
\end{proof}

\begin{question}\label{E:q:loc}
Is $x\LL^n\neq0$ for all $n$? Is $x\neq0$ in $\Khat$, or in the Grothendieck ring of stacks
$\KVar{k}[\LL^{-1},(\LL^n-1)^{-1}:n\geq1]$ (Ekedahl \cite{Ekedahl09})? Is $\KVar{\CC}[\LL^{-1}]$ reduced?
\end{question}

This contains Question~\ref{A:q:localization}; it is the first of the open problems of Section~\ref{s:open}.

\subsection{The annihilator of L}\label{E:ss:annL}

Let $(X,Y)$ be the pair of Calabi--Yau threefolds of Ito, Miura, Okawa and Ueda, zero loci of a general section in the
two $G_2$-Grassmannians $F_1=G_2/P_1$ and $F_2=G_2/P_2$ over an algebraically closed field $k$ of characteristic $0$.
They have Picard groups generated by ample classes of degrees $42$ and $14$, are not birational, and
$([X]-[Y])\LL=0$ \cite[Theorem~1.1, \S2]{IMOU16}. Put $u=[X]-[Y]$.

\begin{lemma}\label{E:l:G2}
(a) $H^1(X,\mathcal O_X)=H^1(Y,\mathcal O_Y)=0$, so $X,Y$ have trivial Albanese varieties.
(b) For $0\le a,b\le n$, $X^a\times Y^{n-a}$ and $X^b\times Y^{n-b}$ are birational only if $a=b$.
(c) Let $S,S'$ be abelian varieties and $W,W'$ smooth projective irreducible varieties with trivial Albanese. If
$S\times W$ and $S'\times W'$ are birational, then $S\cong S'$ and $W$, $W'$ are birational.
\end{lemma}

\begin{proof}
(a) By the Lefschetz principle take $k=\CC$. The zero locus $D$ of the section in $G_2/B$ is a smooth ample divisor
(the line bundle is very ample), and $D\to F_1$ is the blow-up of $F_1$ along $X$ \cite[Lemma~2.1]{IMOU16}. By
Lefschetz, $H^3(D,\QQ)\cong H^3(G_2/B,\QQ)=0$, and the blow-up formula gives $H^3(D,\QQ)\cong H^3(F_1,\QQ)\oplus
H^1(X,\QQ)$. So $H^1(X,\QQ)=0$; likewise for $Y$.

(b) The varieties have trivial canonical class, so a birational map between them is an isomorphism in codimension
one \cite{KollarMori98}; it identifies Picard groups, effective cones and volumes. By (a) and the Künneth formula for
Picard groups, $\operatorname{Pic}(X^aY^{n-a})=\bigoplus_i\ZZ H_i$ with $H_i$ the pull-back of the ample generator
of the $i$-th factor. Curves $C_i$ in the $i$-th factor (times a point) form covering families with $C_i\cdot
H_l=0$ for $l\neq i$ and $C_i\cdot H_i>0$, so the effective cone is the orthant spanned by the $H_i$, whose primitive
ray generators are therefore permuted. Thus $\sum H_i$ goes to $\sum H_i'$, and
$\operatorname{vol}(\sum H_i)=\frac{(3n)!}{6^n}42^a14^{n-a}$. Equality forces $3^a=3^b$.

(c) Albanese varieties are birational invariants and $\operatorname{Alb}(S\times W)=S$, so $S\cong S'$, and the
birational map $\phi$ commutes with the projections up to an isomorphism $\psi\colon S\to S'$ (a morphism $W\to S'$ is
constant). If $\phi$ is an isomorphism $U\to U'$ of dense opens, then for $s$ in a dense open subset of $S$ it
restricts to an isomorphism of the dense opens $U\cap(\{s\}\times W)$ and $U'\cap(\{\psi(s)\}\times W')$.
\end{proof}

\begin{theorem}\label{E:t:annL}
Let $k$ be algebraically closed of characteristic $0$, $A/k$ an abelian variety, $\Lambda=\End(A)$, $P$ with
$P\oplus\Lambda\cong\Lambda^2$, $P\not\cong\Lambda$, and $x=[A_P]-[A]$.
\begin{enumerate}
\item[(A)] $u$ is not nilpotent and $\LL u=0$. Hence $\LL$ is a zero divisor in the reduced ring $\KVar{k}/\Nil(\KVar{k})$ ($\LL$ is
  not nilpotent, as $\chi_c(\LL)=1$).
\item[(B)] $y=x\,u$ satisfies $y\neq0$, $y^2=0$, $\LL y=0$ and $y\notin\LL\cdot\KVar{k}$.
\item[(C)] Let $k=\CC$, $\End(A)=\OO$ maximal with $h(\OO)\geq2$, $I$ non-principal. There are $2^{\aleph_0}$ pairwise
  non-isogenous $A_t$ ($t\in\mathcal T$) with $\End(A_t)=\OO$; the elements $y_t=([A_{t,I}]-[A_t])u$ are $\ZZ$-linearly
  independent modulo $(\LL)$ and lie in $\Nil\cap\operatorname{Ann}(\LL)$.
\item[(D)] In (C), for distinct $t_1,\dots,t_n$, $s=y_{t_1}+\dots+y_{t_n}$ satisfies $s^n\neq0=s^{n+1}$. So
  $\Nil\cap\operatorname{Ann}(\LL)$ is not nilpotent.
\end{enumerate}
\end{theorem}

\begin{proof}
All varieties below are smooth projective and not uniruled, so (by the uniqueness of the MRC quotient
\cite{KollarMiyaokaMori92}) two of them of the same dimension have the same class in $\SB_k$ only if they are
birational. We use the ring homomorphism $\sbm\colon\KVar{k}\to\ZZ[\SB_k]$ with kernel $(\LL)$
(Proposition~\ref{A:p:sb}, Remark~\ref{A:r:sbring}).

(A) $\sbm(u^n)=\sum_a\binom na(-1)^{n-a}\SB(X^aY^{n-a})$ has coefficient $1$ at $\SB(X^n)$ by
Lemma~\ref{E:l:G2}(b). So $u^n\neq0$, and $\bar u\neq0$, $\LL\bar u=0$ in the reduced quotient.

(B) $y^2=x^2u^2=0$ and $\LL y=x\LL u=0$. Next, $\sbm(y)=\SB(A_PX)-\SB(A_PY)-\SB(AX)+\SB(AY)$, and by
Lemma~\ref{E:l:G2}(c) with $A_P\not\cong A$ and $X,Y$ not birational, the four classes are distinct. So
$\sbm(y)\neq0$.

(C) In the family of Theorem~\ref{A:t:existence} (lattice $\OO^m$) the conditions defining the very general locus
depend only on the complex structure $J_g$, so the set of $J_g$ with $\End(A_g)=\OO$ is comeagre in the
positive-dimensional manifold of all $J_g$ and has cardinality $2^{\aleph_0}$. An isogeny class contains countably
many isomorphism classes, and for a fixed $A'$ only countably many $J$ give $(V_\RR,J)/\OO^m\cong A'$ (one for each
lattice isomorphism). So there are $2^{\aleph_0}$ pairwise non-isogenous members with $\End=\OO$. These are
simple ($\End^0=B$ is a division algebra), so all $A_{t,I},A_t$ are pairwise non-isomorphic and by
Lemma~\ref{E:l:G2}(c) the supports of the $\sbm(y_t)$ are pairwise disjoint and non-empty.

(D) $s^{n+1}=0$ and $s^n=n!\prod_ky_{t_k}$ since $y_t^2=0$. In $\sbm\bigl(\prod_k([A_{t_k,I}]-[A_{t_k}])\,u^n\bigr)$
the term $\SB(\prod_kA_{t_k,I}\times X^n)$ has coefficient $1$: if
$\prod_kA_{t_k,I}\times X^n$ were birational to $\prod_kW_k\times X^aY^{n-a}$ with $W_k\in\{A_{t_k,I},A_{t_k}\}$, then
$a=n$ and $\prod_kA_{t_k,I}\cong\prod_kW_k$ by Lemma~\ref{E:l:G2}; there are no non-zero homomorphisms between the
non-isogenous simple factors, so the isomorphism is diagonal and $W_k=A_{t_k,I}$ for all $k$. Hence
$\sbm(s^n)\neq0$.
\end{proof}

Nilpotent elements of $\operatorname{Ann}(\LL)$ can also be built from Borisov's pair
\cite[Proposition~2.11]{Borisov18}, but the $G_2$ pair gives $\LL y=0$ directly. An abelian variety $A$ as in (B),
with $\End(A)=\OO$ for a maximal order of class number $2$, exists over every algebraically closed field of
characteristic $0$: over $\CC$ by Theorem~\ref{A:t:mainC}, and in general by Corollary~\ref{C:c:dimfour}. So
(B) holds over every such field.

\begin{proposition}\label{E:p:zakharevich}
In the situation of Theorem~\ref{E:t:annL}(B) put $\mathfrak X=(A_P\times X)\sqcup(A\times Y)$ and
$\mathfrak Y=(A_P\times Y)\sqcup(A\times X)$. Then $[\mathfrak X]-[\mathfrak Y]=y$ is a non-zero element of square
zero, $[\mathfrak X\times\mathbb A^n]=[\mathfrak Y\times\mathbb A^n]$ for all $n\geq1$, and for no $n\geq0$ is
$\mathfrak X\times\mathbb A^n$ piecewise isomorphic to $\mathfrak Y\times\mathbb A^n$.
\end{proposition}

\begin{proof}
The first two claims are expansion and $\LL y=0$. A piecewise isomorphism between varieties of pure dimension $e$
makes every $e$-dimensional irreducible component of the source birational to one of the target. The components of
$\mathfrak X\times\mathbb A^n$ are birational to $A_P\times X\times\mathbb P^n$ and $A\times Y\times\mathbb P^n$; if
$A_P\times X\times\mathbb A^n$ were birational to $A_P\times Y\times\mathbb A^n$ or to $A\times X\times\mathbb A^n$, then
comparing MRC quotients $A_P\times X$ would be birational to $A_P\times Y$ or $A\times X$, contradicting
Lemma~\ref{E:l:G2}(c).
\end{proof}

Over fields of characteristic $0$, Zakharevich proved that every $\chi$ with $\LL\chi=0$ is $[\mathfrak X]-[\mathfrak
Y]$ with $[\mathfrak X\times\mathbb A^1]=[\mathfrak Y\times\mathbb A^1]$ and $\mathfrak X\times\mathbb A^1$, $\mathfrak
Y\times\mathbb A^1$ not piecewise isomorphic \cite[Theorem~D]{Zakharevich17}; explicit pairs were given by Borisov
\cite[Theorem~2.13]{Borisov18} and Ito, Miura, Okawa and Ueda \cite{IMOU16}. Proposition~\ref{E:p:zakharevich} gives an
explicit pair whose difference is a non-zero nilpotent. By contrast, over an algebraically closed field of
characteristic $0$, $[\mathfrak X]=[\mathfrak Y]$ forces a piecewise isomorphism when $\mathfrak X$ contains only
finitely many rational curves, e.g.\ for abelian varieties \cite[Theorem~5]{LiuSebag10}.
\section{Derived categories}\label{s:derived}

The pair $(A_I,A)$ is invisible to the standard realizations of Section~\ref{s:blind}, but it is seen by the derived
category: $D^b(A_I)\not\simeq D^b(A)$. The reason is a derived invariant of abelian varieties with quaternionic
multiplication, the conjugacy class of the endomorphism order, valid for every order (Theorem~\ref{E:t:type}). We
then classify Fourier--Mukai partners among Serre twists (Theorem~\ref{E:t:FM}), show that $A\times\widehat A\cong
A_I\times\widehat A_I$ although no isomorphism is isometric (Proposition~\ref{E:p:nonisometric}), record what the
Bondal--Larsen--Lunts measure can and cannot see (Proposition~\ref{E:p:dgkill}), and show that D-equivalence and
nilpotence of $[A]-[A']$ are independent (Proposition~\ref{E:p:independent}). Throughout $k=\CC$ and $B$ is a
definite quaternion algebra over $\QQ$.

\subsection{The endomorphism order is a derived invariant}\label{E:ss:type}

For a complex abelian variety $A$ with $\End^0(A)\cong B$, put $V=H_1(A,\QQ)$, a left $B$-module, and
$\Lambda=H_1(A,\ZZ)$; then $\End(A)=\{b\in B:b\Lambda\subseteq\Lambda\}$. Let $E$ be a Riemann form. Its Rosati
involution is a positive involution of $B$, hence the canonical involution: an involution $b\mapsto c\bar bc^{-1}$
with $c$ pure is not positive, since a pure $d$ anticommuting with $c$ is symmetric with $\trd(d^2)<0$. So
$E(bv,w)=E(v,\bar bw)$. For a lattice $L\subset V$ put $L^E=\{v:E(v,L)\subseteq\ZZ\}$ and
$\OO_L=\{b\in B:bL\subseteq L\}$. If $bL\subseteq L$ then $E(\bar bv,L)=E(v,bL)\subseteq\ZZ$ for $v\in L^E$; with
$(L^E)^E=L$ this gives $\OO_{L^E}=\overline{\OO_L}=\OO_L$, every order being stable under $b\mapsto\trd(b)-b$.

\begin{theorem}\label{E:t:type}
Let $A_1,A_2$ be complex abelian varieties with $\End^0(A_1)\cong B$. If $D^b(A_1)\simeq D^b(A_2)$, then
$\End(A_1)\cong\End(A_2)$; more precisely, under any identification $\End^0(A_1)=\End^0(A_2)=B$ the two orders are
conjugate by an element of $B^\times$. Moreover every Hodge isometry of $H_1(A_1\times\widehat A_1,\QQ)$ with Orlov's form
has the form $\gamma\otimes\beta$ below.
\end{theorem}

\begin{proof}
\emph{Orlov.} A derived equivalence gives an isometric isomorphism $A_1\times\widehat A_1\cong A_2\times\widehat A_2$
\cite[Theorem~2.19]{Orlov02} (theorem numbers of arXiv:alg-geom/9712017v4), i.e.\ an isomorphism whose map on $H_1$ is an isometry for
$Q((x,l),(y,m))=l(y)+m(x)$ on $\Lambda_i\oplus\Lambda_i^\vee$ \cite[Proposition~2.21]{Orlov02}. In particular $A_2$ is
isogenous to $A_1$ ($A_1$ is simple and $\widehat A_i\sim A_i$). Fix an isogeny $A_2\to A_1$ and use it to view
$\Lambda_2=H_1(A_2,\ZZ)$ as a lattice in $V=H_1(A_1,\QQ)$ with the same complex structure and $B$-action.

\emph{The space $W$.} Via $v\mapsto E(v,\cdot)$, which is an isomorphism of rational Hodge structures
$V\to H_1(\widehat A_i,\QQ)$, put $W=V\oplus V$ with $Q((v_1,v_2),(w_1,w_2))=E(v_2,w_1)+E(w_2,v_1)$; then
$H_1(A_i\times\widehat A_i,\ZZ)$ becomes $M_i=\Lambda_i\oplus\Lambda_i^E$, and the isometric isomorphism gives a Hodge
isometry $g$ of $(W,Q)$ with $gM_1=M_2$.

\emph{Hodge isometries.} $\End_{\mathrm{Hdg}}(W)=M_2(B)=M_2(\QQ)\otimes B$, with $B$ acting on both copies of $V$ and
$M_2(\QQ)$ on the coordinates. A direct computation from $E(bv,w)=E(v,\bar bw)$ shows that the adjoint involution of $Q$
is $\tau(\gamma\otimes b)=\operatorname{adj}(\gamma)\otimes\bar b$, where $\operatorname{adj}(\gamma)=\operatorname{tr}
(\gamma)-\gamma$; so $\tau(g)g=1$. Since $\operatorname{adj}$ is $+1$ on scalars and $-1$ on $\mathfrak{sl}_2$, and
the bar is $+1$ on $\QQ$ and $-1$ on $B^0=\{\trd=0\}$,
\[\mathfrak g=\{X:\tau(X)=-X\}=(\mathfrak{sl}_2(\QQ)\otimes1)\oplus(1\otimes B^0),\]
a sum of two commuting simple three-dimensional ideals. They are not isomorphic: $\mathfrak{sl}_2(\QQ)$ has non-zero
ad-nilpotent elements, while $B^0\otimes\RR\cong\mathfrak{su}(2)$ has definite Killing form, so ad-nilpotent elements of
$B^0$ vanish. As $\tau(g)=g^{-1}$, $\operatorname{Ad}(g)$ is a Lie automorphism of $\mathfrak g$, so it fixes each simple
ideal: $g(1\otimes B)g^{-1}=1\otimes B$. By Skolem--Noether, $g(1\otimes b)g^{-1}=1\otimes\beta b\beta^{-1}$ for some
$\beta\in B^\times$; then $g(1\otimes\beta)^{-1}$ centralises $1\otimes B$, so lies in $M_2(\QQ)\otimes1$, and
$g=\gamma\otimes\beta$ with $\gamma\in GL_2(\QQ)$ and $\det\gamma\cdot\nrd\beta=1$.

\emph{The invariant.} For a lattice $M\subset W$ put $\OO_M=\{b:(1\otimes b)M\subseteq M\}$. Since
$(1\otimes b)(\gamma\otimes\beta)=(\gamma\otimes\beta)(1\otimes\beta^{-1}b\beta)$, $\OO_{gM}=\beta\OO_M\beta^{-1}$. And
$\OO_{M_i}=\OO_{\Lambda_i}\cap\OO_{\Lambda_i^E}=\End(A_i)$. Hence $\End(A_2)=\beta\End(A_1)\beta^{-1}$.
\end{proof}

\begin{corollary}\label{E:c:AI}
Let $\End(A)=\Lambda$ be any order in $B$ and $P$ a locally principal right $\Lambda$-ideal with $\OO_l(P)$ not
conjugate to $\Lambda$. Then $D^b(A_P)\not\simeq D^b(A)$. In particular, for $\End(A)=\OO$ maximal and $D=11$,
$D^b(A_I)\not\simeq D^b(A)$, while $A_I\times A\cong A\times A$ and $x=[A_I]-[A]$ is a non-zero element of square zero.
\end{corollary}

\begin{proof}
$\End(A_P)=\End_\Lambda(P)=\OO_l(P)$ (Proposition~\ref{A:p:serre}(c)). For $D=11$ the left orders of the two ideal
classes have unit groups of orders $4$ and $6$ (Example~\ref{A:ex:B11}), so they are not isomorphic.
\end{proof}

\begin{proposition}\label{E:p:nonisometric}
Let $\End(A)=\OO$ be maximal and $I$ a right ideal. Then $A\times\widehat A\cong A_I\times\widehat A_I$ as abelian
varieties; for $D=11$ and $I$ non-principal no such isomorphism is isometric.
\end{proposition}

\begin{proof}
With $n=\nrd(I)$, $\bar II=n\OO$ and $I\bar I=n\OO_l(I)$ give $(I\Lambda)^E=\{v:\bar Iv\subseteq\Lambda^E\}=n^{-1}I\Lambda^E$.
So in $W$, $H_1(A_I\times\widehat A_I,\ZZ)=I\Lambda\oplus n^{-1}I\Lambda^E$. Let $R_X=\End(A\times\widehat A)$, an order in
$M_2(B)$ containing $\operatorname{diag}(\OO,\OO)$ ($\OO_{\Lambda^E}=\OO$). Locally $I_\ell=u_\ell\OO_\ell$, so
$\mathfrak N=\Hom(A\times\widehat A,A_I\times\widehat A_I)$ satisfies
$\mathfrak N_\ell=\operatorname{diag}(u_\ell,n^{-1}u_\ell)R_{X,\ell}$: it is locally free of rank one over $R_X$. The
algebra $M_2(B)$ has centre $\QQ$ and satisfies the Eichler condition, and
$\Nrd(R_{X,\ell}^\times)\supseteq\nrd(\OO_\ell^\times)=\ZZ_\ell^\times$ (use $\operatorname{diag}(\gamma,1)$). By Fröhlich's
description, $\operatorname{Cl}(R_X)$ is a quotient of $\mathbb A_f^\times/\QQ_{>0}\widehat\ZZ^\times=1$, so $\mathfrak N$
is stably free, hence free by Jacobinski's cancellation theorem \cite[Theorem~4.1]{Jacobinski68}. Lemma~\ref{E:l:genus}(b)
gives $A_I\times\widehat A_I\cong\mathfrak N\otimes_{R_X}(A\times\widehat A)\cong A\times\widehat A$. An isometric
isomorphism would make $\OO_l(I)$ conjugate to $\OO$ (proof of Theorem~\ref{E:t:type}).
\end{proof}

So for $(A_I,A)$ the necessary condition ``$A_1\times\widehat A_1\cong A_2\times\widehat A_2$'' of Orlov's theorem
holds and the isometry condition fails.

\subsection{Fourier--Mukai partners among Serre twists}\label{E:ss:FM}

Let $\End(A)=\OO$ be maximal, of discriminant $D$. Invertible two-sided fractional $\OO$-ideals form a free abelian
group on the primes $p\OO$ ($p\nmid D$) and $\mathfrak P_p$ ($p\mid D$, $\mathfrak P_p^2=p\OO$) \cite{Voight21}. Modulo
$\QQ^\times$ this gives $\mathcal T\cong\bigoplus_{p\mid D}\ZZ/2$, $[\mathfrak Q]\mapsto(v_{\mathfrak P_p}(\mathfrak
Q)\bmod 2)_p$. Let $\mathcal H\subseteq\mathcal T$ be the image of the normaliser $N(\OO)$, $\beta\mapsto\beta\OO$. For a
two-sided $\mathfrak Q$, $A_{\mathfrak Q}\cong A_{\mathfrak Q'}$ iff $\mathfrak Q'=\beta\mathfrak Q$ with $\beta\in N(\OO)$
(Lemma~\ref{A:l:homideals}), i.e.\ iff $[\mathfrak Q]=[\mathfrak Q']$ in $\mathcal T/\mathcal H$.

For $p\mid D$ let $\OO_p$ be the maximal order of the division algebra $B_p$, $\pi$ a uniformiser
($\pi\OO_p=\OO_p\pi$, $\pi^2\in p\OO_p^\times$). $\Lambda_p$ is free over $\OO_p$, and by the elementary divisor theorem
over $\OO_p$ there is a basis $f_1,\dots,f_m$ of $\Lambda_p$ with $\Lambda_p^E=\bigoplus_i\OO_p\pi^{c_i}f_i$. Put
\[S(A)=\{p\mid D:\ \Lambda^E_p=\pi^c\Lambda_p\text{ for some odd }c\}=\{p\mid D: c_1=\dots=c_m\text{ odd}\}.\]
This does not depend on $E$: since the Rosati involution is the canonical one, $\mathrm{NS}(A)_\QQ\cong\QQ$ and $E$ is
unique up to $\QQ^\times$, and replacing $E$ by $qE$ shifts all $c_i$ by $-2v_p(q)$.

\begin{theorem}\label{E:t:FM}
For an invertible two-sided $\OO$-ideal $\mathfrak P$: $D^b(A_{\mathfrak P})\simeq D^b(A)$ if and only if
$[\mathfrak P]\in\mathcal H+\langle e_p:p\in S(A)\rangle$ in $\mathcal T$.
\end{theorem}

\begin{proof}
\emph{Step 1.} For two-sided $\mathfrak Q$, $\bar{\mathfrak Q}^{-1}=\nrd(\mathfrak Q)^{-1}\mathfrak Q$ gives
$(\mathfrak Q\Lambda)^E=\nrd(\mathfrak Q)^{-1}\mathfrak Q\Lambda^E$; put
$M_{\mathfrak Q}=\mathfrak Q\Lambda\oplus\nrd(\mathfrak Q)^{-1}\mathfrak Q\Lambda^E\subset W$, the lattice of
$A_{\mathfrak Q}\times\widehat A_{\mathfrak Q}$. By Orlov's theorem and its converse \cite[Theorem~4.13]{Orlov02},
together with \cite[Proposition~2.21]{Orlov02}, $D^b(A_{\mathfrak P})\simeq D^b(A)$ iff some Hodge isometry maps $M_\OO$
onto $M_{\mathfrak P}$; by Theorem~\ref{E:t:type} these are the $\gamma\otimes\beta$ with $\det\gamma\,\nrd\beta=1$.

\emph{Step 2: normalising.} $\OO_{M_\OO}=\OO=\OO_{M_{\mathfrak P}}$, so $\beta\in N(\OO)$. For $\beta\in N(\OO)$ with
$\nu=\nrd\beta$ one checks $(1\otimes\beta)M_\OO=(\operatorname{diag}(1,\nu)\otimes1)M_{\beta\OO}$ and
$(1\otimes\beta^{-1})M_{\mathfrak P}=(\operatorname{diag}(1,\nu^{-1})\otimes1)M_{\beta^{-1}\mathfrak P}$. It follows that
$D^b(A_{\mathfrak P})\simeq D^b(A)$ iff there is $\beta\in N(\OO)$ with $M_{\beta^{-1}\mathfrak P}\in SL_2(\QQ)\cdot M_\OO$.

\emph{Step 3: local--global.} For two-sided $\mathfrak Q$, $M_{\mathfrak Q}\in SL_2(\QQ)M_\OO$ iff
$M_{\mathfrak Q,\ell}\in SL_2(\QQ_\ell)M_{\OO,\ell}$ for every $\ell$. Indeed the stabiliser $K_\ell$ of $M_{\OO,\ell}$ is
open and contains $SL_2(\ZZ_\ell)$ when $\Lambda_\ell^E=\Lambda_\ell$, and $M_{\mathfrak Q,\ell}=M_{\OO,\ell}$ for almost all
$\ell$; given local solutions $\delta_\ell$ (equal to $1$ almost everywhere), strong approximation for $SL_2$ over $\QQ$
\cite{PlatonovRapinchuk94} gives $\delta\in SL_2(\QQ)\cap\prod_\ell\delta_\ell K_\ell$, and then $\delta M_\OO=M_{\mathfrak Q}$.

\emph{Step 4: local analysis.} If $\mathfrak Q_\ell=t\OO_\ell$ with $t\in\QQ_\ell^\times$ (always if $\ell\nmid D$, and
for $p\mid D$ when $v_\pi(\mathfrak Q_p)$ is even) then $M_{\mathfrak Q,\ell}=(\operatorname{diag}(t,t^{-1})\otimes1)
M_{\OO,\ell}$. If $v_\pi(\mathfrak Q_p)=2s+1$, then $\mathfrak Q_p=p^s\pi\OO_p$ and
$M_{\mathfrak Q,p}=(\operatorname{diag}(p^s,p^{-s})\otimes1)M'$ with
$M'=\bigoplus_i(\OO_p\pi f_i\oplus\OO_p\pi^{c_i-1}f_i)$, while $M_{\OO,p}=\bigoplus_i(\OO_pf_i\oplus\OO_p\pi^{c_i}f_i)$. An
element $\delta\otimes1$, $\delta\in SL_2(\QQ_p)$, preserves each summand $B_pf_i\oplus B_pf_i$; writing its elements as
rows $(x,y)\in B_p^2$, it acts by right multiplication by $\delta^{\mathsf T}$ (the entries are central), which commutes
with the left $\OO_p$-structure. So $\delta M_{\OO,p}=M'$ iff for every $i$, with $c=c_i$,
\[N=\operatorname{diag}(1,\pi^c)\,\delta^{\mathsf T}\operatorname{diag}(\pi^{-1},\pi^{1-c})=
\begin{pmatrix}\delta_{11}\pi^{-1}&\delta_{21}\pi^{1-c}\\ \delta_{12}\pi^{c-1}&\delta_{22}\pi\end{pmatrix}\in GL_2(\OO_p).\]
The diagonal entries have odd $\pi$-valuation, so if integral they vanish modulo $\pi$; invertibility over
$\OO_p/\pi\OO_p$ then requires both off-diagonal entries to be units, i.e.\ $2v_p(\delta_{21})=c-1$ and
$2v_p(\delta_{12})=1-c$. Thus $c$ is odd, and since $\delta$ is the same for all $i$, $c_1=\dots=c_m$. Conversely,
if all $c_i=c$ is odd, the matrix
\[\delta=\begin{pmatrix}0&p^{(1-c)/2}\\-p^{(c-1)/2}&0\end{pmatrix}\]
works.
Hence $M_{\mathfrak Q}\in SL_2(\QQ)M_\OO$ iff every $p$ with $v_{\mathfrak P_p}(\mathfrak Q)$ odd lies in $S(A)$.
Combining with Step 2 gives the statement.
\end{proof}

Every Serre twist $A_J$ ($J$ a right ideal) has $\End(A_J)=\OO_l(J)$, $H_1=J\Lambda$, and Riemann form $E$. If
$D^b(A_J)\simeq D^b(A_{J'})$, Theorem~\ref{E:t:type} lets us replace $J'$ by an isomorphic ideal with
$\OO_l(J')=\OO_l(J)=:\OO'$; then $J'=\mathfrak PJ$ with $\mathfrak P=J'J^{-1}$ two-sided invertible for $\OO'$, and
$A_{J'}\cong\mathfrak P\otimes_{\OO'}A_J$. So:

\begin{corollary}\label{E:c:FMall}
(a) $D^b(A_J)\simeq D^b(A_{J'})$ iff, after replacing $J'$ by an isomorphic right ideal, $\OO_l(J')=\OO_l(J)$ and
$[J'J^{-1}]\in\mathcal H_{\OO_l(J)}+\langle e_p:p\in S(A_J)\rangle$. The number of D-equivalence classes among the
$A_J$ is at least the type number.
(b) For $D=11$, $A$ has no Fourier--Mukai partner among its Serre twists other than itself ($j\in N(\OO)$ gives
$\mathcal T=\mathcal H$, and $\OO_l(I)\not\cong\OO$).
(c) If $A$ is principally polarized, so is every $A_J$ (as $(J\Lambda)^E=\nrd(J)^{-1}J\Lambda$), all $S(A_J)$ are
empty, and the $A_J$, $[J]\in\Cls\OO$, are pairwise D-inequivalent. Such $A$ exist for $D=11$ in dimension $6$: in
the family of \S\ref{A:ss:family} take $m=3$, $T=\operatorname{diag}(j^{-1},j^{-1},j^{-1})$; then
$\Lambda^E=\OO^3$ because $\OO j^{-1}=\mathfrak P^{-1}$ is the trace dual of $\OO$.
\end{corollary}

We do not claim that every Fourier--Mukai partner of $A$ is a Serre twist. For the fourfold of
Theorem~\ref{E:t:dual}, $\Lambda^E_{11}=\mathfrak P^{-1}\oplus\mathfrak P^{-2}$, so $c_1,c_2$ have different parity and
$11\notin S(A)$.

\subsection{The dg measure}\label{E:ss:dg}

Let $\mu\colon\KVar{\CC}\to\Gamma_\CC$ be the Bondal--Larsen--Lunts measure to the ring generated by enhanced derived
categories of smooth projective varieties modulo semiorthogonal decompositions,
$[W]\mapsto[D^b(W)]$; it satisfies $\mu(\LL)=1$ (\cite{BondalLarsenLunts04}, section ``Another application: a motivic measure''), \cite[(1.14)--(1.15)]{IMOU20},
\cite{KuznetsovShinder18}. Then $\mu(x)^2=0$, $\mu(x)\mu[W]=0$ for $0\neq W\in\addcat(A)$, and $\mu(xf(\LL))=f(1)\mu(x)$
for $f\in\ZZ[t]$; so $\mu(x)\neq0$ would give $x\LL^n\neq0$ for all $n$. Corollary~\ref{E:c:AI} does not decide
$\mu(x)$.

\begin{proposition}\label{E:p:dgkill}
The image of $\mu(x)$ under the map to $\Kadd$ of Tabuada's category $\mathrm{Hmo}_0\otimes\ZZ[1/d]$
\cite{Tabuada05} vanishes for every isogeny degree $d$ of $A\to A_I$, and so does its image in $\Kadd(\mathcal N)$
(Theorem~\ref{E:t:integral}). Hence every additive invariant of dg categories factoring through either kills
$\mu(x)$.
\end{proposition}

\begin{proof}
For $\varphi\colon A\to A_I$ of degree $d$, the composite $\varphi_*\varphi^*$ is given by the kernel
$\Delta_*\varphi_*\mathcal O_A=\bigoplus_\chi\Delta_*L_\chi$ with $L_\chi\in\operatorname{Pic}^0(A_I)$ of order dividing $d$.
$N=[L_\chi]-1$ is nilpotent in $K_0(A_I)$ and $(1+N)^d=1$, so $N(d+\binom d2N+\cdots)=0$ and $N=0$ after inverting
$d$. The composite $\varphi^*\varphi_*$ has kernel $\sum_t[\mathcal O_{\Gamma_{t_t}}]$, and translation by a point of order
$n\mid d$ is the identity on $K_0(A\times A)\otimes\ZZ[1/n]$: it acts trivially on the graded pieces of the
topological filtration (quotients of Chow groups, Lemma~\ref{E:l:torsion}), so $t_*-1$ is nilpotent, and
$t_*^n=1$ forces $t_*=1$ as before. The case of $\mathcal N$ is Theorem~\ref{E:t:integral}; the map from $\Gamma_\CC$
exists because additive invariants send semiorthogonal decompositions to direct sums.
\end{proof}

So a proof of $\mu(x)\neq0$ needs an integral additive invariant sensitive to torsion classes in $K_0(A\times A_I)$
(the dg analogue of Remark~\ref{E:r:chowZ}), or an invariant of $\Gamma_\CC$ that is not additive.

\begin{proposition}\label{E:p:independent}
(a) $x=[A_I]-[A]$ is a non-zero nilpotent and $D^b(A_I)\not\simeq D^b(A)$ ($D=11$).
(b) Let $A$ be a complex abelian variety with $\End(A)=\ZZ$ and $A\not\cong\widehat A$ (these exist in every dimension
$g\geq2$ \cite[Lemma~6.6]{IMOU20}). Then $D^b(A)\simeq D^b(\widehat A)$ and $[A]-[\widehat A]$ is not nilpotent.
\end{proposition}

\begin{proof}
(a) is Corollary~\ref{E:c:AI}. (b) $\Hom(A,\widehat A)=\ZZ\lambda$ with $\pm\lambda$ a polarization, and
$\deg\lambda\neq1$ since $A\not\cong\widehat A$. Suppose $A^k\cong A^{k-j}\times\widehat A^j$ with $1\le j\le k$.
Lemma~\ref{E:l:ekedahl} with $C=A^{k-j}$ gives $\widehat A^j\cong M\otimes A^j$ with $M$ locally free of rank one over
$M_j(\ZZ)$, hence free (Morita), so $\widehat A^j\cong A^j$. An isomorphism $A^j\to\widehat A^j$ is $\lambda G$ with
$G\in M_j(\ZZ)$, of degree $(\deg\lambda)^j(\det G)^{2g}\neq1$, a contradiction. Since stably birational abelian
varieties are isomorphic (Lemma~\ref{A:l:sbabelian}), $\sbm(([A]-[\widehat A])^k)$ has coefficient $1$ at $\SB(A^k)$.
\end{proof}

Kuznetsov and Shinder conjecture that D-equivalent simply connected varieties are $\LL$-equivalent
\cite[Conjecture~1.6]{KuznetsovShinder18}; simple connectivity is needed because of abelian examples, of which
Theorem~\ref{E:t:dual} is one with $\End=\OO$.
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\trd}{\operatorname{trd}}
\providecommand{\Cls}{\operatorname{Cls}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\Alb}{\operatorname{Alb}}
\providecommand{\KVd}[2]{K_0(\mathrm{Var}^{\leq #2}_{#1})}
\providecommand{\Kbl}[1]{K_{\mathrm{bl}}(\mathrm{Sm}^{\mathrm c}_{#1})}
\providecommand{\ZSB}[1]{\ZZ^{(\SB_{#1})}}
\providecommand{\Bpinf}{B_{p,\infty}}

\section{Positive characteristic}\label{s:charp}

Bot, Cangini and van Santen \cite{BCvS25} work over an algebraically closed field $k$ of characteristic $11$ or
$\geq17$. They take two non-isomorphic supersingular elliptic curves $E_1,E_2$, recall Deligne's theorem that
$E_1^2\cong E_1\times E_2\cong E_2^2$ \cite[Theorem~3.5]{Shioda79}, and conclude that $[E_1]-[E_2]$ is a non-zero
square-zero element of the blow-up ring $\Kbl{k}$, detected by the Albanese homomorphism
$\Kbl{k}\to\ZZ[\AV_k]$ of Joshi \cite[Theorem~2.2.1]{Joshi18}. In characteristic~$0$, Bittner's theorem identifies
$\Kbl{k}$ with $\KVar{k}$; in characteristic~$p$ no such identification is known, and they ask whether $\KVar{k}$
itself has nilpotents.

This section records what can be said in characteristic $p>0$. \textbf{We do not know whether $\KVar{k}$ is
reduced for any field $k$ of positive characteristic}; in particular we do not know whether $[E_1]\neq[E_2]$ in
$\KVar{k}$. What is proved: $([E_1]-[E_2])^2=0$ in $\KVar{k}$ itself, the elliptic differences span a square-zero
ideal, and elliptic non-cancellation pairs exist exactly over the fields described in Theorem~\ref{F:t:fields}; the
question does not depend on the algebraically closed field of characteristic $p$ (Theorem~\ref{F:t:ideal}); in the
group generated by varieties of dimension $\leq2$ with the scissor relations among them, $[E_1]-[E_2]$ is non-zero,
by a stable-birational homomorphism built from classical surface theory (Theorem~\ref{F:t:trunc}), so a proof that
$[E_1]=[E_2]$ must use varieties of dimension $\geq3$; a Bittner-type presentation, or a stable-birational
homomorphism correct on curves and surfaces, would make $\KVar{k}$ non-reduced (Theorem~\ref{F:t:cond}); the
unconditional invariants we know of all kill $[E_1]-[E_2]$ (Theorem~\ref{F:t:blind}); and the characteristic-$11$
element and the characteristic-$0$ elements come from the same order and ideal, but neither specialises to the other
(Theorem~\ref{F:t:bcvs}). In the graded ring $K(\mathrm{Var}_k^{\dim})$ of Nicaise and Ottem \cite{NicaiseOttem21}
the element is non-zero unconditionally (Section~\ref{s:rings}), and Theorem~\ref{F:t:trunc} pushes the detection
one degree further (Remark~\ref{F:r:NO}). That little is known about $\KVar{k}$ in characteristic $p$ was already
stressed by Liu and Sebag: the class determines the dimension in every characteristic
\cite[Proposition~4]{LiuSebag10}, but the piecewise-isomorphism question is not obvious there even in dimension zero
\cite[\S5.1]{LiuSebag10}.

\subsection{Conventions and main results}\label{F:ss:main}

We follow Section~\ref{s:prelim}; in particular varieties are reduced, $[X]=[X_{\mathrm{red}}]$ for a scheme $X$ of
finite type, $A_I=I\otimes_\OO A$ for a right ideal $I$, and $A\,\rho\,B$ means $A^2\cong A\times B\cong B^2$. Let
$p$ be a prime and $\Bpinf$ the quaternion algebra over $\QQ$ ramified exactly at $p$ and $\infty$; let $\OO_p$ be
a maximal order of $\Bpinf$ and $h(p)=\#\Cls\OO_p$. By \cite[Theorem~25.4.1]{Voight21},
\[h(p)\geq2\iff p=11\text{ or }p\geq17.\]
By Deuring, $h(p)$ is also the number of supersingular $j$-invariants in $\bar\FF_p$ \cite[Chapter~42]{Voight21}.

\emph{Stable birational classes.} In this section $\SB_k$ denotes the set of stable birational equivalence classes
of \emph{integral} $k$-varieties ($X\sim Y$ if $X\times\mathbb{P}^m$ and $Y\times\mathbb{P}^n$ are birational for
some $m,n$), and $\ZSB{k}$ the free abelian group on $\SB_k$. For a smooth variety $X$ with connected components
$X_1,\dots,X_r$ put $\sbm(X)=\sum_i\SB(X_i)$, and write $[\mathrm{pt}]=\SB(\operatorname{Spec}k)$. This differs
from convention (C10) of Section~\ref{s:prelim}, which uses only connected smooth projective varieties; in
characteristic~$0$ every integral variety is stably birational to a smooth projective one, so the two sets
$\SB_k$ coincide, while in characteristic $p$ the present definition needs no resolution.

\emph{Truncated scissor groups.} For $d\geq0$ let $\KVd{k}{d}$ be the abelian group generated by isomorphism classes
$[X]_d$ of $k$-schemes of finite type of dimension $\leq d$, modulo $[X]_d=[Z]_d+[X\smallsetminus Z]_d$ for
$Z\subseteq X$ closed. This is the degree-$d$ part of the graded ring $K(\mathrm{Var}^{\dim}_k)$ of
\cite[\S2.2]{NicaiseOttem21}: the products $[X]_d[Y]_e=[X\times Y]_{d+e}$ are well defined, the class
$\tau=[\operatorname{Spec}k]_1$ acts by $[X]_d\mapsto[X]_{d+1}$, and
$\KVar{k}=K(\mathrm{Var}^{\dim}_k)/(\tau-1)$ \cite[Proposition~2.2.1]{NicaiseOttem21}. Equivalently, $\KVar{k}$ is
the colimit of $\KVd{k}{0}\xrightarrow{\tau}\KVd{k}{1}\xrightarrow{\tau}\KVd{k}{2}\to\cdots$, so for
$\xi\in\KVd{k}{d}$ with image $\bar\xi\in\KVar{k}$:
\begin{equation}\label{F:e:colim}
\bar\xi=0\iff\tau^n\xi=0\text{ in }\KVd{k}{d+n}\text{ for some }n\geq0.
\end{equation}
The transition maps $\tau$ need not be injective, and this is exactly where the problem lies.

Let $k\supseteq\FF_{p^2}$ and $h(p)\geq2$. By \S\ref{F:ss:fields} the supersingular elliptic curves over
$\bar\FF_p$ have models $E_1,\dots,E_h$ ($h=h(p)$) over $\FF_{p^2}$ whose Frobenius is $-p$; we denote their base
changes to $k$ by the same letters and put
\[x_{ij}=[E_i]-[E_j]\in\KVar{k},\qquad J=\text{the ideal of }\KVar{k}\text{ generated by all }x_{ij}.\]
For $p=11$, $E_1$ and $E_2$ are the curves with $j=1728$ and $j=0$, and $x_{12}$ is the element of \cite{BCvS25}
(viewed in $\KVar{k}$ rather than in $\Kbl{k}$).

\begin{theorem}[elliptic non-cancellation]\label{F:t:fields}
Let $k$ be any field. There are elliptic curves $E\not\cong E'$ over $k$ with $E\times E\cong E\times E'$ if and only
if $\operatorname{char}k=p>0$, $h(p)\geq2$ and $\FF_{p^2}\subseteq k$. Every such pair satisfies $E\,\rho\,E'$,
$E_{\bar k}\not\cong E'_{\bar k}$, and $([E]-[E'])^2=0$ in $\KVar{k}$.
\end{theorem}

\begin{theorem}[the square-zero ideal]\label{F:t:ideal}
Let $k\supseteq\FF_{p^2}$ with $h(p)\geq2$.
\begin{enumerate}
\item[(a)] For $g\geq2$ all products $E_{i_1}\times\cdots\times E_{i_g}$ are isomorphic over $k$.
\item[(b)] $x_{ij}\cdot[E_l\times Y]=0$ in $\KVar{k}$ for all $i,j,l$ and every $k$-variety $Y$. In particular
  $x_{ij}x_{lm}=0$ and $x_{ij}[E_l]=0$.
\item[(c)] $J^2=0$.
\item[(d)] For an algebraically closed field $k$ (any characteristic) and any field $K\supseteq k$, the base change
  homomorphism $\KVar{k}\to\KVar{K}$ is injective. Hence whether $x_{12}=0$ does not depend on the algebraically
  closed field of characteristic~$p$.
\end{enumerate}
\end{theorem}

\begin{theorem}[nonvanishing in dimension $\leq2$]\label{F:t:trunc}
Let $k$ be a perfect field. There is a unique group homomorphism $\Phi\colon\KVd{k}{2}\to\ZSB{k}$ such that
$\Phi([X]_2)=\sbm(X)$ for every smooth proper $k$-variety $X$ of dimension $\leq2$; the composite
$\Phi_1=\Phi\circ\tau\colon\KVd{k}{1}\to\ZSB{k}$ satisfies $\Phi_1([X]_1)=\sbm(X)$ for smooth proper $X$ of dimension
$\leq1$. Consequently, if $k\supseteq\FF_{p^2}$ and $h(p)\geq2$:
\begin{enumerate}
\item[(a)] $\tau x_{1j}\neq0$ in $\KVd{k}{2}$ for $2\leq j\leq h$, and these elements are linearly independent;
\item[(b)] if $k$ is algebraically closed, the elements $x_{12}\cdot[C]$, for $C$ running over pairwise
  non-isomorphic smooth projective curves of genus $\geq2$, are linearly independent in $\KVd{k}{2}$.
\end{enumerate}
All these elements square to zero in $\KVar{k}$. In particular $x_{1j}$ does not lie in the kernel of
$\KVd{k}{1}\to\KVd{k}{2}$, and $x_{1j}=0$ in $\KVar{k}$ would require a scissor relation among varieties of
dimension $\geq3$.
\end{theorem}

\begin{theorem}[conditional non-reducedness]\label{F:t:cond}
Let $k$ be algebraically closed of characteristic $p$ with $h(p)\geq2$. Each of the following implies that
$x_{12},\dots,x_{1h}$ are linearly independent in $\KVar{k}$, that $J$ has infinite rank, and hence that $\KVar{k}$
is not reduced:
\begin{enumerate}
\item[(H1)] the natural map $\Psi\colon\Kbl{k}\to\KVar{k}$ is injective (by Bittner's argument this holds if resolution of singularities
  and weak factorization hold over $k$ \cite{BCvS25});
\item[(H2)] there is a group homomorphism $\mu\colon\KVar{k}\to\ZSB{k}$ with $\mu([X])=\sbm(X)$ for smooth projective
  $X$ of dimension $\leq2$.
\end{enumerate}
Moreover, with $\xi=[E_1]_1-[E_2]_1\in\KVd{k}{1}$, $x_{12}\neq0$ in $\KVar{k}$ if and only if $\tau^n\xi\neq0$ in
$\KVd{k}{1+n}$ for every $n\geq1$; this holds for $n=1$ (Theorem~\ref{F:t:trunc}) and is open for $n\geq2$.
\end{theorem}

\begin{theorem}[blindness in characteristic $p$]\label{F:t:blind}
Let $k\supseteq\FF_{p^2}$ with $h(p)\geq2$. The element $x_{12}$ maps to $0$ under every ring homomorphism from
$\KVar{k}$ to a reduced ring, and under every group homomorphism $\mu\colon\KVar{k}\to K_0^{\oplus}(\mathcal A)$ to the
split Grothendieck group of an additive category with $\mu([E])=c+[F(E)]$ for elliptic curves $E$, where $c$ is a
constant and $F$ an additive functor from elliptic curves (with homomorphisms) to $\mathcal A$.
The curves $E_1,E_2$ have isomorphic $\ell$-adic Tate modules as $\operatorname{Gal}(\bar k/k)$-modules, and over
$\bar k$ isomorphic $p$-divisible groups, crystalline cohomology and étale fundamental groups.
\end{theorem}

\begin{theorem}[the element of Bot--Cangini--van Santen and ours]\label{F:t:bcvs}
\begin{enumerate}
\item[(a)] Let $\OO_{11}=\OO'\oplus\OO'u\subset(-1,-11)_\QQ$, with $\OO'=\ZZ[(1+\sqrt{-11})/2]$, $u^2=-1$ and
  $u\alpha=\bar\alpha u$. Then $\OO_{11}\cong\End_{\bar\FF_{11}}(E_1)$ ($j(E_1)=1728$), and for a non-principal right
  ideal $I$ one has $I\otimes_{\OO_{11}}E_1\cong E_2$ ($j(E_2)=0$). So the element of \cite{BCvS25} at $p=11$ is
  $-x_I$ for the pair $(E_1,I)$, the same algebraic datum $(\OO_{11},I)$ that underlies the characteristic-$0$
  nilpotents of Sections~\ref{s:mechanism} and~\ref{s:fields}.
\item[(b)] It is the reduction of $[y^2=x^3-x]-[y^2=x^3+1]$, which is not nilpotent in $\KVar{\QQ}$ or $\KVar{\Qbar}$.
\item[(c)] Conversely, let $B$ be an abelian variety with good reduction over a complete discretely valued field
  $K$ of characteristic $0$ whose residue field is algebraic over $\FF_p$, let $\OO\subseteq\End_K(B)$ be a maximal
  order of a definite quaternion algebra over $\QQ$, and let $I$ be a right $\OO$-ideal. The
  reduction of $x_I=[I\otimes_\OO B]-[B]$ is homogeneous of degree $\dim B\geq2$ for the dimension grading, and it is
  $0$ in $\ZZ[\AV_{\bar\FF_p}]$ whenever the reduction of $B$ is superspecial.
\end{enumerate}
\end{theorem}

Only Theorem~\ref{F:t:trunc} is a nonvanishing statement, and it concerns the truncated group. Subsections~\ref{F:ss:fields}--\ref{F:ss:bcvs} prove the six theorems in order.

\subsection{Elliptic non-cancellation pairs}\label{F:ss:fields}

\begin{proposition}\label{F:p:comm}
Let $A,B$ be abelian varieties over a field $k$ with $R=\End_k(A)$ commutative. If $A\times A\cong A\times B$ as
$k$-varieties, then $A\cong B$.
\end{proposition}

\begin{proof}
An isomorphism of varieties followed by a translation is an isomorphism of abelian varieties, so we may assume
$\varphi\colon A^2\to A\times B$ is a homomorphism. Applying $\Hom_k(A,-)$, a functor to right $R$-modules (by
precomposition), gives $R^2\cong R\oplus M$ with $M=\Hom_k(A,B)$; so $M$ is finitely generated projective. By
Poincaré reducibility and uniqueness of isogeny decompositions, $B$ is isogenous to $A$, so $M\otimes\QQ\cong
R\otimes\QQ$. Since $R$ is torsion-free over $\ZZ$, every minimal prime of $R$ lies over $(0)$, so the locally
constant rank of $M$ is $1$ everywhere on $\operatorname{Spec}R$. As $R$ is commutative,
$R\cong\wedge^2_R(R^2)\cong\wedge^2_R(R\oplus M)\cong M\oplus\wedge^2_RM=M$. Thus $M=\lambda R$ for some
$\lambda\in\Hom_k(A,B)$. Write $\varphi=\begin{pmatrix}a&b\\c&d\end{pmatrix}$ with $a,b\in R$ and $c=\lambda c'$,
$d=\lambda d'$ ($c',d'\in R$). Then $\varphi=\operatorname{diag}(1,\lambda)\circ\psi$ with
$\psi=\begin{pmatrix}a&b\\c'&d'\end{pmatrix}\in\End_k(A^2)$. Since $\varphi$ is an isomorphism and $\dim A=\dim B$,
both $\lambda$ and $\psi$ are isogenies, and $1=\deg\varphi=\deg\lambda\cdot\deg\psi$. Hence $\deg\lambda=1$ and
$\lambda\colon A\to B$ is an isomorphism.
\end{proof}

\begin{lemma}\label{F:l:noncomm}
Let $E$ be an elliptic curve over a field $k$ with $\End_k(E)$ non-commutative. Then $\operatorname{char}k=p>0$, $E$
is supersingular, $\FF_{p^2}\subseteq k$, and $\End_k(E)=\End_{\bar k}(E)$ is a maximal order of $\Bpinf$.
\end{lemma}

\begin{proof}
In characteristic~$0$, and for ordinary $E$, $\End^0_{\bar k}(E)$ is $\QQ$ or an imaginary quadratic field. So $E$ is
supersingular and $\End^0_{\bar k}(E)\cong\Bpinf$, a division algebra in which every non-commutative subalgebra is
everything. Hence $\End_k(E)$ has rank $4$, and for $\varphi\in\End_{\bar k}(E)=\End_{k^{\mathrm{sep}}}(E)$ some
$n\varphi$ ($n\geq1$) lies in $\End_k(E)$; as $\operatorname{Gal}(k^{\mathrm{sep}}/k)$ acts on the torsion-free group
$\End_{k^{\mathrm{sep}}}(E)$ fixing $n\varphi$, it fixes $\varphi$. So $\End_k(E)=\End_{\bar k}(E)$, which is a maximal
order by Deuring's theorem (see \cite[Chapter~42]{Voight21}).

Suppose $\FF_{p^2}\not\subseteq k$. Since $j(E)\in\FF_{p^2}\cap k=\FF_p$, there is $E_0$ over $\FF_p$ with
$j(E_0)=j(E)$ and an isomorphism $\iota\colon E_{\bar k}\to E_{0,\bar k}$. For $\sigma\in G_k$, transporting the
Galois action through $\iota$ gives $\sigma(\iota^{-1}\psi\iota)=\iota^{-1}a_\sigma^{-1}\,\psi^{\sigma}\,a_\sigma\iota$
with $a_\sigma=\iota^\sigma\iota^{-1}\in\operatorname{Aut}(E_{0,\bar k})$. As $E_0$ is defined over $\FF_p$, the
relation $\pi_0\psi=\psi^{(p)}\pi_0$ for its Frobenius $\pi_0$ gives $\psi^\sigma=\pi_0^{n}\psi\pi_0^{-n}$ where
$\sigma|_{\bar\FF_p}=\mathrm{Frob}_p^{\,n}$; here $n$ is taken modulo an even integer $N$ such that all endomorphisms
of $E_0$ are defined over $\FF_{p^N}$. So $\sigma$ acts on $\End^0_{\bar k}(E)\cong\Bpinf$ by conjugation by
$c_\sigma=a_\sigma^{-1}\pi_0^{n}$. Since $\FF_{p^2}\not\subseteq k$, some $\sigma$ restricts non-trivially to
$\FF_{p^2}$, i.e.\ has $n$ odd. Then $\nrd(c_\sigma)=p^{n}$ is not a square, so $c_\sigma\notin\QQ$, and the
$\sigma$-invariants lie in the centraliser of $c_\sigma$, a quadratic field. This contradicts the first paragraph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:t:fields}]
($\Rightarrow$) An isomorphism $E^2\cong E\times E'$ of varieties gives one of abelian varieties after translation.
By Proposition~\ref{F:p:comm}, $\End_k(E)$ is non-commutative, so by Lemma~\ref{F:l:noncomm} $\operatorname{char}k=p$,
$\FF_{p^2}\subseteq k$ and $\OO:=\End_k(E)$ is a maximal order of $\Bpinf$. The curve $E'$ is a direct factor of
$E^2=\OO^2\otimes_\OO E$, cut out by an idempotent of $M_2(\OO)=\End_k(E^2)$, so $E'\cong P\otimes_\OO E$ with $P$ a
projective right $\OO$-module; by full faithfulness of the Serre tensor construction (Section~\ref{s:prelim}),
$\Hom_k(E,P\otimes_\OO E)\cong P$, and applying $\Hom_k(E,-)$ to $E^2\cong E\times E'$ gives $\OO^2\cong\OO\oplus P$.
If $P\cong\OO$ then $E'\cong E$; so $P$ is stably free and not free, $\OO$ is not Hermite, and $h(p)\geq2$
(Section~\ref{s:prelim}: a definite maximal order is Hermite if and only if its class number is $1$). Moreover
$P\oplus P\cong\OO^2$ (Section~\ref{s:prelim}), so $E'^2\cong E^2$ and $E\,\rho\,E'$; and since
$\End_{\bar k}(E_{\bar k})=\OO$ by Lemma~\ref{F:l:noncomm}, $E'_{\bar k}=P\otimes_\OO E_{\bar k}\not\cong E_{\bar k}$.
This proves the last sentence of the theorem for every pair; the square-zero identity is computed below.

($\Leftarrow$) By \cite[\S5]{JKPRST18}, every supersingular elliptic curve over $\bar\FF_p$ has a unique model over
$\FF_{p^2}$ that is \emph{maximal}, i.e.\ whose $p^2$-power Frobenius endomorphism equals $-p$
\cite[Proposition~5.1]{JKPRST18}; for such $E$ every $\bar\FF_p$-endomorphism commutes with $-p$ and is defined
over $\FF_{p^2}$ \cite[Lemma~5.2]{JKPRST18}, so $\OO:=\End_{\FF_{p^2}}(E)$ is a maximal order of $\Bpinf$. For
$k\supseteq\FF_{p^2}$, $\End^0_k(E_k)$ lies in the quaternion algebra $\End^0_{\bar k}(E_{\bar k})$ and contains
$\OO\otimes\QQ$, so $\End_k(E_k)$ is an order of $\Bpinf$ containing $\OO$, hence equal to $\OO$. Choose a
non-principal right ideal $I$ (possible as $h(p)\geq2$) and put $E'=I\otimes_\OO E_k$, an elliptic curve
(Section~\ref{s:prelim}). Since $I\oplus\OO\cong\OO^2\cong I\oplus I$ (Eichler, Section~\ref{s:prelim}), additivity of
the Serre construction gives $E_k\times E'\cong E_k^2\cong E'^2$. Over $\bar k$ we still have
$\End_{\bar k}(E_{\bar k})=\OO$ and $E'_{\bar k}=I\otimes_\OO E_{\bar k}$, so $E'_{\bar k}\not\cong E_{\bar k}$ because
$I\not\cong\OO$. Finally, for any pair with $E\,\rho\,E'$, $([E]-[E'])^2=[E^2]-2[E\times E']+[E'^2]=0$.
\end{proof}

\begin{remark}\label{F:r:fields}
(1) Over an algebraically closed field the existence part is Deligne's theorem \cite[Theorem~3.5]{Shioda79}, used by
Joshi \cite[Theorem~2.1.1]{Joshi18} and by \cite{BCvS25}; see also Ogus \cite{Ogus79}. For CM elliptic curves in
Kani's sense (geometric endomorphism algebra imaginary quadratic, all geometric endomorphisms defined over $k$), Kani
gives a complete isomorphism criterion for products over an arbitrary field \cite[Theorem~1,
Proposition~65]{Kani11}, from which cancellation $E\times E\cong E\times E'\Rightarrow E\cong E'$ follows in that case.
Proposition~\ref{F:p:comm} is an elementary argument covering every abelian variety with commutative $\End_k$.
The characterisation of all fields carrying a pair, with the condition $\FF_{p^2}\subseteq k$
(Lemma~\ref{F:l:noncomm}), we have not found in the literature.
(2) In particular there are no pairs over $\FF_{p^m}$ with $m$ odd, nor in characteristic~$0$, which is why the
characteristic-$0$ nilpotents need abelian varieties of dimension $\geq2$ (Section~\ref{s:fields}).
\end{remark}
\subsection{The square-zero ideal and independence of the field}\label{F:ss:ideal}

\begin{proof}[Proof of Theorem~\ref{F:t:ideal}]
(a) The $E_i$ are maximal elliptic curves over $\FF_{p^2}$, and any two products of $g\geq2$ maximal elliptic curves
over $\FF_{p^2}$ are isomorphic \cite[Theorem~5.3(c)]{JKPRST18}. Base change to $k$.

(b) By (a) with $g=2$, $E_i\times E_l\cong E_j\times E_l$, so $x_{ij}[E_l]=0$; multiply by $[Y]$.

(c) $J^2$ is generated by the products $x_{ij}x_{lm}\,a\,b$ with $a,b\in\KVar{k}$, and
$x_{ij}x_{lm}=x_{ij}[E_l]-x_{ij}[E_m]=0$ by (b).

(d) This is the spreading-out argument of Liu and Sebag \cite[proof of Proposition~4]{LiuSebag10}, plus a rational
point. Let $\xi=\sum_r n_r[X_r]\in\KVar{k}$ map to $0$ in $\KVar{K}$. Then in the
free abelian group on isomorphism classes of $K$-varieties,
$\sum_rn_r[X_{r,K}]=\sum_im_i\bigl([Y_i]-[Z_i]-[Y_i\smallsetminus Z_i]\bigr)$ for finitely many $K$-varieties $Y_i$ with
closed subvarieties $Z_i$. Choosing representatives, this is an identity of formal sums that becomes literally true
after identifying the representatives along finitely many isomorphisms of $K$-varieties. Choose a finitely
generated $k$-subalgebra $R\subseteq K$ such that the $Y_i$, the closed immersions $Z_i\hookrightarrow Y_i$, and all
these isomorphisms and their inverses are defined over $R$, with the models of the $X_{r,K}$ taken to be
$X_r\otimes_kR$; the open complements $Y_i\smallsetminus Z_i$ are then modelled by the complements of the models.
(Fibres of the models need not be reduced; this is harmless because $[X]=[X_{\mathrm{red}}]$ by the scissor
relation.) As $k$ is algebraically closed and $R\neq0$ is a finitely generated $k$-algebra, $R$ has a $k$-point $s$
(Nullstellensatz). Specialising at $s$, closed immersions stay closed immersions, complements specialise to
complements, isomorphisms to isomorphisms, and $X_r\otimes_kR$ to $X_r$. Terms identified over $K$ remain identified
over $k$ (others may become identified too, which does not affect the identity). So $\sum_rn_r[X_r]$ is a sum of
scissor relations over $k$, and $\xi=0$. The second assertion follows because every algebraically closed field of
characteristic $p$ contains $\bar\FF_p$, and $x_{12}$ is defined over $\bar\FF_p$.
\end{proof}

\begin{remark}\label{F:r:ideal}
Similarly $\KVar{\bar\FF_p}=\varinjlim_q\KVar{\FF_q}$, so $x_{12}=0$ over $\bar\FF_p$ if and only if $[E_1]=[E_2]$ in
$\KVar{\FF_q}$ for some $q$. The maximal models have equal zeta functions, so point counting cannot decide this
(Theorem~\ref{F:t:blind}). Part (d) is presumably folklore; we include the argument for completeness.
\end{remark}

\subsection{A stable-birational homomorphism in dimension at most two}\label{F:ss:trunc}

We prove Theorem~\ref{F:t:trunc}. The point is that, in dimension $\leq2$, everything needed to run a
Larsen--Lunts type construction is classical and characteristic-free: resolution of surfaces and the factorisation
of birational morphisms of regular surfaces into blow-ups of closed points. We do not need simple normal crossing
boundaries or weak factorisation. Throughout, $k$ is perfect, so regular $k$-varieties are smooth and every reduced
$k$-scheme of finite type has a dense open smooth subscheme. We use:
\begin{enumerate}
\item[(S1)] (Resolution) Every reduced excellent scheme $Y$ of dimension $\leq3$ admits a proper birational morphism
  $Y'\to Y$ with $Y'$ regular that is an isomorphism over the regular locus of $Y$
  \cite[Theorem~1.1]{CossartPiltant19}; in dimension $2$ this is Lipman's theorem \cite{Lipman78}.
\item[(S2)] (Factorisation) A proper birational morphism between regular integral two-dimensional noetherian
  schemes is a composite of blow-ups of closed points \cite[II, Theorem~1.15]{Lichtenbaum68}, see also
  \cite{Shafarevich66}. Lichtenbaum's ``surfaces'' are arbitrary integral noetherian schemes with local rings of
  dimension $\leq2$; no base scheme and no perfectness enter, so (S2) holds over every field. Perfectness of $k$ is
  used elsewhere (regular $=$ smooth, generic smoothness). The exceptional curve of the blow-up of a regular
  surface at a closed point $P$ is $\mathbb{P}^1_{\kappa(P)}$ (cf.\ the charts in \cite[II, Proposition~1.4]{Lichtenbaum68}).
\end{enumerate}

\begin{lemma}\label{F:l:sbcurves}
Let $k$ be algebraically closed, $E,E'$ elliptic curves and $C,C'$ smooth projective curves of genus $\geq2$. If
$E\times C$ and $E'\times C'$ are stably birational, then $E\cong E'$ and $C\cong C'$. Over an arbitrary field, stably birational abelian varieties are isomorphic as varieties (Section~\ref{s:prelim}).
\end{lemma}

\begin{proof}
Let $f\colon E\times C\times\mathbb{P}^m\dashrightarrow E'\times C'\times\mathbb{P}^n$ be birational. Embed $C'$ in
its Jacobian by a base point. Weil's extension theorem (a rational map from a smooth variety to an abelian variety
is a morphism) shows that $\mathrm{pr}_{E'}\circ f$ and $\mathrm{pr}_{C'}\circ f$ extend to morphisms, the latter with
image in the closed subset $C'$. Morphisms from $\mathbb{P}^m$ to abelian varieties are constant, so both factor
through $\mathrm{pr}_{E\times C}$, giving a morphism $F\colon E\times C\to E'\times C'$; symmetrically $f^{-1}$ gives
$G$. On a dense open set $G\circ F\circ\mathrm{pr}_{E\times C}=\mathrm{pr}_{E\times C}$, so $G\circ F=\mathrm{id}$, and
likewise $F\circ G=\mathrm{id}$. Now $\mathrm{pr}_{C'}\circ F$ is constant on every $E\times\{c\}$, since a morphism
from a curve of genus $1$ to a curve of genus $\geq2$ is constant; so $\mathrm{pr}_{C'}\circ F=h\circ\mathrm{pr}_C$ with
$h\colon C\to C'$, and symmetrically $h'$ with $h'h=\mathrm{id}$, $hh'=\mathrm{id}$. Hence $C\cong C'$, and $F$ maps
$E\times\{c\}$ isomorphically onto $E'\times\{h(c)\}$, so $E\cong E'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:t:trunc}]
A \emph{stratum} is a smooth integral locally closed subscheme; a \emph{partition} of a $k$-scheme $X$ of finite type
is a finite set of pairwise disjoint strata whose union is $X$ (as sets). Partitions exist by generic smoothness
and noetherian induction, and any two partitions have a common refinement (stratify the pairwise intersections).
If $V$ is a stratum and $\{W\}$ is a partition of $V$, exactly one $W_0$ contains the generic point of $V$; being
locally closed and dense, $W_0$ is open in $V$, and the other members partition $V\smallsetminus W_0$, which has
smaller dimension.

\emph{Step 1 (dimension $\leq1$).} For an integral smooth $V$ of dimension $0$, $V=\operatorname{Spec}K$, put
$\psi(V)=\SB(V)$. For an integral smooth curve $V$, let $\bar V$ be the regular proper curve containing $V$ as a dense
open subscheme (the normalisation of a projective closure; it is smooth, $k$ being perfect) and put
\[\psi(V)=\SB(\bar V)-\textstyle\sum_{P\in\bar V\smallsetminus V}\SB(P).\]
If $F\subset V$ is a finite set of closed points, then $\psi(V\smallsetminus F)+\sum_{P\in F}\psi(P)=\psi(V)$, because
$\overline{V\smallsetminus F}=\bar V$. By the remark on partitions and common refinements,
$\Phi_1(X):=\sum_{V}\psi(V)$, summed over a partition of $X$, is independent of the partition when $\dim X\leq1$. It is
additive, $\Phi_1(X)=\Phi_1(Z)+\Phi_1(X\smallsetminus Z)$ for $Z\subseteq X$ closed (take a partition of $X$ that is the
union of partitions of $Z$ and $X\smallsetminus Z$), and it is an isomorphism invariant. So $\Phi_1$ is a
homomorphism $\KVd{k}{1}\to\ZSB{k}$.

\emph{Step 2 (completions of surfaces).} Let $V$ be an integral smooth surface. A \emph{completion} of $V$ is an open
immersion $V\hookrightarrow S$ with dense image into a smooth proper integral surface $S$. Completions exist: take a
Nagata compactification $\bar V$, normalise (an isomorphism over the normal $V$), and resolve by (S1); the
resolution is an isomorphism over the regular locus, which contains $V$. Put
\[\psi(V)=\SB(S)-\Phi_1(S\smallsetminus V),\]
where $S\smallsetminus V$ has dimension $\leq1$.

\emph{Step 3 ($\psi(V)$ does not depend on $S$).} Let $V\hookrightarrow S$ and $V\hookrightarrow S'$ be completions and
$\Gamma\subseteq S\times S'$ the closure of the image of $V$ under the diagonal map. Since $S'$ is separated, the graph
of $V\to S'$ is closed in $V\times S'$, so $\Gamma\cap(V\times S')$ is that graph; thus $V$ is open in $\Gamma$ and the
projection $\Gamma\to S$ is an isomorphism over $V$; similarly for $S'$. Resolving $\Gamma$ by (S1) gives a smooth
proper surface $S''$ with birational morphisms $g\colon S''\to S$ and $g'\colon S''\to S'$, both isomorphisms over
$V$. It suffices to compare $S''$ with $S$ (and symmetrically with $S'$). By (S2), $g$ is a composite of blow-ups
$S''=S_n\to\cdots\to S_0=S$ of closed points $P_i\in S_i$. The image of $P_i$ in $S$ lies outside $V$: otherwise the
fibre of $g$ over a point of $V$ would contain the image in $S''$ of a curve, i.e.\ would be positive-dimensional,
whereas $g$ is an isomorphism over $V$. So it suffices to treat a single blow-up $\beta\colon\tilde S=\Bl_PS\to S$
with $P\notin V$. Then $\SB(\tilde S)=\SB(S)$, and $\tilde S\smallsetminus V$ is the disjoint union of the closed
exceptional curve $\mathbb{P}^1_{\kappa(P)}$ and of $(S\smallsetminus V)\smallsetminus\{P\}$. As a $k$-variety
$\mathbb{P}^1_{\kappa(P)}=\operatorname{Spec}\kappa(P)\times_k\mathbb{P}^1_k$ is smooth proper and stably birational to
$\operatorname{Spec}\kappa(P)$, so $\Phi_1(\mathbb{P}^1_{\kappa(P)})=\SB(P)=\Phi_1(\{P\})$, and by additivity of $\Phi_1$,
\[\Phi_1(\tilde S\smallsetminus V)=\Phi_1\bigl((S\smallsetminus V)\smallsetminus\{P\}\bigr)+\SB(P)=\Phi_1(S\smallsetminus V).\]

\emph{Step 4 (refinement).} Let $V$ be an integral smooth surface, $V^\circ\subseteq V$ dense open, $W=V\smallsetminus
V^\circ$, and $S$ a completion of $V$, hence also of $V^\circ$. Then $S\smallsetminus V^\circ=(S\smallsetminus V)\sqcup W$
with $S\smallsetminus V$ closed, both of dimension $\leq1$, so
$\psi(V^\circ)=\SB(S)-\Phi_1(S\smallsetminus V)-\Phi_1(W)=\psi(V)-\Phi_1(W)$. With the remark on partitions, this shows
that $\Phi(X):=\sum_V\psi(V)$, summed over a partition of $X$, is independent of the partition for $\dim X\leq2$. As in
Step~1, $\Phi$ is additive and an isomorphism invariant, so it is a homomorphism $\KVd{k}{2}\to\ZSB{k}$; on schemes of
dimension $\leq1$ it equals $\Phi_1$, which is the statement $\Phi\circ\tau=\Phi_1$.

\emph{Step 5 (values and uniqueness).} For $X$ smooth proper connected of dimension $\leq2$, take the partition
$\{X\}$ and $S=X$ (or $\bar V=X$): $\Phi([X]_2)=\SB(X)$; for disconnected $X$ sum over components. Every class in
$\KVd{k}{2}$ is an integral combination of classes of smooth proper varieties: by induction on dimension, using a
partition and $[V]=[S]-[S\smallsetminus V]$ for a completion. This gives uniqueness.

\emph{Consequences.} Let $k\supseteq\FF_{p^2}$, $h(p)\geq2$. Then $\Phi(\tau x_{1j})=\SB(E_1)-\SB(E_j)$. The $E_i$ are
pairwise non-isomorphic, so by Lemma~\ref{F:l:sbcurves} (last sentence) the $\SB(E_i)$ are distinct basis elements,
and the $\Phi(\tau x_{1j})$, $2\leq j\leq h$, are linearly independent; this is (a). For (b), $\Phi(x_{12}[C])=
\SB(E_1\times C)-\SB(E_2\times C)$, and by Lemma~\ref{F:l:sbcurves} all the classes $\SB(E_i\times C)$, $i\in\{1,2\}$,
$C$ as in (b), are pairwise distinct. The images have pairwise disjoint supports, hence are linearly independent.
The elements square to zero in $\KVar{k}$ because $x_{1j}^2=0$. The last assertion is \eqref{F:e:colim} with $n=1$.
\end{proof}

\begin{remark}\label{F:r:NO}
(1) In the language of \cite{NicaiseOttem21}, $\xi=[E_1]_1-[E_2]_1\in K(\mathrm{Var}^{\dim}_k)$ satisfies $\xi^2=0$, and
$\xi\neq0$ already by the birational-type homomorphism $\mathrm{bir}$ of \cite[Proposition~2.3.1]{NicaiseOttem21},
which is valid in every characteristic (Section~\ref{s:rings}). But $\mathrm{bir}$ kills $\tau$, so it says nothing
about $\KVar{k}$. Theorem~\ref{F:t:trunc} shows $\tau\xi\neq0$; by \eqref{F:e:colim}, $x_{12}\neq0$ in $\KVar{k}$
if and only if $\tau^n\xi\neq0$ for all $n$, which is open for $n\geq2$.
(2) Over a perfect non-closed field the classes $\SB(\operatorname{Spec}K)$ of finite extensions $K/k$ enter through
closed points. Over imperfect fields regular curves need not be smooth and the construction is not available as
stated.
\end{remark}
\subsection{Conditional results and dimension three}\label{F:ss:cond}

\begin{proof}[Proof of Theorem~\ref{F:t:cond}]
\emph{(H1).} The stable birational class defines a homomorphism $\sbm\colon\Kbl{k}\to\ZSB{k}$ unconditionally. Indeed,
for the blow-up $\Bl_YX$ of a smooth proper $X$ along a smooth closed $Y$ with exceptional divisor $E$, each component
of $\Bl_YX$ not lying over a component of $X$ contained in $Y$ is birational to the corresponding component of $X$,
and $E\to Y$ is a Zariski-locally trivial projective bundle, so componentwise $E$ is birational to
$Y\times\mathbb{P}^{c-1}$; components of $X$ contained in $Y$ contribute equally to $[X]$ and $[Y]$ and nothing to
$[\Bl_YX]$, $[E]$. So $\sbm[\Bl_YX]-\sbm[E]=\sbm[X]-\sbm[Y]$. Since $\Psi$ maps the classes $[E_1]-[E_j]$ and
$([E_1]-[E_2])[C]$ of $\Kbl{k}$ to $x_{1j}$ and $x_{12}[C]$, and their images under $\sbm$ are linearly independent
(proof of Theorem~\ref{F:t:trunc}), injectivity of $\Psi$ gives the claim. The parenthetical statement is Bittner's
argument \cite[Theorem~3.1]{Bittner04}, which uses only resolution and weak factorisation, as observed in
\cite{BCvS25}.

\emph{(H2).} $\mu(x_{1j})=\SB(E_1)-\SB(E_j)$ and $\mu(x_{12}[C])=\SB(E_1\times C)-\SB(E_2\times C)$, and these are
linearly independent by Lemma~\ref{F:l:sbcurves}, as in the proof of Theorem~\ref{F:t:trunc}. The elements $x_{12}[C]$
lie in $J$, so $J$ has infinite rank, and they are non-zero with square zero.

The last assertion is \eqref{F:e:colim}.
\end{proof}

In characteristic~$0$, (H1) is Bittner's theorem and (H2) follows from it (Section~\ref{s:prelim}); this is how the
nonvanishing of the characteristic-$0$ elements is proved. Bot, Cangini and van Santen prove nonvanishing in
$\Kbl{k}$ with the Albanese homomorphism; (H1) is what would transfer it to $\KVar{k}$. For these elements the
question for $\KVar{k}$ is therefore a ``Larsen--Lunts statement for curves and surfaces''. We know of no
unconditional construction of such a $\mu$.

\begin{remark}[dimension three]\label{F:r:three}
Let $k$ be algebraically closed of characteristic $p$, and consider the condition
\textup{(W3)}: for every birational morphism $f\colon X''\to X$ of smooth proper threefolds and every closed point
$z\in X$, $\Phi([f^{-1}(z)]_2)=[\mathrm{pt}]$. Threefold resolution is available by (S1), and over the generic point
of a curve in the non-isomorphism locus of such an $f$ the factorisation (S2) applies; we expect that (W3) is
exactly what is missing to extend Steps~2--4 to a homomorphism on $\KVd{k}{3}$, and hence to prove
$\tau^2\xi\neq0$, but we do not claim this. (W3) holds when $f$ is a composite of blow-ups
with smooth centres, so it would follow from strong factorisation for threefolds, which is not known. In dimension
$\geq4$ resolution of singularities in characteristic $p$ is itself open.
\end{remark}

\subsection{Blindness of unconditional invariants}\label{F:ss:blind}

\begin{proof}[Proof of Theorem~\ref{F:t:blind}]
A nilpotent element maps to a nilpotent, hence to $0$ in a reduced ring. For the second class, $F$ extends uniquely
to an additive functor on the full subcategory of abelian varieties that are products of elliptic curves (morphisms
are matrices of homomorphisms), sending $E\times E'$ to $F(E)\oplus F(E')$. Applying it to the isomorphism
$E_1\times E_1\cong E_1\times E_2$ of Theorem~\ref{F:t:ideal}(a) gives $F(E_1)\oplus F(E_1)\cong F(E_1)\oplus F(E_2)$,
so $[F(E_1)]=[F(E_2)]$ in $K_0^{\oplus}(\mathcal A)$ and $\mu(x_{12})=0$.

For the local invariants: $\Hom(E_1,E_2)\cong I$ for an ideal $I$ that is locally principal (Section~\ref{s:prelim}),
and $E_2\cong I\otimes_\OO E_1$. Hence $T_\ell E_2\cong I\otimes_\OO T_\ell E_1\cong T_\ell E_1$ as
$\OO_\ell$-modules for $\ell\neq p$. Since $E_1,E_2$ are base changes of curves over $\FF_{p^2}$ with Frobenius $-p$,
$\operatorname{Gal}(\bar k/k)$ acts on both through its image in $\operatorname{Gal}(\bar\FF_p/\FF_{p^2})$, by the same
scalar character with value $-p$ on the Frobenius; so the isomorphism is Galois-equivariant. The $p$-divisible
groups of supersingular elliptic curves over an algebraically closed field are isomorphic (connected, of height $2$
and dimension $1$), hence so are their Dieudonné modules and the crystalline cohomology groups with Frobenius. The
étale fundamental group of an elliptic curve is its total Tate module, here $\prod_{\ell\neq p}\ZZ_\ell^2$ for both.
\end{proof}

\begin{remark}\label{F:r:blind}
The first class contains Euler characteristics, point counts and zeta functions of models over finite fields, and
Euler characteristics with values in Grothendieck rings of semisimple $\ell$-adic representations. The second
contains measures into split Grothendieck groups of integral or $\ZZ[1/p]$-linear pure motives with
$h(E)\cong\mathbf 1\oplus h^1(E)\oplus\LL$ and $h^1$ functorial for homomorphisms. The invariants of Annala,
Satriano and Sundbo \cite[Theorem~A]{ASS26} (Hodge and de Rham polynomials and crystalline isomorphism types, defined
on $\KVar{k}$ conditionally on weak resolution) do not detect $x_{12}$ either: the first two take values in
polynomial rings, and the crystalline cohomology of $E_1$ and $E_2$ is isomorphic.
\end{remark}

\subsection{The element of Bot--Cangini--van Santen and ours}\label{F:ss:bcvs}

For a complete discretely valued field $K$ with residue field $\kappa$, let $\AV_K^{\mathrm{good}}\subseteq\AV_K$ be
the submonoid of abelian varieties with good reduction. Taking the special fibre of the Néron model, which for such
$B$ is an abelian scheme \cite{BLR90}, gives a ring homomorphism $\mathrm{red}\colon\ZZ[\AV^{\mathrm{good}}_K]\to\ZZ[\AV_\kappa]$:
Néron models of products are products. If $\Lambda\subseteq\End_K(B)$ is an order and $B$ has good reduction,
$\Lambda$ acts on the abelian scheme $\mathcal B$ by the Néron mapping property; the Serre construction over the base
(Section~\ref{s:prelim}, \cite{AmirKhosravi15}) gives the abelian scheme $P\otimes_\Lambda\mathcal B$, a direct
factor of $\mathcal B^n$, with generic fibre $P\otimes_\Lambda B$ and special fibre $P\otimes_\Lambda\bar B$. Hence
\begin{equation}\label{F:e:red}
\mathrm{red}\bigl([P\otimes_\Lambda B]-[B]\bigr)=[P\otimes_\Lambda\bar B]-[\bar B].
\end{equation}
An abelian variety over $\bar\FF_p$ is \emph{superspecial} if it is isomorphic to a product of supersingular
elliptic curves.

\begin{proof}[Proof of Theorem~\ref{F:t:bcvs}]
(a) By Section~\ref{s:fields}, $\OO_{11}$ is a maximal order of $(-1,-11)_\QQ\cong B_{11,\infty}$ with
$\OO_{11}^\times=\{\pm1,\pm u\}$ of order $4$ (reduced discriminant $11$; $\nrd(\alpha+\beta u)=N(\alpha)+N(\beta)$). By \cite[Example~42.3.11]{Voight21},
$h(11)=2$, the two left orders have unit groups of orders $4$ and $6$, and $\End(E_1)$ has unit group of order $4$.
Every maximal order is conjugate to the left order of a right ideal of a fixed one, so there are exactly two
conjugacy classes of maximal orders, distinguished by their unit groups; hence $\OO_{11}\cong\End(E_1)$. For a
non-principal right ideal $I$, $I\otimes E_1$ is a supersingular elliptic curve not isomorphic to $E_1$
(Section~\ref{s:prelim}), so it is $E_2$, the only other one.

(b) The curves $y^2=x^3-x$ and $y^2=x^3+1$ have discriminants prime to $11$, and their reductions are supersingular
because $11\equiv3\bmod4$ and $11\equiv2\bmod3$; their $j$-invariants are $1728\equiv1$ and $0$, the two
supersingular $j$-invariants mod~$11$ \cite[Example~42.3.11]{Voight21}. Their reductions have trace of Frobenius
$0$ over $\FF_{11}$, so their $\FF_{121}$-Frobenius is $-11$: over $\FF_{121}$ they are the maximal models $E_1$
and $E_2$. Over $\Qbar$ they have CM by $\ZZ[i]$ and
$\ZZ[\zeta_3]$ and are not isogenous, so the monomials $E_a^{n-i}E_b^i$ are pairwise non-isomorphic and
$([E_a]-[E_b])^n$ has coefficient $1$ at $[E_a^n]$. By the stable-birational homomorphism of Section~\ref{s:prelim}
and the fact that stably birational abelian varieties are isomorphic, $([E_a]-[E_b])^n\neq0$ in $\KVar{\Qbar}$, hence
also in $\KVar{\QQ}$.

(c) $\dim B\geq2$ because $\End$ of an elliptic curve in characteristic~$0$ is commutative, and $\mathrm{red}(x_I)$ is
homogeneous of degree $\dim B$ for the dimension grading of $\ZZ[\AV_{\bar\FF_p}]$, whereas the element of
\cite{BCvS25} has degree $1$. Suppose $\bar B_{\bar\FF_p}\cong E^g$, $g\geq2$, with $E$ the base change of a maximal
elliptic curve over $\FF_{p^2}$ (every superspecial variety has this form by Theorem~\ref{F:t:ideal}(a)). By
\eqref{F:e:red}, $I\otimes\bar B$ is the image of an idempotent $e\in M_{ng}(\End E)$ on $E^{ng}$. All
endomorphisms of $E^{ng}$ are defined over $\FF_{p^2}$ \cite[Lemma~5.2]{JKPRST18}, and the image of $e$ on the
maximal variety $E^{ng}$ over $\FF_{p^2}$ is maximal (its Frobenius is the restriction of $-p$). So $I\otimes\bar B$ is
the base change of a maximal abelian variety of dimension $g\geq2$, hence isomorphic to $E^g\cong\bar B$
\cite[Theorem~5.3(c)]{JKPRST18}. Thus $\mathrm{red}(x_I)=0$ in $\ZZ[\AV_{\bar\FF_p}]$.
\end{proof}

\begin{remark}\label{F:r:bcvs}
The characteristic-$11$ and characteristic-$0$ nilpotents are the same algebraic datum $(\OO_{11},I)$, realised
on an elliptic curve in characteristic~$11$ and on an abelian fourfold in characteristic~$0$; in characteristic~$0$
the order cannot act on an elliptic curve. Nilpotency is neither preserved nor reflected by reduction: the element of
\cite{BCvS25} is the reduction of a non-nilpotent element, and characteristic-$0$ nilpotents die at superspecial
primes. For
instance, a fourfold over a number field that becomes isomorphic over $\Qbar$ to $E_0^4$, with $E_0$ having CM by
$\ZZ[(1+\sqrt{-11})/2]$ (as for the explicit fourfold of Section~\ref{s:fields}), has potentially good supersingular
reduction at $11$, because $11$ ramifies in the CM field; over a finite extension of $\QQ_{11}$ on which it has
good reduction, its reduction is superspecial, so by (c) the reduction of its nilpotent vanishes in
$\ZZ[\AV_{\bar\FF_{11}}]$.
\end{remark}

\begin{question}\label{F:q:main}
Let $k$ be algebraically closed of characteristic $11$ or $\geq17$. Is $[E_1]\neq[E_2]$ in $\KVar{k}$? Equivalently,
is $\tau^n([E_1]_1-[E_2]_1)\neq0$ in $K(\mathrm{Var}^{\dim}_k)$ for all $n\geq2$? Does (W3) hold?
\end{question}

\begin{question}\label{F:q:other}
(1) Is there a group homomorphism $\KVar{k}\to\ZSB{k}$ in characteristic $p$ that is correct on smooth projective
curves and surfaces? (2) For $p\in\{2,3,5,7,13\}$, does $\ZZ[\AV_{\bar\FF_p}]$ have non-zero nilpotents?
(3) Is $K_0(\mathrm{Var}_S)$ reduced for schemes $S$ of pure characteristic $p$ (compare Section~\ref{s:rings})?
\end{question}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\Bir}{\mathrm{Bir}}
\providecommand{\Burn}{\mathrm{Burn}}
\providecommand{\Rrat}{R_{\mathrm{rat}}}
\providecommand{\gr}{\operatorname{gr}}
\providecommand{\Alb}{\operatorname{Alb}}
\providecommand{\CHM}{\mathrm{CHM}}
\providecommand{\NUM}{\mathrm{NUM}}
\providecommand{\Kahl}{\mathrm{K\ddot ah}}

\section{Neighbouring rings}\label{s:rings}

Much of the literature works not in $\KVar{k}$ but in rings built from it: the quotient by $\LL$, the localisation
$\mathcal M_k=\KVar{k}[\LL^{-1}]$, the ring of stacks, the dimension-graded rings of Kontsevich--Tschinkel and
Nicaise--Ottem, relative versions, and the targets of motivic measures. This section decides for each of them
whether it is reduced, as far as we can; Table~1 collects the answers. Every ring into which $\ZZ[\AV_k]$ still
injects inherits the abelian nilpotents (Theorems~\ref{G:t:quot}, \ref{G:t:graded}, \ref{G:t:relative}). Nilpotents
never occur in degrees $\leq1$ (Theorem~\ref{G:t:deg1}). Every semisimple linearisation kills every nilpotent
(Theorem~\ref{G:t:num}). In the analytic category quaternionic multiplication, and with it a nilpotent, appears
already in dimension~$2$ (Theorem~\ref{G:t:kahler}). The localisation problem of Section~\ref{s:blind} is moved into
the subring generated by rational varieties (Theorem~\ref{G:t:rat}).

Notation is as in Section~\ref{s:mechanism}: $\OO$ is a maximal order in a definite quaternion algebra $B$ over $\QQ$
with a non-principal right ideal $I$, $A$ is an abelian variety over $k$ with $\End_k(A)=\OO$, $A_I=I\otimes_\OO A$
and $x=[A_I]-[A]$. We use:
\begin{enumerate}
\item[(F1)] $A_I^2\cong A_I\times A\cong A^2$ and $A_I\not\cong A$, so $x^2=0$ (Section~\ref{s:mechanism}).
\item[(F2)] For $k$ of characteristic~$0$, $\sbm\colon\KVar{k}\to\ZZ^{(\SB_k)}$, $[X]\mapsto\SB(X)$ for $X$ smooth
  projective connected, is a surjective group homomorphism with kernel $\LL\cdot\KVar{k}$; for $k$ algebraically
  closed it is a ring map onto $\ZZ[\SB_k]$. Stably birational abelian varieties are isomorphic, so
  $\ZZ[\AV_k]\to\ZZ^{(\SB_k)}$ maps the basis injectively into the basis (Section~\ref{s:prelim}).
\item[(F3)] For every $k$ of characteristic~$0$ there are a number field $F$ and an abelian variety $A_0/F$ with
  $\End_F(A_0)=\End_{\bar\QQ}(A_0)=\OO$ and $\Hom_{\bar\QQ}(A_0^\sigma,A_0^{\sigma'})=0$ for embeddings
  $\sigma\neq\sigma'\colon F\to\bar\QQ$; then $R=\operatorname{Res}_{kF/k}(A_0\otimes_FkF)$ has $\End_k(R)=\OO$
  (Section~\ref{s:allfields}). Simple witnesses $A$ of dimension $4$ exist over $\CC,\bar\QQ,\QQ$, of dimension $2$
  over $\QQ(i)$, of dimension $8$ over $\RR$ (Sections~\ref{s:mechanism}, \ref{s:fields} and~\ref{s:allfields}).
\item[(F4)] $\ZZ[S]$ is reduced iff the commutative monoid $S$ is separative ($a^2=ab=b^2\Rightarrow a=b$)
  (Hewitt--Zuckerman; Section~\ref{s:nilradical}).
\end{enumerate}

\subsection{Main results}

\begin{theorem}\label{G:t:quot}
Let $k$ have characteristic~$0$, $J\subseteq\LL\cdot\KVar{k}$ an ideal and $\Lambda\neq0$ a commutative ring. Then
$\ZZ[\AV_k]\otimes\Lambda\to(\KVar{k}/J)\otimes\Lambda$ is injective. So $\KVar{k}/J$ (e.g.\ $J=(\LL^n)$, $(f(\LL))$
with $f(0)=0$), $\KVar{k}\otimes\QQ$ and $\KVar{k}\otimes\ZZ/n$ ($n\geq2$) are non-reduced, and the nilradical of
$(\KVar{k}/J)\otimes\Lambda$ is neither nilpotent nor finitely generated. It contains an element of nilpotency index
exactly $m+1$ whenever $m!\cdot1_\Lambda\neq0$, so of every index if $\Lambda$ has characteristic~$0$.
\end{theorem}

\begin{theorem}\label{G:t:graded}
\textup{(a)} Let $k$ have characteristic~$0$. The dimension-graded ring $\ZZ[\AV_k]$ embeds into $\gr\KVar{k}$
(dimension filtration); so the class of $x$ in $\gr_{\dim A}\KVar{k}$ is non-zero of square zero.
\textup{(b)} For every field $k$, $\ZZ[\AV_k]$ is a graded subring of the Burnside ring $\Burn(k)=\ZZ[\Bir_k]$ and of
the graded Grothendieck ring $K(\mathrm{Var}_k^{\dim})$. Both are non-reduced in characteristic~$0$ and over
algebraically closed fields of characteristic $11$ or $\geq17$.
\end{theorem}

\begin{theorem}\label{G:t:deg1}
\textup{(a)} If $k$ has characteristic~$0$ or is finite, the subring of $\KVar{k}$ generated by zero-dimensional
varieties is isomorphic to the Burnside ring of $\operatorname{Gal}(\bar k/k)$; it is reduced, and a domain iff $k$
is separably closed.
\textup{(b)} Let $k$ be algebraically closed of characteristic~$0$. The image under $\sbm$ of the subring generated by
varieties of dimension $\leq1$, and the subring of $\Burn(k)$ generated by degrees $0$ and $1$, are polynomial rings
over the reduced monoid ring $\ZZ[E]$ of products of elliptic curves; so they are reduced, and $\Burn(k)$ has no
non-zero homogeneous nilpotent of degree $\leq1$.
\end{theorem}

\begin{theorem}\label{G:t:relative}
Let $k$ have characteristic~$0$. There is $x^{\mathrm{geo}}\in\KVar{k}$ of square zero whose image in $\KVar{K}$ is
non-zero for every field extension $K/k$ \textup{(}Corollary~\ref{C:c:persist}\textup{)}. If $S$ is a noetherian scheme with a point of characteristic~$0$, then
$K_0(\mathrm{Var}_S)$ is not reduced.
\end{theorem}

\begin{theorem}\label{G:t:rat}
Let $k$ have characteristic~$0$ and $\Rrat\subseteq\KVar{k}$ the subring generated by classes of smooth projective
$k$-rational varieties.
\textup{(i)} If $Y$ is smooth projective of pure dimension $d$ and $c\geq d+1$, then
$[Y](\LL+\dots+\LL^{c-1})\in\Rrat$ and $[Y]\LL^c\in\Rrat$.
\textup{(ii)} $\Rrat[\LL^{-1}]=\mathcal M_k$ and $\Rrat[\LL^{-1},(\LL^n-1)^{-1}]=K_0(\mathrm{Stck}_k)$.
\textup{(iii)} $\Nil(\Rrat)\subseteq\LL\cdot\KVar{k}$, and $\Nil(\mathcal M_k)=\Nil(\Rrat)\mathcal M_k$.
\textup{(iv)} If $\mathcal M_k$ is non-reduced, or if $x\LL^{\dim A+1}\neq0$, then $\Rrat$ is non-reduced.
\end{theorem}

\begin{theorem}\label{G:t:num}
\textup{(a)} If $\mathcal T$ is a semisimple abelian $\QQ$-linear rigid symmetric monoidal category with
finite-dimensional $\Hom$-spaces, then $K_0(\mathcal T)$ is reduced. In particular the
Grothendieck ring of numerical motives $K_0(\NUM_{k,\QQ})$ is reduced for every field $k$.
\textup{(b)} Let $k$ have characteristic~$0$. The Grothendieck ring of rational Chow motives of abelian type injects
into $K_0(\NUM_{k,\QQ})$ and is reduced. Every nilpotent of $\KVar{k}$ maps to $0$ in $K_0(\NUM_{k,\QQ})$, and every
nilpotent of the subring generated by smooth projective varieties with motive of abelian type maps to $0$ in $K_0(\CHM_{k,\QQ})$. If
all Chow motives are Kimura finite-dimensional, $K_0(\CHM_{k,\QQ})$ is reduced.
\end{theorem}

\begin{theorem}\label{G:t:kahler}
There are $2$-dimensional complex tori $T\not\cong T_I$ with $T_I^2\cong T_IT\cong T^2$. Hence the monoid ring
$\ZZ[\mathrm{Tori}]$ of complex tori and the blow-up Grothendieck ring $K_{\mathrm{bl}}(\Kahl)$ of compact K\"ahler
manifolds are non-reduced with $2$-dimensional witnesses; $2$ is the least dimension of a nilpotent difference of
two complex tori; and $\KVar{\CC}\to K_{\mathrm{bl}}(\Kahl)$ maps $x$ to a non-zero element.
\end{theorem}

Theorems~\ref{G:t:quot}, \ref{G:t:graded} and~\ref{G:t:relative} are short consequences of (F1)--(F3); Theorems~\ref{G:t:deg1}, \ref{G:t:rat}, \ref{G:t:num} and~\ref{G:t:kahler} need independent arguments.
Proofs are in \S\S\ref{G:ss:quot}--\ref{G:ss:analytic}.

\begin{center}
\small
\begin{tabular}{|p{5.6cm}|p{3.0cm}|p{1.7cm}|p{1.2cm}|}
\hline
Ring & char $0$ & char $p$ & where\\ \hline
$\KVar{k}/J$, $J\subseteq(\LL)$; $\KVar{k}\otimes\QQ$, $\otimes\ZZ/n$ & not reduced & ? & \ref{G:t:quot}\\
$\gr\KVar{k}$ & not reduced & ? & \ref{G:t:graded}\\
$\Burn(k)$, $K(\mathrm{Var}_k^{\dim})$ & not reduced & not red.$^{*}$ & \ref{G:t:graded}\\
subring gen.\ by $0$-dim.\ varieties & reduced & red.\ ($\FF_q$) & \ref{G:t:deg1}\\
$\sbm$(subring gen.\ by curves), $k=\bar k$ & reduced & & \ref{G:t:deg1}\\
$\Burn(\bar k)$: degrees $\leq1$ / degrees $2,3$ & reduced / open & & \ref{G:t:deg1}\\
subring of $\KVar{\bar k}$ gen.\ by curves & open & & \ref{G:r:deg1}\\
subring gen.\ by abelian var.\ of dim.\ $\leq d$ & reduced if $d<\operatorname{dq}(k)$, iff for the five fields of the caption & & \ref{G:c:abd}\\
$K_0(\mathrm{Var}_S)$, $S$ with a char-$0$ point & not reduced & ? (\ref{F:q:other}) & \ref{G:t:relative}\\
$K_0^G(\mathrm{Var}_k)$; $\KVar{k}$ mod univ.\ homeo.; definable sets of $\mathrm{ACF}_0$ & not reduced & & \ref{G:r:variants}\\
$\mathcal M_k$, $K_0(\mathrm{Stck}_k)$, $\widehat{\mathcal M}_k$, $\Rrat$, $\KVar{k}/(\LL-1)$ & open & & \ref{G:t:rat}\\
$K_0(\NUM_{k,\QQ})$; $K_0(\CHM^{\mathrm{ab}}_{k,\QQ})$ & reduced & reduced; ? & \ref{G:t:num}\\
$K_0(\CHM_{k,\QQ})$ & reduced if Kimura & & \ref{G:t:num}\\
$K_0(\CHM_{k,\ZZ})$; $K_0$ of dg categories & open & & \ref{G:r:intmot}\\
$\ZZ[\mathrm{Tori}]$, $K_{\mathrm{bl}}(\Kahl)$ & not reduced, dim.\ $2$ & & \ref{G:t:kahler}\\
semialgebraic, o-minimal $K_0$ & $\cong\ZZ$ & & \S\ref{G:ss:contrast}\\
\hline
\end{tabular}
\end{center}

\noindent\textsc{Table 1.} Reducedness of rings near $\KVar{k}$. $^{*}$Over algebraically closed fields of
characteristic $11$ or $\geq17$, by the supersingular pairs of Bot--Cangini--van Santen \cite{BCvS25}
(Theorem~\ref{F:t:fields}). ?: open. Blank: not examined. $\operatorname{dq}(k)$ as in Corollary~\ref{G:c:abd}: $4$
for $\CC,\bar\QQ,\QQ$; $2$ for $\QQ(i)$; $8$ for $\RR$.
\subsection{Quotients, coefficients and graded rings}\label{G:ss:quot}

\begin{proof}[Proof of Theorem~\ref{G:t:quot}]
By (F2), $\sbm$ vanishes on $J$ and induces $\overline{\sbm}\colon\KVar{k}/J\to\ZZ^{(\SB_k)}$. The composite
$\ZZ[\AV_k]\to\KVar{k}/J\to\ZZ^{(\SB_k)}$ maps the basis $\AV_k$ injectively into the basis $\SB_k$, so it is a split
injection of free abelian groups, and stays injective after $\otimes\Lambda$. Hence the ring map
$\ZZ[\AV_k]\otimes\Lambda=\Lambda^{(\AV_k)}\to(\KVar{k}/J)\otimes\Lambda$ is injective, and
$\sum_ic_i[B_i]\otimes1\neq0$ once some $c_i\cdot1_\Lambda\neq0$. Over every field of characteristic~$0$ there are
square-zero $x_1,\dots,x_n\in\ZZ[\AV_k]$, for every $n$, with $x_1\cdots x_n$ a signed sum of $2^n$ distinct basis
elements (Sections~\ref{s:allfields}, \ref{s:nilradical}). So $x_1\cdots x_n\otimes1\neq0$ and the nilradical is not
nilpotent, hence not finitely generated (a finitely generated nil ideal is nilpotent). Finally $g=x_1+\dots+x_m$ has
$g^{m+1}=0$ and $g^m=m!\,x_1\cdots x_m$.
\end{proof}

If $p\Lambda=0$, every element $f$ of an ideal generated by square-zero elements has $f^p=0$, so the abelian
nilpotents give no index above $p$ there. With $\FF_p$-coefficients there are also non-abelian nilpotents: for $L/k$
Galois of degree $n$, $p\mid n$, the class $\varpi=[\operatorname{Spec}L]$ has $\varpi^2=n\varpi$ and $\sbm(\varpi)$ is a basis
element, so $\varpi\otimes1$ is non-zero of square zero.

Let $F_n\subseteq\KVar{k}$ be the subgroup generated by classes of varieties of dimension $\leq n$; then
$F_mF_n\subseteq F_{m+n}$ and $\gr\KVar{k}=\bigoplus_nF_n/F_{n-1}$ is a graded ring. For an arbitrary field $k$, Nicaise
and Ottem \cite[\S\S2.2--2.3]{NicaiseOttem21} define $K(\mathrm{Var}_k^{\dim})=\bigoplus_dK(\mathrm{Var}_k^{\leq d})$,
where $K(\mathrm{Var}_k^{\leq d})$ is generated by classes $[X]_d$ of $k$-schemes of finite type of dimension $\leq d$
modulo $[X]_d=[Y]_d+[X\smallsetminus Y]_d$ for $Y\subseteq X$ closed, with $[X]_d[X']_e=[X\times X']_{d+e}$; and
$\Burn(k)=\ZZ[\Bir_k]$, free on birational classes $\{X\}$ of integral $k$-schemes of finite type, graded by
dimension, with $\{X\}\{X'\}=\sum_i\{C_i\}$ over the irreducible components $C_i$ of $X\times X'$. In
characteristic~$0$ this is the Burnside ring of Kontsevich and Tschinkel \cite[\S2]{KontsevichTschinkel19}. Over every
field there is a unique morphism of graded rings $\mathrm{bir}\colon K(\mathrm{Var}_k^{\dim})\to\Burn(k)$ with
$\mathrm{bir}[X]_d=\{X\}$ for $X$ integral of dimension $d$ and $\mathrm{bir}[X]_d=0$ if $\dim X<d$
\cite[Proposition~2.3.1]{NicaiseOttem21}.

\begin{lemma}\label{G:l:dimension}
Let $k$ have characteristic~$0$. \textup{(a)} $F_n$ is generated by classes of connected smooth projective varieties of
dimension $\leq n$. \textup{(b)} If $A'$ is an abelian variety of dimension $g$ and $X$ a connected smooth projective
variety of dimension $<g$, then $\SB(X)\neq\SB(A')$.
\end{lemma}

\begin{proof}
(a) Stratify into smooth connected quasi-projective pieces $U$; by Hironaka $U$ is dense open in a smooth projective
$\bar U$ with $\dim(\bar U\smallsetminus U)<\dim U$; induct on dimension. (b) If $A'\times\mathbb P^a$ is birational
to $X\times\mathbb P^b$, then $X_{\bar k}\times\mathbb P^b$ is birational to the irreducible
$A'_{\bar k}\times\mathbb P^a$, so $X_{\bar k}$ is irreducible, and the projection
$X_{\bar k}\times\mathbb P^b\dashrightarrow A'_{\bar k}$ is dominant. It extends to a morphism (Weil) and is constant on
the slices $\{y\}\times\mathbb P^b$, so it factors through a dominant map $X_{\bar k}\dashrightarrow A'_{\bar k}$,
impossible for dimension reasons.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{G:t:graded}]
(a) Let $z=\sum_in_i[B_i]$ with pairwise non-isomorphic abelian varieties $B_i$ of dimension $g$ and all $n_i\neq0$.
If $z\in F_{g-1}$, then by Lemma~\ref{G:l:dimension}(a) $\sbm(z)$ lies in the span of the $\SB(X)$ with $\dim X<g$,
while $\sbm(z)=\sum_in_i\SB(B_i)$ has non-zero coefficients outside that span by Lemma~\ref{G:l:dimension}(b) and (F2).
So $\ZZ[\AV_k]\to\gr\KVar{k}$, $[B]\mapsto[B]+F_{\dim B-1}$, is an injective graded ring map, and $\bar x^2$ is the
class of $x^2=0$.
(b) Products of abelian varieties are integral, so $\{B\}\{B'\}=\{B\times B'\}$; birational abelian varieties are
isomorphic (a birational map and its inverse extend to morphisms by Weil, and the composites are the identity on a
dense open, hence everywhere). So $\ZZ[\AV_k]\subseteq\Burn(k)$. The map $[B]\mapsto[B]_{\dim B}$ into
$K(\mathrm{Var}_k^{\dim})$ composed with $\mathrm{bir}$ is this inclusion, hence injective. In characteristic~$0$
this gives $x$; over algebraically closed fields of characteristic $p=11$ or $p\geq17$ there are non-isomorphic
supersingular elliptic curves, and $E_1^2\cong E_1E_2\cong E_2^2$ (Theorem~\ref{F:t:fields}; Deligne, see
\cite{BCvS25}).
\end{proof}

\begin{remark}\label{G:r:graded}
$(\{A_I\}+\{A\})(\{A_I\}-\{A\})=0$ shows that $\Burn(k)$ is not a domain. The least degree of a non-zero homogeneous
nilpotent of $\Burn(k)$ is $\leq4$ for $k=\CC,\bar\QQ,\QQ$, $\leq2$ for $\QQ(i)$, $\leq8$ for $\RR$, and $\geq2$ over
algebraically closed fields of characteristic~$0$ (Theorem~\ref{G:t:deg1}). The surjection $\Burn(k)\to\gr\KVar{k}$, $\{X\}\mapsto[X]+F_{\dim X-1}$ \cite[Introduction]{KontsevichTschinkel19}, has
non-zero kernel: for the Calabi--Yau threefolds $Z$, $Z'$ of Borisov \cite{Borisov18} one has $\LL^6([Z]-[Z'])=0$
by Martin's refinement \cite{Martin16}, so
$\{Z\times\mathbb P^6\}-\{Z'\times\mathbb P^6\}\neq0$ \cite[Example~2.3.3]{NicaiseOttem21} maps to
$\LL^6([Z]-[Z'])+F_8=0$. By (a), $\ZZ[\AV_k]$ meets the kernel trivially.
\end{remark}

\subsection{Degrees zero and one}\label{G:ss:deg1}

\begin{proof}[Proof of Theorem~\ref{G:t:deg1}(a)]
Let $G_k=\operatorname{Gal}(\bar k/k)$ and $B(G_k)$ the Grothendieck ring of finite continuous $G_k$-sets. Galois
theory gives an anti-equivalence between finite \'etale $k$-algebras and such sets, under which $\times$ of algebras
and $\otimes_k$ correspond to $\sqcup$ and $\times$; so $S\mapsto[\operatorname{Spec}A_S]$ is a ring map
$\beta\colon B(G_k)\to\KVar{k}$ onto the subring generated by zero-dimensional varieties ($k$ is perfect).
\emph{Injectivity, characteristic~$0$:} $B(G_k)$ is free on the finite extensions $L/k$ up to isomorphism, and if
$\operatorname{Spec}L\times\mathbb P^a$ and $\operatorname{Spec}L'\times\mathbb P^b$ are birational, then
$L(t_1,\dots,t_a)\cong L'(s_1,\dots,s_b)$ over $k$, and the algebraic closures of $k$ in these fields give $L\cong L'$;
so $\sbm\circ\beta$ maps a basis injectively into a basis. \emph{Injectivity, $k=\FF_q$:} point counting
$\KVar{\FF_q}\to\prod_n\ZZ$ is a ring map sending $\beta(S)$ to $(\#S^{n\hat\ZZ})_n$, which are all the marks of $S$;
marks determine elements of Burnside rings of finite groups. \emph{Reducedness:} $B(G)=\varinjlim B(G/N)$ with
injective transition maps, and for finite $G$ the mark map $B(G)\to\prod_{H\leq G}\ZZ$ is an injective ring map.
\emph{Domain:} for $L/k$ Galois of degree $n>1$, $\varpi(\varpi-n)=0$ as above, with $\varpi\neq0,n$.
\end{proof}

$B(G_k)$ is $\Burn_0(k)$ in \cite{KontsevichTschinkel19}; Naumann found zero divisors in the zero-dimensional
subring over finite fields \cite{Naumann07}.

\begin{lemma}\label{G:l:factor}
Let $k$ be algebraically closed, $Z_1,\dots,Z_r$ connected smooth projective varieties and $D$ a smooth projective
curve of genus $\geq2$. A non-constant morphism $f\colon Z_1\times\dots\times Z_r\to D$ factors as $h\circ\mathrm{pr}_i$
for exactly one $i$. Morphisms from abelian varieties to $D$ are constant.
\end{lemma}

\begin{proof}
It suffices to treat $r=2$. The Hom scheme $\mathcal H=\Hom(Z_2,D)$ exists, and $y\mapsto f(y,-)$ is a morphism
$\Phi\colon Z_1\to\mathcal H$. Let $h\colon Z_2\to D$ be non-constant, hence surjective. The tangent space to $\mathcal H$
at $[h]$ is $H^0(Z_2,h^*T_D)$. Take $0\neq s\in H^0(\omega_D)$; it has a zero as $\deg\omega_D>0$, and $h^*s\neq0$. For
$t\in H^0(h^*T_D)$ the function $\langle h^*s,t\rangle$ is constant on the proper connected $Z_2$ and vanishes
somewhere, so it is $0$, and $t=0$ since $Z_2$ is integral. So $[h]$ is a reduced isolated point, a connected
component of $\mathcal H$. As $Z_1$ is connected, either $\Phi$ is constant at a non-constant $[h]$ and
$f=h\circ\mathrm{pr}_2$, or every $f(y,-)$ is constant and $f=f(-,z_0)\circ\mathrm{pr}_1$. If $f=h\circ\mathrm{pr}_i=
h'\circ\mathrm{pr}_j$ with $i\neq j$, varying one coordinate shows $f$ constant. For $\varphi\colon A'\to D$, apply this
to $(a,b)\mapsto\varphi(a+b)$: a factorisation through $\mathrm{pr}_1$ gives $\varphi(a+b)=\varphi(a)$.
\end{proof}

\begin{proposition}\label{G:p:ufd}
Let $k$ be algebraically closed, $C_i$, $D_j$ smooth projective curves of genus $\geq2$ and $A'$, $A''$ abelian
varieties. If $C_1\times\dots\times C_a\times A'\cong D_1\times\dots\times D_b\times A''$, then $a=b$,
$C_i\cong D_{\pi(i)}$ for a permutation $\pi$, and $A'\cong A''$.
\end{proposition}

\begin{proof}
Let $\Phi$ be the isomorphism and $\Psi=\Phi^{-1}$. By Lemma~\ref{G:l:factor}, $\mathrm{pr}_{D_j}\Phi=\varphi_j\circ
\mathrm{pr}_{C_{\sigma(j)}}$ and $\mathrm{pr}_{C_i}\Psi=\psi_i\circ\mathrm{pr}_{D_{\tau(i)}}$ (factorisation through the
abelian factor is impossible). Then $\mathrm{pr}_{C_i}=\psi_i\varphi_{\tau(i)}\circ\mathrm{pr}_{C_{\sigma\tau(i)}}$, so by
uniqueness $\sigma\tau=\mathrm{id}$ and $\psi_i\varphi_{\tau(i)}=\mathrm{id}$; symmetrically $\tau\sigma=\mathrm{id}$ and
$\varphi_j\psi_{\sigma(j)}=\mathrm{id}$. So $a=b$ and the $\varphi_j$ are isomorphisms. The $D$-coordinates of
$\Phi(c,\alpha)$ depend only on $c$, so $\Phi$ maps $\{c\}\times A'$ to some $\{d(c)\}\times A''$, and $\Psi$ maps
$\{d(c)\}\times A''$ back; the induced maps $A'\rightleftarrows A''$ are mutually inverse.
\end{proof}

This is folklore in the spirit of de Franchis; we include it for the precise form used (for products of curves
alone, compare Lemma~\ref{D:l:factor}).

\begin{proof}[Proof of Theorem~\ref{G:t:deg1}(b)]
Let $E\subseteq\AV_k$ be the submonoid of products of elliptic curves and $\mathcal C$ the set of isomorphism classes of
curves of genus $\geq2$.
\emph{$E$ is separative.} By Theorem~\ref{D:t:endo}(a), $A'\in E$ lies in a non-trivial $\rho$-class only if
$\End^0(A')$ violates the Eichler condition; its simple factors are $M_n(D)$ with $D=\QQ$ or imaginary quadratic,
so it does not. By (F4), $\ZZ[E]$ is reduced.
\emph{Rigidity.} Let $X$, $Y$ be products of curves of genus $\geq1$. By Lemma~\ref{D:l:extend}, stably birational
such products are isomorphic; so $X\times(\mathbb P^1)^s$, $Y\times(\mathbb P^1)^{s'}$ are birational only if
$X\cong Y$, and then $s=s'$ by dimension.
\emph{Curves modulo $\sbm$.} The subring $R_{\leq1}$ generated by varieties of dimension $\leq1$ is generated by the
classes $[C]$ of smooth projective curves (punctured curves differ by points), and $\sbm[\mathbb P^1]=1$. Since $\sbm$
is a ring map over $k$ (F2), $\sbm(R_{\leq1})$ is spanned by the classes $\SB(C_1\times\dots\times C_r)$ with all
$g(C_i)\geq1$. By rigidity and Proposition~\ref{G:p:ufd}, their monoid is $\NN^{(\mathcal C)}\times E$, so
$\sbm(R_{\leq1})\cong\ZZ[E][x_C:C\in\mathcal C]$, which is reduced.
\emph{Burnside ring.} $\Bir^0_k=\{\mathrm{pt}\}$ and $\Bir^1_k$ is the set of smooth projective curves; the monoid they
generate consists of the classes of $X\times(\mathbb P^1)^s$ with $X$ as above, and by rigidity and
Proposition~\ref{G:p:ufd} it is $\NN\times\NN^{(\mathcal C)}\times E$. The subring is $\ZZ[E][t,x_C]$ with
$t=\{\mathbb P^1\}$, and it contains all homogeneous elements of degree $\leq1$.
\end{proof}

\begin{remark}\label{G:r:deg1}
(1) By (b) and (F2), every nilpotent of $R_{\leq1}$ lies in $\ker\sbm=(\LL)$; whether it vanishes is open, since
$\LL\in R_{\leq1}$ and no known invariant separates $\LL g$ from $0$ (compare Theorem~\ref{G:t:rat}). The
\emph{subgroup} $F_1$ contains no non-zero nilpotent (Theorem~\ref{D:t:rigid}(b)).
(2) Degrees $2$ and $3$ of $\Burn(\bar k)$ are open: a nilpotent there would need non-uniruled surfaces or threefolds
whose products fail cancellation up to birational equivalence; the abelian part is separative in dimension $\leq3$
(Corollary~\ref{G:c:abd}). Over non-closed $k$ degree one is open.
\end{remark}
\subsection{Abelian subrings}\label{G:ss:abelian}

The separativity argument for $E$ uses only the Eichler condition. If $N\subseteq\AV_k$ is a submonoid such that
$\End^0_k(A)$ satisfies the Eichler condition for all $A\in N$ ($k$ any field), the same proof shows that $N$ is
separative and $\ZZ[N]$ reduced. A simple factor of $\End^0_k(A)$ is $M_n(\End^0_k(S))$ for a $k$-simple isogeny
factor $S$ of $A$ of multiplicity $n$, so the Eichler condition fails only if some $k$-simple factor of multiplicity
one has totally definite quaternion endomorphism algebra (compare Theorem~\ref{D:t:endo}(a); by
Corollary~\ref{D:c:nilAV}, $\AV_k$ is separative iff all $\End_k(A)$ are Hermite).

\begin{corollary}\label{G:c:abd}
Let $k$ have characteristic~$0$, $K^{\mathrm{ab}}_{\leq d}\subseteq\KVar{k}$ the subring generated by abelian
varieties of dimension $\leq d$, and $\operatorname{dq}(k)$ the least dimension of a $k$-simple abelian variety with
totally definite quaternion endomorphism algebra. If $d<\operatorname{dq}(k)$, then $K^{\mathrm{ab}}_{\leq d}$ is reduced. In particular
the subring generated by elliptic curves is reduced. $K^{\mathrm{ab}}_{\leq d}$ is reduced iff $d\leq3$ for
$k=\CC,\bar\QQ,\QQ$; iff $d\leq1$ for $k=\QQ(i)$; iff $d\leq7$ for $k=\RR$.
\end{corollary}

\begin{proof}
$K^{\mathrm{ab}}_{\leq d}=\ZZ[N_d]$ for the monoid $N_d$ of products of abelian varieties of dimension $\leq d$ (F2),
whose $k$-simple factors have dimension $<\operatorname{dq}(k)$; apply the preceding paragraph. Let $A_1$ be
$k$-simple with $D=\End^0_k(A_1)$ totally definite quaternion over a totally real field $F$. The arguments of
Section~\ref{s:fields}, which use only this property of $A_1$ (Remark~\ref{B:r:simple}), give: $4[F:\QQ]\mid2\dim A_1$
(Lemma~\ref{B:l:structure}), so $\operatorname{dq}(k)\geq2$; if $\dim A_1\leq3$, then $F=\QQ$, $\dim A_1=2$ and
$D\otimes_\QQ k$ is split (Theorem~\ref{B:t:surface}), which is impossible for $k$ orderable, while for $k$
algebraically closed such an $A_1$ does not exist by Lemma~\ref{B:l:nosurface} (proof of
Proposition~\ref{B:p:lowdim}); so
$\operatorname{dq}(k)\geq4$ there; and for $k=\RR$, $4[F:\QQ]\mid\dim A_1$ (Lemma~\ref{B:l:realeigen}), so
$\dim A_1\leq7$ forces $F=\QQ$, $\dim A_1=4$, $\End^0_\RR(A_1)=D$, excluded by Theorem~\ref{B:t:real}(c); so
$\operatorname{dq}(\RR)\geq8$. The witnesses of (F3) are $k$-simple of dimension $4,4,4,2,8$ for the five fields and
give $x\in K^{\mathrm{ab}}_{\leq d}$ once $d$ reaches that dimension.
\end{proof}

For general $k$ we do not claim the converse: a maximal order in a totally definite quaternion algebra may be
Hermite (e.g.\ of class number one), so $d\geq\operatorname{dq}(k)$ alone does not produce a nilpotent. Passing to isogeny classes (a free
monoid by Poincar\'e reducibility) or to the additive group of abelian varieties ($A_I\times A\cong A\times A$) kills
$x$.

\subsection{Base change and relative rings}\label{G:ss:variants}

\begin{proof}[Proof of Theorem~\ref{G:t:relative}]
\emph{Persistence.} Let $A_0$, $F$, $R$ be as in (F3), $R_I=I\otimes_\OO R$ and $x^{\mathrm{geo}}=[R_I]-[R]$; this is
the element $x$ of Theorem~\ref{C:t:main}, and Corollary~\ref{C:c:persist} shows that its image in $\KVar{K}$ is
non-zero, of square zero and not in $\LL\cdot\KVar{K}$ for every extension $K/k$.

\emph{Relative rings.} Take $k=\QQ$. The varieties $R$, $R_I$ and the isomorphisms $R_I^2\cong R_IR\cong R^2$ spread
out to abelian schemes and isomorphisms over $U=\operatorname{Spec}\ZZ[1/N]$ for some $N$ \cite[\S8]{Grothendieck66}, giving
$\xi\in K_0(\mathrm{Var}_U)$ with $\xi^2=0$. Let $j\colon S_U=S\times_\ZZ U\hookrightarrow S$, an open subscheme
containing all points of characteristic~$0$. Pull $\xi$ back to $K_0(\mathrm{Var}_{S_U})$ and push forward by
$j_!\colon[Y\to S_U]\mapsto[Y\to S]$, which is additive and multiplicative (not unital) because
$Y\times_SY'=Y\times_{S_U}Y'$. So $z=j_!(\xi_{S_U})$ has $z^2=0$. For $s\in S$ of characteristic~$0$ the fibre map
$K_0(\mathrm{Var}_S)\to\KVar{\kappa(s)}$ is a ring homomorphism sending $z$ to $x^{\mathrm{geo}}_{\kappa(s)}\neq0$.
\end{proof}

\begin{remark}\label{G:r:variants}
Three variants are non-reduced in characteristic~$0$ for formal reasons. (1) For a finite group $G$, the ring
$K_0^G(\mathrm{Var}_k)$ (diagonal action on products, with or without the vector-bundle relation) has $\KVar{k}$ as a
ring retract via the trivial action and the forgetful map. (2) A universal homeomorphism $f\colon X\to Y$ is finite,
surjective and radicial \cite{Grothendieck67}; in characteristic~$0$, for $X$, $Y$ reduced, $f$ is then an isomorphism
over a dense open subset of $Y$, and noetherian induction gives $[X]=[Y]$, so these relations change nothing.
(3) For $k=\bar k$ the Grothendieck ring of definable sets of $\mathrm{ACF}_0$ is $\KVar{k}$, since a bijective
morphism in characteristic~$0$ is an isomorphism over a dense open subset of each component.
\end{remark}

\subsection{Localisation, stacks and the rational subring}\label{G:ss:loc}

Let $\mathcal M_k=\KVar{k}[\LL^{-1}]$, $K_0(\mathrm{Stck}_k)=\KVar{k}[\LL^{-1},(\LL^n-1)^{-1}:n\geq1]$
\cite[Theorem~1.2]{Ekedahl09}, and $\widehat{\mathcal M}_k$ the completion of $\mathcal M_k$ for the dimension
filtration; there are ring maps $\KVar{k}\to\mathcal M_k\to K_0(\mathrm{Stck}_k)\to\widehat{\mathcal M}_k$, the last
because $\LL^n-1=\LL^n(1-\LL^{-n})$ is a unit in $\widehat{\mathcal M}_k$. For a multiplicative set $T$ in a
commutative ring $R$, $\Nil(T^{-1}R)=T^{-1}\Nil(R)$ (if $(r/s)^m=0$ then $tr^m=0$ for some $t\in T$, and
$r/s=tr/ts$), and $z/s=0$ iff $tz=0$ for some $t\in T$. Hence:

\begin{proposition}\label{G:p:loc}
Let $k$ have characteristic~$0$. $\mathcal M_k$ is reduced iff every nilpotent $z\in\KVar{k}$ has $\LL^nz=0$ for some
$n$; $K_0(\mathrm{Stck}_k)$ is reduced iff every nilpotent is annihilated by a product of elements $\LL$ and
$\LL^n-1$. A nilpotent with non-zero image in $\widehat{\mathcal M}_k$ makes all three rings non-reduced.
\end{proposition}

None of the three is known to be reduced or non-reduced; Section~\ref{s:blind} shows that every realization
through $\mathcal M_k$ treated there kills $x$, and that reducedness of $\mathcal M_k$ would make $A_I$ and $A$ $\LL$-equivalent.

\begin{proof}[Proof of Theorem~\ref{G:t:rat}]
(i) As $k$ is infinite, $Y$ embeds in $\mathbb P^{2d+1}$, hence in $\mathbb P^N$ with $N=d+c$. The blow-up
$X=\Bl_Y\mathbb P^N$ is smooth, projective and $k$-rational, with exceptional divisor a Zariski-locally trivial
$\mathbb P^{c-1}$-bundle over $Y$, so $[X]=[\mathbb P^N]+[Y](\LL+\dots+\LL^{c-1})$. Subtract the values at $c+1$ and $c$.
(ii) $\LL=[\mathbb P^1]-1\in\Rrat$. By Bittner's presentation (Section~\ref{s:prelim}) every $z\in\KVar{k}$ is a
combination of classes of smooth projective varieties, so $\LL^cz\in\Rrat$ for large $c$ by (i). Localisation is
exact, so $\Rrat[\LL^{-1}]\to\mathcal M_k$ is injective, and $z/\LL^n=\LL^cz/\LL^{n+c}$ gives surjectivity; localise
further for stacks.
(iii) Products of smooth projective rational varieties are smooth projective rational, so $\Rrat$ is spanned by their
classes, each with $\sbm=\SB(\mathrm{pt})$. Writing $\sbm(z)=\varepsilon(z)\SB(\mathrm{pt})$ on $\Rrat$, the map
$\varepsilon$ is multiplicative on the spanning set, hence a ring map $\Rrat\to\ZZ$. A nilpotent has $\varepsilon=0$,
so lies in $\ker\sbm=\LL\KVar{k}$. The second assertion follows from (ii) and $\Nil(T^{-1}R)=T^{-1}\Nil(R)$.
(iv) A non-zero nilpotent of $\mathcal M_k$ is $z/\LL^n$ with $0\neq z\in\Nil(\Rrat)$ by (iii). And $x\LL^{g+1}\in\Rrat$
with $g=\dim A$ by (i), of square zero.
\end{proof}

\begin{corollary}\label{G:c:rat}
Let $k$ have characteristic~$0$, $g=\dim A$, $N\geq2g+1$ and $c=N-g$. The smooth projective $k$-rational varieties
$X_I=\Bl_{A_I}\mathbb P^N$ and $X=\Bl_A\mathbb P^N$ satisfy $w_N:=[X_I]-[X]=x\LL[\mathbb P^{c-2}]$ and $w_N^2=0$. If
$x\neq0$ in $K_0(\mathrm{Stck}_k)$ then $w_N\neq0$; conversely $w_N\neq0$ implies $x\LL\neq0$.
\end{corollary}

\begin{proof}
By the proof of (i), $w_N=x(\LL+\dots+\LL^{c-1})=x\LL[\mathbb P^{c-2}]$; its square is a multiple of $x^2$. In
$K_0(\mathrm{Stck}_k)$, $\LL$ and $[\mathbb P^{c-2}]=(\LL^{c-1}-1)(\LL-1)^{-1}$ are units.
\end{proof}

So the localisation problem has a concrete form: over $\QQ$ or $\CC$, are the blow-ups of $\mathbb P^9$ along the
abelian fourfolds $A_I$ and $A$ distinguished in $\KVar{k}$? Their difference has square zero and lies in $(\LL)$,
where Larsen--Lunts detection gives nothing.

\begin{remark}\label{G:r:Lminus1}
It is open whether $x\in(\LL-1)$; the Bondal--Larsen--Lunts measure, constructed on $\KVar{\CC}$ in
\cite[\S7.2, arXiv version]{BondalLarsenLunts04}, factors through $\KVar{\CC}/(\LL-1)$, since $D^b(\mathbb P^1)$ has a
semiorthogonal decomposition into two copies of $D^b(\CC)$ (\emph{loc.\ cit.}, Example~7.4). As $(\LL)+(\LL-1)=(1)$, $\KVar{k}/(\LL(\LL-1))\cong\KVar{k}/(\LL)\times
\KVar{k}/(\LL-1)$ is non-reduced.
\end{remark}
\subsection{Motives}\label{G:ss:motives}

Let $\NUM_{k,\QQ}$ and $\CHM_{k,\QQ}$ be the categories of numerical and of Chow motives over $k$ with rational
coefficients (idempotent complete, with Tate twists); $K_0$ is the Grothendieck ring of the underlying additive
category, with product from $\otimes$. Let $\CHM^{\mathrm{ab}}_{k,\QQ}$ be the smallest full subcategory of
$\CHM_{k,\QQ}$ containing the motives of abelian varieties, the Artin motives and the Lefschetz motive and its
inverse, and closed under $\oplus$, $\otimes$, duals and direct summands.

\begin{proof}[Proof of Theorem~\ref{G:t:num}(a)]
$K_0(\mathcal T)$ is commutative and free on the isomorphism classes of simple objects. Duality induces a ring
involution $z\mapsto z^*$ (as $(M\otimes N)^\vee\cong M^\vee\otimes N^\vee$ and $M^{\vee\vee}\cong M$), and
$\varepsilon(M)=\dim_\QQ\Hom(\mathbf 1,M)$ defines an additive map $\varepsilon\colon K_0(\mathcal T)\to\ZZ$. For simple
$S$, $T$,
\[\varepsilon([S][T]^*)=\dim_\QQ\Hom(\mathbf 1,S\otimes T^\vee)=\dim_\QQ\Hom(T,S),\]
which is $0$ for $S\not\cong T$ and $\dim_\QQ\End(S)\geq1$ for $S=T$. For
$z=\sum_Sa_S[S]$ we get $\varepsilon(zz^*)=\sum_Sa_S^2\dim_\QQ\End(S)$, positive unless $z=0$. A non-zero nilpotent has a
non-zero power of square zero, so let $z^2=0$ and put $y=zz^*$. Then $y^*=y$ and $y^2=z^2(z^*)^2=0$, so
$\varepsilon(yy^*)=0$ and $y=0$; then $\varepsilon(zz^*)=0$ and $z=0$. By Jannsen \cite[Theorem~1]{Jannsen92}
(any field $k$, coefficients in any field of characteristic~$0$), $\NUM_{k,\QQ}$ is
semisimple abelian; it is rigid symmetric monoidal (with the usual commutativity constraint; \cite[proof of
Corollary~2]{Jannsen92}) with finite-dimensional Hom-spaces.
\end{proof}

This is the positivity argument familiar from fusion rings. The form $\varepsilon(zz^*)$ is built from dimensions of
Hom-spaces, not from categorical traces, so objects of negative or odd categorical dimension play no role; the proof
needs neither the Tannakian formalism nor the sign conjecture, and applies to every full subcategory of
$\NUM_{k,\QQ}$ containing $\mathbf 1$ and closed under $\oplus$, $\otimes$, duals and summands.

\begin{proof}[Proof of Theorem~\ref{G:t:num}(b)]
Motives of abelian varieties and Artin motives are finite-dimensional in Kimura's sense, finite-dimensionality is
preserved by $\oplus$, $\otimes$, duals, twists and summands, and for a finite-dimensional motive $M$ every numerically
trivial endomorphism is nilpotent \cite{Kimura05}, \cite{Andre05}. Let $\mathcal N\subseteq\NUM_{k,\QQ}$ be the full
subcategory of direct summands of images of objects of $\CHM^{\mathrm{ab}}_{k,\QQ}$. The functor
$\Phi\colon\CHM^{\mathrm{ab}}_{k,\QQ}\to\mathcal N$ is full; it is essentially surjective because idempotents lift
modulo a nil ideal; and it reflects isomorphisms, because if $\Phi(\psi)$ is inverse to $\Phi(\varphi)$ then
$\psi\varphi$ and $\varphi\psi$ are unipotent. So $\Phi$ is a bijection on isomorphism classes compatible with $\oplus$
and $\otimes$, and $K_0(\CHM^{\mathrm{ab}}_{k,\QQ})\cong K_0(\mathcal N)$, which is reduced by (a). Moreover
$K_0(\mathcal N)\to K_0(\NUM_{k,\QQ})$ is injective, since simple objects of $\mathcal N$ are simple and pairwise
non-isomorphic in $\NUM_{k,\QQ}$.

Let $\mu\colon\KVar{k}\to K_0(\CHM_{k,\QQ})$ be the Gillet--Soul\'e measure, $[X]\mapsto[h(X)]$ for $X$ smooth projective
(\cite[Theorem~4 and Proposition~5, \S\S3.2.1--3.2.2, arXiv version]{GilletSoule96}: for $k$ of characteristic~$0$ and
quasi-projective $X$, a ring-valued class in $K_0$ of effective integral Chow motives, composed with the evident functor to
$\CHM_{k,\QQ}$; see also \cite{GuillenNavarro02}). A nilpotent $z\in\KVar{k}$ maps to a nilpotent of the reduced ring
$K_0(\NUM_{k,\QQ})$, i.e.\ to $0$. If $z$ lies in the subring generated by smooth projective varieties with motive in
$\CHM^{\mathrm{ab}}_{k,\QQ}$, then $\mu(z)=\iota(w)$ for some $w\in K_0(\CHM^{\mathrm{ab}}_{k,\QQ})$; the composite
$K_0(\CHM^{\mathrm{ab}}_{k,\QQ})\to K_0(\CHM_{k,\QQ})\to K_0(\NUM_{k,\QQ})$ is injective and kills $w$, so $w=0$ and
$\mu(z)=0$. If all Chow motives are finite-dimensional, the same argument applies to $\CHM_{k,\QQ}$ itself.
\end{proof}

This explains structurally why $\mu(x)=0$ (Section~\ref{s:blind}). By Bondarko \cite[Theorem~5.3.1, Remark~5.3.2, Proposition~5.3.3, \S6.6 and
Remark~6.6.1, arXiv version]{Bondarko10} (the Chow weight structure is bounded with heart the Chow motives), the inclusion
induces a ring isomorphism $K_0(\CHM_{k,\QQ})\cong K_0(\mathrm{DM}_{\mathrm{gm}}(k,\QQ))$, so the statements carry over to Voevodsky motives.

\begin{remark}\label{G:r:intmot}
In $K_0(\CHM_{k,\ZZ})$, (F1) gives $([h(A_I)]-[h(A)])^2=0$; whether $[h(A_I)]\neq[h(A)]$ is open. Likewise
$[D^b(A_I)]-[D^b(A)]$ in the Bondal--Larsen--Lunts ring ($k=\CC$) has square zero and its non-vanishing is open,
although $D^b(A_I)\not\simeq D^b(A)$ for the order of discriminant~$11$ (Corollary~\ref{E:c:AI}).
\end{remark}

\subsection{Complex tori and compact K\"ahler manifolds}\label{G:ss:analytic}

Let $\mathbb H=B\otimes_\QQ\RR$ (the Hamilton quaternions, $B$ being definite) and $\Sigma=\{J\in\mathbb H:J^2=-1\}$, a
$2$-sphere in the pure quaternions. For $J\in\Sigma$ and a finitely generated projective right $\OO$-module $P$ let
$T_{J,P}=(P\otimes_\OO\mathbb H)/P$ with complex structure $1\otimes R_J$, $R_J(h)=hJ$, and $T_J=T_{J,\OO}=\mathbb H/\OO$, on
which $\OO$ acts holomorphically by left multiplication.

\begin{lemma}\label{G:l:tori}
For $J\in\Sigma$ outside a countable union of great circles and pairs of points, $\End(T_J)=\OO$, and $P\mapsto
T_{J,P}$ is an additive fully faithful functor to complex tori with $T_{J,I}=(\mathbb H,R_J)/I$.
\end{lemma}

\begin{proof}
Rational endomorphisms of $T_J$ are the $\QQ$-linear $f\colon B\to B$ whose real extension commutes with $R_J$. Left
multiplications do. For any $f$, $\{J\in\Sigma:[f,R_J]=0\}=\Sigma\cap V_f$ for a linear subspace $V_f$ of the pure
quaternions, as $J\mapsto R_J$ is linear. If $V_f$ is everything, $f$ commutes with all $R_h$ and $f=L_{f(1)}$.
Otherwise $\Sigma\cap V_f$ is a great circle, two points or empty. There are countably many $f$; for $J$ outside the
union, $\End^0(T_J)=B$ and $\End(T_J)=\{b:b\OO\subseteq\OO\}=\OO$. Then $\Hom(T_J^n,T_J^m)=M_{m\times n}(\OO)=
\Hom_\OO(\OO^n,\OO^m)$, and full faithfulness passes to direct summands as for the Serre construction
(Section~\ref{s:prelim}). Finally $I\otimes_\OO\mathbb H\to\mathbb H$, $i\otimes h\mapsto ih$, is an isomorphism carrying
$I\otimes_\OO\OO$ onto $I$.
\end{proof}

Let $K_{\mathrm{bl}}(\Kahl)$ be the abelian group generated by isomorphism classes of compact K\"ahler manifolds, modulo
$[X\sqcup X']=[X]+[X']$ and $[\Bl_YX]-[E]=[X]-[Y]$ for every closed complex submanifold $Y\subseteq X$ with exceptional
divisor $E$. Blow-ups along submanifolds, projective bundles and products of compact K\"ahler manifolds are K\"ahler
\cite{Voisin02}, and $\Bl_{Y\times Z}(X\times Z)=\Bl_YX\times Z$, so $[X][Z]=[X\times Z]$ makes it a commutative ring.

\begin{proof}[Proof of Theorem~\ref{G:t:kahler}]
Take $T=T_J$ as in Lemma~\ref{G:l:tori} and $T_I=T_{J,I}$. From $I\oplus I\cong I\oplus\OO\cong\OO^2$
(Section~\ref{s:prelim}) we get $T_I^2\cong T_IT\cong T^2$ as complex Lie groups. A biholomorphism of complex tori is
affine, so $T_I\cong T$ would give, after translation, $I\cong\OO$. One-dimensional tori are elliptic curves, and
the separativity of $E$ (proof of Theorem~\ref{G:t:deg1}(b)) excludes dimension $1$; for complex abelian varieties the
least dimension is $4$ (Theorem~\ref{B:t:mindim}(a)). Since $\End(T)=\OO$ (Lemma~\ref{G:l:tori}) and no complex abelian surface has
endomorphism algebra equal to a definite quaternion algebra (Lemma~\ref{B:l:nosurface}), $T$ is not algebraic.

For connected compact K\"ahler $X$ let $\Alb X=H^0(X,\Omega^1_X)^\vee/H_1(X,\ZZ)_{\mathrm{free}}$, which is determined
by the Hodge structure on $H^1(X,\ZZ)$ and satisfies $\Alb T'=T'$ for a torus $T'$; extend additively. For $X$ connected and $Y=\bigsqcup_jY_j$ with $Y_j$ connected of codimension $c_j$: if some
$c_j=0$ then $Y=X$ and the relation is trivial; components with $c_j=1$ have $E_j=Y_j$ and do not change $X$; for
$c_j\geq2$ the blow-up formula gives $H^1(\Bl_YX,\ZZ)\cong H^1(X,\ZZ)$, and Leray--Hirsch gives
$H^1(E_j,\ZZ)\cong H^1(Y_j,\ZZ)$ with $E_j$ connected, as Hodge structures. So both sides of the relation map to
$[\Alb X]-\sum_j[\Alb Y_j]$. By K\"unneth, $\Alb(X\times X')=\Alb X\times\Alb X'$, and $\Alb(\mathrm{pt})$ is the
trivial torus, the unit of $\ZZ[\mathrm{Tori}]$. Hence
$\Alb\colon K_{\mathrm{bl}}(\Kahl)\to\ZZ[\mathrm{Tori}]$ is a ring map, and $s\colon[T']\mapsto[T']$ is a ring map with
$\Alb\circ s=\mathrm{id}$; so $s([T_I]-[T])$ is non-zero of square zero. Bittner's presentation of $\KVar{\CC}$ by smooth
projective varieties and blow-up relations (Section~\ref{s:prelim}) maps to $K_{\mathrm{bl}}(\Kahl)$, algebraic and
analytic blow-ups agreeing; composed with $\Alb$ it sends $x$ to $[A_I^{\mathrm{an}}]-[A^{\mathrm{an}}]\neq0$ by GAGA.
\end{proof}

\subsection{Contrasts and questions}\label{G:ss:contrast}

The Grothendieck ring of semialgebraic sets over a real closed field, and of definable sets in any o-minimal expansion
of an ordered field, is $\ZZ$ via the Euler characteristic with compact supports \cite{KrajicekScanlon00},
\cite{vandenDries98}; so the real-points measure kills every nilpotent of $\KVar{\RR}$. Koll\'ar proved that the
subring generated by conics has no nilpotents over number fields and function fields of complex surfaces
\cite[Remark~5]{Kollar05}, the only earlier reducedness statement for a natural subring that we know.

\begin{question}\label{G:q:loc}
Are $\mathcal M_k$, $K_0(\mathrm{Stck}_k)$, $\widehat{\mathcal M}_k$ non-reduced? Is $[\Bl_{A_I}\mathbb P^9]\neq
[\Bl_A\mathbb P^9]$ for the abelian fourfolds over $\QQ$ (Corollary~\ref{G:c:rat})? Is $\Rrat$ reduced? Is
$\KVar{k}/(\LL-1)$?
\end{question}

\begin{question}\label{G:q:curves}
Is the subring of $\KVar{\bar k}$ generated by curves reduced? Does $\Burn(\bar k)$ have homogeneous nilpotents of
degree $2$ or $3$? Is $K_0(\CHM_{k,\QQ})$ reduced (Theorem~\ref{G:t:num}(b))? Is $K_0(\CHM_{k,\ZZ})$ reduced?
\end{question}

\begin{question}\label{G:q:charp}
Is $\KVar{k}$ modulo universal homeomorphisms reduced in characteristic $p$? (For $\ZZ[\AV_{\bar\FF_p}]$ with
$p\in\{2,3,5,7,13\}$ see Section~\ref{s:charp}.)
\end{question}
\providecommand{\KVar}[1]{K_0(\mathrm{Var}_{#1})}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\SB}{\mathrm{SB}}
\providecommand{\AV}{\mathrm{AV}}
\providecommand{\Nil}{\operatorname{nil}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\OO}{\mathcal{O}}
\providecommand{\sbm}{\mathrm{sb}}
\providecommand{\nrd}{\operatorname{nrd}}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\Gr}{\operatorname{Gr}}
\providecommand{\Pj}{\mathbb{P}}
\providecommand{\age}{\operatorname{age}}
\providecommand{\Fix}{\operatorname{Fix}}

\section{Geometry of the nilpotent}\label{s:geometry}

This section shows how $x=[A_I]-[A]$ appears in other geometric constructions and what the non-additive
operations of $\KVar{k}$ do to it.

First, $x$ is the difference of the classes of the \emph{schemes of lines} of two smooth hypersurfaces of the same
degree in the same projective space, fibres of one smooth family over a rational curve, while the classes of the
hypersurfaces differ by an element that is not nilpotent and not in $(\LL)$ (Theorem~\ref{H:t:lines}).

Second, over algebraically closed fields the nilradical is \emph{not stable under the $\sigma$-operations} of the
Kapranov zeta function: $\sigma^n(x)$, $[\Sym^nA_I]-[\Sym^nA]$ ($n\ge2$) and the differences of Hilbert squares and
of Kummer varieties are not nilpotent (Theorem~\ref{H:t:sym}). The engine is a rigidity statement for terminal
quotients of abelian varieties (Proposition~\ref{H:p:rigid}). Thus the non-linear structure of $\KVar{k}$ sees the
pair $(A_I,A)$, although every standard realization is blind to it (Section~\ref{s:blind}).

Third, nonzero square-zero differences of smooth projective varieties occur in every dimension $d\ge g$ and every
Kodaira dimension $0\le\kappa\le d-g$, and $\kappa=-\infty$ if $d>g$ (Theorem~\ref{H:t:kodaira}); general type is
open (Question~\ref{H:q:general}). We also show that over $\CC$ the varieties $A$, $A_I$ carry polarizations of
the same type, that every
class is a difference of classes of schemes of lines (Corollary~\ref{H:c:everyclass}), and that $x_J=0$ is decidable
for explicit $J$ (Section~\ref{H:ss:decision}).

\subsection{Standing hypotheses and the main results}\label{H:ss:main}

Throughout this section, unless stated otherwise:

\begin{enumerate}
\item[(H)] $k$ is a field of characteristic $0$; $A$ is an abelian variety over $k$ of dimension $g$ with
  $\End_k(A)=\OO$, a maximal order in a definite quaternion algebra $B$ over $\QQ$; $I$ is a non-principal right
  $\OO$-ideal; $A_I=I\otimes_\OO A$ and $x=[A_I]-[A]\in\KVar{k}$.
\end{enumerate}

We use from Sections~\ref{s:prelim} and~\ref{s:mechanism}: $A_I\times A\cong A\times A\cong A_I\times A_I$ as
abelian varieties, so $x^2=0$; $A_I\not\cong A$ as $k$-varieties; $A$ and $A_I$ are $k$-simple (their
endomorphism algebras are division algebras) and isogenous; and $\Hom_k(A_I,A)\cong\Hom_\OO(I,\OO)$ is a free
$\ZZ$-module. We also use that $g\ge2$ always, and $g\ge4$ when $k$ is algebraically closed, since $A$ is a
witness (Theorem~\ref{B:t:mindim}). We write $\sbm\colon\KVar{k}\to\ZZ^{(\SB_k)}$ for the group homomorphism of
Section~\ref{s:prelim} (Nicaise--Shinder \cite[Theorem~2.4.2]{NicaiseShinder19}, from Bittner's presentation
\cite[Theorem~3.1]{Bittner04}): $\ZZ^{(\SB_k)}$ is the free abelian group on stable birational classes of
non-empty connected smooth projective $k$-schemes, $\sbm[Y]=\SB(Y)$ for such $Y$, $\sbm$ is surjective and its
kernel is the ideal $(\LL)$. Only this group homomorphism is used; products are always expanded in $\KVar{k}$
before $\sbm$ is applied.

\begin{theorem}[schemes of lines]\label{H:t:lines}
Assume (H), and use the theorem of the preprint \cite{Ganz4} \textup{(}Proposition~\ref{H:p:ganz}\textup{)}. There are integers $N\ge5$ and $d>N+1$ and smooth hypersurfaces $X_I,X\subset\Pj^N_k$ of degree $d$
such that $F_1(X_I)\cong A_I$ and $F_1(X)\cong A$ as $k$-schemes, with universal lines $A_I\times\Pj^1$ and
$A\times\Pj^1$. Hence $[F_1(X_I)]-[F_1(X)]=x$ and the universal lines differ by $(1+\LL)x$, both nonzero and
square-zero. Moreover $X_I$ and $X$ are fibres of one smooth projective family over an open subset of a line in
the space of degree-$d$ forms, $X_I\not\cong X$, and $[X_I]-[X]$ is not nilpotent and not in $(\LL)$.
\end{theorem}

\begin{theorem}[symmetric powers, Kapranov zeta, Kummer varieties]\label{H:t:sym}
Assume (H) and let $n\ge2$. Put $y_n=[\Sym^nA_I]-[\Sym^nA]$ and let $\sigma^n$ be the $\sigma$-operations
defined by $\sum_n\sigma^n(u)t^n=Z_u(t)$, the Kapranov zeta function.
\begin{enumerate}
\item Over every $k$ as in (H): $\sigma^2(x)=y_2$, and $y_n$, $\sigma^n(x)$ and
  $[A_I^{[2]}]-[A^{[2]}]$ are not in $(\LL)$. In particular $\Sym^nA_I$ and $\Sym^nA$ are not stably birational.
\item If $k$ is algebraically closed (more generally, if $g\ge3$ and $A_I\otimes_k\bar k\not\cong A\otimes_k\bar
  k$), then $y_n$, $\sigma^n(x)$, $[A_I^{[2]}]-[A^{[2]}]$ and $[A_I/\pm1]-[A/\pm1]$ are \emph{not nilpotent}, and
  $[A_I/\pm1]-[A/\pm1]\notin(\LL)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{H:c:notlambda}
If $k$ is algebraically closed of characteristic $0$, the nilradical of $\KVar{k}$ is not stable under any of
the operations $\sigma^n$, $n\ge2$, nor under $\lambda^2$: $x$ is nilpotent but $\sigma^n(x)$ and
$\lambda^2(x)=-\sigma^2(x)$ are not.
\end{corollary}

\begin{theorem}[every dimension and every Kodaira dimension]\label{H:t:kodaira}
Assume (H). For every $d\ge g$ and every $\kappa\in\{0,1,\dots,d-g\}$, and also for $\kappa=-\infty$ if $d>g$,
there are smooth projective
geometrically integral $k$-varieties $Y,Y'$ of dimension $d$ and Kodaira dimension $\kappa$ such that
$[Y]-[Y']$ is nonzero, square-zero, and not in $(\LL)$; in particular $Y$ and $Y'$ are not stably birational.
\end{theorem}

\begin{proposition}[polarization types]\label{H:p:polarization}
Assume (H) with $k=\CC$. For every right $\OO$-ideal $J$, the abelian varieties $A$ and $A_J$ carry polarizations
of the same type. In particular $A_J$ is principally polarizable if and only if $A$ is.
\end{proposition}

Proofs are in Sections~\ref{H:ss:lines}--\ref{H:ss:decision}. We first collect three lemmas used repeatedly.

\subsection{Three lemmas}\label{H:ss:lemmas}

A geometrically integral $k$-variety $Y$ is \emph{uniruled} if there are a $\bar k$-variety $Z$ and a dominant
rational map $Z\times\Pj^1\dashrightarrow Y_{\bar k}$ that is non-constant on $\{z\}\times\Pj^1$ for general $z$;
cutting $Z$ by general hypersurfaces one may assume $\dim Z=\dim Y-1$ \cite[Chapter~IV]{Kollar96}.

\begin{lemma}\label{H:l:plurigenera}
A smooth projective geometrically integral variety $Y$ with $H^0(Y,\omega_Y^{\otimes m})\ne0$ for some $m\ge1$ is
not uniruled. In particular abelian varieties, and smooth projective varieties with ample canonical bundle, are
not uniruled.
\end{lemma}

\begin{proof}
Let $f\colon Z\times\Pj^1\dashrightarrow Y_{\bar k}$ be as in the definition, with $Z$ smooth and $\dim
Z=\dim Y-1$; then $f$ is generically finite, hence generically \'etale (characteristic $0$). For $0\ne s\in
H^0(Y,\omega_Y^{\otimes m})$, $f^*s$ is a nonzero section of $\omega^{\otimes m}$ on the domain of $f$, whose
complement has codimension $\ge2$, so it extends to $Z\times\Pj^1$. Its restriction to $\{z\}\times\Pj^1$ is a
section of $\omega_{\Pj^1}^{\otimes m}=\OO(-2m)$, hence zero for every $z$, so $f^*s=0$: a contradiction.
\end{proof}

\begin{lemma}[stable birationality of non-uniruled varieties]\label{H:l:mrc}
Let $Y$ be a smooth projective geometrically integral non-uniruled $k$-variety of dimension $D$.
\begin{enumerate}
\item If $T$ is a geometrically integral $k$-variety and $f\colon T\times\Pj^s\dashrightarrow Y$ is a dominant
  rational map, then $f=g\circ\mathrm{pr}_T$ for a dominant rational map $g\colon T\dashrightarrow Y$.
\item If $T$ is a non-empty connected smooth projective $k$-scheme with $\SB(T)=\SB(Y)$, then $T$ is geometrically
  integral and $\dim T\ge D$, and if $\dim T=D$ then $T$ is birational to $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Suppose that for general $\tau\in T(\bar k)$ the map $f_\tau=f(\tau,-)$ is non-constant. Then for general
$\tau$ and general $p\in\Pj^s$, $f_\tau$ is non-constant on a general line through $p$. Parametrizing triples
(point $\tau$, point $p$, line through $p$) by a variety $Z$, the map $Z\times\Pj^1\dashrightarrow Y_{\bar k}$
sending $((\tau,p,\ell),\lambda)$ to $f(\tau,\ell(\lambda))$ is dominant and non-constant on general fibres, so $Y$
is uniruled, a contradiction. Hence $f_\tau$ is constant for general $\tau$. Since $k$ is infinite there is
$t_0\in\Pj^s(k)$ such that $T\times\{t_0\}$ meets the domain of $f$; put $g=f(-,t_0)$. Then $f$ and
$g\circ\mathrm{pr}_T$ agree on a dense open subset, so they are equal, and $g$ is dominant because $f$ is.

(2) Let $f\colon T\times\Pj^s\dashrightarrow Y\times\Pj^t$ be birational. Its function field
$k(T)(t_1,\dots,t_s)\cong k(Y)(t_1,\dots,t_t)$ contains $k$ algebraically closed, hence so does $k(T)$, and $T$
(connected and smooth, hence integral) is geometrically integral. By (1) applied to $\mathrm{pr}_Y\circ f$ there is
a dominant $g\colon T\dashrightarrow Y$ with $\mathrm{pr}_Y\circ f=g\circ\mathrm{pr}_T$; so $\dim T\ge D$. If
$\dim T=D$ then $s=t$, $g$ is generically finite, and $f$ is a birational map over $Y$; it identifies the function
fields of the generic fibres, $k(T)(t_1,\dots,t_s)\cong k(Y)(t_1,\dots,t_s)$ as $k(Y)$-algebras. The algebraic
closure of $k(Y)$ in the left side is $k(T)$, and in the right side is $k(Y)$. Hence $k(T)=k(Y)$ and $g$ is
birational.
\end{proof}

For $D\ge0$ let $F_{<D}\subset\KVar{k}$ be the subgroup generated by classes of varieties of dimension $<D$. By
Nagata compactification, resolution of singularities and induction on the dimension, $F_{<D}$ is generated by
classes of connected smooth projective varieties of dimension $<D$.

\begin{lemma}[top terms]\label{H:l:top}
Let $u=\sum_{i=1}^r n_i[Y_i]+v$ with $v\in F_{<D}$, $n_i\in\ZZ$, and $Y_1,\dots,Y_r$ smooth projective
geometrically integral non-uniruled varieties of dimension $D$. Then the coefficient of $\SB(Y_i)$ in $\sbm(u)$ is
$\sum_jn_j$, the sum over those $j$ for which $Y_j$ is birational to $Y_i$. In particular, if this sum is non-zero
for some $i$ (e.g.\ if $Y_i$ is birational to no $Y_j$, $j\ne i$, and $n_i\ne0$), then $u\ne0$ and $u\notin(\LL)$.
\end{lemma}

\begin{proof}
$\sbm(v)$ is a combination of classes $\SB(T)$ with $\dim T<D$, and none of them equals $\SB(Y_i)$ by
Lemma~\ref{H:l:mrc}(2). By the same lemma $\SB(Y_j)=\SB(Y_i)$ if and only if $Y_j$ is birational to $Y_i$. Since
$\ZZ^{(\SB_k)}$ is free on the classes and $\ker\sbm=(\LL)$, the claims follow.
\end{proof}

We shall apply Lemma~\ref{H:l:top} to classes of singular varieties $P$ of dimension $D$: if $\tilde P\to P$ is a
resolution, then $[P]-[\tilde P]\in F_{<D}$, since both contain a common dense open subset.

The third lemma is a version, for symmetric products, of the Albanese argument of Section~\ref{s:prelim}. For an
abelian variety $C$ and $n\ge1$, the sum map $C^n\to C$ is invariant under $S_n$ and descends to $\Sym^nC\to C$.

\begin{lemma}[sum maps]\label{H:l:sum}
Let $B_1,\dots,B_f$ and $C_1,\dots,C_e$ be abelian varieties over $k$ and $n_l,m_j\ge1$. If
$P=\prod_l\Sym^{n_l}B_l$ and $Q=\prod_j\Sym^{m_j}C_j$ are birational over $k$, then $\prod_lB_l\cong\prod_jC_j$
as abelian varieties over $k$.
\end{lemma}

\begin{proof}
Let $q_P\colon\prod_lB_l^{n_l}\to P$ be the quotient map and $\sigma_P\colon P\to\prod_lB_l$ the product of the sum
maps; similarly $q_Q,\sigma_Q$. Let $\varphi\colon P\dashrightarrow Q$ be birational. The rational map
$\sigma_Q\circ\varphi\circ q_P$ from the smooth variety $\prod_lB_l^{n_l}$ to an abelian variety is a morphism
\cite{Milne86}; it is a translate $c+F_0$ of a homomorphism $F_0=\sum_{l,i}h_{l,i}\circ\mathrm{pr}_{l,i}$, and it is
invariant under $\prod_lS_{n_l}$, so $h_{l,i}=h_l$ does not depend on $i$. Thus
$\sigma_Q\circ\varphi\circ q_P=c+h\circ\sigma_P\circ q_P$ with $h=(h_l)_l\colon\prod_lB_l\to\prod_jC_j$ a
homomorphism, and since $q_P$ is surjective, $\sigma_Q\circ\varphi=c+h\circ\sigma_P$ as rational maps.
Symmetrically $\sigma_P\circ\varphi^{-1}=c'+h'\circ\sigma_Q$. Hence $\sigma_P=\sigma_P\circ\varphi^{-1}\circ\varphi
=c''+h'h\circ\sigma_P$; as $\sigma_P$ is surjective, the homomorphism $\mathrm{id}-h'h$ is constant, hence zero.
Likewise $hh'=\mathrm{id}$.
\end{proof}

\begin{remark}\label{H:r:sumuse}
Lemma~\ref{H:l:sum} shows that $\Sym^nA_I$ and $\Sym^nA$ are not birational over $k$, and that products of
symmetric powers of $A_I$ and $A$ with different numbers of factors are not birational. It cannot distinguish
$(\Sym^nA_I)^2$ from $(\Sym^nA)^2$, because $A_I^2\cong A^2$; for that we need Proposition~\ref{H:p:rigid}.
\end{remark}
\subsection{Schemes of lines on smooth hypersurfaces}\label{H:ss:lines}

For a closed subscheme $X\subset\Pj^N$ let $F_j(X)$ be its Fano scheme of $j$-planes, and $\mathcal U_1(X)\subset
F_1(X)\times\Pj^N$ the universal line. The input is the following theorem of the preprint \cite{Ganz4}.

\begin{proposition}[{\cite[Theorem~2.1]{Ganz4}}]\label{H:p:ganz}
Let $W$ be a projective scheme over an infinite field $K$, with a chosen embedding given by a very ample line
bundle $L$. For each integer $a\ge2$ one can choose $\Pj^N_K$ such that for every sufficiently large $d$ it contains
a smooth hypersurface $H_d$ of degree $d$ with $F_1(H_d)\cong W$ and $\mathcal U_1(H_d)\cong W\times\Pj^1$; the
evaluation of the universal line is a closed immersion, all identifications are scheme-theoretic and defined over
$K$.
\end{proposition}

The statement fixes $N$ after $W$ and its embedding. We need one $N$ for two different schemes, and read it off
from the construction in the proof \cite[\S\S2.1--2.2]{Ganz4}: there $S=W\times\Pj^1$ is embedded by the given
embedding $W\subset\Pj^m$, its $a$-th Veronese, and the Segre product with $\Pj^1$, into a projective space
$\Pj^M$ with $M=2\binom{m+a}{a}-1$; then $\Pj^M$ is included linearly in $\Pj^N=\Pj^{M+r}$ with $r>\dim S$ new
coordinates and $N\ge5$, and $H_d\supset S$ is a general member, of any sufficiently large degree $d$, of a linear
system of degree-$d$ forms vanishing on $S$. So $N$ depends only on $m$, $a$ and the choice of $r>\dim W+1$. The
argument of \cite[\S\S2.1--2.2]{Ganz4} uses only that $S$ is a closed subscheme of $\Pj^M$ on which $\OO(1)$
restricts to $L^a\boxtimes\OO(1)$; it does not use that the embedding $W\subset\Pj^m$ is non-degenerate or linearly
normal.

\begin{proof}[Proof of Theorem~\ref{H:t:lines}]
\emph{Construction.} Embed $A$ and $A_I$ by very ample line bundles into projective spaces and include both
linearly into one $\Pj^m_k$. Fix $a=2$ and $r=g+2$. Since $\dim(A\times\Pj^1)=\dim(A_I\times\Pj^1)=g+1$, the
construction just recalled, applied to $W=A_I$ and to $W=A$, uses the same $\Pj^N$, $N=M+r\ge5$. Taking $d$
larger than both thresholds and than $N+1$, Proposition~\ref{H:p:ganz} gives smooth hypersurfaces
$X_I,X\subset\Pj^N_k$ of degree $d$ with $F_1(X_I)\cong A_I$, $F_1(X)\cong A$ and universal lines $A_I\times\Pj^1$,
$A\times\Pj^1$.

\emph{Classes of the Fano schemes.} $[F_1(X_I)]-[F_1(X)]=x$, and $[\mathcal U_1(X_I)]-[\mathcal
U_1(X)]=(1+\LL)x$. Both are square-zero. Since $\sbm$ kills $(\LL)$ and $\sbm(x)=\SB(A_I)-\SB(A)\ne0$
(Section~\ref{s:prelim}), both are nonzero and not in $(\LL)$.

\emph{The family.} Let $\Pj^{M'}=\Pj(H^0(\Pj^N,\OO(d)))$ and $U\subset\Pj^{M'}$ the open subset of forms with smooth
zero locus. The line through the points $[X_I]$ and $[X]$ meets $U$ in an open subset of $\Pj^1_k$ containing two
$k$-points, and the universal hypersurface restricted to it is a smooth projective family containing $X_I$ and
$X$ as fibres. (Its general fibre has no lines once $d>2N-3$; $X_I$ and $X$ are special members.)

\emph{$X_I\not\cong X$.} As $N\ge5$, $\dim X\ge4$ and by the Grothendieck--Lefschetz theorem
\cite{Grothendieck68} $\mathrm{Pic}(X_{\bar k})=\ZZ\cdot\OO(1)$, and similarly for $X_I$. Let
$\psi\colon X_I\to X$ be a $k$-isomorphism. Then $\psi^*\OO_X(1)$ is an ample generator of
$\mathrm{Pic}(X_{I,\bar k})$, so it is $\OO(1)$ over $\bar k$, hence over $k$ (as $H^0(X_I,\OO)=k$, the map
$\mathrm{Pic}(X_I)\to\mathrm{Pic}(X_{I,\bar k})$ is injective). Restriction $H^0(\Pj^N,\OO(1))\to H^0(X,\OO(1))$
is an isomorphism, since $H^0$ and $H^1$ of $\OO_{\Pj^N}(1-d)$ vanish; so $\psi$ is induced by a linear
automorphism of $\Pj^N$ carrying $X_I$ onto $X$, which induces an isomorphism of $k$-schemes $F_1(X_I)\cong
F_1(X)$, i.e.\ $A_I\cong A$. This is impossible.

\emph{$[X_I]-[X]\notin(\LL)$.} Adjunction gives $\omega_X=\OO_X(d-N-1)$, ample since $d>N+1$, and the same for
$X_I$. By Lemma~\ref{H:l:plurigenera} both are non-uniruled. Birational smooth projective varieties with ample
canonical bundle are isomorphic, each being $\mathrm{Proj}$ of its canonical ring. Hence $X_I$ and $X$ are not
birational, and Lemma~\ref{H:l:top} gives $\sbm([X_I]-[X])=\SB(X_I)-\SB(X)\ne0$.

\emph{Non-nilpotence.} We have $([X_I]-[X])^n=\sum_{a=0}^n(-1)^{n-a}\binom na[X_I^a\times X^{n-a}]$. Products
of varieties with ample canonical bundle have ample canonical bundle, so by Lemmas~\ref{H:l:plurigenera}
and~\ref{H:l:top} it suffices to show $X_I^a\times X^{n-a}\not\cong X_I^n$ for $a<n$. Let $\psi\colon X_I^n\to
X_I^a\times X^{n-a}$ be a $k$-isomorphism. Since $H^1(X,\OO)=H^1(X_I,\OO)=0$, the Picard group of a product of
copies of $X_{\bar k}$ and $X_{I,\bar k}$ is $\bigoplus_i\ZZ\,\mathrm{pr}_i^*\OO(1)$, and a class $\sum_i
c_i\,\mathrm{pr}_i^*\OO(1)$ is nef if and only if all $c_i\ge0$ (restrict to curves in one factor). The isomorphism
$\psi^*$ preserves the nef cones, hence permutes their extremal rays and their primitive generators: there is a
bijection $\pi$ of $\{1,\dots,n\}$ with $\psi^*\mathrm{pr}_j^*\OO(1)\cong\mathrm{pr}_{\pi(j)}^*\OO(1)$, over $\bar k$
and hence over $k$. The complete linear system of $\mathrm{pr}_j^*\OO(1)$ on a product of varieties with
$H^0(\OO)=k$ is $\mathrm{pr}_j^*H^0(\OO(1))$, and the associated morphism is $\mathrm{pr}_j$ followed by the
embedding of the $j$-th factor in $\Pj^N$. So $\psi$ induces a linear isomorphism of $\Pj^N$ carrying the
$\pi(j)$-th factor of the source onto the $j$-th factor of the target. Since $a<n$, some factor $X$ of the target is
matched with a factor $X_I$ of the source, and $X_I\cong X$, a contradiction.
\end{proof}

\begin{remark}\label{H:r:linesextra}
(1) With \cite[\S2.3]{Ganz4} ($S=W\times\Pj^r$ embedded by $L^a\boxtimes\OO(1)$) the same argument gives, for
every $r\ge1$, smooth $X_I,X$ with $[F_j(X_I)]-[F_j(X)]=[\Gr(j+1,r+1)]\,x$ for $1\le j\le r$: square-zero, and
non-zero since $[\Gr(j+1,r+1)]\equiv1\bmod\LL$. (2) Using only the statement of Proposition~\ref{H:p:ganz},
everything except the common ambient space and family survives.
\end{remark}

Every element of $\KVar{k}$ is a difference $[W_1]-[W_2]$ of classes of projective schemes: $\KVar{k}$ is
generated by classes of projective varieties, $[U]=[\bar U]-[\bar U\smallsetminus U]$, and a finite disjoint union
of projective schemes is projective. Embedding $W_1$ and $W_2$ in one $\Pj^m$ and arguing as above gives:

\begin{corollary}\label{H:c:everyclass}
Let $k$ be a field of characteristic $0$. Every $u\in\KVar{k}$, in particular every nilpotent, is of the form
$[F_1(X_1)]-[F_1(X_2)]$ for smooth hypersurfaces $X_1,X_2$ of the same degree in the same $\Pj^N_k$. Since
$[W]=[W_{\mathrm{red}}]$ for every scheme $W$ of finite type, the classes of the Fano schemes do not see their
(possibly non-reduced) scheme structure.
\end{corollary}

\subsection{Symmetric powers, the Kapranov zeta function and Kummer varieties}\label{H:ss:sym}

For a quasi-projective $k$-variety $X$ the Kapranov zeta function is $Z_X(t)=\sum_{n\ge0}[\Sym^nX]t^n$. It
extends to a homomorphism from $(\KVar{k},+)$ to the multiplicative group $1+t\KVar{k}[[t]]$
\cite{Kapranov00}; we write $Z_u(t)=\sum_n\sigma^n(u)t^n$ for $u\in\KVar{k}$, so $\sigma^n([X])=[\Sym^nX]$ and
$\sigma^n$ is additive in the sense that $Z_{u+v}=Z_uZ_v$. The opposite operations $\lambda^n$ are defined by
$\sum_n\lambda^n(u)(-t)^n=Z_u(t)^{-1}$; comparing coefficients of $t^2$ in $Z_u(t)\cdot Z_u(t)^{-1}=1$ gives
$\lambda^2(u)=u^2-\sigma^2(u)$.

\subsubsection{Quotients of abelian varieties}

Let $X$ be an abelian variety over $k$ and $G$ a finite group acting on $X$ by automorphisms of abelian varieties
(fixing $0$), defined over $k$. For $\gamma\in G$ let $\age(\gamma)=\sum_j\theta_j$ if the eigenvalues of
$d\gamma$ on $\Lie(X)\otimes\bar k$ are $e^{2\pi i\theta_j}$ with $0\le\theta_j<1$ (after fixing an embedding of the
roots of unity of $\bar k$ in $\CC$). Consider the conditions:
\begin{enumerate}
\item[(Q1)] for $1\ne\gamma\in G$ the eigenvalue-$1$ subspace of $d\gamma$ has codimension $\ge2$ (no
  pseudo-reflections), and $\det(d\gamma)=\pm1$;
\item[(Q2)] $\age(\gamma)\ge1$ for all $\gamma\ne1$;
\item[(Q3)] $\age(\gamma)>1$ for all $\gamma\ne1$.
\end{enumerate}

\begin{lemma}\label{H:l:quot}
Assume (Q1) and let $Z=X/G$. Then $Z$ is a normal projective geometrically integral variety with
$\omega_Z^{[2]}\cong\OO_Z$, and $X\to Z$ is \'etale over an open subset $Z^\circ$ whose complement has codimension
$\ge2$. Under (Q2) $Z$ has canonical singularities, and every resolution $\tilde Z$ satisfies
$h^0(\tilde Z,\omega_{\tilde Z}^{\otimes2})=1$ and is not uniruled. Under (Q3) $Z$ has terminal singularities.
\end{lemma}

\begin{proof}
The quotient exists, is projective and normal. The fixed locus of $\gamma\ne1$ is the subgroup
$\ker(\gamma-1)$, whose dimension is that of the eigenvalue-$1$ subspace, so the locus $X\smallsetminus X^\circ$
of points with non-trivial stabilizer has codimension $\ge2$, and $X^\circ\to Z^\circ:=X^\circ/G$ is \'etale. A
translation-invariant generator $\omega_0$ of $H^0(X,\Omega^{\dim X})$ satisfies $\gamma^*\omega_0=\det(d\gamma)\omega_0$,
so $\omega_0^{\otimes2}$ is $G$-invariant; it descends to a nowhere vanishing section of $\omega_{Z^\circ}^{\otimes2}$,
which extends to a trivialization of the reflexive sheaf $\omega_Z^{[2]}$.

For a point $x\in X(\bar k)$ with stabilizer $G_x$ and $\gamma\in G_x$ we have $\gamma(x+v)=x+\gamma(v)$, so
translation by $x$ identifies $(X,x)$ with $(X,0)$ $G_x$-equivariantly, and $T_xX\cong\Lie(X)$ as
$G_x$-representations. Since $G_x$ is finite and the characteristic is $0$, there is a $G_x$-equivariant morphism
from a neighbourhood of $x$ to $T_xX$ that is \'etale at $x$; consequently $Z$ is \'etale-locally at the image of
$x$ isomorphic to $T_xX/G_x$ at the origin. By (Q1), $G_x\subset GL(T_xX)$ contains no pseudo-reflections, so by the
Reid--Tai criterion \cite{Reid87,Tai82} $T_xX/G_x$ has canonical (resp.\ terminal) singularities under (Q2) (resp.\
(Q3)). These properties are \'etale-local and insensitive to extension of the base field.

Let $p\colon\tilde Z\to Z$ be a resolution and $\sigma$ a generator of $\omega_Z^{[2]}$. By definition of the
discrepancies $a(E,Z)$ (and since $2K_Z$ is Cartier), $p^*\sigma$ is a rational section of
$\omega_{\tilde Z}^{\otimes2}$ with divisor $\sum_E2a(E,Z)E$, the sum over $p$-exceptional prime divisors; it is
regular if $Z$ is canonical. Conversely, $p$ is an isomorphism over an open $U\subset Z$ with complement of
codimension $\ge2$ ($Z$ is normal), so $H^0(\tilde Z,\omega^{\otimes2})\hookrightarrow
H^0(U,\omega_Z^{[2]})=H^0(Z,\OO_Z)=k$. Hence $h^0=1$, and $\tilde Z$ is not uniruled by
Lemma~\ref{H:l:plurigenera}.
\end{proof}

\begin{example}\label{H:ex:ages}
(1) Let $B_1,\dots,B_f$ be abelian varieties of dimensions $g_l$ and $G=\prod_lS_{n_l}$ act on $\prod_lB_l^{n_l}$ by
permuting factors, so that the quotient is $\prod_l\Sym^{n_l}B_l$. On $\Lie(B^n)=\Lie(B)\otimes k^n$ a $c$-cycle
has the eigenvalues $e^{2\pi ij/c}$, $0\le j<c$, each with multiplicity $\dim B$, so a permutation with $r$ cycles
has age $\dim B\cdot(n-r)/2$. The eigenvalue-$1$ space of a non-trivial permutation has codimension $\ge\dim B$,
and $\det=\pm1$. Hence (Q1) and (Q2) hold if all $g_l\ge2$, and (Q3) holds if all $g_l\ge3$.

(2) Let $G=\{\pm1\}^m$ act on $\prod_{j=1}^mB_j$ factorwise. The element $\varepsilon$ has age $\frac12\sum_{j:
\varepsilon_j=-1}g_j$ and eigenvalue-$1$ space of codimension $\sum_{\varepsilon_j=-1}g_j$. So (Q1) holds if all
$g_j\ge2$ and (Q3) if all $g_j\ge3$; the quotient is $\prod_j(B_j/\pm1)$.
\end{example}

\begin{proposition}[rigidity of terminal quotients]\label{H:p:rigid}
Let $k$ be algebraically closed of characteristic $0$, let $X_1,X_2$ be abelian varieties with actions of a finite
group $G$ by automorphisms of abelian varieties satisfying (Q1) and (Q3), and let $Z_i=X_i/G$. If $Z_1$ and $Z_2$
are birational, there are an automorphism $\alpha$ of $G$ and an isomorphism of abelian varieties
$h_0\colon X_1\to X_2$ with $h_0\circ\gamma=\alpha(\gamma)\circ h_0$ for all $\gamma\in G$.
\end{proposition}

\begin{proof}
\emph{Step 1: an isomorphism in codimension one.} Let $\varphi\colon Z_1\dashrightarrow Z_2$ be birational and let
$W$ be a resolution of the closure of its graph, with $p\colon W\to Z_1$, $q\colon W\to Z_2$. Let $\sigma_i$
generate $\omega_{Z_i}^{[2]}$ (Lemma~\ref{H:l:quot}). Then $p^*\sigma_1$ and $q^*\sigma_2$ are nonzero elements of
the one-dimensional space $H^0(W,\omega_W^{\otimes2})$, hence proportional, so their divisors coincide:
$\sum_E2a(E,Z_1)E=\sum_{E'}2a(E',Z_2)E'$, the sums over $p$-, resp.\ $q$-exceptional prime divisors. As both
$Z_i$ are terminal, all coefficients are positive, so a prime divisor of $W$ is $p$-exceptional if and only if it is
$q$-exceptional. Consequently, for every prime divisor $D$ of $Z_1$ with strict transform $D_W$, $q(D_W)$ is a
prime divisor $D'$ of $Z_2$, and the discrete valuation rings $\OO_{Z_1,D}$ and $\OO_{Z_2,D'}$ coincide in the
common function field. So $\varphi$ is a local isomorphism at every point of codimension one, and restricts to an
isomorphism $V_1\to V_2$ between open subsets $V_i\subset Z_i$ whose complements have codimension $\ge2$.

\emph{Step 2: lifting to the covers.} Let $Z_i^\circ$ be as in Lemma~\ref{H:l:quot} and put
$W^\circ=V_1\cap Z_1^\circ\cap\varphi^{-1}(V_2\cap Z_2^\circ)$; its complement in $Z_1$, and the complement of
$\varphi(W^\circ)$ in $Z_2$, have codimension $\ge2$. Let $P_1\subset X_1$ and $P_2\subset X_2$ be the preimages of
$W^\circ$ and $\varphi(W^\circ)\cong W^\circ$. Both are connected finite \'etale Galois covers of $W^\circ$ with
group $G$, and their complements in $X_i$ have codimension $\ge2$. By Zariski--Nagata purity \cite{Grothendieck71},
$\pi_1(P_i)=\pi_1(X_i)$, which is the profinite completion $\hat T(X_i)\cong\hat\ZZ^{2\dim X_i}$ of the Tate module,
so in $\Gamma=\pi_1(W^\circ)$ (\'etale fundamental groups, compatible base points) the cover $P_i$ corresponds to an
open normal subgroup $N_i\cong\hat\ZZ^{2\dim X_i}$ with $\Gamma/N_i\cong G$, and the conjugation action of
$\Gamma/N_i$ on the abelian group $N_i$ is the action of $G$ on $\hat T(X_i)$. This action is faithful, because an
endomorphism of an abelian variety that acts trivially on a Tate module is the identity.

We claim $N_1=N_2$. Let $m\in N_2$. The open subgroup $N_1\cap N_2$ of $N_1$ has some finite index $e$, so $y^e\in
N_1\cap N_2$ for $y\in N_1$; as $N_2$ is abelian, $m$ commutes with $y^e$, so $(mym^{-1}y^{-1})^e=1$ ($N_1$ is
abelian and normal), and $mym^{-1}=y$ because $N_1$ is torsion-free. So the image of $m$ in $\Gamma/N_1$ acts
trivially on $N_1$, hence is trivial: $N_2\subseteq N_1$. By symmetry $N_1=N_2$.

By Galois theory of \'etale covers there is an isomorphism $\theta\colon P_1\to P_2$ over $W^\circ$, and
$\alpha(\gamma)=\theta\gamma\theta^{-1}$ defines an isomorphism $\alpha$ from the deck group $G$ of $P_1$ to the deck
group $G$ of $P_2$. The birational map $\theta\colon X_1\dashrightarrow X_2$ and its inverse extend to morphisms
\cite{Milne86}, which are mutually inverse; so $\theta=t_c\circ h_0$ with $h_0$ an isomorphism of abelian varieties
and $t_c$ a translation. From $\theta\gamma=\alpha(\gamma)\theta$ and $\gamma(0)=0$ we get $\alpha(\gamma)(c)=c$ and
then $h_0\gamma=\alpha(\gamma)h_0$.
\end{proof}

\subsubsection{Proof of Theorem~\ref{H:t:sym}}

Throughout, $\tilde P$ denotes a resolution of a variety $P$; all products below are of dimension $D$ (a multiple of
$g$), and $[P]-[\tilde P]\in F_{<D}$.

\emph{Products of symmetric powers.} Every variety in the proof is of the form
$P=\prod_{l=1}^f\Sym^{n_l}B_l$ with $B_l\in\{A_I,A\}$, $n_l\ge1$. Call $f$ the number of factors. By
Example~\ref{H:ex:ages}(1) and Lemma~\ref{H:l:quot} (with $g\ge2$), $\tilde P$ is non-uniruled. By
Lemma~\ref{H:l:sum}, if $P$ and $P'$ are birational then $\prod B_l\cong\prod B'_l$, so they have the same number of
factors; and $\Sym^nA_I$ is not birational to $\Sym^nA$, since $A_I\not\cong A$.

\emph{(1), $y_n$.} $y_n=[\widetilde{\Sym^nA_I}]-[\widetilde{\Sym^nA}]+v$ with $v\in F_{<ng}$, and the two
resolutions are non-uniruled and not birational. By Lemma~\ref{H:l:top}, $y_n\notin(\LL)$, and $\Sym^nA_I$,
$\Sym^nA$ are not stably birational.

\emph{(1), $\sigma^n(x)$.} $\sigma_t(x)=Z_{A_I}(t)Z_A(t)^{-1}$, and $Z_A(t)^{-1}=\sum_{r\ge0}(-1)^r(Z_A(t)-1)^r$.
Hence
\[
\sigma^n(x)=\sum_{k=0}^n\ \sum_{r\ge0}(-1)^r\!\!\sum_{\substack{i_1+\dots+i_r=n-k\\ i_j\ge1}}
\big[\Sym^kA_I\times\Sym^{i_1}A\times\dots\times\Sym^{i_r}A\big],
\]
a signed sum of classes of products $P$ of dimension $ng$ (factors $\Sym^0$ omitted). Those with one factor are
$\Sym^nA_I$ ($k=n$, $r=0$, sign $+$) and $\Sym^nA$ ($k=0$, $r=1$, sign $-$); all others have at least two factors.
So $\sigma^n(x)=y_n+R_n$, where $R_n$ is a combination of classes of products with $\ge2$ factors, none birational to
$\Sym^nA_I$. Lemma~\ref{H:l:top} gives coefficient $1$ at $\SB(\widetilde{\Sym^nA_I})$, so $\sigma^n(x)\notin(\LL)$.
For $n=2$: $\sigma^2(x)=[\Sym^2A_I]-[A_I\times A]+[A\times A]-[\Sym^2A]=y_2$, because $A_I\times A\cong A\times A$.

\emph{(1), Hilbert squares.} For a smooth projective $X$ of dimension $g$, $X^{[2]}$ is the blow-up of $X^2$ along
the diagonal divided by $S_2$; it maps isomorphically to $\Sym^2X$ off the diagonal, and the preimage of the
diagonal is $\Pj(T_X)$, a Zariski-locally trivial $\Pj^{g-1}$-bundle over $X$. So
$[X^{[2]}]=[\Sym^2X]+([\Pj^{g-1}]-1)[X]$ (this is \cite[Corollary~3.2]{GalkinShinder14} for smooth $X$), and
\[
[A_I^{[2]}]-[A^{[2]}]=y_2+([\Pj^{g-1}]-1)\,x .
\]
$A_I^{[2]}$ and $A^{[2]}$ are resolutions of $\Sym^2A_I$, $\Sym^2A$, and the second summand lies in $F_{<2g}$; so
the class is not in $(\LL)$.

\emph{(2), $y_n$.} We may assume $k$ algebraically closed: if $A_I\otimes\bar k\not\cong A\otimes\bar k$, then
$A_{\bar k}$ and $I$ satisfy everything used below (with $\End_{\bar k}(A)\supseteq\OO$ possibly larger, only
$A_{I,\bar k}\not\cong A_{\bar k}$ and $g\ge3$ are used), and a nilpotent of $\KVar{k}$ stays nilpotent in
$\KVar{\bar k}$. Fix $m\ge1$. Then
\[
y_n^m=\sum_{a=0}^m(-1)^{m-a}\binom ma\,[Z_a],\qquad Z_a=(\Sym^nA_I)^a\times(\Sym^nA)^{m-a}.
\]
By Lemma~\ref{H:l:top} it suffices to show that $Z_a$ is not birational to $Z_m$ for $a<m$. Suppose it is. We have
$Z_m=X_1/G$ and $Z_a=X_2/G$ with $G=S_n^m$, $X_1=(A_I^n)^m$ and $X_2=(A_I^n)^a\times(A^n)^{m-a}$, the $j$-th factor
of $G$ permuting the $j$-th block. By Example~\ref{H:ex:ages}(1) ($g\ge3$), (Q1) and (Q3) hold, so
Proposition~\ref{H:p:rigid} gives $\alpha\in\mathrm{Aut}(G)$ and an isomorphism $h_0\colon X_1\to X_2$ with
$h_0\gamma=\alpha(\gamma)h_0$. Let $C_j\in\{A_I,A\}$ be the abelian variety of the $j$-th block of $X_2$ (and
$A_I$ for every block of $X_1$).

Let $R_0=\ker(\ZZ^n\to\ZZ,\ \text{sum})$, a direct summand of $\ZZ^n$ with $R_0\otimes\QQ$ the absolutely
irreducible standard representation of $S_n$ (non-trivial, as $n\ge2$). For an abelian variety $C$ write
$C\otimes R_0=\ker(C^n\to C,\ \text{sum})\cong C^{n-1}$; $S_n$ acts faithfully on it. The primitive central
idempotents of $\QQ[G]=\bigotimes_j\QQ[S_n^{(j)}]$ are tensor products of primitive central idempotents of the
factors. Such an idempotent acts on the $j$-th block $C_j\otimes\ZZ^n$ (where only $S_n^{(j)}$ acts) as zero unless
its components at the factors $i\ne j$ are those of the trivial representation and its $j$-th component is that of
the trivial representation or of $R_0$. Hence, on $X_1$ and on $X_2$ alike, the primitive central idempotents that
act non-trivially (in $\End^0$) are $e_{\mathrm{triv}}$ and $e_1,\dots,e_m$, where $e_j$ has component $R_0$ at $j$
and trivial components elsewhere; $e_j$ acts as zero on blocks $i\ne j$, and for a positive integer $M$ with
$Me_j\in\ZZ[G]$, the image of $Me_j$ is the abelian subvariety $K_j=C_j\otimes R_0$ of the $j$-th block. The ring
automorphism of $\QQ[G]$ induced by $\alpha$ permutes primitive central idempotents and fixes $e_{\mathrm{triv}}$;
since $h_0e=\alpha(e)h_0$ and $h_0$ is an isomorphism, $\alpha(e)$ acts non-trivially on $X_2$ exactly when $e$ does
on $X_1$. So $\alpha(e_j)=e_{\tau(j)}$ for a permutation $\tau$, and $h_0$ maps $K_j^{(1)}=A_I\otimes R_0$ isomorphically
onto $K_{\tau(j)}^{(2)}=C_{\tau(j)}\otimes R_0$.

As $X_2$ has only $a<m$ blocks with $C_j=A_I$, there is $j$ with $C_{\tau(j)}=A$. Let $\beta\colon S_n\to S_n$ be
$\gamma\mapsto(\tau(j)\text{-th component of }\alpha(\gamma))$ for $\gamma$ in the $j$-th factor; then the restriction
$h\colon A_I\otimes R_0\to A\otimes R_0$ of $h_0$ satisfies $h\gamma=\beta(\gamma)h$, and $\beta$ is injective (the
action on $A_I\otimes R_0$ is faithful), hence an automorphism. Now
$\Hom(A_I\otimes R_0,A\otimes R_0)=\Hom(A_I,A)\otimes_\ZZ\End_\ZZ(R_0)$, and writing
$h=\sum_k\varphi_k\otimes u_k$ with $(\varphi_k)$ a $\ZZ$-basis of $\Hom(A_I,A)$, equivariance says
$u_k\in\Hom_{S_n}(R_0,R_0^\beta)$, where $R_0^\beta$ is $R_0$ with $\gamma$ acting as $\beta(\gamma)$. By Schur's lemma
(absolute irreducibility) this group is $0$ or $\ZZ u$ for one $u$; it is not $0$, since $h\ne0$. Hence
$h=\varphi\otimes u$, and likewise
$h^{-1}=\psi\otimes u'$ with $u'\in\Hom_{S_n}(R_0^\beta,R_0)$. Then $u'u\in\End_{S_n}(R_0)=\ZZ$ and $uu'\in\ZZ$ are
equal integers $c$ (since $u(u'u)=(uu')u$), and $\mathrm{id}=h^{-1}h=c\,\psi\varphi\otimes\mathrm{id}$,
$\mathrm{id}=hh^{-1}=c\,\varphi\psi\otimes\mathrm{id}$. So $\varphi\colon A_I\to A$ is an isomorphism, a contradiction.

\emph{(2), $\sigma^n(x)$ and Hilbert squares.} $\sigma^n(x)^m=(y_n+R_n)^m=y_n^m+R'$, where $R'$ is a combination of
classes of products with more than $m$ factors in total. By Lemma~\ref{H:l:sum} none of them is birational to
$(\Sym^nA_I)^m$, which has $m$ factors. So the coefficient of $\SB(\widetilde{Z_m})$ in $\sbm(\sigma^n(x)^m)$ is the
one in $\sbm(y_n^m)$, namely $1$. For Hilbert squares, $([A_I^{[2]}]-[A^{[2]}])^m=y_2^m+(\text{element of
}F_{<2gm})$, and the same conclusion holds.

\emph{(2), Kummer varieties.} Let $\tilde K(C)=\Bl_{C[2]}(C)/\pm1$. The involution acts on $\Bl_{C[2]}C$ freely
off the exceptional divisors and fixes them pointwise ($-1$ acts on $T_pC$ by $-1$, hence trivially on
$\Pj(T_pC)$), with eigenvalue $-1$ in the normal direction; so $\tilde K(C)$ is smooth, a resolution of $C/\pm1$, and
$[\tilde K(C)]=[C/\pm1]+[C[2]]([\Pj^{g-1}]-1)$. Since $I$ is projective and $I/2I\cong\OO/2\OO$,
$A_I[2]=I\otimes_\OO A[2]\cong A[2]$; so $[A_I/\pm1]-[A/\pm1]=[\tilde K(A_I)]-[\tilde K(A)]$, over any $k$. The
$m$-th power is $\sum_a(-1)^{m-a}\binom ma[(A_I/\pm1)^a\times(A/\pm1)^{m-a}]$. Suppose the terms for $a<m$ and $a=m$
are birational. With $G=\{\pm1\}^m$, $X_1=A_I^m$, $X_2=A_I^a\times A^{m-a}$, Example~\ref{H:ex:ages}(2) and
Proposition~\ref{H:p:rigid} give $h_0$ and $\alpha$. The primitive idempotents of $\QQ[G]$ acting non-trivially on
$X_i$ are $e_j=e_{\chi_j}$, $\chi_j(\varepsilon)=\varepsilon_j$, and $e_j$ is the projection onto the $j$-th factor.
As before $\alpha$ permutes them, so $h_0$ maps each factor isomorphically onto a factor; as $a<m$, some factor $A_I$
goes onto a factor $A$, a contradiction. The resolutions are non-uniruled (Lemma~\ref{H:l:quot}), so
Lemma~\ref{H:l:top} gives non-nilpotence, and the case $m=1$, $a=0$ gives $[A_I/\pm1]-[A/\pm1]\notin(\LL)$. \qed

\begin{proof}[Proof of Corollary~\ref{H:c:notlambda}]
Theorem~\ref{H:t:sym}(2), and $\lambda^2(x)=x^2-\sigma^2(x)=-\sigma^2(x)$.
\end{proof}

\begin{remark}\label{H:r:symhyp}
(1) The hypothesis $g\ge3$ in (2) is used only for terminality, i.e.\ in Step~1 of Proposition~\ref{H:p:rigid}; it
holds automatically over algebraically closed fields, where $g\ge4$. For $g=2$ a transposition in $S_n$ (resp.\ $-1$
on a factor) has age exactly $1$, so the quotients are canonical but not terminal, and the conclusion of
Proposition~\ref{H:p:rigid} can fail: there are non-isomorphic complex abelian surfaces with isomorphic Kummer surfaces
(\cite[Main Theorem~(3)]{Hosono03}: for every $N$ some Kummer surface has $N$ pairwise non-isomorphic Kummer structures), i.e.\ with birational quotients by $\pm1$.

(2) For $n=1$, $y_1=x$ is nilpotent: with $G$ trivial, Proposition~\ref{H:p:rigid} only yields $A_I^m\cong
A_I^a\times A^{m-a}$, which is true for $m\ge2$. The $S_n$-equivariance of $h_0$ on $A_I\otimes R_0$ is what
excludes the twist.
\end{remark}
\subsection{Every dimension and every Kodaira dimension}\label{H:ss:kodaira}

\begin{lemma}\label{H:l:prod}
Assume (H). Let $V$ be a smooth projective geometrically integral $k$-variety with $V(k)\ne\emptyset$ such that
every $k$-morphism from $V$ to $A$ and every $k$-morphism from $V$ to $A_I$ is constant. Then $V\times A_I$ and
$V\times A$ are not stably birational, and $x[V]$ is a nonzero square-zero element not in $(\LL)$.
\end{lemma}

\begin{proof}
Suppose $f\colon V\times A_I\times\Pj^s\dashrightarrow V\times A\times\Pj^t$ is birational. The rational map
$\mathrm{pr}_A\circ f$ extends to a morphism $F$ \cite{Milne86}. Fix $v_0\in V(k)$, $t_0\in\Pj^s(k)$. By the
rigidity lemma \cite{Milne86}, a morphism from a product of complete geometrically integral varieties with
$k$-points to an abelian variety is a sum of morphisms from the factors up to a constant:
$F(v,b,t)=F(v,0,t_0)+F(v_0,b,t_0)+F(v_0,0,t)-2F(v_0,0,t_0)$. The first summand is a $k$-morphism $V\to A$, constant
by hypothesis, and the third is constant because morphisms from $\Pj^s$ to abelian varieties are constant. Hence
$F=G\circ\mathrm{pr}_{A_I}$ with $G=F(v_0,-,t_0)\colon A_I\to A$. Symmetrically $\mathrm{pr}_{A_I}\circ f^{-1}=H\circ\mathrm{pr}_A$
with $H\colon A\to A_I$. Then $\mathrm{pr}_{A_I}=H\circ\mathrm{pr}_A\circ f=H\circ G\circ\mathrm{pr}_{A_I}$ on a dense
open subset, so $HG=\mathrm{id}$, and likewise $GH=\mathrm{id}$: $A_I\cong A$ as $k$-varieties, which is false.
So $\SB(V\times A_I)\ne\SB(V\times A)$, i.e.\ $\sbm(x[V])\ne0$; and $(x[V])^2=x^2[V]^2=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{H:t:kodaira}]
Put $e=d-g\ge0$. Let $E$ be an elliptic curve over $k$, and $C$ the smooth projective genus-$2$ curve with affine
model $y^2=f(x^2)$, where $f\in k[u]$ is a separable cubic with $f(0)=1$; it has the $k$-point $(0,1)$. The maps
$(x,y)\mapsto(x^2,y)$ and $(x,y)\mapsto(x^2,xy)$ are degree-$2$ morphisms onto the curves $E_1\colon y^2=f(u)$ and
$E_2\colon v^2=uf(u)$, which have genus one and $k$-points ($\infty$, resp.\ $(0,0)$). The pull-backs of the
invariant differentials, $2x\,dx/y$ and $2\,dx/y$, span $H^0(C,\Omega^1)$, so the induced homomorphism $E_1\times
E_2\to J(C)$ is an isogeny.

Let $V=\Pj^e$ if $\kappa=-\infty$ (then $e\ge1$), and $V=C^\kappa\times E^{e-\kappa}$ if $0\le\kappa\le e$. Then $V$ is smooth,
projective, geometrically integral, of dimension $e$, with a $k$-point, and $\kappa(V)=\kappa$ (Kodaira dimension is
additive on products, $\kappa(C)=1$, $\kappa(E)=0$). We check the hypothesis of Lemma~\ref{H:l:prod}. Morphisms from
$\Pj^e$ to abelian varieties are constant. A $k$-morphism $V=V_1\times\dots\times V_e\to A$ from a product of curves
with $k$-points has the form $\sum_i\phi_i(v_i)-(e-1)c$ with $\phi_i\colon V_i\to A$ (a consequence of the rigidity
lemma \cite{Milne86}); each $\phi_i$ factors through the Jacobian of $V_i$, which is $k$-isogenous to a product of
elliptic curves. Since $A$ is $k$-simple of dimension $g\ge2$, $\Hom_k(E',A)=0$ for every elliptic curve $E'$, so
every $\phi_i$ is constant; the same holds for $A_I$. Now put $Y=V\times A_I$ and $Y'=V\times A$: they have dimension
$d$ and Kodaira dimension $\kappa+0=\kappa$, and Lemma~\ref{H:l:prod} applies.
\end{proof}

\begin{remark}\label{H:r:kodaira}
(1) The same proof works for every $V$ as in Lemma~\ref{H:l:prod}, e.g.\ for a smooth hypersurface of dimension
$\ge2$ with a $k$-point (its Albanese variety is trivial). Every pair $V\times A_I$, $V\times A$ has
$\kappa\le d-g$.

(2) The conclusion of Lemma~\ref{H:l:prod} needs some hypothesis on $V$: for an abelian variety $W$ with
$\Hom_k(A,W)\ne0$ one has $A_I\times W\cong A\times W$ and $x[W]=0$ (Proposition~\ref{D:p:annih}(a)).
\end{remark}

\begin{question}\label{H:q:general}
Is there a nonzero nilpotent of the form $[Y]-[Y']$ with $Y,Y'$ smooth projective varieties of general type? The
hypersurfaces of Theorem~\ref{H:t:lines} are of general type, but their difference is not nilpotent.
\end{question}

\begin{proof}[Proof of Proposition~\ref{H:p:polarization}]
Let $\Lambda=H_1(A,\ZZ)$, a left $\OO$-module, $V=\Lambda\otimes\QQ$, and $E$ a Riemann form on $\Lambda$. The
Rosati involution of a polarization is a positive involution of $\End^0(A)=B$, and the only positive involution of a
definite quaternion algebra over $\QQ$ is the canonical one $b\mapsto\bar b$ \cite{Mumford70}; so
$E(b\lambda,\mu)=E(\lambda,\bar b\mu)$. Then $H_1(A_J,\ZZ)=J\otimes_\OO\Lambda=J\Lambda\subset V$, with the same
complex structure on $V\otimes\RR$. Let $n=\nrd(J)$, so that $\bar JJ=n\OO$ and $J\bar J=n\OO_l(J)$
\cite{Voight21}. For $a,b\in J$, $E(a\lambda,b\mu)=E(\lambda,\bar ab\mu)\in nE(\Lambda,\Lambda)\subseteq n\ZZ$, so
$E/n$ is a Riemann form on $J\Lambda$. Its dual lattice is $\{v:E(v,J\Lambda)\subseteq n\ZZ\}=n\{v:\bar
Jv\subseteq\Lambda^E\}$, where $\Lambda^E=\{v:E(v,\Lambda)\subseteq\ZZ\}$ is an $\OO$-module. We claim
$\{v:\bar Jv\subseteq\Lambda^E\}=n^{-1}J\Lambda^E$: if $v=n^{-1}aw$ with $a\in J$, $w\in\Lambda^E$, then $\bar
Jv\subseteq n^{-1}\bar JJ\Lambda^E=\Lambda^E$; conversely, $\bar Jv\subseteq\Lambda^E$ implies $nv\in J\bar
Jv\subseteq J\Lambda^E$. So the dual of $J\Lambda$ for $E/n$ is $J\Lambda^E$, and the type of the polarization is
given by $J\Lambda^E/J\Lambda\cong J\otimes_\OO(\Lambda^E/\Lambda)$ ($J$ is flat). For a finite $\OO$-module $M$,
$J\otimes_\OO M\cong M$, because $M$ is the sum of its $\ell$-primary parts and $J_\ell\cong\OO_\ell$ for every
$\ell$. Hence the types agree.
\end{proof}

\subsection{Decision problems}\label{H:ss:decision}

\begin{proposition}\label{H:p:abclasses}
Let $A,B$ be abelian varieties over a field $k$ of characteristic $0$. Then $[A]=[B]$ in $\KVar{k}$ if and only if
$A\cong B$, and $([A]-[B])^2=0$ if and only if $A\times A\cong A\times B\cong B\times B$.
\end{proposition}

This restates Proposition~\ref{A:p:avsub} and Theorem~\ref{D:t:class} ((3)$\Leftrightarrow$(6)), recorded here
for the decision problem.

So these questions reduce to isomorphism problems for abelian varieties; we make no claim about their
decidability in general. For the Serre twists themselves the
question is arithmetic: for a right $\OO$-ideal $J$, $[A_J]-[A]$ is always square-zero (Section~\ref{s:prelim}),
and it vanishes if and only if $A_J\cong A$, i.e.\ $J$ is principal. A right ideal $J$ is principal if and only if it
contains an element $\alpha$ with $\nrd(\alpha)=\nrd(J)$ (then $\alpha\OO\subseteq J$ has the same reduced norm, hence
equals $J$). Since $\nrd$ is a positive definite quadratic form on the lattice $J$, this is a finite search. Thus,
once $\OO$ and $J$ are given explicitly, deciding whether $x_J=0$ is a finite computation.

\subsection{Further questions}\label{H:ss:questions}

\begin{question}\label{H:q:nonclosed}
Let $k$ be a non-closed field of characteristic $0$ and $(A,I)$ as in (H) with $g=2$ or $A_I\otimes\bar k\cong
A\otimes\bar k$ (possible when $\End_{\bar k}(A)\supsetneq\OO$). Is $\sigma^2(x)=[\Sym^2A_I]-[\Sym^2A]$ nilpotent
in $\KVar{k}$? It is not in $(\LL)$ by Theorem~\ref{H:t:sym}(1).
\end{question}

\begin{remark}\label{H:r:sigmaL}
Let $k$ be algebraically closed. For a variety $X$ one has $[\Sym^n(X\times\mathbb A^1)]=\LL^n[\Sym^nX]$ (Totaro's lemma, \cite{Gottsche01}), so
$Z_{\LL u}(t)=Z_u(\LL t)$ for all $u\in\KVar{k}$, both sides being additive in $u$; that is,
$\sigma^n(\LL^mu)=\LL^{mn}\sigma^n(u)$. Hence $x\LL^m=0$ implies $\sigma^n(x)\LL^{mn}=0$ for every $n$. So the open
question whether $x\LL^m\ne0$ for all $m$ (Section~\ref{s:blind}) would follow from a positive answer to the next
question for a single $n$.
\end{remark}

\begin{question}\label{H:q:sigmaL}
Is $\sigma^n(x)\LL^j\ne0$ for all $j$, for some $n\ge2$? In particular, are $A_I^{[2]}$ and $A^{[2]}$ (not stably
birational by Theorem~\ref{H:t:sym}) $\LL$-equivalent? Since $[A_I^{[2]}]-[A^{[2]}]=\sigma^2(x)+([\Pj^{g-1}]-1)x$,
a negative answer would show $x\LL^m\ne0$ for all $m$.
\end{question}
\section{Open problems}\label{s:open}

We collect the questions that the paper leaves open, in what we consider their order of importance. Questions
already stated in the body are referred to rather than repeated. Throughout, $A$ is an abelian variety over a
field $k$ of characteristic $0$ with $\End_k(A)=\OO$ a maximal order of class number at least $2$ in a definite
quaternion algebra over $\QQ$, $I$ is a non-principal right ideal, and $x=[A_I]-[A]$.

\subsection{Inverting \texorpdfstring{$\LL$}{L}}

\begin{question}\label{O:q:loc}
Is $x\LL^n\ne0$ in $\KVar{k}$ for every $n\ge0$? Is $\KVar{k}[\LL^{-1}]$ reduced? Are its completion
$\widehat{\mathcal M}_k$ and the Grothendieck ring of algebraic stacks reduced?
\end{question}

This is the main problem (Questions~\ref{A:q:localization}, \ref{E:q:loc} and~\ref{G:q:loc}). The rings in which
motivic integrals and motivic zeta functions take their values are localisations or completions of $\KVar{k}$ at
$\LL$, and nothing in this paper shows that any of them fails to be reduced. By
Corollary~\ref{E:c:localisation}, over an algebraically closed field the first question is equivalent to asking
whether $A_I$ and $A$ are $\LL$-equivalent; and by Theorem~\ref{E:t:Lclass}, over an algebraically closed field
the $\LL$-equivalence class of $A$ is contained in its set of Serre twists $A_J$, so that for the order of
discriminant $11$ the only question is whether the two varieties $A$, $A_I$ form one class or two. Both answers
would be interesting. If $x\LL^n=0$ for some $n$, then $A$ and $A_I$ are $\LL$-equivalent abelian varieties that
are not derived equivalent (Corollary~\ref{E:c:AI}), contrary to the expectation that $\LL$-equivalence of
smooth projective varieties with trivial canonical bundle should be governed by derived equivalence. If
$x\LL^n\ne0$ for all $n$, the localised ring is not reduced.

The obstacle is that the only invariant known to detect $x$ is the stable birational class, which lives on
$\KVar{k}/(\LL)$. Theorem~\ref{E:t:blind} and Proposition~\ref{E:p:profile} describe what a detector would have
to look like: a motivic measure with values in a non-reduced ring in which no power of the image of $\LL$
annihilates the image of $x$, and which is not computed from K\"unneth functors on the additive category generated by $A$. Two
candidates remain untested.

\begin{question}\label{O:q:dg}
Does the measure of Bondal, Larsen and Lunts \cite{BondalLarsenLunts04}, with values in the Grothendieck ring of
pretriangulated dg categories, distinguish $[A_I]$ from $[A]$? That is, is $[D^b(A_I)]\ne[D^b(A)]$ in that
ring?
\end{question}

This measure sends $\LL$ to $1$, and $D^b(A_I)\not\simeq D^b(A)$ by Corollary~\ref{E:c:AI}; but inequivalent
categories can have equal classes, and by Proposition~\ref{E:p:dgkill} the difference dies in the two quotients we could compute, the additive one with an isogeny degree inverted and the integral
numerical one.

\begin{question}\label{O:q:chow}
Are the integral Chow motives of $A_I$ and $A$ isomorphic? Is $K_0$ of the category of integral Chow motives
reduced?
\end{question}

They are isomorphic after inverting any isogeny degree and stably isomorphic in integral homological and
numerical motives (Theorems~\ref{E:t:chowd} and~\ref{E:t:integral}). Question~\ref{H:q:sigmaL} offers a geometric
route to Question~\ref{O:q:loc}: if the Hilbert squares $A_I^{[2]}$ and $A^{[2]}$ are not $\LL$-equivalent,
then $x\LL^m\ne0$ for all $m$.

\subsection{Positive characteristic}

\begin{question}\label{O:q:charp}
Let $k$ be algebraically closed of characteristic $p$, with $p=11$ or $p\ge17$, and let $E_1\not\cong E_2$ be
supersingular elliptic curves. Is $[E_1]\ne[E_2]$ in $\KVar{k}$?
\end{question}

This is the question of Bot, Cangini and van~Santen~\cite{BCvS25} in its sharpest form
(Question~\ref{F:q:main}): the element $[E_1]-[E_2]$ has square zero in $\KVar{k}$, and $\KVar{k}$ is non-reduced
as soon as it is nonzero. We prove it nonzero in the truncation to dimension at most $2$
(Theorem~\ref{F:t:trunc}), and in $\KVar{k}$ under a Bittner-type presentation (Theorem~\ref{F:t:cond}). The
missing step is a stable birational invariant for threefolds and beyond that is additive for the scissor
relations, which at present requires resolution of singularities and weak factorisation. It would be
interesting to know whether the answer could be \emph{negative}: we know of no mechanism in characteristic $p$
that would identify the classes of two non-isomorphic curves.

For the primes $p\in\{2,3,5,7,13\}$, where there is one supersingular curve, the question whether
$\ZZ[\AV_{\bar\FF_p}]$ is reduced is Question~\ref{F:q:other}; a nilpotent there would have to come from abelian
varieties of dimension at least $2$ with non-Hermite endomorphism ring (Corollary~\ref{D:c:nilAV}).

\subsection{The nilradical}

\begin{question}\label{O:q:nil}
Let $k$ be algebraically closed of characteristic $0$. Is the nilradical of $\KVar{k}$ generated, as an ideal,
by the classes $[A_P]-[A]$ of Theorem~\ref{D:t:class} together with $\LL$-torsion? Is its image in
$\KVar{k}/(\LL)=\ZZ[\SB_k]$ the full nilradical of $\ZZ[\SB_k]$?
\end{question}

The second part asks for the non-separative part of the monoid of stable birational classes: pairs of smooth
projective varieties $X,Y$ with $X\times X$, $X\times Y$ and $Y\times Y$ stably birational to one another but
$X$ not stably birational to $Y$. For abelian varieties stable birationality is isomorphism, and
Theorem~\ref{D:t:class} gives the complete answer; by Theorem~\ref{D:t:rigid}, no nilpotent $[A]-[Y]$ in $\KVar{k}$ has $A$ abelian and $Y$ connected, smooth,
projective and not abelian. We know no example that is not built from abelian varieties, and the first open case is
that of surfaces (Question~\ref{D:q:surfaces}): by Proposition~\ref{D:p:surfaces} such surfaces would be
non-uniruled, non-birational, with equal Hodge numbers and Kodaira dimension. A related question is whether a
difference of two varieties of general type can be a nonzero nilpotent (Question~\ref{H:q:general}); note that
for varieties of general type $X\times X$ birational to $X\times Y$ forces $X$ birational to $Y$ whenever the
canonical models can be cancelled, so a positive answer would have to come from the difference between
birational and stably birational equivalence.

Further questions on the structure of the nilradical and the units are Questions~\ref{D:q:units}, \ref{D:q:filt},
\ref{D:q:ideal} and~\ref{D:q:index}: whether $\KVar{k}^\times=\pm(1+\Nil\KVar{k})$, whether $\KVar{k}$ is
torsion-free, and whether the intersection of the powers of the nilradical is zero. Since the nilradical is not
stable under the operations $\sigma^n$ (Corollary~\ref{H:c:notlambda}), one may also ask for the largest
$\lambda$-ideal contained in it; we do not know whether it is zero.

\subsection{Fields and dimensions}

\begin{question}\label{O:q:dim}
What is the least dimension $d(k)$ of an abelian variety over $k$ with non-Hermite endomorphism ring, as a
function of the field $k$ of characteristic $0$? Is $d(k)\le8$ for every $k$? Is $d(k)\in\{2,4,8\}$ always?
\end{question}

We know $2\le d(k)\le4[kF:k]$ for a fixed number field $F$ (Theorem~\ref{C:t:main}), the values listed in
Theorem~\ref{B:t:mindim}, and $d(\RR)=8$. The bound $d(k)\le8$ for all $k$ would follow from one abelian
fourfold over an imaginary quadratic field with the properties of Question~\ref{C:q:bound}; the value $3$ is not
excluded in general, and neither is the range $4<d<8$ for real closed fields that do not embed in $\RR$
(Question~\ref{B:q:mindim}). Over non-closed fields there is a further question which the paper does not touch:
whether a nilpotent $[A]-[Y]$ with $Y$ a non-trivial torsor under an abelian variety can occur in dimension
smaller than $d(k)$.

\begin{question}\label{O:q:arith}
The explicit nilpotent of Theorem~\ref{B:t:fourfoldQ} is nonzero in $\KVar{\QQ}$ and vanishes in $\KVar{\Qbar}$.
What is the kernel of $\KVar{\QQ}\to\KVar{\Qbar}$ on the nilradical? Over which number fields $K$ does this
element survive?
\end{question}

The kernel of base change on the whole ring is large for elementary reasons (already in dimension $0$); the
question is about the interaction with the nilradical, and more generally about the functor
$K\mapsto\Nil\KVar{K}$ on extensions of $\QQ$, which by Corollary~\ref{C:c:persist} has sections that persist
under every extension and by Theorem~\ref{B:t:fourfoldQ} sections that do not.

\subsection{Neighbouring rings}

Section~\ref{s:rings} leaves open whether the following rings are reduced: the subring of $\KVar{k}$ generated
by smooth projective rational varieties, the quotient $\KVar{k}/(\LL-1)$, the subring generated by curves, and
the Grothendieck ring of Chow motives with rational coefficients (Questions~\ref{G:q:loc} and~\ref{G:q:curves}).
The last is reduced if every Chow motive is finite-dimensional in the sense of Kimura
(Theorem~\ref{G:t:num}), so a nilpotent there would refute a standard conjecture; in contrast, the ring of
numerical motives is reduced unconditionally. For the rational subring the situation is the opposite of what one
might expect: by Theorem~\ref{G:t:rat} its nilradical is contained in $(\LL)$, and it is non-reduced as soon as
$x\LL^n\neq0$ for all $n$ (the first part of Question~\ref{O:q:loc}).

Finally, the equivariant, relative and logarithmic variants of $\KVar{k}$, and the Grothendieck rings of
definable sets in the theories for which a universal Euler characteristic has been computed, could be examined
in the same way. For the relative ring $K_0(\mathrm{Var}_S)$ the characteristic-$0$ points of $S$ suffice
(Theorem~\ref{G:t:relative}); whether $K_0(\mathrm{Var}_S)$ can be reduced for some $S$ of positive
characteristic is part of Question~\ref{F:q:other}.

\end{document}